\documentclass[11pt,a4paper]{amsart}
\usepackage{amssymb,amsmath,amsthm,mathtools,mathrsfs,bm}
\usepackage{enumitem,booktabs}
\usepackage[textwidth=165mm,textheight=247mm,centering,headheight=14pt]{geometry}
\usepackage{graphicx}
\usepackage[bookmarksnumbered]{hyperref}
\setlist[enumerate]{topsep=4pt,itemsep=2pt,parsep=1pt}
\setlist[itemize]{topsep=4pt,itemsep=2pt,parsep=1pt}
\allowdisplaybreaks
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb R}
\newcommand{\T}{\mathbb T}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\Div}{\operatorname{div}}
\newcommand{\Curl}{\operatorname{curl}}

\newcommand{\supp}{\operatorname{supp}}
\newcommand{\id}{\operatorname{id}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\ii}{\mathrm i}
\newcommand{\pv}{\operatorname{p.v.}}
\newcommand{\e}{\mathrm e}
\newcommand{\ol}{\overline}
\newcommand{\eps}{\varepsilon}
\newcommand{\loc}{\mathrm{loc}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}

\newcommand{\norm}[1]{\left\|#1\right\|}

\newcommand{\wh}{\widehat}
\newcommand{\sg}{\varsigma}

\newcommand{\fl}{\flat}

\newcommand{\del}{\delta}

\newcommand{\sT}{T_0}

\newcommand{\Arg}{\operatorname{arg}}
\newcommand{\F}{\mathcal F}
\newcommand{\G}{\mathcal G}
\newcommand{\K}{\mathcal K}
\newcommand{\PP}{\mathcal P}
\newcommand{\D}{\mathcal D}

\newcommand{\CC}{\mathbb C}
\newcommand{\RR}{\mathbb R}

\begin{document}
\setlength{\abovedisplayskip}{7pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 3pt}
\setlength{\abovedisplayshortskip}{2pt plus 1pt}
\setlength{\belowdisplayshortskip}{5pt plus 2pt minus 2pt}
\title[Roll-up of a sinusoidal vortex sheet]{Roll-up of a sinusoidal vortex sheet beyond the first curvature singularity}
\author[F. Shao]{Feng Shao}
\address[F. Shao]{Academy of Mathematics \& Systems Science and Hua Loo-Keng Center for Mathematical Sciences, Chinese Academy of Sciences, Beijing 100190, China}
\email{fshao@amss.ac.cn}

\author[D. Wei]{Dongyi Wei}
\address[D. Wei]{School of Mathematical Sciences, Peking University, Beijing 100871, China}
\email{jnwdyi@pku.edu.cn}

\author[Z. Zhang]{Zhifei Zhang}
\address[Z. Zhang]{School of Mathematical Sciences, Peking University, Beijing 100871, China}
\email{zfzhang@math.pku.edu.cn}

\date{\today}
\begin{abstract}
In this paper, we consider the Birkhoff-Rott equation with initial data $z(0,x)=x+\eps\e^{\ii\phi}\sin x$. For every fixed $\phi$ and sufficiently small $\eps>0$, we prove that the analytic solution develops a curvature singularity in finite time. There is one singular point in each period if $\sin\phi\ne\cos\phi$ and there are two singular points if $\sin\phi=\cos\phi$. We determine the first singular time up to an error of order $o(1/|\log\eps|)$. We prove that the limiting curve has a term of order $3/2$ at each singular point and obtain a holomorphic extension on a logarithmic covering of each side of the point. Using a two-center self-similar solution constructed in a companion paper, we continue the vortex sheet beyond the singular time. At each singular point the two parts of the sheet roll up into algebraic spirals with different centers. We determine the terms of orders one and $3/2$ in the distance between the centers as a function of the time elapsed since the formation of the singularity. The sign of the second coefficient uses an additional computer-assisted estimate for the odd part of the linearized equation. The velocity of the continued sheet is a weak solution of the incompressible Euler equations satisfying the local energy equality.
\end{abstract}
\maketitle
\setcounter{tocdepth}{2}
\tableofcontents
\section{Introduction}\label{Sec.introduction}

In this paper, we study the evolution of a periodic vortex sheet before and after the formation of the first curvature singularity. Let $z(t,x)$ denote the position of the vortex sheet, where $x$ is the circulation variable. We identify $\R^2$ with $\C$ and take the circulation in one period to be $2\pi$. The vorticity $\omega$ on the cylinder $\T\times\R$, $\T=\R/(2\pi\Z)$, is given by
\[
	\int_{\T\times\R}\varphi(y)\dd\omega(t,y)=\int_0^{2\pi}\varphi(z(t,x))\dd x,\qquad
	\varphi\in C_c^\infty(\T\times\R).
\]
In particular, the strength of the sheet per unit arc length is $1/|z_x|$. Taking the average of the limiting velocities on the two sides of the sheet, we get the Birkhoff-Rott equation \cite{Birkhoff,Rott}
\begin{equation}\label{br}
	\left\{
	\begin{aligned}
		\partial_t\ol{z(t,x)}&=\frac1{2\pi\ii}\pv\int_\R\frac{\dd x'}{z(t,x)-z(t,x')},\\
		z(t,x+2\pi)&=z(t,x)+2\pi,\\
		z(0,x)&=x+\eps\e^{\ii\phi}\sin x .
	\end{aligned}
	\right.
\end{equation}
Here $\ii=\sqrt{-1}$, the bar denotes complex conjugation and $\pv$ denotes the Cauchy principal value. At infinity we take the limit over symmetric intervals. By pairing the translates of one period, we can write the first equation in \eqref{br} as
\begin{equation}\label{Eq.BR}
	\partial_t\ol{z(t,x)}=\frac1{4\pi\ii}\pv\int_0^{2\pi}\cot\left(\frac{z(t,x)-z(t,x')}{2}\right)\dd x' .
\end{equation}
We refer to \cite{Saffman,MB} for the derivation of the equation.

In 1979, Moore \cite{Moore79} studied \eqref{br} with $\phi=\pi/2$. He predicted that for small $\eps>0$ the solution develops a curvature singularity at a finite time $T$. Near the singular point, $z(T,x)$ has a term of order $|x|^{3/2}$. Thus, although the curvature becomes infinite, the tangent and the strength of the sheet are continuous at the singular point. A natural question is how the vortex sheet evolves after the singular time.

An interesting answer to this question was proposed by Pullin and Shen \cite{PullinShen}. In their calculation, the two parts of the sheet on the two sides of the singular point wind around two different points as soon as $t>T$. The distance between the two centers is of order $t-T$. Moreover, they found a correction of order $(t-T)^{3/2}$ due to the part of the vortex sheet away from the centers. One would like to justify such a motion for a solution of \eqref{br}. In particular, the initial value in \eqref{br} and the trace at time $T$ cannot be prescribed independently.

We will construct a solution with the above properties. There are two questions concerning the first singularity which arise in carrying out the construction. What happens if the initial perturbation belongs to the decaying part of the linearized equation? To what extent can we continue the sheet at the singular time as a function of the complex circulation variable? We will see that in the former case there are two points of curvature blow-up in each period. We will also see why the usual expansion in a sector at each singular point has to be supplemented by an estimate on a logarithmic covering.

\subsection{Main results}

We use the signed curvature
\[\kappa(t,x)=\frac{\Im(\ol{z_x(t,x)}z_{xx}(t,x))}{|z_x(t,x)|^3}.\]
Put $\lambda=\sin\phi-\cos\phi$. If $\lambda<0$, replace $z(t,x)$ by $z(t,x+\pi)-\pi$ and $\phi$ by $\phi+\pi$. In the following we use the new coordinates so that $\lambda\ge0$. In the original coordinates the singular point for $\lambda<0$ corresponds to $x=\pi$ modulo $2\pi$.
\begin{theorem}\label{main}
	Fix $\phi\in\R$. Let $\eps>0$ be sufficiently small depending on $\phi$. Define $m$ and the positive number $\sT$ by
	\begin{align}
		m=1,\qquad &\eps\lambda\sT\e^{\sT/2}=4/\e &&(\lambda>0),\label{time1}\\
		m=2,\qquad &\eps^2\cos^2\phi\,\sT\e^{\sT}=4/\e &&(\lambda=0).\label{time2}
	\end{align}
	The analytic solution of \eqref{br} has a first curvature singularity at time $T$. Write $\del=1/\sT$. Then
	\begin{equation}\label{time}
		T=\sT+O(\del^{1/m}),\qquad
		\sup_{0\le t<T}\|z(t)-\id\|_{C^{1,1/2}(\T)}\le C\del.
	\end{equation}
	In particular the chord quotient has modulus at least $1-C\del$. In the case $m=1$ the only singularity modulo $2\pi$ occurs at $x_1=0$. In the case $m=2$ there are two singularities at opposite labels $x_1=-\pi/2+O(\sqrt\del)$ and $x_2=-x_1$.

	The curve converges in $C^1$ to a $C^{1,1/2}$ trace, analytic away from these labels. Put $z_j=z(T,x_j)$ and $p_j=z_x(T,x_j)$. There are constants $C_j$ such that
	\begin{equation}\label{cj}
		p_j=1-\frac{2(1-\ii)}{m}\del+O(\del^{1+1/m}),\qquad
		C_j=\sqrt{2/m}+O(\del^{1/m}).
	\end{equation}
	For real $l\to0$ and fixed $\eps$ we have
	\begin{equation}\label{trace}
		z(T,x_j+l)=z_j+p_jl+
		\tfrac43\del(1-\ii)p_j l\,\re(C_j\sqrt{-\ii l})
		+O_\eps\big(|l|^2(1+|\log|l||)^4\big).
	\end{equation}
	Here we take the principal branch of the square root. On each side the corresponding expansion holds holomorphically in a sector specified in Proposition~\ref{sector}. Moreover
	\begin{equation}\label{curv}
		K_-:=\lim_{t\uparrow T}\sqrt{T-t}\,\|\kappa(t)\|_\infty
		=\sqrt2\,\del\max_j\sup_{w\in\R}|\re(-\ii C_j(1-\ii w)^{-1/2})|.
	\end{equation}
	For $m=1$ we have $C_1>0$, $K_-=\del C_1/2$ and the coefficient of $(1-\ii)p_1\sgn(l)|l|^{3/2}$ in \eqref{trace} is exactly $4\sqrt2 K_-/3$.
\end{theorem}
We next state the result on the continuation of the vortex sheet. Write $\mathcal Z$ for the two-center self-similar profile in \cite[Theorem 1.2]{SWZexist}. The equation and all the properties of the profile used for the construction are given in Definition~\ref{Def.profile} below. In particular, $\mathcal Z$ is odd and
\begin{equation}\label{c.profile}
	\begin{aligned}
		&c_{\rm sp}=\mathcal Z(0+),\qquad |c_{\rm sp}-(.22546841194624-.07630591449543\ii)|<7.7\times10^{-10},\\
		&.476061328<2|c_{\rm sp}|<.476061332,\qquad 2.9046012<B_{\rm sp}<2.9046093,
	\end{aligned}
\end{equation}
where $B_{\rm sp}$ is the coefficient of the leading term in the angle of the spiral. In Figure~\ref{Fig.profile} we plot the two arms of the approximate solution used in \cite{SWZexist}.

\begin{figure}[tb]
	\centering
	\includegraphics[width=.965\linewidth]{Jan2027-Rollup-Profile.pdf}
	\caption{The reference curve for $\mathcal Z$. On the right we have translated the origin to $c_{\rm sp}$ and enlarged the part of the curve in the square on the left. Only finitely many turns are shown.}\label{Fig.profile}
\end{figure}

At a singular point set
\[\ol{V_j}=\frac1{2\pi\ii}\pv\int_\R\frac{\dd y}{z_j-z(T,y)} .\]
The principal value exists. Indeed, the difference between the integrand and $1/(p_j(x_j-y))$ is $O(|x_j-y|^{-1/2})$ near $x_j$ by \eqref{trace}.

\begin{theorem}\label{Thm.roll}
	Let $z$ be the solution given by Theorem~\ref{main}. There exist $T_+>0$, $1/4<\vartheta<1/2$ and a continuation of $z$ to $T<t<T+T_+$ with the following properties.
	\begin{enumerate}[label=\textup{(\roman*)}]
		\item For $x\notin\bigcup_{j=1}^m(x_j+2\pi\Z)$ the curve is continuously differentiable in $(t,x)$ and satisfies the first two equations of \eqref{br}. For $0<h<T_+$, with the supremum taken over the same labels,
		\[\sup_x\big(|\partial_t z(T+h,x)|+h^{-1}|z(T+h,x)-z(T,x)|\big)\le C_\eps .\]
		The quotient of chords is bounded from below by a positive constant. For each compact interval $J$ avoiding the singular labels, $z(T+h,\cdot)$ is smooth on $J$ for $h>0$ sufficiently small depending on $J$. For each integer $l\ge0$ we have
		\[
			\|z(T+h,\cdot)-z(T,\cdot)-hV\|_{C^l(J)}=O_{\eps,J,l}(h^2)\qquad\text{as }h\downarrow0,
		\]
		where $V$ is the velocity of the sheet at $T$.
		\item Let $h_j=h/|p_j|^2$. For every compact interval $J\Subset\R\setminus\{0\}$ we have
		\begin{equation}\label{c.inner}
			z(T+h,x_j+h_jQ)=z_j+h V_j+\frac{h}{\ol p_j}\mathcal Z(Q)+O_{\eps,J}(h^{1+\vartheta})
			\quad\hbox{in } C^{1,1/4}(J).
		\end{equation}
		The two endpoints issuing from $z_j$ satisfy
		\begin{equation}\label{c.centres}
			C_j^\pm(T+h):=\lim_{x\to x_j^\pm}z(T+h,x)
			=z_j+hV_j\pm\frac{h}{\ol p_j}c_{\rm sp}+O_\eps(h^{1+\vartheta}).
		\end{equation}
		The arcs including their endpoints are embedded and disjoint modulo the period. For each fixed $h\in(0,T_+)$, let $\theta_j^\pm$ be a continuous argument of $z(T+h,x)-C_j^\pm(T+h)$ on the corresponding arm. Then
		\[
			\lim_{x\to x_j^\pm}\theta_j^\pm=+\infty,\qquad
			\lim_{x\to x_j^\pm}\theta_j^\pm|z(T+h,x)-C_j^\pm(T+h)|=\frac{h}{|p_j|}\sqrt{\frac{B_{\rm sp}}{2\pi}} .
		\]
		\item Let $\omega=z(t,\cdot)_\#\dd x$ on the cylinder and let $u$ be the velocity given by the periodic Biot-Savart law. Then $\omega$ is nonnegative and $u$ is a locally bounded weak solution of the incompressible Euler equations on $0<t<T+T_+$. For some $p_{\rm E}\in L^1_{\loc}$ we have, in the sense of distributions,
		\begin{equation}\label{Eq.energyMain}
			\partial_t\frac{|u|^2}2+\Div\left(\left(\frac{|u|^2}2+p_{\rm E}\right)u\right)=0.
		\end{equation}
		In particular \eqref{Eq.energyMain} holds across $t=T$.
	\end{enumerate}
\end{theorem}

In Figures~\ref{Fig.local.evolution} and \ref{Fig.exceptional.phase} we illustrate the geometry of Theorems~\ref{main} and \ref{Thm.roll}. In particular, for $\phi=\pi/4$ there are two singular labels and hence four spiral centers in each period after $T$.

\begin{figure}[tb]
	\centering
	\includegraphics[width=.96\linewidth]{Jan2027-Rollup-LocalEvolution.pdf}
	\caption{Schematic evolution near one singular point in tangent coordinates. At $T$ the tangent remains continuous while the curvature is unbounded. The third panel uses the reference two-center curve in Figure~\ref{Fig.profile}, not a numerical time integration of \eqref{br}.}\label{Fig.local.evolution}
\end{figure}

\begin{figure}[tb]
	\centering
	\includegraphics[width=.96\linewidth]{Jan2027-Rollup-ExceptionalPhase.pdf}
	\caption{Schematic comparison of $\phi=\pi/2$ (one singular point) and $\phi=\pi/4$ (two singular points). For $\phi=\pi/4$ the labels are $x_1=-\pi/2+O(\sqrt\delta)$ and $x_2=-x_1$; they are drawn at their leading-order values. The two arms issuing from each singular point wind around their own centers, and the regular arcs between them remain connected. The sizes of the spiral pairs are illustrative.}\label{Fig.exceptional.phase}
\end{figure}

In \eqref{c.centres} the first term of the relative motion of the centers depends on the tangent at $x_j$. It is independent of the coefficients of order $3/2$ in \eqref{trace}. Do these coefficients affect the motion of the centers? To state the answer, put
\begin{equation}\label{Eq.coefs}
	d_{j,\sigma}=\frac{4\sigma\delta}{3}\Re(C_j\e^{-\sigma\ii\pi/4}),\qquad
	d_{o,j}=\frac{d_{j,+}-d_{j,-}}2=\frac{2\sqrt2}3\delta\Re C_j,\qquad \sigma=\pm1 .
\end{equation}
Thus $d_{o,j}>0$ for small $\eps$. Denote the distance between the two centers issuing from $z_j$ by $D_j(h)=|C_j^+(T+h)-C_j^-(T+h)|$.

\begin{theorem}\label{Thm.distance}
	For every $1/2<\nu<1$ we can choose the continuation in Theorem~\ref{Thm.roll} so that
	\begin{equation}\label{c.distance}
		D_j(h)=\frac{2|c_{\rm sp}|}{|p_j|}h+\frac{2d_{o,j}}{|p_j|^2}P_0 h^{3/2}+O_{\eps,\nu}(h^{1+\nu}),\quad j=1,\ldots,m .
	\end{equation}
	Here $P_0$ depends only on the profile $\mathcal Z$ and satisfies
	\begin{equation}\label{Eq.Pbounds}
		-.874<P_0<-.521 .
	\end{equation}
	In particular, if $m=1$, then
	\begin{equation}\label{c.relation}
		\frac{|p_1|^2}{K_-}\lim_{h\downarrow0}
		\frac{D_1(h)-2|c_{\rm sp}|h/|p_1|}{h^{3/2}}=\frac{8\sqrt2}3P_0 .
	\end{equation}
\end{theorem}

\begin{figure}[tb]
	\centering
	\includegraphics[width=.96\linewidth]{Jan2027-Rollup-Distance.pdf}
	\caption{Illustration of the expansion \eqref{c.distance}. Here $A_j=2|c_{\rm sp}|/|p_j|$ and $B_j=2d_{o,j}P_0/|p_j|^2$. The curves on the left illustrate a positive leading coefficient and a negative second coefficient; they are not numerical data. On the right we indicate the interval \eqref{Eq.Pbounds} for the limiting coefficient $P_0$.}\label{Fig.center.distance}
\end{figure}

Several remarks are in order.

\noindent (1) At the single singular point we have $z_1=V_1=0$ by oddness. For $m=2$ one has to subtract the velocity at each of the two singular points in deriving \eqref{c.inner}. Also, in general $d_{j,+}+d_{j,-}$ need not vanish. The corresponding even part of the first correction has the same limit at the two centers. We will subtract the two center positions before taking the absolute value.

\noindent (2) Theorems~\ref{main} and \ref{Thm.cover} below are independent of the construction of $\mathcal Z$. The continuation in Theorem~\ref{Thm.roll} works for every profile satisfying Definition~\ref{Def.profile}, with its own $c_{\rm sp}$ and $B_{\rm sp}$. It is only in obtaining \eqref{Eq.Pbounds} and excluding a logarithmic term from the difference of the two center positions that we use further estimates on a particular profile. In Subsections~\ref{s:inverse} and \ref{s:sign} we prove the invertibility on the odd subspace at $1/2$ and estimate the value of the solution at the center. The invertibility used in constructing the profile in \cite{SWZexist} does not imply this assertion.

\noindent (3) We construct a continuation with precisely the $m$ pairs of spiral centers described in Theorem~\ref{Thm.roll}. No point of an open regular arc is cut in this construction. We do not claim uniqueness under this restriction. If one also allows a pair to start at a regular point, the same incoming solution has a continuum of weak continuations with nonnegative vorticity. We return to this question in Section~\ref{Sec.motion}. We do not know whether desingularization of the kernel or a limit of thin vortex layers leads to the continuation in Theorem~\ref{Thm.roll}.

We give two consequences of Theorem~\ref{main}. The first one concerns the time of formation. The second one concerns the entire sheet at this time.
\begin{corollary}\label{refined}
	Put $L_\eps=\log(1/\eps)$. For $\lambda>0$ let
	\[
		b=-\frac{\cos(2\phi)-\sin(2\phi)}{\lambda^2},\qquad
		\beta=\frac{\cos\phi+\sin\phi}{\lambda}.
	\]
	Then
	\begin{align}
		T&=\sT+\frac{2b+2\beta-3}{\sT}+o(\sT^{-1}),\label{moretime}\\
		\sT&=2L_\eps-2\log L_\eps+2\log(2/(\e\lambda))+o(1).
	\end{align}
	For $\lambda=0$ we have $T=2L_\eps-\log L_\eps+\log(4/\e)+o(1)$.
\end{corollary}

For the exceptional phases we will also prove
\[
	T=T_0-\frac{17}{4T_0}+o(T_0^{-1}),\qquad
	x_1=-\frac\pi2-\frac{5\sgn(\cos\phi)}{3\sqrt{T_0}}+o(T_0^{-1}),\qquad x_2=-x_1 .
\]
See Proposition~\ref{exceptional} below.
\begin{corollary}\label{lambert}
	In the case $m=1$ with the singular label at zero, define $d_n=n^{n-2}\e^{-n}/n!$. Then
	\begin{equation}\label{whole}
		\left\|z(T,x)-x+2\del(1-\ii)\sum_{n=1}^\infty d_n\sin(nx)\right\|_{C^{1,1/2}(\T)}\le C\del^2 .
	\end{equation}
\end{corollary}

In the proof of Theorem~\ref{Thm.roll} we will use the following result for the solution of Theorem~\ref{main}. We state it separately to specify the domain in which we need the estimate. We write $r=\e^\zeta$ and continue $\sqrt r$ from the positive real axis, so that $r^{3/2}=\e^{3\zeta/2}$.

\begin{theorem}\label{Thm.cover}
	For some $d_*>0$ depending on $\eps$ and $\phi$, the two functions $\zeta\mapsto z(T,x_j\pm\e^\zeta)$ extend holomorphically to
	\[\D(d_*)=\{\zeta\in\C:\Re\zeta+|\Im\zeta|<\log d_*\}.\]
	With the constants in \eqref{Eq.coefs} we have, for $\sigma=\pm1$,
	\begin{equation}\label{c.exp}
		\frac{z(T,x_j+\sigma r)-z_j}{p_j}
		=\sigma r+(1-\ii)d_{j,\sigma}r^{3/2}
		+O_\eps\left(|r|^2(1+|\log|r||)^4\right),\qquad \zeta\in\D(d_*).
	\end{equation}
	The constant in the error is independent of $\Im\zeta$.
\end{theorem}

To see the difference between \eqref{trace} and \eqref{c.exp}, let $|r|=d_*\e^{-N}$. In \eqref{c.exp} we can let the argument of $r$ vary from $-N$ to $N$. In particular, no convergent expansion in half-integer powers is assumed.

\subsection{Previous results and the work of Pullin and Shen}

The instability of a surface of discontinuity in a fluid goes back to Helmholtz \cite{Helmholtz} and Kelvin \cite{Thomson}. For instance, write $z(t,x)=x+w(t,x)$ and set $w=(1-\ii)f+(1+\ii)g$ with $f,g$ real valued. By linearizing \eqref{Eq.BR} at $z=x$, we get
\begin{equation}\label{Eq.introlinear}
	\partial_t\ol w=\frac{\ii}2|\partial_x|w,\qquad \partial_t f=\frac12|\partial_x|f,\qquad \partial_t g=-\frac12|\partial_x|g,
\end{equation}
where $|\partial_x|$ is the Fourier multiplier with symbol $|\xi|$. Therefore the growth rate of the unstable mode tends to infinity as $|\xi|\to\infty$. The nonlinear evolution of the instability, in particular the formation and pairing of large vortices, has been studied extensively in experiments on shear layers. We refer to Thorpe \cite{Thorpe71,Thorpe73,Thorpe12}, Brown and Roshko \cite{BrownRoshko} and Winant and Browand \cite{WinantBrowand}. In \eqref{Eq.BR} we neglect the thickness of the shear layer, viscosity and stratification.

For the Cauchy problem with analytic initial data, see Sulem, Sulem, Bardos and Frisch \cite{SSBF} and the abstract Cauchy-Kowalewski theorem of Nirenberg \cite{Nirenberg}. Caflisch and Orellana \cite{CO86} studied the lifespan of small analytic perturbations of the flat sheet. By choosing the data on the decaying modes and solving for the remaining components, Duchon and Robert \cite{DR} constructed global solutions. Caflisch and Orellana \cite{CO89} constructed singular solutions of the nonlinear equation and proved ill-posedness in Sobolev spaces. The different behavior of the two components in \eqref{Eq.introlinear} is also important for the construction of singularities in this paper. On the other hand, if a solution stays sufficiently regular on an open time interval, it enjoys much higher regularity in the interior of the interval. We refer to Lebeau \cite{Lebeau} and Wu \cite{Wu} for regularity and analyticity results. For the linearized problem on a circle we refer to Wilcox and Murray \cite{WilcoxMurray}.

The analysis of Moore \cite{Moore79} starts with a single Fourier mode of small amplitude. One has to follow many more modes, since a mode of frequency $k$ generated by the nonlinearity can grow like $\e^{|k|t/2}$. The approach of complex singularities to the real axis and the order of the singularity on the sheet were studied by Meiron, Baker and Orszag \cite{MBO}, Krasny \cite{Krasny86a}, Caflisch and Semmes \cite{CaflischSemmes}, Shelley \cite{Shelley} and Ely and Baker \cite{ElyBaker}. In particular, a bound on the slope is consistent with an unbounded curvature. Cowley, Baker and Tanveer \cite{CBT} studied the formation of Moore singularities by considering the equation in the complex circulation plane. The corresponding questions for layers of small positive thickness are also of interest. See Moore \cite{Moore78}, Baker and Shelley \cite{BakerShelley}, Caflisch, Lombardo and Sammartino \cite{CLS}, Caflisch, Gargano, Sammartino and Sciacca \cite{CGSS} and Baker, Chang, Llewellyn Smith and Pullin \cite{BCLP}.

One way to study the solution after the time of singularity formation is to regularize the Birkhoff-Rott integral. Point vortex calculations go back to Rosenhead \cite{Rosenhead}. See also Moore \cite{Moore74} and Higdon and Pozrikidis \cite{HigdonPozrikidis}. Krasny \cite{Krasny86b,Krasny87} computed the roll-up of periodic sheets and of trailing vortex sheets by desingularizing the kernel. For further numerical studies of roll-up, see Nitsche and Krasny \cite{NitscheKrasny}, Krasny and Nitsche \cite{KN} and Baker and Pham \cite{BakerPham}. When the sheet has wound many times around a point, a regularization length which is small compared with the radius may still be large compared with the distance between two consecutive turns. To recover the original equation one needs estimates which hold as the regularization length goes to zero. For a desingularization of analytic solutions before loss of regularity, we refer to Enciso, Fern\'andez and Meyer \cite{EFM}.

Another approach is to look for a self-similar solution. In the problem of roll-up of a semi-infinite sheet, Kaden \cite{Kaden} approximated the velocity near the center by that due to the circulation inside a circle. For a generalization of Kaden's problem and for the determination of the large scale shape of the sheet, we refer to Pullin \cite{Pullin78} and Pullin and Phillips \cite{PP}. Related problems occur in the study of trailing and starting vortices. See Moore and Saffman \cite{MooreSaffman}, DeVoria and Mohseni \cite{DeVoriaMohseni} and Pullin and Sader \cite{PSader}. The form of the spiral depends on the distribution of circulation. In particular, for an algebraic spiral the radius decays as a power of the angle. For logarithmic spirals, see Prandtl \cite{Prandtl}, Alexander \cite{Alexander}, Kambe \cite{Kambe}, Kaneda \cite{Kaneda}, Elling and Gnann \cite{EG} and Cie\'slak, Kokocki and O\.za\'nski \cite{CKO,CKOinst}.

Elling \cite{Elling,Elling2} constructed self-similar solutions of the Euler equations with algebraic spirals. See also \cite{SWZ1} and the work of Bieganowski, Cie\'slak and Siemianowski \cite{BCS} on the initial trace. In \cite{SWZ2}, we constructed self-similar algebraic spiral vortex sheets with $m$-fold symmetry for sufficiently large $m$. In these solutions all the arms wind around the same point. In the problem considered here, there is one arm around each of two distinct points. In particular the two centers have nonzero velocities and the problem cannot be reduced to the one in \cite{SWZ2} by taking $m=2$. For earlier studies on similarity solutions with two branches we refer to Pullin \cite{Pullin89} and Sohn \cite{Sohn}.
We explain in more detail the relation of our results with the work of Pullin and Shen \cite{PullinShen}. There are three stages in their analysis. The distinction between the last two stages is important in interpreting the power $3/2$ in \eqref{c.distance}.

First, the initial value in \cite[(2.5)]{PullinShen} is exactly the one in \eqref{br}. In terms of the two components in \eqref{Eq.introlinear}, we have
\[
	f(0,x)=-\frac{\eps}2(\sin\phi-\cos\phi)\sin x,\qquad
	g(0,x)=\frac{\eps}2(\sin\phi+\cos\phi)\sin x .
\]
Pullin and Shen assumed $\lambda\ne0$ in the large time expansion following \cite[(2.17)]{PullinShen}. We consider this case first and use the translation in the beginning of this paper to take $\lambda>0$. In computing the positive Fourier coefficient of order $n$, they first retained the coefficient of $\eps^n$ and then took its leading term as $t\to\infty$. The coefficient of $t^{n-1}\e^{nt/2}$ so obtained is a constant multiple of the coefficient determined by the recursion in \cite[(2.19)]{PullinShen}. In fact, if $W_0$ denotes the principal branch of the Lambert function, then their generating function is
\[
	-\frac12 W_0(-\lambda y)\big(W_0(-\lambda y)+2\big)
	=\sum_{n\ge1}\frac{n^{n-2}}{n!}\lambda^n y^n .
\]
At $\lambda y=1/\e$ we recover the coefficients in Corollary~\ref{lambert}. Also, the value $s_c$ in \cite[(2.30)]{PullinShen} is precisely
\[T_0=2W_0\left(\frac{2}{\e\lambda\eps}\right).\]
Thus both the leading time and the coefficients of the series in Corollary~\ref{lambert} have a counterpart in their analysis. An estimate of a fixed coefficient in the expansion with respect to $\eps$ does not give the error in \eqref{whole}, since the time at which we are estimating the solution tends to infinity as $\eps$ goes to zero.

There is a difference between the series in \eqref{whole} and the function used in \cite[(2.34)]{PullinShen} to approximate the critical sheet. In summing the Fourier series, Pullin and Shen replaced $d_n$ by its equivalent $(2\pi)^{-1/2}n^{-5/2}$ as $n\to\infty$. As pointed out after (2.34) in their paper, the lower modes also contribute to the shape of the sheet. For instance, $\sum_{n\ge1}nd_n=1$, whereas the sum obtained by the above replacement is $\zeta(3/2)/\sqrt{2\pi}$. It follows that the coefficients of $1/T_0$ in the tangent at zero are different. On the other hand, the difference of the two series has a bounded second derivative by Stirling's formula. Thus it has no effect on the coefficient of $\sgn(x)|x|^{3/2}$ in the leading term of the displacement. In our notation $d_{o,1}=4/(3T_0)+O(T_0^{-2})$, in agreement with the small amplitude limit in \cite[(6.9)]{PullinShen}.

For the correction to the time, we make the comparison using the convention $t=s+\alpha_1/s+O(s^{-2})$ of \cite[(A6)]{PullinShen}. With $\alpha_1$ as printed in (A13) of that paper, we have
\begin{equation}\label{Eq.timecomparison}
	\alpha_1=-4+\frac{2-4\cos(2\phi)}{1-\sin(2\phi)},\qquad
	2b+2\beta-3=\alpha_1-1.
\end{equation}
We specify this convention since the relation between $s$ and $t$ as written in (2.28) of the same paper gives the opposite sign upon inversion. The second identity in \eqref{Eq.timecomparison} follows from $\lambda^2=1-\sin(2\phi)$ and $\lambda(\cos\phi+\sin\phi)=-\cos(2\phi)$. For $\phi=\pi/2$ the coefficient in \eqref{moretime} is $1$. In our calculation the reflected positive Fourier part of the logarithmic derivative contributes $-1$ to this coefficient. Indeed its integral along the characteristic which gives the first singularity converges to $-1/2$. This term is exponentially small when the characteristic is far from the real line. We compute its integral near the time of contact in the proof of Corollary~\ref{refined}.

For $\lambda=0$, the first term of the growing component vanishes identically in the linearized equation. One cannot obtain \eqref{time2} by letting $\lambda\to0$ in \eqref{time1}. The logarithm of the tangent already has a nonzero projection on the growing component at the second harmonic. This accounts for the change of the coefficient of $\log\log(1/\eps)$ in Corollary~\ref{refined} and for the appearance of two singularities. The estimates in this paper are for a fixed $\phi$. We do not consider the transition when $\lambda$ tends to zero together with $\eps$.

Second, Pullin and Shen considered the continuation of the approximate critical sheet. Write $\tau=t-T>0$. They continued the polylogarithm occurring in the sum of the Fourier series across the circle of convergence, with different limiting values at the cut. They also calculated successive time derivatives in the Birkhoff-Rott equation for nonzero circulation. The first two derivatives have terms of orders $|x|^{1/2}$ and $|x|^{-1/2}$ near zero. In their intermediate region, a term of the form $\tau^n x^{3/2-n}$ for $x>0$ is comparable to $x^{3/2}$ when $x$ is comparable to $\tau$. They summed a family of singular terms under the approximations described in \cite[Section 5]{PullinShen}. Continuing the resulting expression to the two ends gives a separation of order $\tau^{3/2}$ for the unrolled sheet. The expansion at fixed nonzero $x$ gives no description of the infinitely many turns at an end.

Finally, in their inner region, let $b_{\rm PS}$ denote the tangent used in matching to the intermediate region. Up to the first correction, their expansion in \cite[(6.1)-(6.5)]{PullinShen} takes the form
\[
	\eta=\frac{|b_{\rm PS}|^2x}{\tau},\qquad
	z_{\rm III}=\frac{\tau}{\ol{b_{\rm PS}}}
	\left(\omega_0(\eta)+\frac{\sqrt\tau}{|b_{\rm PS}|}\omega_1(\eta)\right).
\]
The equation for $\omega_0$ is nonlinear. In the notation of their similarity problem the exponent is $p=1$. By extending $\omega_0$ as an odd function, their equation (6.4) becomes \eqref{Eq.profile} below. In particular the straight sheet satisfies the equation and the leading matching condition. Using a different branch of solutions computed earlier by Pullin \cite{Pullin89}, they obtained two distinct centers of roll-up. They compared the innermost part of the computed arm with a Kaden spiral. The equation for $\omega_1$ is linear, with prescribed growth of order $\eta^{3/2}$ at infinity. In \cite[Section 6.4]{PullinShen} they observed numerically that the correction moves the two spirals towards one another relative to the leading motion. Thus the two different powers in \eqref{c.distance}, as well as the direction of the correction, were already suggested by their inner calculation.

In Theorem~\ref{Thm.roll} we use the tangent $p_j$ of the solution at the first singular time. The estimates on the two sides of that time concern the same sheet in the original circulation variable. In particular the singularity at which the spirals start is determined by the initial sine in \eqref{br}. For the correction we have to take into account the change in the velocity at the singular point and the possible poles of the inverse of the linearized operator. The infinite integral for the correction will be written with a subtraction at infinity. At a single symmetric singularity the subtractions on the two arms cancel in symmetric truncations, which gives the form of the integral in \cite[(6.5)]{PullinShen}. At the two singularities for $\lambda=0$ there is no such local symmetry. Formula \eqref{c.distance} follows in both cases by solving for the odd part and estimating its value at the center. It gives, in particular, the relation \eqref{c.relation} between the maximum curvature before the singularity and the motion of the two centers after the singularity.

The existence of the above solution does not exclude a different similarity solution with two arms winding about a common point. The latter problem was also discussed in \cite[Sections 6 and 7]{PullinShen}. The estimates in the present paper do not compare the two possible motions under a selection procedure.

The question of continuation can also be studied in the framework of weak solutions of the Euler equations. One difficulty in passing to the limit in the momentum equation is the possible concentration of the kinetic energy. See DiPerna and Majda \cite{DiPernaMajda}. Delort \cite{Delort} proved global existence for vortex sheet initial data with distinguished sign. Schochet \cite{Schochet} gave a proof using the weak vorticity formulation. The equivalence criterion of Lopes Filho, Nussenzveig Lopes and Schochet \cite{LNS} assumes, in particular, uniform arclength bounds in balls. In the present problem every neighborhood of either center contains an arc of infinite length. We will use the circulation variable to estimate the mass of the sheet in small balls and to prove the weak Euler equations directly.

For nonuniqueness by convex integration we refer to Sz\'ekelyhidi \cite{Szekelyhidi} and Mengual and Sz\'ekelyhidi \cite{MS}. Here we keep the vorticity a nonnegative measure carried by curves on the interval on which the sheets roll up. In particular the local energy equality is obtained for the actual velocities induced by these curves.

\subsection{Notations and organization of the paper}

We write $\T=\R/(2\pi\Z)$. Unless otherwise specified, we identify a vector $(x_1,x_2)$ with $x_1+\ii x_2$, so that $x^\perp=\ii x$ and $x\cdot y=\Re(\ol x y)$. If $\mu$ is a measure, $X_\#\mu$ denotes its pushforward by $X$. We denote by $C$ a positive constant which may be different from line to line. We write $A\lesssim B$ if $A\le CB$ and $A\asymp B$ if $A\lesssim B$ and $B\lesssim A$. A subscript indicates dependence on the corresponding parameter. We use $J\Subset I$ to denote that the closure of $J$ is a compact subset of the open set $I$.

The organization of the paper is as follows. In Section~\ref{Sec.overview} we explain the main ideas of the proof. In Section~\ref{Sec.sine} we construct the solution up to the first singular time. In Section~\ref{Sec.cover} we prove Theorem~\ref{Thm.cover}. We give the estimates for the linearized equation at a two-center profile in Section~\ref{Sec.linear} and construct the solution from a given singular sheet in Section~\ref{Sec.rollup}. Section~\ref{Sec.contour} is devoted to the estimates of the Cauchy integrals used in Section~\ref{Sec.cover}. Finally, in Section~\ref{Sec.motion}, we prove Theorems~\ref{Thm.roll} and \ref{Thm.distance} and discuss the weak solutions of the Euler equations. In Subsection~\ref{s:inverse} we reduce the estimate of the second coefficient in \eqref{c.distance} to two estimates for the linearized equation. We prove the two estimates in Subsection~\ref{s:sign}.


\section{Roadmap of the proof}\label{Sec.overview}

There are two initial value problems in the proof. In the first one we are given the initial sheet in \eqref{br} and have to determine the first singular time and the sheet at that time. In the second one we start from the latter sheet and construct the two spirals at each singular point. We first explain how to solve the first problem. We will then state the precise result which we use for the second problem.

\subsection{The characteristic which reaches the real axis}

One difficulty in proving Theorem~\ref{main} is the length of the time interval. For instance, for $\lambda>0$ the solution to the first equation for $f$ in \eqref{Eq.introlinear} at time $T_0$ is $-2\sin x/(\e T_0)$. Its curvature is small. However, as can be seen from \eqref{whole}, the terms of higher order in the initial amplitude may be of the same order as the first term at this time.

We use the complex circulation variable, as in the analysis of Cowley, Baker and Tanveer \cite{CBT}. Put $p=z_x(t,x)$ and $q=\ol{z_x(t,\ol x)}$. In the lower half-plane we write the integral over a contour above the point under consideration. When the point crosses the real line the two half residues in the equations for $z$ and $\ol{z(t,\ol x)}$ are $1/(2q)$ and $-1/(2p)$, respectively. Differentiating them and taking logarithms, we find the two characteristic variables
\[
	A=\frac{\log p-\ii\log q}{2(1-\ii)\delta},\qquad
	B=\frac{\log p+\ii\log q}{2(1+\ii)\delta},\qquad c=\frac1{2pq}.
\]
Their speeds in the $x$ plane are $\ii c$ and $-\ii c$ in forward time. Thus in the variable $y=(T_0-t)/2-\ii x$ the speeds are $c-1/2$ and $-c-1/2$. The first is small and the second is close to $-1$.

Let $U$ denote the positive Fourier part of $A$ with half its constant term. Write $X(t,\alpha)$ for the solution of $X_t=c(t,X)-1/2$, $X(0,\alpha)=\alpha$, in the $y$ variable. As long as the characteristic is far from the line $\Re y=(T_0-t)/2$, the contribution of the negative frequencies and of the exterior integrals is exponentially small. Also $c-1/2=-\delta(A+B)+O(\delta^2|A+B|^2)$. The decaying part may be large at time zero in this normalization. Its contribution to $X$ can be estimated by integrating along the second family of characteristics. We are thus led to the approximation
\begin{equation}\label{Eq.modelroad}
	U(t,X(t,\alpha))\simeq u(\alpha),\qquad
	X(t,\alpha)\simeq F_\tau(\alpha)=\alpha-\tau u(\alpha),\qquad \tau=\delta t .
\end{equation}
To determine $u$, note that the positive exponential in the initial tangent at label $\alpha$ is $\eps\e^{\ii\phi}\e^{T_0/2-\alpha}/2$. The first degree term of $\Pi_+ A$ is $-\eps\lambda\e^{T_0/2-\alpha}/(4\delta)$. When $\lambda=0$, its second degree term with frequency two is $\eps^2\e^{T_0-2\alpha}/(16\delta)$. Substituting \eqref{time1} and \eqref{time2}, respectively, we have
\[
	u(\alpha)=-\e^{-1-\alpha}\quad (m=1),\qquad
	u(\alpha)=\frac12\e^{-1-2\alpha}\quad (m=2).
\]
At $\tau=1$, $F_1'$ vanishes at $-1$ in the first case and at $-1/2\pm\ii\pi/2$ in the second case, modulo $2\pi\ii$. The images are $0$ and $\pm\ii\pi/2$, respectively. At each point $F_1''=m$.

For the full equation we have to show that a zero of the derivative of $X$ reaches the physical line at the first singular time. More precisely, write $J=X_\alpha$ and $D=(T_0-t)/2-\Re X(t,\alpha)$. Near a critical label we follow the solution with
\[|J-2\delta D|\le b_0\,2\delta D,\qquad D>0 .\]
If this estimate first becomes an equality at a positive $D$, we record the direction of $J-2\delta D$. On the boundary of a small neighborhood of the approximate label this direction is homotopic to the direction of $1-u'(\alpha)$. Since the zero is simple, some choice of label reaches $D=0$ without leaving the above region. Only the label is varied. The initial condition for the Birkhoff-Rott equation is the same for all these choices.

In carrying out this argument we have to estimate $J$ and its first divided difference. Near a point where $J$ is small, direct differentiation of the exterior Cauchy integral gives a nonintegrable bound. We subtract the linearization at the instantaneous tangent of the sheet. The singular linear term cancels with the equation for the reflected Fourier projection. The remaining quadratic part is estimated by integrating on annuli centered at the corresponding point on the physical line. After composition with $X$ one spatial derivative is multiplied by $J$. A divided difference of the differentiated equation can still give a power of a logarithm. This loss is integrable in the equation for $J$. Inverting the resulting quadratic expansion for $X$ gives the square root in the tangent in Theorem~\ref{main}.

\subsection{The estimate on the logarithmic covering}

At the first singular time the inverse constructed above is defined only on a fixed sector. On the other hand, to match a solution on the scale $|x-x_j|\simeq t-T$ to one on the original scale we will deform the contours in both $\log(t-T)$ and $\log|x-x_j|$. This is the reason for proving Theorem~\ref{Thm.cover}.

Put $a=T-t$ and let $x$ be the increment from a singular label. We omit the factor $1/\delta$ in $A,B$ in this part of the argument. Choose $b$ proportional to the increment of the label of the first characteristic. Label the characteristics of the second family by the value $v$ of $a$ at $b=0$. To leading order, in a suitable normalization we have
\begin{equation}\label{Eq.roadbv}
	a=v+b^2,\qquad x=\ii c_*(b^2-v),\qquad c_*=\frac1{2|p_j|^2}.
\end{equation}
In particular, to recover the terminal value at $x=-2\ii c_* h$ we need $v=h$ and $b=\ii\sqrt h$ to leading order. The two signs of the square root correspond to different branches. We determine the sign by comparing the two charts for positive real $a$ on part of the incoming sector.

Let $F_1$ and $G_1$ be the exterior terms in $A_a-\ii c A_x=F_1$, $B_a+\ii c B_x=G_1$. The terms contain spatial derivatives of Cauchy integrals over the two images of a deformed circulation contour. Set
\[m=a_b,\qquad n=a_v,\qquad Q=A_b-mF_1,\qquad R=B_v-nG_1 .\]
Since $A_v=nF_1$ and $B_b=mG_1$, we have
\[Q_v=(n\partial_b-m\partial_v)F_1,\qquad R_b=-(n\partial_b-m\partial_v)G_1 .\]
The vector field on the right annihilates $a$. Thus we can differentiate the exterior fields in the spatial variable only. Moreover $m$ is allowed to vanish in these equations. We solve for $M=\sqrt c\,m$ and $Q$ along the first family and for $N=\sqrt c\,n$ and $R$ along the second family. The point $b=\kappa\sqrt v$, $\kappa<1$ close to one, is near $x=0$ at nonzero $a$ by \eqref{Eq.roadbv}. It is here that we can prescribe the values of $B$ and $R$ from an ordinary spatial disk about the singular label.

We explain how the exterior integrals are obtained at a new angle. Write $z-x=(1-\ii)f+(1+\ii)g$ in the original, uncentered coordinates and $P_a=\exp(-a|\partial_x|/2)$. In backward time, with $\mathcal N_f,\mathcal N_g$ denoting the nonlinear remainders, we have
\[
	f(a)=P_a f(0)+\int_0^a P_{a-s}\mathcal N_f(s)\dd s,\qquad
	g(a)=P_{D-a}g(D)-\int_a^D P_{s-a}\mathcal N_g(s)\dd s ,
\]
where $D>0$ is a fixed small time. Both $f(0)$ and $g(D)$ are known from the incoming solution. Given the continuation of $f(0)$ up to an angle $\Psi$, these equations supply the exterior fields for a smaller range of time angles. For example, the angle of $v$ in \eqref{Eq.roadbv} can be taken up to $\Psi-1.43$. In recovering the terminal trace the multiplication of $h$ by $\ii$ adds $\pi/2$ to the argument of the distance on the negative arm. We will gain $.10$ in the angle at each step, with the same bound on $|r|\exp(|\Arg r|)$.

It remains to have the same estimate for the tangent after each step. A bound by a fixed multiple of the previous estimate would not suffice. After subtracting the negative Fourier projection of the linear part of $A$, the derivative in $v$ is bounded by $Ck^2(1+|\log|v||)^2$, where $k$ bounds the weighted tangent variation. This determines the leading term of the positive projection, with a coefficient of order $\delta$. We take $\delta$ small compared with $k$ and use the lower order remainder to recover the original bound. In this way the number of steps is arbitrary for a single choice of $\eps$.

\subsection{A general result on continuation}

We now give the precise assumptions on the self-similar solution. In the rest of this section and in Sections~\ref{Sec.linear} and \ref{Sec.rollup} we measure time from the beginning of roll-up and use $\gamma$ for the circulation variable. We give the construction also for a closed sheet, since the proof is the same.

The straight vortex sheet is parametrized by $z(0,\gamma)=\gamma$. Substitution of $z(t,\gamma)=tZ(\gamma/t)$ into the Birkhoff-Rott equation on $\R$ gives
\begin{equation}\label{Eq.profile}
	\ol{Z(Q)-QZ'(Q)}=\frac1{2\pi\ii}\pv\int_\R\frac{\dd S}{Z(Q)-Z(S)},\qquad Q\in\R\setminus\{0\}.
\end{equation}
At infinity the integral in \eqref{Eq.profile} is defined by letting $L\to\infty$ in the integral over $[-L,L]$. The solution $Z(Q)=Q$ gives the stationary sheet. For an odd solution with $Z(0+)=c\ne0$, the two one-sided limits at $\gamma=0$ are $tc$ and $-tc$. The following conditions describe the winding about these points and the behavior at infinity.

\begin{definition}\label{Def.profile}
	We say that $Z$ is a two-center profile if the following conditions hold.
	\begin{enumerate}
		\item[(i)] $Z$ is an odd solution of \eqref{Eq.profile}. Both arms are smooth regular embedded curves on the open half-lines. They extend continuously to distinct endpoints $\pm c$, where $c=Z(0+)$ and $\Im c<0$. The extended curves are embedded and disjoint.
		\item[(ii)] For $j=0,1,2$, we have
		\begin{equation}\label{Eq.far}
			|\partial_Q^j(Z(Q)-Q)|\le C_j |Q|^{-3-j},\qquad |Q|\ge1.
		\end{equation}
		\item[(iii)] There exist $B>0$, $\theta_0\in\R$ and an increasing $H^2_{\loc}$ change of variables $Q=\Gamma(p)$, $0<p<p_0$, with $\Gamma(0)=0$. Denote
		\begin{equation}\label{Eq.clock}
			a=(2\pi B)^{-1/2},\qquad Y(p)=Z(\Gamma(p)),\qquad Y_0(p)=c+ap\e^{\ii(B/p+\theta_0)}.
		\end{equation}
		We have
		\begin{equation}\label{Eq.corelimits}
			\lim_{p\downarrow0}\Gamma'(p)=\lim_{p\downarrow0}\frac{Y(p)-c}{Y_0(p)-c}=\lim_{p\downarrow0}\frac{Y'(p)}{Y_0'(p)}=1,
		\end{equation}
		and
		\begin{equation}\label{Eq.coregraph}
			\sup_{0<s<p<p_0}\left|\frac{Y(p)-Y(s)}{Y_0(p)-Y_0(s)}-1\right|<\frac12,\qquad \int_0^{p_0}p^2\left(|\Gamma''(p)|^2+\left|\left(\frac{Y'}{Y_0'}\right)'(p)\right|^2\right)\dd p<\infty .
		\end{equation}
		\item[(iv)] The following strict inequality holds
		\begin{equation}\label{Eq.subcritical}
			k_*:=\sup_{Q>0}\frac{1}{2Q|Z'(Q)|^2}<1.
		\end{equation}
	\end{enumerate}
\end{definition}

The two derivative limits in \eqref{Eq.corelimits} only compare the tangents to the two curves. For instance, if $B/s=B/p+2\pi$, then $|Y_0(p)-Y_0(s)|$ is of order $p^2$. An error $o(p)$ in the position of the sheet may be much larger than the distance between two consecutive turns. This is the reason for imposing the condition on the quotient of chords in \eqref{Eq.coregraph}.

Let $P>0$. We consider both a closed vortex sheet and a horizontally periodic vortex sheet. More generally, we allow the period in the physical space to be any $p\in\C\setminus\{0\}$. In the first case we put $p=0$. We denote
\begin{equation}\label{Eq.pos.kernel}
	K_p(w)=\begin{cases}1/w,& p=0,\\ (\pi/p)\cot(\pi w/p),&p\ne0,\end{cases}
	\qquad
	\mathcal B_p[z](\gamma)=\frac1{2\pi\ii}\pv\int_0^P K_p\big(z(\gamma)-z(\gamma')\big)\dd\gamma'.
\end{equation}
Here and below, for the principal value at an endpoint we use the continuation $z(\gamma+P)=z(\gamma)+p$. In fact, for $p\ne0$, by pairing the images corresponding to $n$ and $-n$ in the partial fraction expansion of the cotangent, we get the Birkhoff-Rott integral over $\R$.

\begin{definition}\label{Def.trace}
	Fix $1/4<\alpha<1$ and $\gamma_1<\cdots<\gamma_N<\gamma_1+P$, $N\ge1$. Let $z_*(\gamma+P)=z_*(\gamma)+p$ with $z_*\in C^{1,\alpha}_{\rm loc}(\R)$. Assume that for some $c_*>0$,
	\begin{equation}\label{Eq.pos.initialchord}
		|z_*(\gamma)-z_*(\gamma')|\ge c_* d_p(\gamma,\gamma'),\qquad d_p(\gamma,\gamma')=\begin{cases}\min_{n\in\Z}|\gamma-\gamma'-nP|,&p=0,\\|\gamma-\gamma'|,&p\ne0.\end{cases}
	\end{equation}
	We say that $z_*$ is an admissible trace at $\{\gamma_j\}_{j=1}^N$ if $z_*$ is real analytic away from $\bigcup_j(\gamma_j+P\Z)$ and the following condition holds. Write $z_j=z_*(\gamma_j)$ and $v_j=z_*'(\gamma_j)$. For some $d_*>0$ the two functions $s\mapsto z_*(\gamma_j\pm\e^s)$ admit holomorphic continuations satisfying
	\begin{equation}\label{Eq.pos.trace}
		|z_*(\gamma_j\pm\e^s)-z_j\mp v_j\e^s|\le C\e^{(1+\alpha)\Re s},\qquad \Re s+|\Im s|<\log d_*.
	\end{equation}
\end{definition}

We point out that \eqref{Eq.pos.trace} holds at every regular real analytic point. Also, a convergent expansion in half-integer powers on either side of $\gamma_j$, with the same constant and linear terms on both sides and no term of order $1/2$, implies \eqref{Eq.pos.trace} with $\alpha=1/2$. In the sequel we will apply \eqref{Eq.pos.trace} directly to the trace of the solution at the time of curvature blow-up.

\begin{theorem}\label{Thm.pos}
	Let $Z$ be as in Definition~\ref{Def.profile}. Let $z_*$ be an admissible trace as in Definition~\ref{Def.trace}. Then there exist $T_+>0$, $1/4<\vartheta<\min\{\alpha,1/2\}$ and a solution $z$ of
	\begin{equation}\label{Eq.pos.br}
		\ol{\partial_t z(t,\gamma)}=\mathcal B_p[z(t,\cdot)](\gamma),\qquad z(t,\gamma+P)=z(t,\gamma)+p,
	\end{equation}
	for $0<t<T_+$ and $\gamma\notin\bigcup_j(\gamma_j+P\Z)$, with the following properties.
	\begin{enumerate}
		\item[(i)] The function $z$ is continuously differentiable in $(t,\gamma)$ and locally $C^{1,1/4}$ in $\gamma$ on the above set. The lower bound \eqref{Eq.pos.initialchord} holds uniformly in $t$, possibly with a smaller constant. Moreover,
		\begin{equation}\label{Eq.pos.motion}
			\sup_{\gamma}\big(|\partial_t z(t,\gamma)|+t^{-1}|z(t,\gamma)-z_*(\gamma)|\big)\le C.
		\end{equation}
		Furthermore, for each compact interval $J$ avoiding the marked points and their translates and each integer $k\ge0$, with $\ol{m_*(\gamma)}=\mathcal B_p[z_*](\gamma)$, we have
		\begin{equation}\label{Eq.pos.regular}
			\|z(t,\cdot)-z_*-t m_*\|_{C^k(J)}=O_{J,k}(t^2)\qquad\text{as }t\downarrow0.
		\end{equation}
		\item[(ii)] Denote $\ol{U_j}=\mathcal B_p[z_*](\gamma_j)$. For any $J\Subset\R\setminus\{0\}$ we have
		\begin{align}
			z(t,\gamma_j+tQ/|v_j|^2)&=z_j+tU_j+\frac{t}{\ol v_j}Z(Q)+O_J(t^{1+\vartheta}),\qquad Q\in J,\label{Eq.pos.asymptotic}\\
			C_j^\pm(t):=\lim_{\gamma\to\gamma_j^\pm} z(t,\gamma)&=z_j+tU_j\pm\frac{tc}{\ol v_j}+O(t^{1+\vartheta}).\label{Eq.pos.centers}
		\end{align}
		The error in \eqref{Eq.pos.asymptotic} is estimated in $C^{1,1/4}(J)$ for each compact interval $J$.
		\item[(iii)] The arcs, with the corresponding endpoints, are embedded and pairwise disjoint modulo the prescribed periodicity. For each fixed $0<t<T_+$, let $\theta_j^\pm(t,\gamma)$ be a continuous argument of $z(t,\gamma)-C_j^\pm(t)$ near $\gamma_j^\pm$. Then
		\begin{equation}\label{Eq.pos.angle}
			\lim_{\gamma\to\gamma_j^\pm}\theta_j^\pm(t,\gamma)=+\infty,\qquad \lim_{\gamma\to\gamma_j^\pm}\theta_j^\pm(t,\gamma)|z(t,\gamma)-C_j^\pm(t)|=\frac{t}{|v_j|}\sqrt{\frac B{2\pi}}.
		\end{equation}
	\end{enumerate}
	If an additional point is prescribed in a fixed compact subarc away from the $\gamma_j$ modulo $P$, then $T_+$ can be chosen independently of this point. Different choices of this point give different vorticity measures for all sufficiently small positive times.
\end{theorem}

In the application to \eqref{br} we take $p=P=2\pi$, $z_*=z(T,\cdot)$, $\gamma_j=x_j$ and $\alpha=1/2$. The estimate \eqref{Eq.pos.trace} follows from \eqref{c.exp}. We explain next how to prove Theorem~\ref{Thm.pos}.

\subsection{The velocity at the point of roll-up}

Suppose that we are given a closed sheet $z_*$ at $t=0$ and want to construct a solution of \eqref{Eq.pos.br} with $p=0$ and two spiral centers issuing from $z_j=z_*(\gamma_j)$. Write $v_j=z_*'(\gamma_j)$. The vorticity carried by an interval of circulation of length $r$ has mass $r$. At distance comparable to $r$ its contribution to the velocity can be of order one. Thus we look for a change of order $t$ in an interval of length comparable to $t$. There is a difficulty with using only the part of the sheet in this interval. In fact, for fixed $d>0$, the part with $d<|s-\gamma_j|<P/2$ contributes, in the limit, the integral
\begin{equation}\label{Eq.road.far}
	\frac1{2\pi\ii}\int_{d<|r|<P/2}\frac{\dd r}{z_j-z_*(\gamma_j+r)}=\ol{U_j}+O(d^\alpha),\qquad \ol{U_j}=\mathcal B_0[z_*](\gamma_j).
\end{equation}
To see this, subtract the tangent in the omitted integral. By \eqref{Eq.pos.trace},
\begin{equation}\label{Eq.road.tangent}
	\frac1{z_j-z_*(\gamma_j+r)}+\frac1{v_jr}=O(|r|^{\alpha-1}),\qquad \pv\int_{-d}^d\frac{\dd r}r=0 .
\end{equation}
In particular, the part of the sheet away from the point of roll-up contributes to the first term of the motion.

We subtract this velocity and write
\begin{equation}\label{Eq.road.variables}
	t_j=\frac{t}{|v_j|^2},\qquad Q=\frac{\gamma-\gamma_j}{t_j},\qquad L=\log t,\qquad z(t,\gamma)=z_j+tU_j+\frac{t}{\ol v_j}W(L,Q).
\end{equation}
The choice of $t_j$ is determined by the matching condition $v_j(\gamma-\gamma_j)=tQ/\ol v_j$. Differentiating at fixed $\gamma$ and changing variables in the integral over $|s-\gamma_j|<d$, we get
\begin{align}
	v_j\ol{\partial_t z-U_j}&=\ol{W+\partial_LW-Q\partial_Q W},\label{Eq.road.dt}\\
	\frac{v_j}{2\pi\ii}\pv\int_{|s-\gamma_j|<d}\frac{\dd s}{z(t,\gamma)-z(t,s)}
	&=\frac1{2\pi\ii}\pv\int_{|S|<d/t_j}\frac{\dd S}{W(L,Q)-W(L,S)}.\label{Eq.road.local}
\end{align}
Consequently, if we look formally for a first term independent of $L$ and let $t\downarrow0$ and then $d\downarrow0$, the equation for this term is
\begin{equation}\label{Eq.road.stat}
	\ol{Z(Q)-QZ'(Q)}=\frac1{2\pi\ii}\pv\int_\R\frac{\dd S}{Z(Q)-Z(S)},\qquad Z(Q)\sim Q\quad\text{as }|Q|\to\infty .
\end{equation}
We take a solution as in Definition~\ref{Def.profile} and estimate the error in the approximation \eqref{Eq.road.variables} with $W$ replaced by $Z$. Since $Z(0\pm)=\pm c$, this gives the separation $2tc/\ol v_j+o(t)$ in \eqref{Eq.pos.centers}.

One can understand the relation between $a$ and $B$ in \eqref{Eq.clock} by replacing the vorticity near the center by its circular average. At radius $aQ$ the circulation inside the circle is approximately $Q$. Equating the resulting angular velocity to the one due to the transport in \eqref{Eq.road.stat} gives $Q/(2\pi a^2Q^2)=B/Q$. We use this argument only to explain the choice of the model. In estimating the integral we need a bound on chords. Indeed, if $\theta=B/p$, the distance between two successive turns of the model along the same ray is
\begin{equation}\label{Eq.road.turn}
	\frac{aB}\theta-\frac{aB}{\theta+2\pi}=\frac{2\pi aB}{\theta(\theta+2\pi)} .
\end{equation}
An error $O(\theta^{-1-\delta})$ in each radius with $0<\delta<1$ may be larger than this distance. We use the estimate for the difference in \eqref{Eq.coregraph}.

\subsection{The equation for the error}

The next question is how fast the error in $W$ can go to zero. Insert $Z+\e^{\eta L}h$ in \eqref{Eq.road.dt} and \eqref{Eq.road.local}, with the integration extended to $\R$. Denote by $\mathsf C$ the conjugation in the physical plane. We first take real $\eta$ and then complexify the two real components of $h$, extending all real linear maps by complex linearity. Thus $\mathsf C(\eta h)=\eta\mathsf C h$. With $V=Z'$ and $D_{QS}=Z(Q)-Z(S)$, the coefficient in the linearization is
\begin{equation}\label{Eq.pencil}
	A_\eta h=(1+\eta)\mathsf C h-Q\mathsf C h' +\frac1{2\pi\ii}\pv\int_\R\frac{h(Q)-h(S)}{D_{QS}^2}\dd S,\qquad \mathcal L_\eta=\mathsf C A_\eta .
\end{equation}
Freeze $V$ and $Q$ at a point of the positive arm. Since $\int_\R(1-\cos(\xi s))\dd s/s^2=\pi|\xi|$, the two factors for the frozen operator $\mathcal L_\eta$ are
\begin{equation}\label{Eq.road.symbol}
	1+\eta-\ii Q\xi\pm\frac{|\xi|}{2|V|^2}.
\end{equation}
If $p$ is either factor and $|\Im\eta|\le b\Re\eta$, we have
\begin{equation}\label{Eq.road.symbolbound}
	|Q\xi|\le |p|+b\Re\eta,\qquad 1+(1-bk_*)\Re\eta\le (1+k_*)|p| .
\end{equation}
We shall need $b>1$ in order to use the domain of analyticity in \eqref{Eq.pos.trace}. This explains the strict inequality in \eqref{Eq.subcritical}.

The freezing argument does not apply uniformly down to $Q=0$. On an interval of length comparable to $Q^2$ the tangent may turn through a full angle. If we shorten the interval further, the integral over all the other turns still has to be estimated. To separate a displacement of the center from a change of circulation, we write, on $0<Q<4r$,
\begin{equation}\label{Eq.weakvariables}
	h=h_c+Vu,\qquad A=|V|^2\Im u,\qquad f=f_c+f_0,\qquad I_f(Q)=\int_0^Q\Im(V f_0)(S)\dd S.
\end{equation}
Here $h_c,f_c$ are constant vectors. We use $A$ without a subscript for the scalar in \eqref{Eq.weakvariables}. Fix $0<\beta<\sqrt3-1$. Write $L^2_\beta(0,4r)=L^2((0,4r),Q^{-2\beta}\dd Q/Q)$. The spaces $X_\beta,Y_\beta$ are defined by the following norms on the two half-lines, with $h\in H^1_{\loc}$ on each open half-line,
\begin{align}
	\|h\|_{X_\beta}&=|h_c|+\|(u/Q,u',A)\|_{L^2_\beta(0,4r)}+\|(h,Qh')\|_{L^2(2r,\infty)},\label{Eq.Xbeta}\\
	\|f\|_{Y_\beta}&=|f_c|+\|(f_0,I_f/Q)\|_{L^2_\beta(0,4r)}+\|f\|_{L^2(2r,\infty)}.\label{Eq.Ybeta}
\end{align}
We use the sum of the two norms obtained by restriction and reflection. The center displacements on the two arms may be different. The choice of the primitive in the norm of $f$ can be seen already in the term containing the spectral parameter. In fact,
\begin{equation}\label{Eq.road.primitive}
	I_{\mathsf C h}(Q)=\int_0^Q\Im(V\ol{Vu})\dd S=-\int_0^Q A(S)\dd S .
\end{equation}
In the integral term of \eqref{Eq.pencil}, the part $V(S)\Re u(S)/D_{QS}^2$ can be integrated by parts since $V(S)/D_{QS}^2=\partial_S(1/D_{QS})$. The remaining normal component involves $A$. On the model curve we sum the interactions of the turns by expanding the Cauchy kernel in angular Fourier modes. We first obtain an estimate for the tail of the sum, then compute the Fredholm index with finitely many modes. The estimates for large $\eta$ and the index calculation give the following result.

\begin{proposition}\label{Prop.road.linear}
	Suppose that $Z$ satisfies Definition~\ref{Def.profile} and $1<b<1/k_*$. Then $A_\eta^{-1}:Y_{1/4}\to X_{1/4}$ is meromorphic in $\Re\eta>1/4$. There are no poles in $|\Im\eta|\le b\Re\eta$ for $|\eta|$ sufficiently large in this half-plane. Given $1/4<\alpha<1$ and $1<m<b$, we can choose
	\begin{equation}\label{Eq.road.rays}
		1/4<\eta_0<\vartheta<\min\{\alpha,1/2\}
	\end{equation}
	so that neither ray $\eta=\eta_0+s(1\pm\ii m)$, $s\ge0$, contains a pole and every pole $\eta_j$ between the rays satisfies $\Re\eta_j-|\Im\eta_j|/m>\vartheta$.
\end{proposition}

\subsection{The change of circulation and the solution for positive time}

For general dependence on $L$, the linear equation, after conjugation, takes the form
\begin{equation}\label{Eq.road.log}
	(\partial_L+\mathcal L_0)h=F,\qquad \mathcal L_\eta=\mathcal L_0+\eta\id .
\end{equation}
We integrate the inverse along the two rays of Proposition~\ref{Prop.road.linear} and use Cauchy's formula for $F$ in a translate of $\Re L<-m|\Im L|$. When moving the contour we also have to estimate the residues at nonreal poles. For $\Re w\ge m|\Im w|$ we have
\begin{equation}\label{Eq.road.gap}
	\Re((\eta_j-\vartheta)w)\ge(\Re\eta_j-\vartheta-|\Im\eta_j|/m)\Re w .
\end{equation}
The positive coefficient on the right allows a polynomial in $w$ from a multiple pole in the estimate with weight $\e^{-\vartheta\Re L}$.

It remains to put the nonlinear terms in the space of right hand sides. A direct addition of $h$ to $Z$ gives poor estimates for chords between neighboring turns. Also the primitive in \eqref{Eq.road.primitive} must be estimated after taking the time derivative. We make a change of circulation $Q\mapsto\Lambda=Q+g$. Near the positive center put $\zeta=Z-c$ and $d_Z=\Im(\zeta\ol V)$. By \eqref{Eq.clock} and \eqref{Eq.corelimits}, $d_Z\to1/(2\pi)$. In the new parameter take
\begin{equation}\label{Eq.introradial}
	W=c+h_c+\zeta\sqrt{1+2A/d_Z},\qquad g=\Re(\zeta/V)A/d_Z-\Re u .
\end{equation}
Here the position at the original circulation is $W\circ\Lambda^{-1}$. To first order its displacement is $h_c+\zeta A/d_Z-Vg=h$, since $\Im(\zeta/V)=d_Z/|V|^2$. Moreover,
\begin{equation}\label{Eq.road.area}
	|W-c-h_c|^2-|\zeta|^2=2|\zeta|^2A/d_Z .
\end{equation}
Thus the change in the square of the radius is exactly linear in $A$. This is used when taking a primitive of the time derivative.

On the remaining arcs we integrate in time at fixed circulation. A cut-off in the real circulation variable would in general destroy analyticity. We use $\log t$ and $\log|\gamma-\gamma_j|$ as two independent complex variables and deform the paths of integration through the target. Near infinity, the equal masses in the circulation variable and the oddness of $Z(Q)-Q$ cancel the first two terms in the expansion of the difference of the kernels. We derive the expansion of $Z$ from the equation and continue it to the required domain. In matching the two solutions on $|Q|\asymp R$ the linear interaction has norm bounded by $C/R+o(1)$ as $t\downarrow0$ for fixed $R$. We first fix the ball for the unknowns, then take $R$ large and finally shorten the time interval. This proves Theorem~\ref{Thm.pos}.

There is a further question if, in the variable $r=|\gamma-\gamma_j|$, the next term of $(z_*-z_j)/v_j$ is $B_\pm r^{3/2}$. Upon division by $t_j$ this term becomes $\sqrt{t_j} B_\pm|Q|^{3/2}$. It grows at infinity and hence cannot be used directly in $X_{1/4}$. There is already a difficulty in writing its equation. At a fixed target the integrand in \eqref{Eq.pencil} has a term $-B_\pm|S|^{-1/2}$ as $S\to\pm\infty$. Exactly the opposite term comes from differentiating the subtraction of the initial velocity at the mark. Thus, writing $B(S)=B_\pm$ for $\pm S>0$, we look for the correction $H$ from
\begin{equation}\label{Eq.road.correction}
	\mathsf C\big((3/2+\partial_\ell)H-QH_Q\big)+\frac1{2\pi\ii}\pv\int_\R\left(\frac{H(\ell,Q)-H(\ell,S)}{D_{QS}^2}+\frac{B(S)}{\sqrt{|S|}}\right)\dd S=0.
\end{equation}
The two terms in the integral must be kept together. We subtract the three powers of $|Q|$ down to order $-1/2$, solve for the remainder at a variable exponent $\eta$ and take the constant Laurent coefficient at $\eta=1/2$. For example, if $H_\eta=\sum_{k=-n}^\infty H_k(\eta-1/2)^k$, then
\begin{equation}\label{Eq.road.fp}
	[\e^{(\eta-1/2)\ell}H_\eta]_{0}=\sum_{k=0}^n\frac{\ell^k}{k!}H_{-k},\qquad \ell=\log t_j .
\end{equation}

Thus even for a trace with a remainder of order $O(|r|^{2-\epsilon})$ in the expansion of the position there may be logarithms in the expansion of the centers. In order to calculate the distance, we take the odd part of \eqref{Eq.road.correction}. By \eqref{c.exp} the corresponding data are $\pm(1-\ii)d_{o,j}$. The value of the even part of the correction at one center is the same as its value at the other. For the particular $Z$ in \eqref{c.profile}, the odd inverse is regular at $1/2$. Consequently, in the difference of the two centers the first correction is given by the solution of \eqref{Eq.road.correction} with $\partial_\ell H=0$. In Section~\ref{Sec.motion} we estimate the component of $H(0+)$ in the direction of $c_{\rm sp}$ for the odd data $\pm(1-\ii)$. For this purpose we choose a test function with a logarithmic singularity at the center. An integration by parts gives the required component as a boundary term. In this way we can estimate the error in the coefficient by integrals over the arm, even though the tangent has no limit at the center.

Finally we have to justify the Euler equations even in a neighborhood of an endpoint. In view of the second limit in \eqref{Eq.pos.angle}, the length of the curve in such a neighborhood is infinite. On the other hand, by \eqref{Eq.pos.initialchord} the circulation in a ball of radius $r$ is at most $Cr$. We use this estimate and the jump formula for the velocity to prove that the velocity is uniformly bounded. A symmetric spatial regularization then gives the arithmetic mean of the two values of the velocity on the sheet. The scalar product of this mean with its perpendicular vanishes. This is the cancellation used in proving \eqref{Eq.energyMain}.


\section{Formation of the first curvature singularity}\label{Sec.sine}

In this section we prove Theorem~\ref{main} and Corollaries~\ref{refined} and \ref{lambert}. The two cases in \eqref{time1} and \eqref{time2} will be treated together until we compute the second term of the singular time. We use the notation
\begin{equation}\label{Eq.sinerecall}
	L(t)=\frac{\sT-t}2,\quad y=L(t)-\ii x,\quad \tau=\del t,\quad
	u(\alpha)=\frac{(-1)^m}{m\e}\e^{-m\alpha},\qquad F_\tau(\alpha)=\alpha-\tau u(\alpha).
\end{equation}
The real axis in the $x$ plane corresponds to the line $\re y=L(t)$. In particular, the lower half of the $x$ plane corresponds to the left half-plane $\re y<L(t)$. We will continue the positive Fourier modes to the left of this line.

\subsection{The equations in the complex plane}\label{Sub.sine1}

Let $Z=z(t,x)$, $W=\ol{z(t,\ol x)}$, $p=Z_x$, $q=W_x$. Use the logarithms close to zero and put
\begin{equation}\label{defA}
	A=\frac{\log p-\ii\log q}{2(1-\ii)\del},\quad
	B=\frac{\log p+\ii\log q}{2(1+\ii)\del},\quad
	c=\frac1{2pq}=\frac12\e^{-2\del(A+B)},\quad v=(c-1/2)/\del .
\end{equation}
Thus $\log p=\del((1-\ii)A+(1+\ii)B)$. Both $A,B$ are real and even on the real axis. Split each into positive and negative modes, denoting the projections including half the constant by $\Pi_+$ and $\Pi_-$. Write
\[
	U=U_1=\Pi_+ A,\quad V=U_{-1}=\Pi_+ B,\quad
	P_\sg=U_\sg+U_\sg^\fl,\quad U_\sg^\fl(y)=U_\sg(2L-y).
\]
Here $\sg=\pm1$, $P_1=A$ and $P_{-1}=B$. The positive part extends to $\re y>L$ by its series. In the lower band $\re y\le L$ we can equally define it by subtracting the negative part. A prime denotes $\partial_y$ except on functions of one explicitly specified variable.

For a contour $\Gamma$ above the target in the $x$ plane define
\[
	\mathcal F(w)=\frac1{2\pi\ii}\int_\Gamma\frac{\dd x'}{w-Z(x')},\qquad
	\mathcal G(w)=\frac1{2\pi\ii}\int_\Gamma\frac{\dd x'}{w-W(x')}.
\]
Take periodic graphs oriented to the right with all images. With the chord estimate below, deformation of the real contour and the half residue give
\begin{equation}\label{ext}
	\partial_t W|_x=\mathcal F(Z)-1/(2p),\qquad
	\partial_t Z|_x=-\mathcal G(W)+1/(2q).
\end{equation}
Taking spatial derivatives in \eqref{ext} gives
\begin{equation}\label{trans}
	(\partial_t+(\sg c-1/2)\partial_y)P_\sg=H_\sg,\qquad
	H_\sg=\frac{-\mathcal G'(W)q/p-\sg\ii \mathcal F'(Z)p/q}{2\del(1-\sg\ii)} .
\end{equation}
The time derivative in \eqref{trans} is at fixed $y$. Define
\begin{align}
	N_\sg&=H_\sg-\sg(U_\sg^\fl)'-\sg\del vP_\sg',\label{N}\\
	E_\sg&=H_\sg-\sg(1+\del v)(U_\sg^\fl)'-\Pi_-N_\sg .\label{E}
\end{align}
At fixed $x$, $\partial_tP_\sg=\sg|D_x|P_\sg/2+N_\sg$, with $|D_x|$ of symbol $|n|$. Therefore
\begin{equation}\label{pos}
	(\partial_t+(\sg c-1/2)\partial_y)U_\sg=E_\sg .
\end{equation}
Indeed the right side is $\Pi_+N_\sg+\sg\del v U_\sg'$. These identities initially hold in a strip and extend in the lower band by holomorphy.

\smallskip
\noindent{\it Local existence and estimates of the initial values.}
For $w=z-x$ the degree $k$ term in the equation for $w_t$ has multiplier on $\prod_{j=1}^k\wh{\ol w}(n_j)$ given by
\begin{equation}\label{sym}
	\frac{(-\ii)^k}2\prod_{j=1}^k n_j\int_{[0,1]^k}
	\sgn\Big(\sum_j s_jn_j\Big)\dd s .
\end{equation}
Expand the denominator and use $(1-\e^{-\ii nh})/h=\ii n\int_0^1\e^{-\ii nsh}\dd s$ and Fourier transformation of $\pv(1/h)$. Truncated sine integrals are uniformly bounded, so the expansion follows first for polynomials and then by absolute summation for small slope in the Fourier algebra. The mean term vanishes by $s_j\mapsto1-s_j$. If $\sum\e^{b_0|n|}|n\wh w(n)|$ is small, solve on a time increment $\zeta s$, $0\le s\le1$, by iteration for the pair of slopes with norm
\[\sum_{n\ne0}\sup_s\e^{b_0(1-s/2)|n|}|n\wh w(s,n)|.\]
In the time integral the outside factor $|n|$ costs $2/b_0$, giving contraction for $|\zeta|<c_1 b_0$. This proves local analyticity and uniqueness on smaller strips. Oddness follows by reflection. Initially one can take $b_0=L(0)+3$ by \eqref{time1}, \eqref{time2}.

Put $\eta=\del^{1/m}$, $R(t)=\del^{1/m-1}\e^{-t/2}$. On $-2\le\re\alpha\le L(0)$, with $U^0=U(0,\cdot)$, $V^0=V(0,\cdot)$, we have
\begin{align}
	|(U^0-u)^{(k)}(\alpha)|&\le C\eta,\qquad
	|(V^0)^{(k)}(\alpha)|\le C R(0)\e^{-\re\alpha},\qquad 0\le k\le 3.\label{init}
\end{align}
For $m=1$, putting $E_0(\alpha)=\e^{-1-\alpha}$, we have more precisely
\begin{equation}\label{init2}
	U^0=-E_0+\del b E_0^2+O(\del^2),\qquad V^0=\beta E_0+O(\del).
\end{equation}
Indeed the positive terms of the first two degrees in $\log p$ are
\[
	\frac{\eps\e^{\ii\phi}}2\e^{L(0)-\alpha},
	\qquad -\frac{\eps^2\e^{2\ii\phi}}8\e^{2L(0)-2\alpha}.
\]
The other terms of those degrees in $\Pi_+\log p$ consist of a constant of size $O(\eps^2)$. Use $\log q$ with reversed phase. For $m=2$ the linear term in $U^0$ vanishes and the second term is $\e^{-2\alpha}/(2\e)$. The degree $k$ sum before dividing by $\del$ is at most $(C\eta)^k$ on a slightly larger domain, by the binomial formula. This also proves the derivative bounds. The initial estimate for $V^0$ on the upper side holds with the additional constant $C\eps^2/\del$.

\smallskip
\noindent{\it The region covered by the characteristics.}
Let $X$ satisfy $X_t=\del v(t,X)$, $X(0,\alpha)=\alpha$, and $J=X_\alpha$. We use imaginary coordinates modulo $2\pi$. Take
\[a^*=-1\quad(m=1),\qquad a^*=-1/2+\ii\pi/2\quad(m=2).\]
For $m=1$ take $a$ real close to $a^*$. For $m=2$ take $a$ complex close to $a^*$ and include $\ol a$. Denote these labels by $a_j$ and their reference values by $a_j^*$. The chart commutes with conjugation since the Fourier coefficients of $A,B$ are real. Set
\begin{equation}\label{stop}
	\xi_j=X(t,a_j),\quad D=L-\re\xi_j,\quad r=2\del D,\qquad
	\partial_t D=-\re c(t,\xi_j),\qquad |J(t,a_j)-r|\le b_0 r .
\end{equation}
In \eqref{stop} and in the argument below $b_0$ is a sufficiently small positive constant, independent of $\eps$. The distances $D$ are the same for both labels if $m=2$. We stop when equality is reached at positive $D$ or when $D$ decreases to zero.

Write $\rho(u)=\min_j|u-\im a_j|$ on the circle, $s=\min_j|\alpha-a_j|$ and
\[d(y)=D+L-\re y+\min_j|\im y-\im\xi_j|,\qquad \re y\le L.\]
Fix a sufficiently small $\chi>0$. The left boundary in the label plane and the right cutoff in the image are
\begin{equation}\label{edge}
	\re\alpha=g(\im\alpha)-\mu r,\qquad g(u)=\re a+\chi\rho(u),\qquad \re X=L .
\end{equation}
Here $\mu>0$ is sufficiently small depending on $\chi$. We follow the labels from the left boundary to the cutoff.

\begin{lemma}\label{geo}
	Suppose $D>0$, \eqref{stop} holds, $|\del v|\le C\eta$, and for fixed small tolerances $\eta_0,s_0$,
	\begin{align}
		|X-F_\tau|+|J-F_\tau'|&\le\eta_0,\label{cl}\\
		|J(t,\alpha)-J(t,a_j)-F_\tau'(\alpha)+F_\tau'(a_j)|
		&\le\eta_0|\alpha-a_j|\quad (|\alpha-a_j|\le s_0).\label{cl2}
	\end{align}
	Then, as long as the above estimates hold by continuity from $t=0$, the image of the label domain under $X$ is the region between a uniformly Lipschitz graph $\re y=G(t,\im y)$ and $\re y=L$, covered once. We have
	\begin{align}
		\re J\gtrsim |J|&\asymp\min(1,r+s),&
		L-G(t,u)&\gtrsim D+\min_j|u-\im\xi_j|,\label{ge1}\\
		|X-\xi_j|&\asymp s(r+s)\quad(s\le s_0),&
		d(X)&\asymp D+\min(s,s^2).\label{ge2}
	\end{align}
	The label domain contains the disks $|\alpha-a_j|\le c_2r$. The unscaled constants are independent of $\del$. Backward trajectories of speed $-1-\del v$ stay inside up to time zero or the physical line. The union of the image and its reflection across the physical line is uniformly quasiconvex.
\end{lemma}

\begin{proof}
	First use the reference labels and $\mu=0$. For $\alpha=a_j^*+h$ the map is
	\[F_\tau(\alpha)=a_j^*+h+\tau\e^{-mh}/m,\qquad F_\tau'=1-\tau\e^{-mh}.\]
	At $\tau=1$ and $h=\chi|u|+\ii u$, $|u|\le\pi/m$, the real part relative to the tip image is
	\[\chi |u|+(\e^{-m\chi|u|}\cos(mu)-1)/m\le-c_3u^2.\]
	This follows near zero by Taylor expansion and away from zero by first setting $\chi=0$. The derivative of the imaginary part along the graph is $\re F_\tau'+g'\im F_\tau'$, bounded below by $1-\tau\e^{-m\chi|u|}$ for $0\le\tau\le1$. In the interior $\re F_\tau'>0$ except at the terminal tips. For $\re\alpha$ large use exponential decay directly.

	We give the perturbation details. First $D(0)=\sT/2+O(1)$ and $-\partial_t D\ge1/3$ imply $\tau\le2$. Thus $\xi_j=O(1)$ by \eqref{cl}, so $r=1-\tau+O(\del)$ and $\tau\le1+C\del$. Outside small tip neighborhoods the inequalities for the derivatives persist by compactness, taking $\mu,\eta_0,|a-a^*|$ sufficiently small in this order after fixing the neighborhoods. At a shifted corner use both one-sided slopes. Near a tip, when $r$ is small,
	\begin{equation}\label{geoexp}
		J=J(t,a_j)+(m+O(s_0+\eta_0+|a-a^*|+r+\del))(\alpha-a_j).
	\end{equation}
	In the unshifted sector $\re(\alpha-a_j)\ge\chi|\im(\alpha-a_j)|$. On the shifted sector the loss in this inequality is $\mu r$. Thus \eqref{stop} and \eqref{geoexp} give the first bound of \eqref{ge1} and $\re J+g'\im J\gtrsim r+s$ on the boundary. For $r$ bounded below use the identity fraction of $F_\tau=(1-\tau)\id+\tau F_1$. The derivative of the imaginary part on the edge and the upper bound on $|J|$ give the Lipschitz estimate.

	For $r$ below a sufficiently small fixed threshold and small $s$, integration of \eqref{geoexp} gives the linear term $J(t,a_j)h$ and the quadratic term $(m/2+o_{\rm tol}(1))h^2$ with $h=\alpha-a_j$, where the error in modulus is as small a multiple of $s^2$ as desired. On $s\ge\sqrt\mu r$ the directions of the two main terms differ by less than $\pi/2$ with a fixed margin, choosing first $b_0$ and then $\sqrt\mu$ small compared with $\chi$. For $s<\sqrt\mu r$ the linear term dominates. One can integrate by first going from $a_j$ horizontally to the edge, then along the edge and horizontally to the target, using straight segments inside the disk for $s\ll\mu r$. These paths have length $O(s)$ and remain within $O(s)$ of the tip. One may shrink the neighborhood for this argument and use \eqref{cl} on the intervening annulus.

	On the edge the real part relative to the tip image is at most $Cr s+C\mu r^2-c_4s^2$ near a tip and the imaginary displacement is $O(r^2+s^2)$. Away from the tips the loss in real part is strict for small $r$ by the reference calculation. When $r$ is bounded below, $D$ is large. These observations and $r=2\del D$ prove the width estimate, also for the intermediate values by absorbing $Cr^2$ into $D$. The disk claim follows from the edge displacement and $Cr^2\ll D$. These integrations are valid by continuation while the edge and disks are below the cutoff, and the strict estimates prevent their first contact with it.

	Each horizontal line reaches the cutoff only once by $\re J>0$. At that edge the derivative of $\im X$ in the vertical label coordinate is $|J|^2/\re J$. The two image graphs and periodicity give injectivity, also seen by strict monotonicity of $\im X$ along each level of $\re X$ on each component between the graph intersections. Equivalently apply the argument principle on the periodic cylinder to the two boundary curves. The second comparison in \eqref{ge2} follows near a tip from the first one and $r^2\ll D$. For $r$ above the fixed threshold and $s$ small, the first comparison in \eqref{ge2} follows instead by integrating $J=J(t,a_j)+O(s)$ and using $|J(t,a_j)|\gtrsim r$. For $D$ bounded away from zero use $X=\alpha+O(1)$, $s\le C(1+D)$. For $D\to0$ away from the tips use the injectivity of the reference map on the closed region to the right of the graph, obtained by the same graph argument, and compactness. In particular on $\re y=L$ or in a small relative tube about that line, $s\asymp\sqrt{D+\min_j|\im y-\im\xi_j|}$ when the latter quantity is small.

	The tangent to the image of the edge is $J(g'+\ii)$. Subtracting the slope of the image times the vertical component of $-\mu r_tJ$ from its horizontal component, we find that the velocity relative to the first family is
	\[-\frac{\mu r_t|J|^2}{\re J+g'\im J}>0.\]
	The second speed differs from the first by $-1+O(\eta)$. The physical cutoff moves to the left relative to the first flow. Finally two points on the lower side can be joined by moving horizontally towards the physical line by at most a constant times their separation to clear the intervening graph, stopping at the line if necessary. Use reflection for the upper side. This proves quasiconvexity.
\end{proof}

\subsection{Estimates up to the first singular time}\label{Sub.sine2}

Write $\mathcal U(t,\alpha)=U(t,X(t,\alpha))$ and $Q=\mathcal U_\alpha$. Put $f(d)=d^{-1/2}$ for $d\le1$ and $f(d)=\e^{-\gamma(d-1)}$ for $d>1$. Fix a large $M$ and suppose
\begin{equation}\label{boot}
	|\mathcal U|+|Q|\le M,\quad |V(X)|\le M(1+R(t)),\quad
	|V'(X)|\le M(R(t)+f(d)).
\end{equation}
Here $\gamma>0$ is a sufficiently small fixed constant. Constants denoted by $C_M$ may depend on $M$ and the fixed geometry. We always take $\del$ small after fixing $M$. The estimates below hold on any time interval of continuation on which the assumptions of Lemma~\ref{geo} and \eqref{boot} hold. The initial bounds follow from \eqref{init} and $r(0)=1+O(\del)$.

We record some estimates used repeatedly. Set $d_u=D+\min_j|u-\im\xi_j|$. For $D$ bounded, $R(t)$ is exponentially small. On $\re y=L-\theta d_u$, $\im y=u$, and its relative neighborhood with $\theta$ sufficiently small, \eqref{ge2} and \eqref{boot} give bounds $C_M$ for the two positive parts and $C_M f(d_u)$ for their derivatives. Projecting to the right of this contour gives on the lower band
\begin{equation}\label{ref}
	|U^\fl|+|V^\fl|\le C_M,\qquad
	|(U^\fl)^{(k)}|+|(V^\fl)^{(k)}|\le C_M d^{1/2-k},\quad k=1,2 .
\end{equation}
Indeed the Cauchy kernel for projecting the derivative is at most $C/(d+|u+\im y|)$ at the reflected point, with periodic distances. The integral of $f(d_u)$ over any interval of length $l$ is at most $C\sqrt l$. Summation on dyadic intervals gives the first derivative estimate, and differentiation gives the second. Integrate the first bound for the values from distance one, keeping the bounded constant mode. This also proves the estimates with the appropriate reflected distance on a smaller relative neighborhood of the physical line.

If $D$ is large, the band contains a full strip of width $c_5 D$ on the lower side. By shifting a Fourier contour, all nonconstant modes on the physical line are at most $C_M(1+R)\exp(-c_5D|n|/2)$. The constants of $A,B$ are small as well. Indeed the means of $p,q$ equal one, so on writing $\log p=a_0+\widetilde a$ with zero mean oscillation,
\[
	\e^{a_0}\langle\e^{\widetilde a}\rangle=1,\qquad
	|a_0|\le C\|\widetilde a\|_\infty^2 .
\]
We use the small branch by continuity, or directly the half-mean bounds in \eqref{boot}. The same holds for $q$. Since $R\le1$ for $t\ge\sT/2$ and $D\gtrsim\sT$ otherwise, powers of $1+R$ can be absorbed in any fixed loss of exponential decay. Thus \eqref{ref}, including its value bound, holds for large $D$ with right side $C_M\e^{-c_6D}$, also for finitely many derivatives near the physical line.

It follows that $|p-1|+|q-1|\le C_M\del(1+R)$ throughout the reflected band. Quasiconvexity gives the same small relative bound on differences from the identity for $Z,W$. In particular all deformations in \eqref{ext} are allowed. Put $P'=|A'|+|B'|$ in estimates only. We have
\begin{align}
	P'(X)&\le C_M\left(\min(1,r+s)^{-1}+R+f(d)\right),\label{derP}\\
	|J|P'(X)&\le C_M(1+R).
\end{align}
When $d$ is small, with $y_c=L+\ii\im\xi_j$ for the nearest tip,
\begin{equation}\label{osc}
	|A(y)-A(y_c)|+|B(y)-B(y_c)|\le C_M\sqrt d .
\end{equation}
Use \eqref{ge2} and the paths in the proof of Lemma~\ref{geo} in the label plane, where the derivatives are bounded. The same estimate holds on the reflected side. These bounds recover $|\del v|\le C_M\eta$ with a fixed margin by choosing its provisional constant large.

\smallskip
\noindent{\it The cancellation in the equation for the positive frequencies.}
Use $g_k(d)=d^{-k}(1+|\log d|)^2$ for $0<d\le1$, and $g_k(d)=\e^{-4\gamma d}$ for $d>1$, $k=0,1$. For a function $Y$ of the label $\alpha$, we write $[Y]=(Y(\alpha)-Y(a_j))/(\alpha-a_j)$ for $0<|\alpha-a_j|\le s_0$.

\begin{lemma}\label{error}
	For either sign we have
	\begin{align}
		|E_\sg|&\le C_M\del g_0(d),&
		E_\sg'&=K_0+K_1 A'+K_2 B',\label{es}\\
		|K_0|&\le C_M\del g_1(d),&
		|K_1|+|K_2|&\le C_M\del f(d),\qquad
		|[K_1\circ X]|\le C_M\del(g_1(D)+f(D)).\label{Ks}
	\end{align}
	The coefficients are holomorphic on the tip neighborhood with one choice of the frozen constants. For upper evaluations $y=L+h+\ii u$, $h\ge0$, put $d_*=d_u+h$. If $d_*$ is small, freeze $v_j^0=v(t,L+\ii\im\xi_j)$ at the nearest tip and put
	\[N_\sg^0=\sg\del v_j^0((U_\sg^\fl)'-U_\sg').\]
	Then
	\begin{equation}\label{pr}
		|\partial_y^k\Pi_+(N_\sg-N_\sg^0)(y)|\le C_M\del g_k(d_*),\qquad k=0,1 .
	\end{equation}
	For $d_*$ bounded below the same left side is at most $C_M\del\e^{-c_7D}$, with any one of the tips used for freezing. For large $D$ the bounds in \eqref{es}, \eqref{Ks} all hold with $C_M\del\e^{-c_7D}$, where $c_7>0$ is independent of $\gamma$.
\end{lemma}

\begin{proof}
	In the formula for $H_\sg$ move $\Gamma$ to $\re y'=L+\theta d_u$, $\im y'=u$. For the projections use contours at smaller fractions of the same width. The chord estimate gives a lower bound $c(d+|u-\im y|)$ for the denominators in the nearest period at a lower target, and the analogous bound with $d_{\im y}$ for either closer contour.

	The projection estimates use the following elementary geometric bound. The distance from a lower target $y$ to the point $L+\theta d_u+\ii u$ is comparable to $d(y)+|u-\im y|$, since $d_u$ has Lipschitz constant one. If the target is on a closer contour, choose its fraction less than $\theta/4$ and use the same inequality by splitting at $|u-\im y|=d_{\im y}/2$. For reflection replace $u$ by $-u$ and use the symmetry of the tip heights. On the cylinder the kernels for the projections with half constant are constant multiples of $\cot((x-x')/2)$ on their respective sides. Their derivatives have the corresponding distance bounds near the diagonal. These formulas follow by summing the positive or negative geometric series on a horizontal contour and then deforming it.

	For $d$ small take $p_0=p(y_c)$, $q_0=q(y_c)$ and $c_0=1/(2p_0q_0)$. By integration of a derivative,
	\begin{equation}\label{sub}
		\mathcal F'(Z)=-\frac1{2\pi\ii}\int_\Gamma
		\frac{1-p(x')/p_0}{(Z(x)-Z(x'))^2}\dd x'.
	\end{equation}
	Use the analogous formula for $\mathcal G'$. Replace $p(x')/p_0-1$ by $\log p(x')-\log p_0$, the chord quotient by $p_0$, and the outside ratios by their frozen values. Do the same for $q$. Since
	\[\frac1{2\pi\ii}\int_\Gamma\frac{b(x')}{(x-x')^2}\dd x'=-\partial_x\Pi_- b(x),\]
	the frozen part of $H_\sg$ is exactly $\sg\,2c_0(U_\sg^\fl)'$. In fact the two factors before $\partial_x\Pi_-\log q$ and $\sg\ii\partial_x\Pi_-\log p$ are both $1/(p_0q_0)$ before division by $2\del(1-\sg\ii)$.

	Write $H^r=H_\sg-\sg\,2c_0(U_\sg^\fl)'$. For $l=d+|u-\im y|\le1$, each difference from the frozen logarithm, tangent or chord quotient is $O_M(\del\sqrt l)$ by \eqref{osc}, integrating along the paths of length $O(l)$ for the quotient. Each remainder has two such factors, the kernel costs $Cl^{-2}$ and \eqref{trans} costs $C/\del$. At $l>1$ use two factors $C_M\del$ and the summable kernels of the other periods. Hence
	\begin{align*}
		|H^r|&\le C_M\del(1+|\log d|),\quad
		(H^r)'=K_0^r+K_1^r A'+K_2^r B',\\
		|K_0^r|&\le C_M\del/d,\qquad |K_1^r|+|K_2^r|\le C_M\del/\sqrt d .
	\end{align*}
	Indeed a derivative on a kernel costs one more $l^{-1}$ by $Z_y=\ii p$ and the bound for $p-p_0$. Differentiating the outside ratios leaves one factor $O_M(\del\sqrt l)$ in the integral. The frozen constants are held fixed during differentiation.

	On the closer contours the identity
	\[N_\sg-N_\sg^0=H^r-\sg\del(v-v_j^0)P_\sg'\]
	gives a bound $C_M\del(1+|\log d_u|)$ near this tip. Near another tip one can use $C_M\del(1+d_u^{-1/2})$ by freezing there and adding back the difference of the linear terms. The latter is integrable. Cauchy projection proves \eqref{pr} and its lower counterpart for $\Pi_-$. Indeed the integral over an interval of length $l<1$ of $1+|\log d_u|$ is at most $Cl(1+|\log l|)$ for bounded $D$. Sum with the differentiated kernels of orders $l^{-1-k}$. Since $\Pi_-N_\sg^0=\sg\del v_j^0(U_\sg^\fl)'$, we get
	\begin{equation}\label{cancel}
		E_\sg=H^r-\sg\del(v-v_j^0)(U_\sg^\fl)'-\Pi_-(N_\sg-N_\sg^0).
	\end{equation}
	This proves the small distance bounds by \eqref{ref} and \eqref{osc}. For $d$ bounded below with $D$ bounded, freeze at one for both tangents, using the same integral bounds off the tips. The projected integrable singularities cost a bounded factor. The periodic Cauchy kernel away from its poles stays bounded also for arbitrarily large $h$.

	For large $D$ use an upper horizontal contour a fixed distance above the physical line. The tangents on that contour differ from one by $O_M(\del\e^{-c_6D})$. In \eqref{sub} with $p_0=q_0=1$ the outside and chord errors cost $C_M\del(1+R)$ while the numerator is exponentially small. The absolute integral of the squared reciprocal distance over the whole contour is bounded. The same argument applies after differentiation. Explicitly, the terms from differentiating the ratios contain $\del P'$ times an exterior derivative divided by $\del$, hence their coefficients contain the small numerator from the contour. For the differentiated kernel use
	\[
		\left|\frac{p(x)}{(Z(x)-Z(x'))^3}-\frac1{(x-x')^3}\right|
		\le C_M\del(1+R)|x-x'|^{-3}
	\]
	and the corresponding bound for $q$. On closer horizontal contours $N_\sg$ is $O_M(\del\e^{-c_8D})$ by \eqref{N} with the flat linear term subtracted. This proves all exponential bounds since $D\le d\le2D+C$ on the lower side.

	Finally the coefficients of $A',B'$ in \eqref{es} come from derivatives of the outside ratios in \eqref{trans} and of $\del v$ in \eqref{E}. They are sums of bounded analytic functions of $\del A,\del B$ times $\mathcal F'(Z),\mathcal G'(W),\del(U_\sg^\fl)'$. By \eqref{sub} with one numerator difference the exterior derivatives are $O_M(\del d^{-1/2})$ and their $y$ derivatives $O_M(\del d^{-3/2})$ for $d\le1$. Thus the derivative of $K_1\circ X$ is at most $C_M\del(d^{-1/2}+|J|d^{-3/2})$. Use $|J|\lesssim\sqrt d$, $d\ge D$ and the label paths of Lemma~\ref{geo}. The other ranges follow from the same bounds with a fixed separation or exponential decay, absorbing $1+R$ in the latter.
\end{proof}

\begin{lemma}\label{Lem.positive}
	Under the assumptions of Lemma~\ref{geo} and \eqref{boot}, we have
	\begin{align*}
		|\mathcal U-U^0|+|Q-(U^0)'|&\le C_M\del,\\
		|V(t,X)|&\le C R(t)+C_M\del\e^{-c_{11}D},\\
		|V'(t,X)|&\le C R(t)+C_M\del\mathcal L(d).
	\end{align*}
	Here $\mathcal L(d)=(1+|\log d|)^3$ if $d\le1$ and $\mathcal L(d)=\e^{-2\gamma d}$ if $d>1$. In particular, the constant $C$ in front of $R(t)$ is independent of $M$.
\end{lemma}

\begin{proof}
	It follows from \eqref{stop} and $c=1/2+O_M(\eta)$ that $1/3\le-\partial_tD\le2/3$. By \eqref{pos}, \eqref{es}, \eqref{derP},
	\begin{align}
		\mathcal U_t&=E_1(t,X),\qquad
		|Q_t|\le C_M\del\big(g_1(d)|J|+(1+R) f(d)\big),\notag\\
		|\mathcal U-U^0|+|Q-(U^0)'|&\le C_M\del .\label{uclose}
	\end{align}
	For $D\le1$ the majorant for $|Q_t|$ is $C_M\del D^{-1/2}(1+|\log D|)^2$. For $D$ large it decreases exponentially. The last error for $\mathcal U$ is at most $C_M\del\e^{-c_9D}$ for $D\ge1$.

	For the stable component on the physical line use the equation for the positive part at fixed $x$. Freeze at one tip $j$ throughout the time integral and use $\Pi_+N_{-1}^0=\del v_j^0 V'$. Moving this term to the linear part gives a Fourier multiplier with exponent $-|n|\int_{t'}^t c_0(l)\dd l$, where $c_0(l)=1/(2|p(l,L+\ii\im\xi_j)|^2)>0$. The argument of $p$ here is the $y$ coordinate. Choose $j$ nearest at the target. The source is evaluated at $L(t')+\int_{t'}^t c_0(l)\dd l+\ii u$ and the distance $d_*$ is comparable to $d_u(t)+t-t'$, since $|\dot\xi_j|\le C_M\eta$. At small distance the same tip is nearest. The homogeneous part and its derivative are $O(\eps/\del)$ there. Thus \eqref{pr}, with $D(t')\ge D(t)+(t-t')/3$, gives
	\begin{equation}\label{Vr}
		|V(t,L+\ii u)|\le C_M\del\e^{-c_{10} D},\quad
		|V'(t,L+\ii u)|\le C_M\del\,\mathcal L(d_u),\quad
		\mathcal L(d)=
		\begin{cases}(1+|\log d|)^3,&d\le1,\\ \e^{-2\gamma d},&d>1.\end{cases}
	\end{equation}
	Here and in what follows, take $\gamma$ sufficiently small from the start. The logarithm cubed comes from integrating $g_1$. More explicitly, if $a(t,t')=\int_{t'}^t c_0(l)\dd l$, then for $k=0,1$ the identity used here is
	\begin{align*}
		V^{(k)}(t,L(t)+\ii u)
		&=(V^0)^{(k)}(L(0)+a(t,0)+\ii u)\\
		&\quad+\int_0^t\partial_y^k\Pi_+(N_{-1}-N_{-1}^0)
		(t',L(t')+a(t,t')+\ii u)\dd t'.
	\end{align*}
	The index of the frozen tip is held fixed before differentiating. The contribution from $d_*<1$ for $k=1$ is at most $C_M\del\int_0^C (1+|\log(d_u+l)|)^2/(d_u+l)\dd l$ when $d_u$ is small. The other contribution decays exponentially in $D$ by \eqref{pr} and the bound for separated evaluations.

	Elsewhere start at $y=X(t,\alpha)$, follow the second family backwards and denote its position at $t-l$ by $Y(l)$. Stop at $l_0$ on the physical line or at time zero. Then
	\begin{equation}\label{path}
		Y(l)=y+l+O_M(\eta l),\quad l_0\le C(L-\re y),\quad
		d_{t-l}(Y(l))\asymp d_t(y)+l .
	\end{equation}
	Indeed the distance to the line decreases at speed $1/2+O_M(\eta)$, and $D$ increases at speed $1/2+O_M(\eta)$. The sum defining $d$ changes by at most $C_M\eta l$, with $l\le C d_t(y)$. We also have
	\begin{equation}\label{cone}
		P'(t-l,Y(l))\le C_M(1+R(t-l)+l^{-1/2}).
	\end{equation}
	To see this, the shifted edge at height $\im\xi_j$ is within $Cr^2$ of $\xi_j$ by \eqref{ge2} and the Lipschitz bound on the image graph. Thus $\re(y-\xi_j)\ge-C|\im(y-\xi_j)|-Cr^2$. For $l\ge C'r^2$ the first estimate of \eqref{path} and the tip speed imply $|Y(l)-\xi_j(t-l)|\gtrsim l$ for each $j$. Apply \eqref{ge2} if the label is close to a tip. For $l<C'r^2$ use $r(t-l)\ge r(t)$. This bounds the first term of \eqref{derP}, and $d_{t-l}\gtrsim l$ bounds the last term.

	The derivative equation for $V'$ has source $E_{-1}'+\del v'V'$. For long paths one needs an improvement over integrating the constant in \eqref{cone}. For $\re y$ sufficiently large the projected functions have
	\begin{equation}\label{deep}
		|U'|+|V'|+|(U^\fl)'|+|(V^\fl)'|\le C_M(1+R)\e^{-\re y/2}
	\end{equation}
	on the lower side. Indeed the chart contains a full vertical circle at a fixed large real coordinate below $L$ in this case. Shift the positive Fourier series from that circle and reflect across $L$. By \eqref{path} the part where \eqref{deep} does not apply has bounded length. Hence $\int_0^{l_0}\del|v'(t-l,Y(l))|\dd l\le C_M\eta$.

	Combining \eqref{Vr}, \eqref{init}, \eqref{path} and \eqref{es} gives
	\begin{equation}\label{Vbound}
		|V(X)|\le C R(t)+C_M\del\e^{-c_{11}D},\qquad
		|V'(X)|\le C R(t)+C_M\del\mathcal L(d).
	\end{equation}
	For the homogeneous term from time zero use $\re Y(t)\ge-C+3t/4$. The lower bound on $\re y$ depends only on the geometry. If the path hits the physical line, use \eqref{Vr}. For the derivative integral at small $d$, after division by $C_M\del$ it suffices to estimate
	\[\int_0^{Cd}\left(g_1(d+l)+f(d+l)(1+l^{-1/2})\right)\dd l\le C(1+|\log d|)^3.\]
	For large $d$ use the last assertion of Lemma~\ref{error} and the exponential decay in $D(t-l)$, absorbing powers of $R$ as before. The free-data constants in \eqref{Vbound} are independent of $M$. Thus \eqref{boot} improves strictly for large $M$ and small $\del$. On the physical line the estimates give
	\begin{equation}\label{px}
		|p-1|\le C_M\del,\qquad
		|p_x|\le C_M\del(1+d_{-x}^{-1/2}).
	\end{equation}
	For $D\ge1$ use the Fourier estimate on the line and for $D\le1$ use \eqref{ge2}, \eqref{ref} and \eqref{Vr}.
\end{proof}

\begin{lemma}\label{Lem.Jac}
	Under the same assumptions, the approximations \eqref{cl} and \eqref{cl2} hold with $\eta_0$ replaced by $C_M\eta$. Moreover, $J_t(t,a_j)/\del=-u'(a_j)+O_M(\eta)$ for $t\ge\sT/2$.
\end{lemma}

\begin{proof}
	Let $B_1=(U^\fl)'+V'+(V^\fl)'$. Then
	\begin{equation}\label{jeq}
		J_t=-2\del c(X)(Q+J B_1(X)).
	\end{equation}
	The time integral of the supremum of $|B_1|+|U^\fl|+|V|+|V^\fl|$ is $O_M(1+R(0))$ by \eqref{ref} and \eqref{Vbound}. Also $v=-(A+B)+O_M(\del(1+R)^2)$ and $\del^2\int_0^t(1+R)^2\dd t'\le C\del$. Equations \eqref{init}, \eqref{uclose}, \eqref{jeq} give
	\begin{align}
		|X-F_\tau|+|J-F_\tau'|&\le C_M\eta,\label{comp1}\\
		J_t(t,a_j)/\del&=-u'(a_j)+O_M(\eta),\qquad t\ge\sT/2.\label{Jdot}
	\end{align}
	In \eqref{Jdot} use $|J(t,a_j)|\lesssim r=2\del D$ and $D f(D)\lesssim1$, with exponential decay of the initial stable part.

	We next estimate the divided difference of $J$. If $H$ is holomorphic and bounded by $K(t)$ on the tip neighborhood, including a disk of radius $c_2r$ (decrease $c_2$ if necessary), then
	\begin{equation}\label{disc}
		|[JH]|\le C K(t).
	\end{equation}
	In fact $|[J]|\le C$, $|J(a_j)|\le Cr$. For $s\ge c_2r/2$ estimate the two terms of $[H]$ separately, otherwise use Cauchy's inequality. By \eqref{es}
	\[Q_t=J K_0+K_1 Q+J\big(K_1(U^\fl)'+K_2 B'\big)\]
	with spatial functions evaluated at $X$. Apply \eqref{disc} to the first and last terms, and \eqref{Ks} to the middle term. With $l(D)=1+|\log\min(D,1)|$, we obtain
	\begin{align}
		|[Q_t]|&\le C_M\del\big(g_1(D)+f(D)(1+|[Q]|)\big),\label{diffQ}\\
		|[Q-(U^0)']|&\le C_M\del l(D)^3 .\label{dQ}
	\end{align}
	For $D\ge1$ we used the stronger exponential bounds on $K_i$ to absorb $R$. The second estimate follows by Gronwall's inequality. By Lemma~\ref{geo}, the two labels $\alpha$ and $a_j$ belong to the domain at every earlier time. Indeed, the left boundary moves to the right and the image of a label which reaches the physical line leaves the region as time increases. In \eqref{jeq} use $|[c(X)]|\le C_M\del(1+R)$ by \eqref{derP}, apply \eqref{disc} to $JB_1(X)$ and integrate \eqref{dQ}. It follows that
	\begin{equation}\label{comp2}
		|[J-F_\tau']|\le C_M\eta,\qquad
		|[J_t]|\le C_M\del(1+R+f(D)+\del l(D)^3).
	\end{equation}
	In particular \eqref{cl} and \eqref{cl2} improve strictly. We first fix the small geometric constants, then the radius about $a^*$, then $M$ and the provisional bound on $|\del v|/\eta$, and finally take $\del$ small.
\end{proof}

\begin{lemma}\label{local}
	At fixed $\del$ the solution and chart continue as long as $D$ stays above a fixed positive number and \eqref{stop} holds. At an equality in \eqref{stop} with $D>0$ they extend locally without that restriction. On compact interior sets the chart and its first derivatives depend continuously on the tip parameter.
\end{lemma}

\begin{proof}
	Suppose $D\ge D_0>0$. Constants in this proof can depend on $\del,D_0$. The physical line has a uniform strip by \eqref{ge1}. By \eqref{px}, $\|p_x\|_{3/2}\le C_M\del$. The Hausdorff-Young and H\"older inequalities give $\sum_{n\ne0}|\wh p(n)|\le C_M\del$. The Fourier sum with a sufficiently small positive exponential weight is also small uniformly, by the uniform strip bound. Thus the argument following \eqref{sym} continues the physical solution for a uniform time. It determines the exterior fields on this interval by a horizontal contour slightly above the physical line. These fields are analytic functions of their arguments in uniform neighborhoods of the old ranges of $Z,W$ from the left edge to a little above the line. Indeed the chart chord estimate separates all targets from the contour at the starting time, and the physical strip solution moves by a uniformly small amount in short time.

	For the extension into the band, use the four equations \eqref{trans}, \eqref{ext} in $y$, with speeds $\del v,-1-\del v,-1/2,-1/2$. Their sources are analytic in $A,B,Z,W$ with these known fields. At a starting time $t_0$ the values (modulo the period for $Z,W$) and first derivatives are uniformly bounded by \eqref{ge1} and \eqref{derP}. Denote the old first speed by $b(y)$. For small $h$ move the left edge by $y\mapsto y+h(b(y)+k)$, where $k>0$ is small. Start the right edge just above the physical line and move it left faster than all four speeds, keeping a neighborhood of the line. For velocities close to the old ones at distance $O(h)$, backward curves from the interior stay inside. At the left edge subtract its slope times the vertical velocity from the horizontal velocity. The margin for the first speed is $k$ initially and that for the others is larger. The slopes at corresponding points change by $O(h)$ by the Lipschitz bound for $b$. The graph inequality holds almost everywhere and also for the one-sided slopes at corners.

	Start with translation at speed $-1/2$ and iterate linear transport with the speeds and sources from the previous iterate. The iterates are holomorphic by the characteristic ordinary differential equations. If the previous first derivative bound is $K$, the next is at most
	\[(K_0+Ch(1+K))\exp(Ch(1+K)).\]
	Choose $K>2K_0+1$ and then $h$ small. The values stay within $Ch$ of those at the corresponding feet, so the required closeness of velocities holds. Subtraction and integration along the newer curves give a contraction in the supremum norm with factor $Ch(1+K)$. The same estimate on a narrower strip identifies the result with the physical solution. All derivative identities thus persist by analytic continuation.

	For clarity the left edge used in this construction is outside the required one. The inverse of the old map is uniformly Lipschitz on the closure by \eqref{ge1} and quasiconvexity. Labels to be retained at time $t_0+h$ have shifted inward from the old label edge by at least $\mu(r(t_0)-r(t_0+h))\ge c_{\del,D_0}h$ horizontally. The tip defining $r$ is interior for uniform short time. The image gap is at least $c'_{\del,D_0}h$ by the graph slope and inverse bound. At time $l\le h$ the approximate map $y\mapsto y+l b(y)$ is bi-Lipschitz with lower constant $1/2$, and the true first flow differs by $O(l^2)$ by the transport equations. Up to any first contact the gap from the constructed boundary is therefore at least $c'_{\del,D_0}h/2-kl-O(l^2)>0$ for $k<c'_{\del,D_0}/8$. The right cutoff recedes relative to the flow, so it is enough to follow points until they reach it. One can also follow points just beyond the cutoff in the extra strip of the local construction. The horizontal derivative $\re J$ at the old cutoff has a positive lower bound for fixed $D_0,\del$. The equation for $J$ with bounded coefficients keeps this bound on a uniform short interval. Thus the new cutoff exists on each horizontal label line by the intermediate value theorem. At a corner of the left graph the gap comparison only uses distances between sets.

	All these time lengths are uniform for $D\ge D_0$. At a possible supremum time start a fixed shorter time before it. The required left edge at the supremum time is then strictly interior to the constructed chart. The strict improvements of \eqref{boot}, \eqref{cl} and \eqref{cl2} in Lemmas~\ref{Lem.positive} and \ref{Lem.Jac} prevent exit through a provisional inequality. Continuous dependence follows by uniqueness on overlaps and ordinary differential equation dependence on interior compact sets.
\end{proof}

\begin{proposition}\label{shoot}
	There is a label choice $a=a^*+O_M(\eta)$ for which $D\downarrow0$ and $J(t,a_j)\to0$ at some $T=\sT+O_M(\eta)$.
\end{proposition}

\begin{proof}
	Take a small closed interval about $a^*$ for $m=1$ and a small closed disk for $m=2$. Write $\mathcal D=J(t,a)-r$. Initially $|\mathcal D|=O(\del)<b_0r$. Uniformly up to a stop we have
	\[\mathcal D=\tau(1-u'(a))+O_M(\eta).\]
	Decrease the radius relative to $b_0$ so there is no exit for $t\le\sT/2$. Afterwards $|\partial_t\mathcal D|<b_0\del/2$ by \eqref{Jdot}, while $-r_t\ge2\del/3$. Thus an exit at positive $r$ is transverse. If all parameters exit, the direction $\mathcal D/|\mathcal D|$ at exit is continuous by Lemma~\ref{local}. On the boundary it is homotopic to the direction of $1-u'(a)$, whose zero at $a^*$ is simple with derivative $m$. In the real case this gives opposite signs at the endpoints. In the complex case it gives degree one on the circle. Neither map can extend over the parameter set. Consequently there is a choice reaching $r=0$, since $-\partial_t D\ge1/3$. It satisfies $1-u'(a)=O_M(\eta)$, so $a=a^*+O_M(\eta)$. At $t=T$ $L(T)=\re \xi_j(T)=\re F_1(a_j^*)+O_M(\eta)=O_M(\eta)$ by \eqref{comp1} and $r=1-\tau+O(\del)$. This proves the time estimate. For $m=2$ we also get $\im\xi_j(T)=\im a_j^*+O_M(\eta)$ from the same comparison. All solutions used for the shooting have the same physical initial condition.
\end{proof}

\subsection{The singularity on the real axis}\label{Sub.sine3}

\begin{lemma}\label{Lem.limitsine}
	Let $a_j$ be chosen as in Proposition~\ref{shoot}. Denote $x_j=-\im\xi_j(T)$. There exist $k_j=1+O_M(\eta)$ and $H_j=m+O_M(\eta)$ such that $Q(t,\alpha)\to k_j$ and $[J(t)]\to H_j$ as $(t,\alpha)\to(T,a_j)$ through the region of Lemma~\ref{geo}. In addition, the limiting functions satisfy
	\begin{equation}\label{mod}
		|Q(T,\alpha)-k_j|\le C_\eps s L_s^3,\qquad |[J(T)]-H_j|\le C_\eps s L_s^4,\qquad L_s=1+|\log s|,
	\end{equation}
	where $s=|\alpha-a_j|$ is sufficiently small.
\end{lemma}

\begin{proof}
	Constants in local moduli below may depend on $\eps$. By \eqref{uclose} and \eqref{comp2} there are joint limits
	\begin{equation}\label{limits}
		Q(t,\alpha)\longrightarrow k_j=1+O_M(\eta),\qquad
		[J(t)]\longrightarrow H_j=m+O_M(\eta)
	\end{equation}
	as $t\uparrow T$, $\alpha\to a_j$ from the allowed side. Indeed the bounds on $Q_t,[J_t]$ are integrable and the labels belong to every earlier chart. At any fixed earlier time the divided difference tends to $J_\alpha(t,a_j)$ by interior analyticity. Thus the assertion follows from the dominated convergence theorem, \eqref{init} and \eqref{comp2}. To prove \eqref{mod}, we estimate the two differences separately.

	At a boundary point we always take the limit from the interior. For $Q$ use \eqref{dQ} down to $D=s^2$ and then integrate the uniform bound $C_\eps D^{-1/2}l(D)^2$ for $Q_t$. We detail the estimate for $J$. Write $\Delta Y=[Y]-Y_\alpha(a_j)$. For $s$ sufficiently small, \eqref{dQ} and Cauchy's inequality applied to the divided difference on $|\alpha-a_j|\le c_2r/2$ give
	\[|\Delta Q|\le C_\eps l(D)^3\min(1,s/D).\]
	In fact for $s\le c_2r/4$ the gain is $s/r$ and otherwise one may enlarge $C_\eps$. The same proof works for a product with any holomorphic factor whose values and first divided differences are bounded. In particular it works for $c(X)Q$. By \eqref{Vbound} the same bound holds for $\Delta(c(X)J V'(X))$ by \eqref{disc}. The argument also applies to $(V^\fl)'$ using the weaker estimate below for both reflected derivatives.

	Let $B_2=(U^\fl)' +(V^\fl)'$ and $B_3=c(X)B_2(X)$. When $D\le1$,
	\[
		|B_3|\le C_\eps D^{-1/2},\qquad
		|[B_3]|\le C_\eps(D^{-1/2}+(D+s)D^{-3/2}).
	\]
	Use \eqref{ref} along the short label paths, where $|J|\le C_\eps(D+s)$. Decompose
	\[
		\Delta(JB_3)=B_3(a_j)\Delta J+
		J(\alpha)[B_3]-J(a_j)(B_3)_\alpha(a_j).
	\]
	For $D\ge C_\eps s$ the last two terms together cost $C_\eps s D^{-1/2}$ by Cauchy's inequality on a disk of radius comparable to $r$, since the function $J(\alpha)[B_3]$ there is $O_\eps(\sqrt D)$. On $s^2\le D\le C_\eps s$ integrate the bound
	\[C_\eps\big(\sqrt D+(D+s)D^{-1/2}+(D+s)^2D^{-3/2}\big)\]
	in $D$ to get $O_\eps(s)$. On $D<s^2$ use \eqref{disc} directly for $JB_3$ at cost $C_\eps D^{-1/2}$. For $D\ge1$ use Cauchy's inequality with constants depending on $\eps$. Now apply Gronwall's inequality to $\Delta J$ in \eqref{jeq}, with integrable coefficient $C_\eps D^{-1/2}$ near zero and $\int_0^1 l(D)^3\min(1,s/D)\dd D\le CsL_s^4$. This proves \eqref{mod}. The estimates also hold at earlier times for differences relative to the values at $a_j$ at the same time, by truncating the integrals.

\end{proof}

\begin{proof}[Proof of Theorem~\ref{main} up to the expansion of the trace]
	For points on the physical line near $\xi_j$ put $Y=D-\ii(x+\im\xi_j)$. Integration of \eqref{limits} along the label paths gives
	\[
		X-\xi_j=J(t,a_j)(\alpha-a_j)+\tfrac12H_j(\alpha-a_j)^2+o(s^2),
		\qquad J=J(t,a_j)+H_j(\alpha-a_j)+o(s).
	\]
	Here $s\asymp\sqrt{|Y|}$ and $r=O_\eps(|Y|)$. Thus
	\begin{equation}\label{root}
		\alpha-a_j=\sqrt{2/H_j}\sqrt Y(1+o(1)),\qquad
		U'(t,L-\ii x)=\frac{C_j+o(1)}{2\sqrt Y},\qquad C_j=k_j\sqrt{2/H_j}.
	\end{equation}
	The sector $\re(\alpha-a_j)\ge\chi|\im(\alpha-a_j)|-\mu r$ selects the positive root. By \eqref{Vr}, $V'=o(|Y|^{-1/2})$. All these little-oh bounds hold in the joint limit at fixed $\eps$.

	Away from $x_j$ there is a common spatial neighborhood by \eqref{ge1} and reflection. There the derivatives are locally bounded and the equations give convergence on smaller neighborhoods. More explicitly the contour displaced by a small fraction of $d_u$ gives bounded exterior derivatives off the tips, and the values of $Z,W$ converge by integrating their tangents, with $z(t,0)=0$. The bound \eqref{px} implies uniform $C^{1/2}$ control of $p$ by integration on intervals. Thus $p$ converges uniformly on the whole circle and the curves converge in $C^1$. The same argument applies to $U,V$ on the physical line by \eqref{ref}, \eqref{derP}, \eqref{pos} and \eqref{Vr}. Equivalently, their Fourier projections converge on smaller H\"older exponents by the Cauchy formula. By \eqref{osc} the tip values of $p,q$ converge to $p_j,\ol p_j$. By \eqref{uclose}, \eqref{init} and \eqref{Vr}, the limiting physical values of $A,B$ there are $-2/m+O_M(\eta)$ and $O_M(\del)$ respectively, proving \eqref{cj}. In particular
	\[D(t)=\frac{T-t}{2|p_j|^2}(1+o(1)).\]
	On the line $A=2\re U$, $B=2\re V$, and $\kappa=\del(B_x-A_x)/|p|$. Thus for $x=-\im\xi_j(t)+D(t)w$,
	\begin{equation}\label{localcurv}
		\sqrt{T-t}\,\kappa(t,x)\longrightarrow
		-\sqrt2\,\del\,\re\big(-\ii C_j(1-\ii w)^{-1/2}\big)
	\end{equation}
	uniformly for $w$ in compact sets. The contribution of $|w|>K$ in the nearest neighborhood is bounded by $C_\eps(1+K)^{-1/2}$ in the limit by \eqref{px}. This proves \eqref{curv}. When $m=1$ all label derivatives at $a$ are real, so $C_1>0$. The maximum of $|\im(1-\ii w)^{-1/2}|$ is $1/(2\sqrt2)$ at $|w|=\sqrt3$. This proves the assertion about $K_-$. In particular the physical solution cannot be analytic through $T$.

\end{proof}

\begin{proposition}\label{sector}
	For any fixed $0<\theta<\pi/2$, taking $\eps$ sufficiently small depending on $\theta,\phi$, there is $d_\eps>0$ such that \eqref{trace} holds holomorphically on
	\[l=\pm r,\qquad 0<|r|<d_\eps,\qquad |\arg r|<\theta .\]
	In this statement $\re(C_j\sqrt{-\ii l})$ is interpreted as
	$\tfrac12(C_j\sqrt{-\ii l}+\ol C_j\sqrt{\ii l})$. The differentiated error of order $k$ is $O_{\eps,k}(|l|^{2-k}(1+|\log|l||)^4)$ on smaller sectors.
\end{proposition}

\begin{proof}
	Choose $\chi$ so small that $2\arctan(1/\chi)>\pi/2+\theta$, with a fixed margin. Use this choice in the construction of Lemma~\ref{geo}. At $t=T$ the image of the two label rays through $a_j$ has limiting directions $\arg H_j\pm2\arctan(1/\chi)$ by \eqref{limits}. The interval between the two directions through zero angle contains $[-\pi/2-\theta,\pi/2+\theta]$ for small $\eps$. To see the domain assertion directly, the shifted corners tend to the tips. On the two edge pieces near them the derivative of the imaginary coordinate is bounded below by $c(r+s)$, and the expansion for $X-\xi_j$ above holds up to the edge. Hence for a point in the indicated smaller angular interval on the lower side, the point is strictly between the image graph and the line, or on the line, for all times sufficiently close to $T$. This assertion is uniform on compact subsets off the tip. All functions have limits there by the equations, or by normal families and uniqueness from the physical line. The inverse label has a limit also, by the differential equation for the inverse at fixed target off the tip. A limiting label strictly inside is retained to $T$.

	Let $w=y-\xi_j(T)$. In the lower part of this sector $\re w\le0$, \eqref{mod} and $J(T,a_j)=0$ give
	\[
		X(T,\alpha)-\xi_j(T)=\tfrac12 H_j(\alpha-a_j)^2+O_\eps(s^3L_s^4),\qquad
		U'(T,y)=C_j/(2\sqrt w)+O_\eps((1+|\log|w||)^4).
	\]
	The first integration can be made before passing to the limit on the edge and horizontal paths of Lemma~\ref{geo}, by the truncated difference estimates after \eqref{mod}. The second equality follows by division of $Q$ by $J$. Also $V'(T,y)=O_\eps((1+|\log|w||)^3)$ by \eqref{Vbound}.

	For $\re w\ge0$ the projections extend by the Fourier formula. By the reflected derivative estimate they are $O_\eps(|w|^{-1/2})$ for the first derivatives. The errors on the imaginary diameter satisfy the logarithmic bounds just proved. For example divide $U'-C_j/(2\sqrt w)$ by $(1-\log w)^4$ and multiply by $\exp(-b w^{-3/4})$, $b>0$. On a right half disk the latter factor has modulus at most one and kills the inner semicircle as its radius tends to zero. The maximum principle followed by $b\downarrow0$ gives the same logarithmic error on the right. Apply the same argument to $V'$ with power three. These upper estimates apply to the reflected functions at the opposite tip as well, since the two tip constants are conjugate (the tip is real for $m=1$).

	Integrating the derivatives and using \eqref{defA} now gives
	\[
		p(T,x_j+l)=p_j+\del(1-\ii)p_j
		\big(C_j\sqrt{-\ii l}+\ol C_j\sqrt{\ii l}\big)+O_\eps\big(|l|(1+|\log|l||)^4\big).
	\]
	Another integration proves \eqref{trace} with the stated interpretation. The derivatives follow by Cauchy's formula. Both one-sided normal terms are nonzero by \eqref{cj}. This finishes the proof of Theorem~\ref{main}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{refined}]
	For $m=1$ use $a=-1+O(\del)$, $T=\sT+O(\del)$, $\xi(t)=X(t,a)$ and omit the index $j$. Along this characteristic
	\begin{equation}\label{xexp}
		X_t=-\del(A+B)+\del^2(A+B)^2+O(\del^3).
	\end{equation}
	By \eqref{boot} and \eqref{ref}, $A$ and $B$ are uniformly bounded along this characteristic. By \eqref{uclose} with the large-distance decay and \eqref{init2},
	\[\int_0^T U(t,\xi(t))\dd t=T(-E_0(a)+\del b E_0(a)^2)+O(\del).\]
	Also $\del\int_0^T(A+B)^2(t,\xi(t))\dd t=1+o(1)$ by the time integral bound preceding \eqref{comp1}. We compute the two endpoint contributions to the first integral in \eqref{xexp}.

	For fixed $t$ the backward characteristic of the second family reaches time zero at $a+t+O_t(\del)$. Its source vanishes in the limit by Lemma~\ref{error}. Hence $V(t,\xi(t))\to\beta\e^{-t}$ by \eqref{init2}. Equation \eqref{Vbound} bounds the initial contribution by $C\e^{-t/2}$ and the error has integral $O(\del)$. Therefore
	\[\int_0^T V(t,\xi(t))\dd t=\beta+o(1).\]
	The reflected stable component has integral $o(1)$. Indeed the projected positive part on the upper side is bounded by its supremum on the line by the maximum principle in the Fourier disk, and \eqref{Vr} applies.

	For fixed $\sigma=T-t>0$, $L(t)\to\sigma/2$ and $\xi(t)\to0$. We claim
	\[
		U^\fl(t,\xi(t))\longrightarrow -\e^{-1-b_\sigma},
		\qquad b_\sigma+\e^{-1-b_\sigma}=\sigma,\quad b_\sigma>-1 .
	\]
	For $0<y<\sigma/2$ on the real $y$ axis, \eqref{comp1} and \eqref{uclose} give the limit $-\e^{-1-b_y}$ by inversion on the increasing branch. The vertical graph meets this axis at a point tending to zero by the shifted tip estimate. Thus every compact subinterval of $(0,\infty)$ has a fixed complex neighborhood for all sufficiently small $\del$: use the graph slope up to the line and the positive projection beyond it. The functions are uniformly bounded there by \eqref{boot} and the maximum principle. The identity theorem for subsequential limits gives the claim at the reflected argument $2L-\xi\to\sigma$. For large $\sigma$ the bound is exponentially small by \eqref{ref} and its large-distance version. Changing variables $v=\e^{-1-b_\sigma}$ now gives
	\[
		\lim_{\del\to0}\int_0^T U^\fl(t,\xi(t))\dd t
		=-\int_0^\infty\e^{-1-b_\sigma}\dd\sigma=-\int_0^1(1-v)\dd v=-1/2 .
	\]
	Consequently
	\[L(T)=\xi(T)=a+E_0(a)+\del(3/2-b-\beta)+o(\del).\]
	Since $a+E_0(a)=O(\del^2)$, \eqref{moretime} follows. Notice that the integral of $U^\fl$ contributes $-1$ to the coefficient of $1/\sT$ in \eqref{moretime}. Although $U^\fl$ is exponentially small on most of the characteristic, its contribution for bounded $T-t$ cannot be omitted. The elementary expansions for $\sT$ follow by taking logarithms in \eqref{time1} and \eqref{time2}.
\end{proof}

We next compute the change of the time and the points of first contact when the growing component of the initial displacement vanishes. In this case the change of the point of contact is larger than the change of the time.

\begin{proposition}\label{exceptional}
	For $m=2$, write $s_\phi=\sgn(\cos\phi)$ and take the tip with $\im a>0$. We have
	\begin{equation}\label{degt}
		T=\sT-\frac{17}{4\sT}+o(\sT^{-1}),\qquad
		-\im\xi(T)=-\pi/2-\frac{5s_\phi}{3\sqrt{\sT}}+o(\sT^{-1}).
	\end{equation}
	The opposite tip follows by symmetry.
\end{proposition}

\begin{proof}
	Here $\eta=\sqrt\del$. Write $b=b(a)=s_\phi\e^{-1/2-a}$, $b_*=b(a^*)=-\ii s_\phi$. At bounded labels the positive exponential in $p(0)-1$ is $(1+\ii)\eta b$. In the expansion of $\log p$ its first four powers give
	\[(1+\ii)\eta b-\ii\eta^2 b^2+\tfrac23(-1+\ii)\eta^3 b^3+\eta^4 b^4 .\]
	Any term up to degree four containing the opposite exponential is exponentially small at these labels. Thus
	\begin{equation}\label{degUV}
		U^0(a)=b^2/2-\tfrac23\eta b^3+\tfrac12\eta^2 b^4+O(\eta^3),\qquad
		V^0(a)=b/\eta-b^2/2+O(\eta),
	\end{equation}
	also with one derivative. For $-2\le\re\alpha\le\sT/3$ the error in the second expansion is $O(\eta\e^{-\re\alpha}+\eps^2/\del)$ by the binomial series.

	First we compute the two initial layer integrals along $\xi(t)=X(t,a)$:
	\begin{equation}\label{lay}
		\int_0^T V(t,\xi(t))\dd t= b/\eta+b^2/2+o(1),\qquad
		\del\int_0^T V(t,\xi(t))^2\dd t=b^2/2+o(1).
	\end{equation}
	For $t\le\sT/4$ the backward second characteristic from the tip reaches time zero before the physical cutoff. Indeed $D(t)\ge3\sT/8-O(1)$ in this range. Its foot $\alpha_0=Y(t)$ satisfies
	\[\alpha_0=a+t+O(\eta+\del t)\]
	by integrating the bound $C\del(1+R)$ along both characteristics. The source in the equation for $V$ is exponentially small by Lemma~\ref{error}. For fixed $t$,
	\begin{equation}\label{foot}
		\alpha_0=a+t-\eta b(1-\e^{-t}+t\e^{-t})+o(\eta).
	\end{equation}
	In fact on bounded time intervals and at bounded $y$ along these paths, $\eta V(t',y)=b(y+t')+o(1)$ by \eqref{degUV}, \eqref{path} and the source bound. Hence $(c-1/2)/\eta=-b(y+t')+o(1)$. The first flow contributes $-b(1-\e^{-t})$ to the scaled displacement, and the backward second flow contributes $-tb\e^{-t}$ since $Y(l)+t-l=a+t+o(1)$.

	Substitution of \eqref{foot} into \eqref{degUV} gives, at each fixed $t$,
	\[
		V(t,\xi(t))-\frac b\eta\e^{-t}
		=b^2\big(\e^{-t}+(t-3/2)\e^{-2t}\big)+o(1).
	\]
	For $t\le\sT/4$ the left hand side is bounded by $C(1+t)\e^{-t}$ plus an exponentially small error in $\sT$, by the coarser foot estimate. Afterwards \eqref{Vbound} gives an integral $o(1)$ for both the absolute difference and $\del|V|^2$. Since $\int_0^\infty(t-3/2)\e^{-2t}\dd t=-1/2$, dominated convergence proves \eqref{lay}.

	For the reflected terms we obtain
	\[
		\int_0^T V^\fl(t,\xi(t))\dd t=o(1),\qquad
		\int_0^T U^\fl(t,\xi(t))\dd t=-1/8+o(1).
	\]
	The first estimate follows from \eqref{Vr}. To prove the second one, we use the normal family argument in the proof of Corollary~\ref{refined} for fixed $\sigma=T-t>0$ on the horizontal ray from the conjugate tip $-\ii\pi/2$. The limiting map on this ray, in the real displacement coordinate $d$ from its label, is $d+(\e^{-2d}-1)/2$. It is increasing for $d>0$. The limiting $U$ at displacement $\sigma$ is $-v/2$, where $v=\e^{-2d}$ and $\sigma=(-\log v+v-1)/2$. Its integral is $-\tfrac14\int_0^1(1-v)\dd v$.

	At the tip the time integral of the cubic Taylor remainder for the speed is at most $C\del^3(\sT+\eta^{-3})=o(\del)$. The quadratic term $\del^2\int(A+B)^2$ equals $\del(b^4/4+b^2/2)+o(\del)$ by \eqref{uclose}, \eqref{lay} and the bounds for the reflections. Products of one bounded term with $V$ have integral $O(\eta^{-1})$ before multiplication by $\del^2$. Thus the $b^2/2$ terms cancel, and $\del T=1+O(\del\eta)$ gives
	\begin{equation}\label{degX}
		\xi(T)=a-b^2/2+\eta(2b^3/3-b)+\del(-b^4/4+1/8)+o(\del).
	\end{equation}

	We obtain the required first order shift of $a$ directly from \eqref{jeq}. For fixed $t$, $\eta V'(t,\xi(t))=-b\e^{-t}+o(1)$ by the differentiated transport equation, whose multiplier tends to one and whose source is exponentially small on bounded time intervals. Also $J\to1$ there. By \eqref{Vbound}, $\eta\int_0^T JV'(t,\xi(t))\dd t=-b+o(1)$. The reflections in $B_1$ have bounded time integrals by \eqref{ref}. Replacing $2c$ by one in \eqref{jeq} costs $O(\del)$ after integration since $\del^2\int_0^T(1+R)(1+R+f(D))\dd t=O(\del)$. Therefore
	\[
		0=J(T,a)=1+b^2+\eta(b-2b^3)+o(\eta),\qquad
		a-a^*=-3b_*\eta/2+o(\eta).
	\]
	The first term $a-b^2/2$ in \eqref{degX} has first derivative zero and second derivative two at $a^*$. The derivative of $2b^3/3-b$ there is $3b_*$. Substitution yields
	\[\xi(T)=\ii\pi/2-\tfrac53 b_*\eta+(9/4-1/8)\del+o(\del).\]
	Now $L(T)=\re\xi(T)$ proves \eqref{degt}.
\end{proof}

We finish the proof of the assertions about the incoming solution by determining the leading term of the whole sheet at the first singular time.

\begin{proof}[Proof of Corollary~\ref{lambert}]
	Take $m=1$. The limiting map in coordinates centered at the critical label is
	\[\Psi(b)=b-1+\e^{-b}.\]
	Denote by $b_0(x)$ the physical inverse at $-\ii x$. It is the boundary value of the branch from $\re w>0$ of $\Psi(b)=w$ with $\re b>0$. Indeed $b=1+w-\e^{-b}$ has a unique solution with $\re b\ge\re w$ by contraction for $\re w>0$. At $\re w=0$ the only possible critical value modulo the period is zero. Uniqueness on the closed half plane follows by integrating $\e^{-b}$ on the segment between any two distinct candidate preimages. The modulus of its average is strictly less than one. Near zero $b_0(x)=\sqrt{-2\ii x}+O(|x|)$.

	Let $a+b_\del(x)$ be the actual limiting label over $y=L(T)-\ii x$. We claim
	\begin{equation}\label{inverseerror}
		|b_\del(x)-b_0(x)|\le C\del\sqrt{|x|},\qquad
		|J(T,a+b_\del(x))-\Psi'(b_0(x))|\le C\del\sqrt{|x|},\quad |x|\le\pi .
	\end{equation}
	By \eqref{comp2}, $J(T,a)=0$, $a=-1+O(\del)$ and $\del T=1+O(\del^2)$, we have
	\[|J(T,a+b)-\Psi'(b)|\le C\del |b|\]
	near the tip throughout the limiting region. Integrating as in Proposition~\ref{sector} gives $|\Psi(b_\del(x))+\ii x|\le C\del |b_\del(x)|^2$. Here $|b_\del(x)|\asymp\sqrt{|x|}$ by \eqref{ge2} and $\re b_\del\gtrsim|b_\del|$ by the label graph. For two such arguments the quadratic factorization gives $|\Psi(b)-\Psi(b')|\gtrsim(|b|+|b'|)|b-b'|$ for sufficiently small $|b|+|b'|$. This proves \eqref{inverseerror} near zero. Elsewhere use \eqref{comp1} and uniqueness of the limiting inverse on the closed right half plane. Compactness first gives convergence on the remaining closed arcs, and the derivative lower bound then gives the stated $O(\del)$ error. The endpoint convention on periods is by continuous lifting.

	Write $g(x)=\e^{-b_0(x)}$. The equation $g\e^{-g}=\e^{-1+\ii x}$ and Lagrange inversion give
	\[g(x)=\sum_{n\ge1} n d_n\e^{\ii nx}.\]
	For example the coefficient of $v^n$ in the inverse of $g\mapsto g\e^{-g}$ is $[z^{n-1}]\e^{nz}/n=n^{n-1}/n!$. The series converges absolutely up to $|v|=1/\e$ by Stirling's formula. Now \eqref{init}, \eqref{uclose}, \eqref{inverseerror} imply
	\begin{align*}
		|U(T,L(T)-\ii x)+g(x)|&\le C\del,\\
		|\partial_x(U(T,L(T)-\ii x)+g(x))|&\le C\del |x|^{-1/2},\qquad 0<|x|\le\pi .
	\end{align*}
	Indeed the derivative of $U$ is $-\ii Q/J$, whereas that of $-g$ is $-\ii\e^{-b_0}/\Psi'(b_0)$. For $V$ use \eqref{Vr}, with $1+|\log |x||^3\le C|x|^{-1/2}$ near zero. Hence $\|A+2\re g\|_{C^{1/2}}+\|B\|_{C^{1/2}}\le C\del$ on the terminal physical line. Exponentiate \eqref{defA}, use the algebra inequality in $C^{1/2}$ and integrate from zero. This proves \eqref{whole}.
\end{proof}


\section{Analyticity of the sheet at the first singular time}\label{Sec.cover}

In Proposition~\ref{sector} we have continued the sheet at time $T$ to two sectors at each singular point. We emphasize that we took $\chi$ small depending on the opening of the sectors and then took $\eps$ small depending on $\chi$. Such a result does not suffice for the construction after the singularity. Indeed, we have to fix $\eps$ and allow the argument of $x-x_j$ to tend to infinity as $x\to x_j$. The purpose of this section is to prove \eqref{c.exp} for this fixed $\eps$.

\subsection{Equations in two characteristic coordinates}\label{Sub.chart}

We use $m_0$ for the number $m$ in \eqref{time1} and \eqref{time2}. In this section $m$ will denote a derivative of the time variable. It is convenient to include the factor $\delta$ in the definition of $A$ and $B$.
Put $a=T-t$, $Z=z(T-a,x)$, $W=\ol{z(T-\bar a,\bar x)}$, $p=Z_x$, $q=W_x$ and
\[
	A=\frac{\log p-\ii\log q}{2(1-\ii)},\qquad
	B=\frac{\log p+\ii\log q}{2(1+\ii)},\qquad
	c=(2pq)^{-1}=\tfrac12\e^{-2(A+B)}.
\]
We choose the branches of the logarithms which vanish at one. For real $a$ and $x$ the two logarithms are complex conjugates. In particular $A$ and $B$ are real. Write
\begin{equation}\label{c.fg}
	Z-x=(1-\ii)f+(1+\ii)g,\qquad W-x=(1+\ii)f+(1-\ii)g,\qquad F=f(0,\cdot).
\end{equation}
Thus $F$ denotes $f(T,\cdot)$ in forward time. Since the solution of \eqref{br} is odd, $p,q,A,B$ are even. In particular, for $m_0=2$ their values at $x_1$ and $x_2$ agree. Use a star for these values, $p_*=p_j$, $q_*=\bar p_j$, $c_*=1/(2|p_j|^2)$. Let $\Pi_\pm$ take the positive and negative Fourier frequencies with half the constant. Define
\begin{equation}\label{c.ell}
	\ell=\frac{(p-p_*)/p_*-\ii(q-q_*)/q_*}{2(1-\ii)},\qquad
	U=\Pi_+\ell,\qquad \PP=\Pi_-\ell .
\end{equation}
At real times $\PP(a,x)=U(a,-x)$. In particular, $U$ in \eqref{c.ell} is defined using the differential of the logarithm at $p_*,q_*$, whereas $U$ in Section~\ref{Sec.sine} was defined using the logarithm itself. Near a mark use $x$ as local increment and use centered positions
\[Z_j(a,x)=Z(a,x_j+x)-Z(a,x_j),\qquad W_j(a,x)=W(a,x_j+x)-W(a,x_j).\]
We often omit the subscript in local formulas. Then the velocities used for positions have their value at the mark subtracted. This is needed when $m_0=2$.

Write $\alpha_{\rm in}$ for the label in Section~\ref{Sec.sine} and $\alpha_j$ for $a_j$ in that section. By Lemma~\ref{Lem.limitsine} and \eqref{root} we have
\begin{equation}\label{c.kj}
	\begin{aligned}
		H_j&=\lim_{t\uparrow T}\partial_{\alpha_{\rm in}}J(t,\alpha_j)=m_0+O(\delta^{1/m_0}),\qquad C_j=k_j\sqrt{2/H_j},\\
		k_j&=\lim_{t\uparrow T}\partial_{\alpha_{\rm in}}
		\left\{\frac1\delta(\Pi_+A)\big(T-t,\ii(X(t,\alpha_{\rm in})-L(t))\big)\right\}\bigg|_{\alpha_{\rm in}=\alpha_j}=1+O(\delta^{1/m_0}).
	\end{aligned}
\end{equation}
The roots of $H_j$ in \eqref{c.kj} have positive real parts. For $m_0=2$ the two values of $H_j$ are conjugate and the same holds for $k_j$. In the rest of this section we write $L(r)=1+|\log |r||$ for the logarithmic weight. In particular the function $L(t)$ of \eqref{Eq.sinerecall} is used only in converting the coordinates of Section~\ref{Sec.sine}.

By \eqref{Jdot}, $J(T-a,\alpha_j)=\delta a(1+O(\delta^{1/m_0}))$ for $a>0$ small. The first derivatives of the reflected growing component and of the two decaying components are bounded there by $C_\chi\delta a^{-1/2}$ by \eqref{ref} and \eqref{Vbound}. We give the estimate for $p$ at the singular label since we will use the exponent $1/2$. On the real line, the velocity has $C^{1/2}$ norm at most $C\delta$ by \eqref{time} and Lemma~\ref{Lem.negCauchy}, applied to the density $1/p$ after subtraction of its constant part. Compare $p$ with a difference quotient of $Z$ at distance $a$. The two errors of approximation are $O(\delta\sqrt a)$ and the difference of the quotients at the two times is bounded by $C\delta a\sqrt a/a$. It follows that
\begin{equation}\label{Eq.tipmod}
	|p(a,x_j)-p_*|+|q(a,x_j)-q_*|\le C\delta\sqrt a .
\end{equation}
The label distance from the physical line to $\alpha_j$ is $O_\chi(\sqrt a)$ by \eqref{ge2}, and the length of its image is $O_\chi(a)$. Integrating the derivative in the label for the positive part and the derivatives in $x$ for the other parts gives the same estimate, with $C_\chi$ in place of $C$, along the path from the line to the characteristic.

For $D>0$ small and fixed we use the actual values of $F$ and $g(D)$ in \eqref{c.fg}. By Lemma~\ref{geo} with one fixed choice of $\chi$, $g(D)$ has $C^{1,1/2}$ norm at most $C_D\delta$ on a strip of width $\eta D$ for some $\eta>0$. Indeed, we can use \eqref{boot} on a wider strip and apply Cauchy's formula. The value of $\eta$ can be fixed before we decrease $\chi$ in Proposition~\ref{sector}, since the two constructions agree on the real line by uniqueness.

We first describe the induction in the argument of the circulation variable.
Put $\alpha=1/2$ for the remainder of the proof. With $\rho(r)=|r|\exp(\Arg r)$ set
\[\D_\Psi=\{r:0\le\Arg r<\Psi,\quad \rho(r)<2.12d_0\}.\]
The constants $d_0,k>0$ are the same at every step. At each mark require continuation from positive real distances with
\begin{align}
	|F'(x_j-r)-F'(x_j)|&\le k\sqrt{|r|},\nonumber\\
	|U(0,x_j-r)-U(0,x_j)|&\le (k/10)\sqrt{|r|} .\label{c.boot}
\end{align}
Oddness gives both arms of $F'$ from the negative arms at all the marks, and reality gives negative angles. For $U(0,x_j+r)$ the upper half plane is initially available with constant $C\delta$ from the real $C^{1/2}$ norm. For $U(0,x_j-r)$ use $\ell-\PP$ and the upper half plane at the opposite mark. Consequently \eqref{c.boot} starts at $\Psi_0=\pi/2-\eta_0$ with $\eta_0>0$ arbitrarily small and fixed. Take a slightly larger sector in the incoming estimate, then choose $\delta$ small and $d_0$ small depending on the fixed solution.
We will prove that \eqref{c.boot} holds with $\Psi$ replaced by $\Psi+.10$. We use two different constants in \eqref{c.boot}. The bound on $F'$ will be used to continue the exterior Cauchy integrals. To recover the same bound on a larger region, we estimate the leading term of $U$ on the newly obtained part of the region.

For convenience, we state here the estimates for the exterior integrals which will be proved independently in Section~\ref{Sec.contour}. At time $a=\lambda h$, $0\le\lambda\le1$, we use an oriented contour $\Gamma_{\lambda,h}$ in the complex circulation plane. In local coordinates at any of the $x_j$ its inner part is given by
\begin{equation}\label{Eq.contourIntro}
	x=h X_\lambda(l),\qquad X_\lambda(l)=\frac{\ii}2(\e^{(.75-\ii)l}-1)+\ii(1-\lambda)c_1(l),\qquad 0\le l\le1.85,
\end{equation}
with the odd extension for negative $l$. Here $0\le c_1\le.48$, $c_1(.45)=.48$ and $c_1$ is smooth with support in $(.449,.451)$. In particular, $X_\lambda$ in \eqref{Eq.contourIntro} is unrelated to the characteristic map in Section~\ref{Sec.sine}. The range of $h$ is
\begin{equation}\label{c.time}
	0\le\Arg h<\Psi-1.14,\qquad \rho(h)<d_0 .
\end{equation}
For $|\Arg h|<.87$ we may also take $c_1=0$, with the conjugate contour at negative angles. The latter construction is available on a small radius independent of $d_0$. See Figure~\ref{Fig.deformed.contour}.

\begin{figure}[tb]
	\centering
	\includegraphics[width=.96\linewidth]{Jan2027-Rollup-Contour.pdf}
	\caption{The inner part of $\Gamma_{\lambda,h}$ in \eqref{Eq.contourIntro} in the coordinates $x/h$, with its odd extension. On the right we illustrate a smooth $c_1$ supported in $(.449,.451)$ with $c_1(.45)=.48$. The dashed horizontal line is the real axis.}\label{Fig.deformed.contour}
\end{figure}

Under \eqref{c.boot}, the displacements on the contours are bounded by $Ck$ in $C^{1,1/2}$. The data at each fixed inner parameter are holomorphic in $h$ and agree with the solution for real $h$. In addition, at $a\ne0$ the solution has a representative on $|x|<\epsilon_1|a|$ about each $x_j$, where $x$ is the increment of circulation. On this disk we have
\begin{equation}\label{c.center}
	|p(a,x_j+x)-p_*|+|q(a,x_j+x)-q_*|\le Ck\sqrt{|a|}.
\end{equation}
The same estimate holds at $x=0$ in every representation. We denote the function $B$ given by this representative by $B^{\rm in}$. We only use the disk in prescribing the value of the second component on one boundary of the characteristic region. In particular, the disk need not contain the point where the first characteristic map degenerates.

\smallskip
\noindent{\it The two families of labels.}
Fix $\kappa<1$ close enough to one that $|c_*(1-\kappa^2)/(1+\kappa^2)|<\epsilon_1/8$. Write $r=|v|$ for the scale of the second characteristic. We need
\begin{equation}\label{c.vset}
	-.035<\Arg v<\Psi-1.43,\qquad |v|\exp(\max(\Arg v,0))<.46d_0.
\end{equation}
All small bounded angles near the real edge can be taken on a larger initial radius by the bounded-angle construction. The two families to be used are
\begin{equation}\label{c.star}
	b=\sqrt v\,\xi,\qquad
	\xi=t\,\e^{(-l+\ii\theta)/2}
	\quad\hbox{or}\quad \xi=\ii t\,\e^{(-l+\ii\theta)/2},
	\quad l\ge0,\quad -.04l\le\theta\le l .
\end{equation}
In the first family $0\le t\le\kappa$, and in the second $0\le t\le\sqrt{1-\gamma}$ for a small fixed $\gamma>0$. We slightly enlarge the two families as explained below. See Figure~\ref{Fig.labels}. The square root uses the lifted argument. The reference evaluations are
\begin{equation}\label{c.model}
	s=v+b^2,\qquad y=\ii c_*(b^2-v).
\end{equation}
\begin{figure}[tb]
	\centering
	\includegraphics[width=.9\linewidth]{Jan2027-Rollup-Labels.pdf}
	\caption{On the left we draw the two families in \eqref{c.star} before enlarging them, with $\kappa=.92$ and $\sqrt{1-\gamma}=.98$ for illustration. On the right we show part of the domain of Theorem~\ref{Thm.cover} in logarithmic coordinates. The two dashed lines indicate the initial sectors. The arrow corresponds to decreasing the radius while increasing the argument by the same amount as the decrease of the logarithm of the radius.}\label{Fig.labels}
\end{figure}
Here $s$ denotes backward time and $y$ denotes local circulation, unrelated to the $y$ of Section~\ref{Sec.sine}. We evaluate the exterior functions
\[
	\F_s(Y)=\frac1{2\pi\ii}\int_\Gamma\frac{\dd x'}{Y-Z(s,x')},\qquad
	\G_s(Y)=\frac1{2\pi\ii}\int_\Gamma\frac{\dd x'}{Y-W(s,x')}
\]
on the lower side. The integrals include all periodic images with symmetric summation. In local coordinates subtract the source position at $x_j$ and use plane targets measured from that position. We also evaluate $\Pi_- \ell$ and the negative projections of the velocities on the same side in circulation.
To specify a common set $K_\gamma$ for the equations, take the two closed families in \eqref{c.star}, adding a small closed disk by Minkowski sum to the first family and a disk of radius $c_3\gamma$ to the second. Include a fixed disk about zero within the common separation region. Choose the first disk small compared with $1-\kappa$, then choose $c_3$ small in the second family. Each thickened set is strictly invariant for positive time under multiplication by $\exp((-1+\ii\beta)t/2)$ for $-.04\le\beta\le1$, because the initial families are invariant and the disks are strictly contracted. Their union is star-shaped. Slightly larger such sets remain admissible. In particular the fixed disk about zero, used in Cauchy estimates, has a radius independent of $\gamma$.
In this subsection and in local calculations below subtract the value of each position at its mark. Denote the principal value velocities in backward time by $(D_Z,D_W)$ at the mark, computed on the unshifted contour. For any separated lower target use
\begin{equation}\label{c.velocity}
	\mathcal V_Z=\G_a(W)-1/(2q)-D_Z,\qquad
	\mathcal V_W=-\F_a(Z)+1/(2p)-D_W .
\end{equation}
In the integrals defining $\F_a,\G_a$ the source positions are centered at the same mark. The value at the mark and each velocity there agree for different descriptions of $a$ by real-edge uniqueness. These velocities must be kept in \eqref{c.velocity} for a nonsymmetric local chart. The global curve is odd, so they vanish at the single fold. For the logarithms one obtains on the lower side
\begin{equation}\label{c.transport}
	(\partial_a-\ii c\partial_x)A=F_1,\quad
	(\partial_a+\ii c\partial_x)B=G_1,\qquad
	F_1=\frac{\G'_a(W)q/p+\ii\F'_a(Z)p/q}{2(1-\ii)} .
\end{equation}
In $G_1$ change the signs of both occurrences of $\ii$ in the fraction. The primes are plane derivatives. These equations follow by spatial differentiation of \eqref{c.velocity} with $Z_x=p,W_x=q$ and the half residues in Section~\ref{Sec.sine}. All subsequent evaluations refer to the indicated continuation of the lower field, including evaluations at another inverse branch.

At mark $j$ use the constant $A$-characteristic label
\[b=\sqrt{H_j/(4c_*)}(\alpha_{\rm in}-\alpha_j).\]
The second label $v$ is constant on each $B$ characteristic and equals $a$ at $b=0$. Write $m=a_b$, $n=a_v$. Then
\begin{equation}\label{c.char}
	x_b=\ii c m,\quad x_v=-\ii c n,\quad A_v=n F_1,\quad B_b=m G_1,\quad
	Q=A_b-m F_1,\quad R=B_v-n G_1 .
\end{equation}
In particular $Q=2\ii c m A_x$ and $R=-2\ii c n B_x$ whenever the original coordinates are regular. Here $Q,R$ are differentiated incoming variables only. Define
\[
	M=\sqrt c\,m,\qquad N=\sqrt c\,n,\qquad
	D_x^0=p\partial_Z+q\partial_W .
\]
We derive the equations for $m,n,Q$ and $R$. Since $x_{bv}=x_{vb}$ and $m_v=n_b$, we have $2c m_v=-c_vm-c_bn$. On the other hand,
\[\frac{c_b}{2c}=-Q-m(F_1+G_1),\qquad \frac{c_v}{2c}=-R-n(F_1+G_1).\]
It follows that
\begin{equation}\label{Eq.compatible}
	m_v=n_b=nQ+mR+2mn(F_1+G_1).
\end{equation}
Differentiating $Q$ in $v$ and $R$ in $b$, we get
\[
	Q_v=(n\partial_b-m\partial_v)F_1,\qquad
	R_b=-(n\partial_b-m\partial_v)G_1 .
\]
In particular $(n\partial_b-m\partial_v)a=0$. Thus we need no time derivative of the exterior integrals. The action on $(Z,W,A,B)$ is $(2\ii cmnp,2\ii cmnq,nQ,-mR)$. Here we have used the equations for the positions
\begin{equation}\label{c.positions}
	\begin{aligned}
		(Z,W)_b&=m\big((\mathcal V_Z,\mathcal V_W)+\ii c(p,q)\big),\\
		(Z,W)_v&=n\big((\mathcal V_Z,\mathcal V_W)-\ii c(p,q)\big).
	\end{aligned}
\end{equation}
Consequently, with the exterior fields fixed when taking partial derivatives of $F_1,G_1$, we obtain
\begin{align}
	M_v&=\sqrt c\, n(Q+(F_1+G_1)m),&
	N_b&=\sqrt c\, m(R+(F_1+G_1)n),\label{c.MN}\\
	Q_v&=2\ii c mnD_x^0 F_1+n(F_1)_A Q-m(F_1)_B R,\nonumber\\
	R_b&=-2\ii c mnD_x^0 G_1-n(G_1)_A Q+m(G_1)_B R.\label{c.QR}
\end{align}
Neither \eqref{c.MN} nor \eqref{c.QR} involves division by $m$.

We specify which of the preceding equations will be used to solve for the unknowns. The evolution unknowns in $v$ are $M,Q$ and $x_0,Z_0,W_0,A_0$, the last four values at $b=0$. At each $v$ solve in $b$ for $a,x,Z,W,A,N,B,R$. For the first six quantities integrate from zero, using $a(0,v)=v$, $N(0,v)=\sqrt{c(0,v)}$, the four given center values, \eqref{c.char}, \eqref{c.positions}, \eqref{c.MN} and $A_b=Q+mF_1$. For $B,R$ integrate back from $b_+=\kappa\sqrt v$ with values
\begin{equation}\label{c.stable}
	B=B^{\rm in}(a,x),\qquad R=-2\ii c n B^{\rm in}_x(a,x)
	\quad\text{at } b_+ .
\end{equation}
The right sides use the spatial disk in \eqref{c.center} at the computed $(a,x)$, which is possible by the choice of $\kappa$ and the estimates below. The integrations go through zero if needed. Use the resulting values in the equations for $M_v,Q_v$ and in the center equations $x_0'=-\ii c(0,v)$, $(Z_0,W_0)'$ from \eqref{c.positions}, $A_0'=F_1(0,v)$. The notation $F_1(0,v)$ means evaluation at $b=0$. All unused differential identities are continued from the real chart by holomorphic uniqueness, after the construction on real scales in the next subsection.

The following proposition is the main step in the proof of \eqref{c.exp}. We will invert the coordinates only on a neighborhood of the end of the second family. Throughout the proof of the proposition $r=|v|$.

\begin{proposition}\label{c.chart}
	Assume \eqref{c.boot} and fix a sufficiently small $\gamma>0$. For $k$ sufficiently small, $\eps$ sufficiently small depending on $k$ and $d_0$ sufficiently small depending on the solution in Theorem~\ref{main}, the characteristic coordinates near $b=0$, $v>0$ continue holomorphically to the region in \eqref{c.vset} with $b/\sqrt v\in K_\gamma$. They satisfy \eqref{c.char}-\eqref{c.stable}. Moreover, we have
	\begin{align}
		|Q|+\sqrt r\,|R|&\le C k,& |n-1|&\le C k\sqrt r,\label{c.mainq}\\
		m&=2b+O_\eps(r L(v)),& |m|&\le C(|b|+ k r),\label{c.mainm}
	\end{align}
	\begin{align}
		a&=v+b^2+O_\eps(r^{3/2}L(v)),& x&=\ii c_*(b^2-v)+O_\eps(r^{3/2}L(v)),\label{c.mainx}
	\end{align}
	\begin{align}
		|A-A_*|+|B-B_*|&\le C k\sqrt r,&
		|Z-p_*x|+|W-q_*x|&\le C k r^{3/2}.\label{c.mainp}
	\end{align}
	The constants are independent of the angular cutoff $\Psi$. The bounds without an $\eps$ subscript can be taken with constants independent of small $\gamma$. The starting radius can depend on all fixed geometric choices and on the incoming solution. Holomorphy on a set with boundary means holomorphy in its interior with continuous boundary values. We can work on a slightly smaller thickening.
\end{proposition}

Before proving Proposition~\ref{c.chart}, we establish two estimates for the exterior integrals. The first one gives the separation of the two families of labels from the deformed contour. The second one concerns the difference between the equation for $A$ and the equation for the negative Fourier projection of $\ell$.

\begin{lemma}\label{c.geom}
	The points \eqref{c.model} admit lower evaluations with separation at least $c_2 r$ and with $\Gamma=\Gamma_{\lambda,h}$, $s=\lambda h$, from the preceding construction. The same holds for $Y=p_*y+o(r),q_*y+o(r)$ in the corresponding plane variables. The estimates persist on small relative neighborhoods. The separation and the available spatial radii there can be fixed independently of $\gamma$ for the second family. The temporal neighborhoods near $s=0$ are relative to $|s|$.
\end{lemma}

\begin{proof}
	Write $w=t^2\e^{-l+\ii\theta}$. For the first family take $h=s=v(1+w)$. We have
	\[\Arg(1+w)\le .257,\qquad |1+w|\exp(\Arg(1+w))\le2 .\]
	For $0\le\theta\le\pi$ the upper argument is attained for $w=\exp(-\theta+\ii\theta)$ at fixed $\theta$. Its maximum has $\cos\theta-\sin\theta+\e^{-\theta}=0$ in $(1.037,1.040)$, giving the bound. For the product use the derivative $-2\im w/|1+w|^2$ of the log product along this last spiral. On each radial segment the derivative has the sign of $\cos\theta+\sin\theta+|w|$, so only the endpoints are needed. For larger angles the amplitude is at most $\e^{-\pi}$. For $\theta<0$ use $|\theta|\le .04l$, separating $l\ge\pi$. Thus the time fits \eqref{c.time} or the bounded-angle region with slack. In particular the largest positive angle is less than $\Psi-1.173$.

	In units of $s$, the real and imaginary parts of $y$ are $c_*(-2\im w,|w|^2-1)/|1+w|^2$. Since $|\sin\theta|\le\sinh l$, the point is below both lines of slope $\pm1$ through zero. The inner graph has height at least $-.75|\re X|$ near zero on the left and is positive on the corresponding right part. Indeed $|\re(y/s)|<.6$ since $|\im w|/|1+w|\le\sin(.257)$ and $|1+w|\ge 1-\e^{-\pi/2}$ when the real part of $w$ is negative. For the reflected graph the same estimate holds. The gap is uniform since $t\le\kappa<1$.

	For the second family $s=v(1-w)$ and take $|h|=1.2r$, $\Arg h=\Arg s$. To verify $|1-w|<1.2$, for $l\ge1.7$ use $1+\e^{-l}$, for $l\le1.2$ use $\cos\theta\ge\cos(1.2)$ and for the intermediate range use $\cos\theta\ge\cos(1.7)$. Also
	\[-\pi/4\le\Arg(1-w)\le .05 ,\]
	by $\e^l-1\ge l$, the bound for negative $\theta$ and the size for $l\ge\pi$. In units of $h$ the two coordinates are
	\[\frac{c_*}{1.2|1-w|}(2\im w,|w|^2-1).\]
	Their modulus lies between $.32$ and $.86$ since $|1+w|\ge1-\e^{-\pi/2}$. Again the imaginary coordinate is at most minus the absolute real coordinate. For $\im w\ge0$ the bump on the right only improves lower separation for positive angles. For $\im w<0$ one has $|\im w|/|1-w|\le .05$ by the same argument estimate. In particular, the projection on the real axis misses the support of the added term on the left. For negative time arguments use the reflected graph without a bump. The graph comparison uses only the interval $|\re X|\le .7$ where $0\le\im X(l)\le .75\re X(l)$ on the right before inserting a bump. This proves separation by compactness, including as $w\to1$. Positive times in the bounded-angle overlap can also use the graph without the bump. The plane estimates follow from \eqref{c.center} and the chord bounds on the contours, first within a large fixed multiple of $r$, then by separation. The same argument applies to a small disk of $\xi$ near zero, where the two choices of $\lambda$ interpolate.

	All fields are evaluated as holomorphic germs. For fixed $\lambda>0$ and a fixed target ratio the contour formula is holomorphic in $h$ as in Lemma~\ref{Lem.negoperators}. Spatial neighborhoods follow by separation. On changing $\lambda$ slightly in an overlap, hold $s$ fixed and interpolate the graphs. At the real edge the evaluations agree by ordinary contour deformation. Holding the normalized target fixed and continuing $s$ proves agreement in the overlap, also for plane targets by using their ratio to $s$. For clarity, at fixed $\lambda$ this comparison is made on a product of a time sector and a small disk in the normalized target, with $h=s/\lambda$ and $x/s$ fixed. The circulation graph in units of $s$ is then independent of the angle on the inner part, and the plane graph differs from its affine image by the uniform slope error there. In the annulus outside a fixed multiple of $|h|$, the length and chord bounds keep the pole away. Shrinking the time modulus at fixed angle and then taking the angle to zero remains admissible for this comparison, using the bounded-angle version for the negative sign. Equality at the real edge for each normalized target gives equality on the product by the one-variable identity theorem after reflection of the zero difference. Small changes in $\lambda$ are enough on any compact chain of representations. On the near-zero disk of $\xi$ this comparison applies throughout the interval of $\lambda$ between the two choices. We next consider representations belonging to different families. Outside a disk on which $|\xi|^2\le .09$ the arguments in \eqref{c.star} for the two families are separated, since $1.04\log(1/.09)<\pi$. For $|\xi|^2\le .09$ the same vertical separation comparison applies for all intermediate $\lambda$ (on either side the absolute real coordinate in units of the contour parameter is at most $2(.501)(.09)/(.91)^2<.11$, whereas $\re X(.449)>.30$). At a real time with spatial targets below the inner graph, deformation is made through points on the same side of the target. When using the two time signs take the bump-free construction near the real edge. This gives the asserted compatible germs.
\end{proof}

We verify that the neighborhoods used in defining $K_\gamma$ can be chosen as above. For the first family the assertion follows by compactness, since $\kappa<1$ is fixed. In the second family $w=-\xi^2$ and $|1-w|\ge\gamma$. Replacing $\xi$ by $\xi+\Delta\xi$ with $|\Delta\xi|\le c_3\gamma$ gives
\[
	\left|\frac{\Delta w}{1-w}\right|\le\frac{(2+c_3\gamma)c_3\gamma}{|1-w|}\le3c_3 .
\]
Consequently the variation of $\Arg s$ and the displacement of the normalized target $y/h$ are at most $C c_3$. The estimates for the unperturbed points have strict margins, so that we may take $c_3>0$ independent of $\gamma$. The fixed disk at zero is covered by the comparison for $|\xi|^2\le .09$. In particular at fixed $s=\gamma h$ the reference points with $|v-h|\le c_4|h|$ and $b=\ii\sqrt{v-s}$ are covered, with $c_4$ fixed before choosing $\gamma$ sufficiently small. We take $c_4$ much smaller than the angular margins and the margin for the final radius. For the last leg $0\le s/h\le\gamma$ and $y$ close to $-2\ii c_*h$ use $\Gamma_{s/h,h}$ directly. Here we only need $\Arg h$ between $-.03$ and $\Psi-1.45$, and lower separation is immediate at the negative imaginary target in scaled coordinates. For the overlap at $s=\gamma h$ interpolate as above, with $|v-h|$ small.

\begin{lemma}[Tangent cancellation]\label{c.cancel}
	Use the separated targets of Lemma~\ref{c.geom} at scale $r=|v|$, or of the last short segment with $r=|h|$. Suppose $p,q$ stay close to the flat values. With the exterior functions held fixed,
	\begin{align}
		|(F_1,G_1)|+|\partial_{A,B}(F_1,G_1)|&\le Ck r^{-1/2},\qquad
		|\partial_{Z,W}(F_1,G_1)|\le C k r^{-3/2} .\label{c.Hbound}
	\end{align}
	If, in addition,
	\begin{equation}\label{c.near}
		|p-p_*|+|q-q_*|+r^{-1}(|Z-p_*x|+|W-q_*x|)\le C_0 k\sqrt r ,
	\end{equation}
	then the negative projection in \eqref{c.ell}, computed at the circulation target, satisfies
	\begin{equation}\label{c.gain}
		|F_1-(\partial_a-\ii c\partial_x)\PP|\le C_{0}' k^2 L(r)^2 .
	\end{equation}
	Here and below $\partial_a$ on $\PP$ holds the circulation fixed. Also
	\begin{equation}\label{c.velbound}
		|\mathcal V_Z|+|\mathcal V_W|\le C\big(k\sqrt r+|p-p_*|+|q-q_*|\big)
	\end{equation}
	whenever the plane targets have size $O(r)$ and the requisite separation. We do not require a time disk of radius comparable to $r$ for these estimates.
\end{lemma}

\begin{proof}
	To prove \eqref{c.velbound}, we compare the Cauchy field at the lower target to its lower boundary value at zero. Its density is the reciprocal tangent. Use the $C^{1/2}$ bound in Lemma~\ref{Lem.negCauchy} and the jump there. The principal values cancel $D_Z,D_W$. The difference between the jump and the displayed rational term costs the right side by \eqref{c.center}. For \eqref{c.Hbound} apply the spatial Cauchy formula on a disk of radius comparable to $r$ after the same subtraction. At a time represented by $(\lambda,h)$ the contour size in this argument is $|h|\asymp r$; the same estimates hold at $a=0$ on the final patch.

	Write $D_-=\Pi_-$ and $\Delta p=p-p_*$, $\Delta q=q-q_*$. At a lower target
	\[\F'_a(Z)=-p_*^{-3}\partial_xD_-\Delta p+O_{C_0}(k^2 L(r)).\]
	Indeed the double pole with numerator $p(y)/p_*$ has zero integral by a primitive and symmetric truncation. Thus one has the integral with numerator $\Delta p(y)/p_*$ and denominator $(Z-Z(y))^2$. Replacing the denominator by $p_*^2(x-y)^2$ gives the stated leading term including its sign. On $|y|\lesssim r$ both denominators have size at least a constant times $r^2$, with relative change $O_{C_0}(k\sqrt r)$. On a shell of size $u\ge r$ up to unit size both the numerator and the relative error cost $C_{0}' k\sqrt u$. Each such shell costs $C_{0}' k^2$. At infinity the actual and frozen chords have relative difference $O_{C_0}(k)$, and the double pole is summable over the images. This proves the expansion. The expansion of $\G'_a(W)$ uses $q_*^{-3}$. Substitution and $|\partial_x D_-\Delta p|+|\partial_xD_-\Delta q|\le Ck r^{-1/2}$ give
	\begin{equation}\label{c.Fleading}
		F_1=-2\ii c_*\,\partial_x\PP+O_{C_0}(k^2L(r)).
	\end{equation}

	For the time derivative, project the physical velocities before differentiating in space. On the contour the linear velocity terms at the fixed affine slope, up to constants, are
	\[
		q_*^{-2}(\tfrac12-D_-)\Delta q,\qquad
		-p_*^{-2}(\tfrac12-D_-)\Delta p .
	\]
	To verify them expand the chord inverse and integrate the linear term by parts. With our orientation the lower value of the parameter Cauchy integral is $D_-$ and its principal value is $D_--\tfrac12\id$. The principal value of the affine kernel vanishes. For the affine displacement, which need not be periodic, the two end contributions cancel by taking the same number of images at both ends. Equivalently one can subtract the constant average slope before the integration by parts.

	Let $\mathcal R$ denote either velocity remainder after removing this linear part. We claim, on the source contour, for $|y|\le u$ and $r\le u\le u_0$,
	\begin{equation}\label{c.shell}
		|\mathcal R(y)-\mathcal R(0)|\le C k^2 u L(u).
	\end{equation}
	In the $Z$ kernel the quadratic part of the inverse chord is
	\[
		\frac{d(y,y')^2}{p_*^2(p_*+d(y,y'))(y-y')},\qquad
		d(y,y')=\frac{Z(y)-Z(y')}{y-y'}-p_* .
	\]
	For $|y'|\le C u$, $|d|\le C'k\sqrt u$ by \eqref{c.center}, the tangent bound and \eqref{Eq.neg.jet}. Subtract the diagonal numerator. The cost in the numerator is at most $Ck^2\sqrt u\, |y-y'|^{1/2}$. The constant numerator contributes $Ck^2u$ by the uniform truncated Cauchy estimate Lemma~\ref{Lem.negCauchy}, since the cutting radii as seen from $y$ are comparable to $u$. This argument also applies at zero. For shells $l\gg u$, $|d(y,y')-d(0,y')|\le Cku/\sqrt l$. Including the change of $1/(y-y')$ gives $Ck^2u$ per shell. The remaining periods cost $Ck^2u$ by differencing, or by expanding the regular part of the periodic kernel. This proves \eqref{c.shell}. Away from the mark the uniform $O(k^2)$ bound modulo constants follows from the quadratic contour estimate Lemma~\ref{Lem.negoperators} and the error of changing the affine tangent from $1$ to $p_*$. The proof is unchanged if the scale of the inner contour is smaller than $r$ and the tangent at the mark is $O(k\sqrt r)$ from its limiting value.

	The projection derivative kills the subtracted constant. Its kernel has absolute integral $O(1/u)$ on a shell of size $u\ge r$ and $O(1/r)$ on the central piece. By \eqref{c.shell},
	\[|\partial_x D_-\mathcal R|\le C k^2 L(r)^2 .\]
	On real times one has $\partial_a\PP=\partial_x D_-[(Z_a/p_*-\ii W_a/q_*)/(2(1-\ii))]$. This identity continues on every lower target disk. Indeed the right side is holomorphic on the local time representation, with equality on the real edge by deformation. One may integrate at a fixed circulation on a small closed half disk in time, identify the primitive on the real edge and apply boundary uniqueness before differentiating. Continue at fixed ratio $x/a$ with the partial derivatives taken first, using the overlaps of Lemma~\ref{c.geom}. Thus no time differentiation along a moving contour is assumed. Since $D_-^2=D_-$ modulo constants, substitution yields
	\[\partial_a\PP=-\ii c_*\,\partial_x\PP+O(k^2L(r)^2).\]
	Combining with \eqref{c.Fleading} and $c-c_*=O_{C_0}(k\sqrt r)$ proves \eqref{c.gain}. The estimate on a segment ending at time zero is applied only before the endpoint and then integrated.
\end{proof}

\subsection{Proof of Proposition~\ref{c.chart}}\label{Sub.chartproof}

We first construct the coordinates on positive real scales. There are two difficulties in this construction. The radius in the label variable given by the incoming solution can be much smaller than $\sqrt v$. Also the values of $B$ and $R$ initially known at $b=0$ may be used for real $v$ only. We first enlarge the label region and then justify the boundary condition \eqref{c.stable}.

\begin{lemma}\label{Lem.realstart}
	For all sufficiently small $v>0$ the solution near $b=0$ continues to $b\in\sqrt v K_\gamma$. The equations \eqref{c.char}, \eqref{c.positions}, \eqref{c.MN} and \eqref{c.QR} hold there. We have \eqref{c.mainq}, \eqref{c.mainp}, $m(0,v)=O(\delta v)$ and
	\[
		\sup_{0\ne b\in\sqrt v K_\gamma}\frac{|m(b,v)-m(0,v)-2b|}{|b|}\to0,\qquad
		a=v+b^2+o(v),\quad x=\ii c_*(b^2-v)+o(v).
	\]
\end{lemma}

\begin{proof}
	For $v>0$ the incoming solution has a holomorphic germ at its label $\alpha_j$. Use the $B$ characteristics through this label, with $a=v$ there. Locally these coordinates exist since $J\ne0$ and $c\ne0$. At fixed $a$, $\partial_b|_a=\partial_b-(m/n)\partial_v$, so that $\partial_bx|_a=2\ii cm$. In particular
	\[
		m(0,v)=\frac{J(T-v,\alpha_j)}{2c(0,v)\sqrt{H_j/(4c_*)}},
		\qquad Q=\partial_b A\big|_a .
	\]
	It follows from \eqref{c.kj}, \eqref{Eq.tipmod} and the estimates of Section~\ref{Sec.sine} that
	\begin{align}
		|m(0,v)|&\le C\delta v,\quad m_b(0,v)\longrightarrow 2,\quad
		Q(0,v)\longrightarrow d_j^0:=\delta k_j\sqrt{4c_*/H_j},\nonumber\\
		|R(0,v)|&\le C_\chi\delta v^{-1/2},\quad
		|A(0,v)-A_*|+|B(0,v)-B_*|\le C_\chi\delta\sqrt v .\label{c.data}
	\end{align}
	Here the order of the arguments is $(b,v)$. To verify the tangent and position estimates at this center, start on the physical sheet at $x_j$. Its tangent differs from $p_j$ by $O(C_\chi\delta\sqrt v)$ by the incoming estimates. Between the center and the line, the label increment has size $O_\eps(\sqrt v)$ and in fact $O_\chi(\sqrt v)$ after shrinking the scale. This follows by the quadratic expansion in \eqref{c.kj} and \eqref{Eq.tipmod} and the lower bound for the retained inverse in Section~\ref{Sec.sine}. The positive logarithm has label derivative $O(C_\chi\delta)$, the reflected logarithm has physical $C^{1/2}$ norm $O(C_\chi\delta)$ also in its half plane, and the incoming stable estimates give the same variation for $B$. Integrating the two tangents to define the centered positions thus costs an extra factor $v$. The limit for $Q$ uses the factor $J$ in the reflected derivative. For the limit of $m_b$, differentiate the fixed-$a$ formula for $m$. The derivative of $J$ contributes $H_j/(2c_* H_j/(4c_*))=2$. The other terms contain $J$ times bounded label derivatives, and the change from fixed $a$ to fixed $v$ costs $m m_v/n$ with bounded $m_v$ by compatibility. Integrating $x_v$ gives $x_0=-\ii c_*v+O(C_\chi\delta v^{3/2})$. The geometric constants in \eqref{c.data} are fixed before $\delta$ is made small.

	There is one derivative at the initial section that must also be controlled at $b=0$.
	At fixed $a$ use the bound on the divided difference of the positive label derivative in \eqref{dQ}. The reflected contribution has derivative bounded by $C_\eps(|J_{\alpha_{\rm in}}|v^{-1/2}+|J|^2v^{-3/2})$. Thus the bound we need is
	\begin{equation}\label{c.Qweak}
		|Q_b(0,v)|\le C_\eps\big(L(v)^3+v^{-1/2}\big).
	\end{equation}
	Indeed $Q_b=\partial_b Q|_a+(m/n)Q_v$ and at $b=0$ we have $m/n=O_\eps(v)$ and $Q_v=O_\eps(v^{-1/2})$ by \eqref{c.QR}, \eqref{c.Hbound} and \eqref{c.data}. In particular $v|Q_b(0,v)|\to0$; this is the fact needed below.

	Temporarily prescribe $B,R$ at $b=0$ from the real solution instead of using \eqref{c.stable}. At a small positive $v_1$ start with a disk $|b|\le d_b$ of the true germ, shrinking $d_b$ so that throughout the disk $m_b$ is as close to $2$ as desired, $|Q|\le k$, and $|Q_b|\le K_1=1+2C_\eps(L(v_1)^3+v_1^{-1/2})$. First choose $v_1$ small enough that $v_1K_1$ is small. During this initialization use the slices
	\[b\in \sqrt v K_\gamma\cap\{|b|\le d_b\},\qquad 0<v\le v_1 .\]
	We give some details on the uniqueness argument on the truncated sets. Fix $0<v'<v''\le v_1$. On a short interval $[v'',v''+\zeta]$ ending at the already constructed solution, solve the integral equations for the earlier values of $v$ on $\sqrt{v''}K_\gamma\cap\{|b|\le d_b\}$. All labels on the latter set are present at every intermediate time. Shrink the closed set slightly when taking a derivative. The spatial integration from zero is a Volterra integral on a radial segment. On a fixed compact subset of the separation region its dependence on $(M,Q)$ is Lipschitz by Gronwall's inequality. Hence the time integral is a contraction for $\zeta$ sufficiently small. The same construction with the endpoint $v''$ replaced by any $v\in[v',v'']$ works on its own smaller set, starting at $v''$ and proceeding to the left in short intervals. The restrictions agree by uniqueness. This proves continuation in every compact interior. The interval length in this argument can be chosen uniformly on compact positive time intervals as long as the bounds and the strict separation below hold. On a slightly smaller label set complex times near any interior positive $v$ are allowed by the same integral equations, since the data at $b=0$ there are those of the original analytic solution. On overlaps with that solution all equations agree by uniqueness, first near $b=0$ and then by the identity theorem on the star. In particular \eqref{Eq.compatible} holds on the whole truncated set.
	We now derive estimates independent of the lower cutoff in $v$. Provisionally let $m-m(0,v)-2b$ have size $\le\eta_m |b|$, $n$ be close to one, the tangents be close to the contact values and the positions and $a,x$ be within fixed small multiples of $v$ of the affine and model values. The tolerances are chosen inside the open separation sets and can depend on $\gamma$. Also assume $|R|\le C_2 k/\sqrt v$. From \eqref{c.QR} and \eqref{c.Hbound},
	\begin{equation}\label{c.Qest}
		|Q_v|\le Ck\{(|b|+v)v^{-3/2}+v^{-1/2}|Q|\}.
	\end{equation}
	The term involving $C_2$ is absorbed by first fixing $C_2$ and decreasing $v_1$. At fixed $b$ we use $|b|\int_v^{v_1}s^{-3/2}\dd s\le C$ and Gronwall to get $|Q|\le Ck$. The spatial equation for $R$ now gives
	\[
		|R_b|\le Ck\big(\sqrt v\,v^{-3/2}+k v^{-1/2}
		+C_2 k v^{-1/2}\big)\le C' k/v.
	\]
	Its integral costs $C' k/\sqrt v$. This improves the bound on $R$ for $C_2$ large. From \eqref{c.char}, \eqref{c.MN} and the position equations,
	\begin{align}
		|A_b|+|B_b|+|n_b|&\le Ck,\qquad
		|(a,x,Z,W)_b|\le C(|b|+v).\label{c.spatial}
	\end{align}
	In bounding $n$ one first integrates $N_b$ and uses $N(0,v)=\sqrt{c(0,v)}$. Thus $n-1$ and the tangent deviations are $O(k\sqrt v)$. By \eqref{c.velbound} and integration the positions relative to the tangent are $O(kv^{3/2})$.

	We emphasize a point about the shrinking label disk. A Cauchy estimate with radius comparable to $\sqrt v$ is unjustified while $d_b$ truncates the slice. Write $\Delta$ for subtraction of the value at zero at the same $v$. From \eqref{c.spatial} and $|\Delta R|\le Ck|b|/v$, the difference of \eqref{c.QR} gives
	\begin{align}
		|\Delta Q_v|&\le C_\gamma k\left(|b|v^{-3/2}+v^{-1/2}|\Delta Q|\right),\nonumber\\
		|\Delta m_v|&\le C_\gamma\left(|\Delta Q|+k |b|v^{-1/2}\right).\label{c.truncated}
	\end{align}
	For the first term of $Q_v$ the difference of $mn$ is $O(|b|)$, and the difference of the plane derivative of $F_1$ costs at most $C_\gamma k v^{-3/2}|b|/\sqrt v$ by the relative neighborhoods of Lemma~\ref{c.geom}. It is multiplied by $m(0,v)=O(v)$. Similarly the differences of $F_1$ and its logarithm derivatives cost $C_\gamma k |b|/v$. For $b$ smaller than a fixed multiple of $\sqrt v$ these bounds follow by Cauchy in the exterior arguments and \eqref{c.spatial}; for larger $b$ take separate bounds. These prove the first inequality including the terms involving $R$. The second follows from compatibility by the same subtraction. Consequently
	\[
		|\Delta Q|\le C_\gamma |b|(K_1+k v^{-1/2}),\qquad
		\int_v^{v_1}|\Delta m_s|\dd s
		\le C_\gamma |b|(v_1K_1+k\sqrt{v_1}).
	\]
	Choosing $v_1$ small and then $d_b$ small improves the tolerance on $\Delta m-2b$. Spatial integration improves the model tolerances on $a,x$ by taking $\eta_m$ small compared with those tolerances. For the position tolerance, for example, use
	\[(Z-p_*x)_b=m\{\mathcal V_Z+\ii c(p-p_*)\};\]
	the factor in braces is $O(k\sqrt v)$, and the integral of $|m|$ is $O(v)$. This proves real initialization with constants independent of the artificial truncation. For $v$ small enough the full slices are present.

	To get the little-oh estimates, let $v_2$ be any smaller scale on which the full set is present. In the estimate of $\Delta m$ start at $v_2$. For all sufficiently small $v$, the labels under consideration belong to the interior disk at $v_2$. By Cauchy's formula, $|\Delta Q(v_2)|\le Ck|b|/\sqrt{v_2}$. It follows that
	\begin{equation}\label{Eq.realerror}
		\limsup_{v\downarrow0}\sup_{0\ne b\in\sqrt v K_\gamma}\frac{|m(b,v)-m(0,v)-2b|}{|b|}
		\le |m_b(0,v_2)-2|+C_\gamma k\sqrt{v_2}.
	\end{equation}
	Let $v_2\downarrow0$ and use \eqref{c.data}. Integration in $b$ gives the remaining assertions.
\end{proof}

\begin{lemma}\label{Lem.anchor}
	For the solution in Lemma~\ref{Lem.realstart}, the two equalities in \eqref{c.stable} hold.
\end{lemma}

\begin{proof}
	We still have to prove \eqref{c.stable}. It does not follow from the size of the error in \eqref{c.mainx} alone that we are using the branch which issued from the real solution.

	For $m_0=2$ the number $H_j$ need not be real. Even for real $v>0$, we cannot start by assuming that $a(b,v)$ is real for real $b$. By \eqref{Jdot} and the formula for $m(0,v)$,
	\[
		\re m(0,v)\gtrsim\delta v,\qquad
		|\im m(0,v)|\le C\delta^{1/m_0}\delta v .
	\]
	For $0\le u\le\kappa\sqrt v$, write $b=u+\ii y$ with $|y|\le\epsilon_3 u$, where $\epsilon_3>0$ is small compared with the thickness of the first family. Then \eqref{Eq.realerror} implies
	\begin{align*}
		\partial_y\im a(u+\ii y,v)&=\re m(u+\ii y,v)\gtrsim\delta v+u,\\
		|\im a(u,v)|&\le C\delta^{1/m_0}\delta vu+o_{v\downarrow0}(1)u^2 .
	\end{align*}
	We first take $\delta$ small and then $v$ small. It follows that there is a unique $y=y(u)$ with $|y|\le\epsilon_3u$ for which $a(u+\ii y,v)$ is real. Moreover $y(0)=0$ and $\sup_u|y(u)|=o(\sqrt v)$.

	Along this path we have $a=v+u^2+o(v)$. The label $\alpha_j+\sqrt{4c_*/H_j}\,b$ belongs to the cone of Lemma~\ref{geo}. In the coordinate of \eqref{Eq.sinerecall} the image increment from the characteristic with label $\alpha_j$ is $2c_*u^2+o(v)$ by \eqref{limits}. Its distance to the physical line, measured horizontally, is therefore $c_*(v-u^2)+o(v)\ge c_*(1-\kappa^2)v/2$. Here the term containing $J(T-a,\alpha_j)b$ is $O_\eps(v^{3/2})$. Thus the path stays where the original solution is defined. Starting at $u=0$, where the two solutions agree, we get equality of the analytic germs along the path. Indeed, at each point the original characteristic equations have analytic coefficients on a neighborhood, and equality on the preceding open overlap gives equality on that neighborhood.

	At the last point of the path, $|x/a|\le c_*(1-\kappa^2)/(1+\kappa^2)+o(1)<\epsilon_1/4$. The segment from this point in the label plane to $b_+=\kappa\sqrt v$ has length $o(\sqrt v)$. Along the segment the variations of $a,x$ are $o(v)$ by \eqref{c.spatial}. Hence the continuation remains in the disk of \eqref{c.center}. Both $B$ and its spatial derivative agree there with those of $B^{\rm in}$, which gives \eqref{c.stable}. This also proves \eqref{c.stable} in the case $m_0=1$.
\end{proof}

For the complex continuation we take the values of $v$ below the radius in Lemma~\ref{Lem.anchor}. All estimates on a fixed initial sector can first be obtained using the contours without the additional function $c_1$. On the common part of the sector, the exterior integrals with the two choices agree by the real-edge argument in Lemma~\ref{c.geom}. The uniqueness in the next lemma will give the same property for the two characteristic coordinates.

\begin{lemma}\label{Lem.spatial}
	Put $Y=(M,Q,x_0,Z_0,W_0,A_0)$, where the last four entries denote the values at $b=0$. Suppose that $\|Q\|_\infty\le C_1 k$ and, for a fixed sufficiently small $\eta_m>0$,
	\begin{align*}
		|M(0,v)|&\le C_4krL(r)^2,\\
		|M(b,v)-M(0,v)-2\sqrt{c_*}b|&\le\eta_m|b|,\\
		|A_0-A_*|&\le C_4 k\sqrt r L(r)^2,\\
		|x_0+\ii c_*v|+|Z_0-p_*x_0|+|W_0-q_*x_0|&\le C_4 k r^{3/2}L(r)^4 .
	\end{align*}
	For $r$ sufficiently small the spatial problem with the boundary conditions in \eqref{c.stable} has a unique solution in the ball $\|B-B_*\|_\infty\le C_3 k\sqrt r$, $\|R\|_\infty\le C_2 k/\sqrt r$. Its dependence on the input and $v$ in the variable $\xi=b/\sqrt v$ is holomorphic locally in the supremum norm.
\end{lemma}

\begin{proof}
	At fixed $v$ the input is $Y=(M,Q,x_0,Z_0,W_0,A_0)$. Supremum norms for functions of $b$ in the rest of this subsection are on $b=\sqrt v\,\xi$, $\xi\in K_\gamma$. We use the equations after \eqref{c.positions}, with the two boundary values in \eqref{c.stable}. Assume first the provisional model tolerances on $a,x,Z,W,m,n$, and the bounds $|Q|\le C_1 k$, $|B-B_*|\le C_3 k\sqrt r$, $|R|\le C_2 k/\sqrt r$. We will allow a larger deviation for $A_0$ while making the continuation. Given trial $B,R$, first integrate the six initial-value equations for $a,x,Z,W,A,N$ from zero. Only the algebraic factors $m=M/\sqrt c$ and $n=N/\sqrt c$ are required. Put $d=\|\Delta B\|_\infty+r\|\Delta R\|_\infty$ for differences of trials at the same input. Then
	\begin{align}
		r^{-1}\|\Delta(a,x,Z,W)\|_\infty
		+\|\Delta n\|_\infty+r^{-1/2}\|\Delta m\|_\infty
		+\|\Delta A\|_\infty&\le C_\gamma d .\label{c.spdiff}
	\end{align}
	Here the exterior functions are already constructed on the relative disks of Lemma~\ref{c.geom}. In units $a/r,x/r,Z/r,W/r$ their derivatives in $F_1,G_1$ cost $C_\gamma k/\sqrt r$, and the derivatives of $D_x^0G_1$ cost $C_\gamma k/r^{3/2}$. This uses the time radius $c_\gamma r$ on these slices and Cauchy's formula at fixed spatial targets. The scaled velocity arguments in \eqref{c.velocity} have bounded Lipschitz constants. Indeed the exterior field minus the corresponding centered boundary velocity differs from the fixed half jump by $O(k\sqrt r)$ on these disks, by the proof of \eqref{c.velbound}. In $\xi$ the coefficients in the integral equations for the scaled positions are bounded, and $F_1,G_1,R$ in $A,N$ come with a factor $O(r)$. The initial value of $N$ changes by $O(d)$. The integral inequality with these bounds along straight segments gives \eqref{c.spdiff}. To justify the provisional tolerances in this solve, one can start with the constant trials $B_*,0$: integration gives $n=1+o(1)$, $A-A_0=O(k\sqrt r)$ and, from the tolerances on $M$ and the center values, the prescribed proximity to the model. Use slightly larger tolerances for the spatial positions than those for the input and smaller than the separation margins. The changes due to trials on the ball are $O_\gamma(k\sqrt r)$ in scaled units by continuation of \eqref{c.spdiff}. This ensures existence on the full star.

	Next update $B,R$ by the endpoint values and the equations $B_b=mG_1$ and \eqref{c.QR}. For example the term $mn D_x^0 G_1$ has change $O_\gamma(k d/r)$, and the integration length is $O(\sqrt r)$. Multiplication by $r$ in the norm for $R$ gives $O_\gamma(k\sqrt r\,d)$. The terms with $Q,R$ have the same or a smaller bound. The endpoint disk has relative radius fixed and $B^{\rm in}-B_*=O(k\sqrt r)$ there. Cauchy on that disk in space and on a time disk of size comparable to $r$ gives the same Lipschitz bound for the endpoint update, including the $n$ factor in $R$. The total constant is $C_\gamma k\sqrt r$. To check the image of the ball, use $|m|\le C\sqrt r$, $|n|\le C$ and \eqref{c.Hbound}. At $b_+$ the bounds on $B-B_*$ and $R$ are $Ck\sqrt r$ and $Ck/\sqrt r$ by \eqref{c.center}. The integrands in the two equations have moduli at most $Ck$ and $Ck/r+C(C_1+C_2)k^2/\sqrt r$, respectively. Their paths from $b_+$ through zero to $b$ have length at most $C\sqrt r$. In particular the term containing $C_2$ has an extra factor $k\sqrt r$ in the estimate of $\sqrt r\,R$. The constants $C_2,C_3$ can be chosen independently of $\gamma$ by \eqref{c.Hbound} and the endpoint estimate. Thus the update is a contraction for sufficiently small outer radius. It is holomorphic in $v$ and the input in local supremum balls by uniform convergence of the iteration. Integrals are taken through zero if necessary; path independence inside the star follows by holomorphy. No derivative of an input with respect to $\xi$ occurs.

\end{proof}

\begin{lemma}\label{Lem.logevolution}
	Starting on the positive real axis, the system for $Y$ with the remaining variables determined by Lemma~\ref{Lem.spatial} has a unique local solution. It is holomorphic in $(b,v)$ in the interior of its domain. On compact ranges of $|v|$ away from zero it can be continued as long as the bounds in Lemma~\ref{Lem.spatial} and the separation inequalities hold with strict margins.
\end{lemma}

\begin{proof}
	Denote by $\mathcal V(v,Y)$ the spatial solver followed by the six right sides for differentiation at fixed $b$, including the four equations at zero. For positive angles put $\mu=-1+\ii$ and for small negative angles put $\mu=-1-.04\ii$. Starting at $\tau>0$ follow $v=\tau\e^{\mu t}$, $t\ge0$. In scaled coordinates let $S_t f(\xi)=f(\e^{\mu t/2}\xi)$, acting trivially on the scalar components. Solve
	\begin{equation}\label{c.mild}
		Y(t)=S_t Y_{\rm in}(\tau)+
		\int_0^t S_{t-u}\,\mu v(u)\,\mathcal V(v(u),Y(u))\dd u .
	\end{equation}
	The notation $Y$ in \eqref{c.mild} includes composition with $b=\sqrt v\,\xi$. On continuous functions holomorphic inside the compact star $S_t$ is a strongly continuous contraction. The star is strictly invariant for $t>0$ by its disk thickening. Picard iteration on a short real interval of $t$ is contractive on any compact annulus since the spatial solver is locally Lipschitz and locally bounded. The required uniform existence interval for given positive inner radius follows also directly in \eqref{c.mild}: the reference term $2\sqrt{c_*}\sqrt v\,\xi$ in $M$ is transported exactly, the center values have no $\xi$ dependence and the suprema of the errors do not increase under $S_t$. No modulus of continuity of the highest unknown on the boundary of the star enters this interval.

	We explain why the solution obtained by \eqref{c.mild} is holomorphic in the complex variable $v$. This point is important since one of the two initial values in \eqref{c.stable} is prescribed at a moving point.

	Let $\mathcal A(K)$ be the space of continuous functions on a compact set $K$ which are holomorphic in the interior, with the supremum norm. Choose $0<\lambda_0<1$ sufficiently close to one that $\kappa$ is an interior point of $\lambda_0 K_\gamma$. For $\lambda_0<\lambda'<\lambda''<1$, the sets $K'=\lambda'K_\gamma$, $K''=\lambda''K_\gamma$ satisfy $K'\Subset\operatorname{int}K''$. Indeed the two sets of generators in \eqref{c.star} are star-shaped and the radii of the disks added to them are strictly positive. Both $K'$ and $K''$ are invariant under $S_t$. All spatial integrations for points in $K'$ can be made inside $K'$, including the integration from $\kappa$ to zero. Consequently restriction to $K'$ commutes with the operation $\mathcal V$ and with its differential in the data.

	Put $s=\log\tau$. For fixed $t$ we may allow $s$ to vary in a complex neighborhood of a real value in \eqref{c.mild}, with values in $\mathcal A(K'')$ for the two functions. At $t=0$ this follows from the construction on positive real intervals, using the gap between $K''$ and the boundary of $K_\gamma$. For $t>0$ use the same integral equation on consecutive short intervals. For this argument we work on a compact subinterval of existence, so a finite number of neighborhoods suffices. At an interior point we can differentiate in $t$ by writing \eqref{c.mild} between $t$ and $t+\Delta t$ and using Cauchy's formula in $\xi$ on the larger set. We get, in $\mathcal A(K')$,
	\begin{equation}\label{Eq.chain}
		\partial_tY=\mu\left(\frac{\xi}2\partial_\xi Y+v\mathcal V(v,Y)\right),\qquad v=\e^{s+\mu t}.
	\end{equation}
	Here and below, the first term in parentheses is zero for the scalar components. We never differentiate the dilation semigroup on the boundary of $K_\gamma$.

	Define $J_0=(\partial_s-\mu^{-1}\partial_t)Y$. On the initial ray, differentiation at fixed $\xi$ gives
	\[\partial_sY(0)=\frac{\xi}2\partial_\xi Y(0)+\tau \mathcal V(\tau,Y(0)),\]
	since the equations on the initial ray were obtained at fixed $b$. Thus $J_0(0)=0$. Acting on \eqref{Eq.chain} by $\partial_s-\mu^{-1}\partial_t$, the terms arising from the explicit dependence on $v$ vanish. Integration along the dilations gives
	\begin{equation}\label{Eq.glue}
		J_0(t)=\int_0^t S_{t-u}\mu v(u)\,
		D_Y\mathcal V(v(u),Y(u))J_0(u)\dd u .
	\end{equation}
	If necessary, we insert another homothetic set between $K'$ and $K''$ when taking a second derivative. Since the derivative of the spatial map restricted to $K'$ acts on $\mathcal A(K')$, the norm on the right hand side of \eqref{Eq.glue} is bounded by $C\int_0^t\|J_0(u)\|_{\mathcal A(K')}\dd u$, with the scalar components included in the norm. By Gronwall's inequality, $J_0=0$. This proves the Cauchy-Riemann equations in $s+\mu t$. Letting $\lambda'\uparrow1$ gives holomorphy in the interior. The two choices of $\mu$ agree on the real edge and extend the same germ. All the identities in \eqref{c.char}, \eqref{Eq.compatible} and \eqref{c.positions} which were not used in \eqref{c.mild} now follow from the identity theorem at fixed $\xi$. The change of variables $(s,t)\mapsto s+\mu t$ has real Jacobian $\Im\mu\ne0$. Thus the argument applies on the logarithmic covering without any periodicity assumption on $\Arg v$.

	We specify the overlap used here. For fixed interior $\xi$, $b=\sqrt v\,\xi$ is a holomorphic function of the lifted variable $v$. On the positive axis the spatial solution agrees with the real initialization by Lemma~\ref{Lem.anchor} and uniqueness in Lemma~\ref{Lem.spatial}. In particular, for each of the unused equations the difference of the two sides vanishes there. To express the equations at fixed $b$ we use
	\[
		\partial_v\big|_b=\partial_v\big|_\xi-\frac{\xi}{2v}\partial_\xi .
	\]
	All these differences are holomorphic on the common open set, including a neighborhood of each point of the initial interval. Hence they vanish throughout the continuation. In particular we may use \eqref{Eq.compatible} in estimating $m_v$ without differentiating the boundary data in \eqref{c.stable}.

	In applying the continuation assertion, we also need the bound on the difference $M(b,v)-M(0,v)-2\sqrt{c_*}b$ divided by $b$. For a holomorphic $f$ on the star, the norm of $(f(\xi)-f(0))/\xi$ is bounded by $C\|f\|_\infty$ by the fixed disk at zero and the estimate outside half this disk. Under $S_t$ the quotient is multiplied by $\e^{\mu t/2}$ and evaluated at $\e^{\mu t/2}\xi$. In the quotient by $b$ the factor cancels the change of $\sqrt v$. The integral term is $O(t)$ in this norm on compact annuli. This proves the continuation assertion for this bound as well.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{c.chart}]
	Use positive angles up to the given cutoff and $\tau<.46d_0$. For the negative side take $\tau<.46d_0\exp(.035/.04)$, using the bounded-angle construction up to that larger radius. This gives \eqref{c.vset}. The path length element is at most $2|\dd r|$ and at fixed $b$ every earlier slice contains the label. Truncate first to $r\ge r_{\min}>0$. At each intermediate $t$ all the shorter angular arcs back to the real edge at fixed radius are included: their initial radius is smaller, still at least $r_{\min}$. On a closed subrange take the common continuation time of all these paths, so this inclusion can be used in a bootstrap. Use the geometric tolerances of the initialization, $|Q|\le C_1 k$, the bounds for $B,R$ just used, and the provisional center bounds
	\begin{align*}
		|m(0,v)|&\le C_4 k r L(r)^2,& |A_0-A_*|&\le C_4 k\sqrt r\, L(r)^2,\\
		|x_0+\ii c_* v|+|Z_0-p_*x_0|+|W_0-q_*x_0|
		&\le C_4 k r^{3/2}L(r)^4 .
	\end{align*}
	The estimates hold with strict inequalities for the initial data by Lemma~\ref{Lem.realstart}. Constants in the provisional bounds are fixed before the outer radius. In \eqref{c.Qest} replace $v$ by $r$ and the $v$ in $|b|+v$ by $C(1+C_4)rL(r)^2$. The added integral is arbitrarily small with the outer radius. At fixed $b$, $|b|\int_r^\tau s^{-3/2}\dd s\le C$ on the slices. Gronwall thus gives $|Q|\le C k$, with $C$ independent of $C_1,C_2,C_4$ on decreasing that radius. The estimates of $R,B$ follow by the spatial solve. Also $n-1=O(k\sqrt r)$ by the difference from $b=0$ in \eqref{c.spatial}, with $n(0,v)=1$.

	By compatibility,
	\[
		|m_v|\le C k,\qquad
		|m_v(b,v)-m_v(0,v)|\le C k |b|/\sqrt r .
	\]
	Here $|m|\le C\sqrt r$ by the provisional estimates. The second estimate uses the fixed disk in $K_\gamma$ about zero, and the separate bounds outside half that disk. The same difference estimate holds for $M_v$ by \eqref{c.MN}. In this argument the provisional bound on $A_0-A_*$ includes $L(r)^2$. The bound \eqref{c.Hbound} for the unprojected source needs only closeness of $p,q$ to one, so the logarithm does not enter the bound for $m_v$. The sharper bound \eqref{c.near} is used for \eqref{c.gain} only after the center estimates below have been improved. On each arc of fixed radius the variation of the argument is at most $C L(r)$, since $r\exp(\Arg v)<.46d_0$ on the positive side. Integrating the first bound at the center improves its provisional bound to $C k r L(r)$. The difference estimate integrated from the real starting radii improves the tolerance on $\Delta m-2b$ by $O(k\sqrt{\tau})|b|$ plus the real starting error. This also improves the corresponding tolerance for $M$ in the spatial solver since $\sqrt c-\sqrt{c_*}=o(1)$. The bound $|(A_0)_v|\le C k/\sqrt r$ gives $|A_0-A_*|\le Ck\sqrt r\,L(r)$ by the arc. Using \eqref{c.velbound}, the center equations for the remaining three errors then give $C k r^{3/2} L(r)^2$. Spatial integration improves the geometric tolerances on the remaining positions. To make the choices in order, first choose the allowed model neighborhoods, then the smaller tolerance on $\Delta m-2b$, then the fixed large bounds on $Q,R,B$ and the center errors, then decrease the real initialization and the outer radii. These strict estimates prevent a first exit on every truncated annulus. The time of existence on compact subranges is uniform by \eqref{c.mild}. We may remove the lower cutoff by uniqueness.

	For a holomorphic scalar with derivative $O(r^{\beta-1}L(r)^j)$, $\beta>0$, every fixed finite angle has the same limit at zero as the positive axis: the difference on the connecting arc is $O(|\Arg v|r^\beta L(r)^j)$. Integrating from zero along each fixed ray now costs $C_{\beta,j} r^\beta L(r)^j$ with no angular factor. Apply this first to $m(0,v)$ and $A_0$, and then to the three position errors. For instance $(Z_0-p_*x_0)_v=\mathcal V_Z-\ii c(p-p_*)$ is $O(k\sqrt r)$ after the $A_0$ estimate. This removes all the provisional logarithms. To obtain the rate in \eqref{c.mainm}, Cauchy on the fixed central disk gives $|(m_b)_v(0,v)|\le C k/\sqrt r$. Thus $m_b(0,v)=2+O(k\sqrt r)$ by \eqref{c.data}. For
	$E_m=m(b,v)-m(0,v)-b m_b(0,v)$ one has $|(E_m)_v|\le C k|b|^2/r$ on the disk and by separate bounds outside it. We used $|\Delta m_v|\le Ck|b|/\sqrt r$ for the qualitative tolerance. For the quantitative estimate we allow a logarithm. The Taylor remainder gives
	\begin{equation}\label{c.logm}
		|m-2b|\le C_\eps r L(r),\qquad
		|a-v-b^2|+|x-\ii c_*(b^2-v)|\le C_\eps r^{3/2}L(r) .
	\end{equation}
	Indeed take a fixed real scale $r_1$ in the full initialization. Decrease $d_0$ so that every label under consideration lies in the central disk at $r_1$. Along the real segment down to $\tau$ the label remains admissible by star-shapedness, and along the spiral it does so by the invariance of $K_\gamma$. Hence, at fixed $b$,
	\[
		|E_m(b,v)|\le C_\eps |b|^2+Ck |b|^2\int_r^{r_1}\frac{\dd u}{u}.
	\]
	Here we used $|\dd v|\le2|\dd r|$ on both spirals. Since $|b|^2\le Cr$, this gives the first inequality in \eqref{c.logm}. Integrating $m$ and $\ii cm$ in $b$ gives the second one. To obtain $|m|\le C(|b|+ k r)$, we use $|m(0,v)|\le Ckr$ and $|\Delta m|\le C|b|$ proved above. The error $O_\eps(rL(r))$ alone would not give the estimate at $b=0$. The position deviations from the actual tangent have no such logarithm by \eqref{c.positions}, \eqref{c.velbound} and spatial integration. These bounds suffice for the inverse and the coefficient. The logarithmic factors in \eqref{c.logm} are retained throughout.
\end{proof}

\subsection{The branch of the inverse at the singular time}\label{Sub.branch}

We first estimate the positive projection along the characteristic which degenerates at $v=0$. In order to get a bound uniform in the argument, it is necessary to keep the coefficient of the linear term in $b$.

\begin{lemma}\label{Lem.sharp}
	Let $U^\sharp=A-A_*-\PP(a,x_j+x)$ in the coordinates of Proposition~\ref{c.chart}. Then
	\begin{equation}\label{c.Uvalue}
		U^\sharp(b,v)=U(0,x_j)+d_j^0 b+O_\eps(|v| L(v)^3),
		\qquad d_j^0=\delta k_j\sqrt{4c_*/H_j}.
	\end{equation}
\end{lemma}

\begin{proof}
	Write $r_v=|v|$.
	Here $U^\sharp(0,v)$ denotes the value at the incoming tip and $U(0,x_j)$ is evaluated on the physical sheet at $a=0$, i.e., at $t=T$. By \eqref{c.char} and Lemma~\ref{c.cancel},
	\begin{equation}\label{c.Uder}
		|U^\sharp_v|\le C k^2 L(v)^2 .
	\end{equation}
	At the center, as $v\downarrow0$ along the real axis, $U^\sharp\to U(0,x_j)$ by H\"older continuity and the convergence of the real projections. At fixed $v$,
	\[
		U^\sharp_b(0,v)=Q(0,v)+m(0,v)
		(F_1-\partial_a\PP-\ii c\partial_x\PP)\big|_{b=0}.
	\]
	Thus $U^\sharp_b(0,v)\to d_j^0$ along this axis by \eqref{c.data}, the separated projection estimate and \eqref{c.gain}. Cauchy's estimate in the fixed central $\xi$ disk gives
	\[|U^\sharp_{bv}(0,v)|\le C k^2 r_v^{-1/2}L(v)^2 .\]
	The ray argument in Proposition~\ref{c.chart} transfers both limiting constants to all angles without a factor depending on the number of turns. The resulting center errors are $O(k^2r_v L(v)^2)$ and $O(k^2\sqrt{r_v}L(v)^2)$, respectively.

	For $E_U=U^\sharp(b,v)-U^\sharp(0,v)-bU^\sharp_b(0,v)$, Cauchy in that disk and the separate bounds outside half of it give
	\[|(E_U)_v|\le C k^2 |b|^2 r_v^{-1}L(v)^2 .\]
	Start on a fixed positive real scale where the full real slice is available. All the subsequent $b$ under consideration are contained in the interior central disk of this starting scale by decreasing $d_0$. The initial bound is $C_\eps|b|^2$. Integrate first down the real axis, then on the spiral to the given $v$, at fixed $b$.
	This proves \eqref{c.Uvalue} since
	\[|b|^2\int_{r_v}^{r_1}\frac{L(u)^2}{u}\dd u\le C r_v L(r_v)^3 .\]
	Here $r_1$ is a fixed real radius independent of the angular cutoff. The error on this initial disk is the Taylor remainder of order two in $b$. A bound by a constant independent of $b$ on that disk would not suffice.
\end{proof}

\begin{lemma}\label{Lem.lastdisk}
	For
	\begin{equation}\label{Eq.angleh}
		-.025<\Arg h<\Psi-1.45,\qquad |h|\exp(\max(\Arg h,0))<.452d_0
	\end{equation}
	and $a=\lambda h$, $0\le\lambda\le\gamma$, the solution from the second family extends to a disk $|x+2\ii c_* h|<c_6|h|$. Here $c_6$ is independent of $\gamma$ for all sufficiently small $\gamma$. We have \eqref{c.near} with $r=|h|$ on the disk. The solution is holomorphic in $h$ and $x/h$ for each fixed $\lambda$.
\end{lemma}

\begin{proof}
	At $s=\gamma h$ the actual chart covers a spatial disk of radius $c_5|h|$ about $-2\ii c_*h$, where $c_5$ can be fixed before choosing $\gamma$ sufficiently small. We justify the assertion using the strict margins in \eqref{c.vset} and \eqref{Eq.angleh}. Write $v=hV$, $b=\sqrt h\,B_1$. In these coordinates the reference map $(a/h,x/h)$ is
	\[(V+B_1^2,\ \ii c_*(B_1^2-V)).\]
	On $|V-1|<c_4$ solve the first equation near $B_1=\ii\sqrt{V-\gamma}$. A disk in $B_1$ of radius $c_3\gamma/4$ is available by the definition of $K_\gamma$ after \eqref{c.model}. In fact $B_1/\sqrt V=\ii\sqrt{1-\gamma/V}$ differs from $\ii\sqrt{1-\gamma}$ by at most $2c_4\gamma$ on the reference level, and we choose $c_4<c_3/16$. The perturbation is smaller than any prescribed multiple of $\gamma$ on choosing $d_0$ sufficiently small after $\gamma$. Rouch\'e's theorem gives a unique simple root on each transverse disk. The resulting second component differs uniformly from $\ii c_*(\gamma-2V)$ by an arbitrarily small amount. A second application of Rouch\'e's theorem on a smaller $V$ disk gives the spatial disk, choosing $\gamma\ll c_4$. In this argument the available $V$ disk at fixed $a/h=\gamma$ does not shrink with $\gamma$, because $b^2/v=-1+\gamma/V$.

	We give a more precise estimate of the time interval allowed by the characteristic argument. Put $y=x/h$, $a=\lambda h$ and divide $A-A_*,B-B_*$ by $k\sqrt{|h|}$ and $Z-p_*x,W-q_*x$ by $k|h|^{3/2}$ in the estimates only. In the construction one may use $\sqrt h$ and $h^{3/2}$ on the chosen branch. In the scaled variables the two speeds are $\mp\ii c$. By \eqref{c.Hbound} and \eqref{c.velbound}, the right hand sides, their spatial derivatives at fixed dependent variables and their derivatives in the dependent variables are bounded on a ball containing the initial data. To see the uniformity, a derivative in $y$ of an exterior field costs a factor $h$ times the physical derivative, and a derivative in a scaled position contributes the factor $kh^{3/2}$. A derivative of the subtracted velocity at the mark is never needed. Thus all bounds are independent of $\gamma$.

	On an interior disk let $K_0$ bound the initial functions and their first derivatives. For the new iterate integrate the two transport equations along the characteristics of the preceding iterate, evaluating the sources at that iterate. Integrate the two position equations at fixed $y$. Denote by $\Omega_\lambda$ the disk with radius $R_0-C_0(\gamma-\lambda)$, where $R_0$ is smaller than the initial radius and $C_0$ exceeds twice the supremum of the speeds. Characteristics ending in $\Omega_\lambda$ stay in $\Omega_s$ for $\lambda\le s\le\gamma$. For $K>2K_0+1$, if the old and new first derivative norms are bounded by $K$, differentiation along the characteristics gives
	\begin{align*}
		\sup_{\lambda}\|\partial_y Y_{\rm new}(\lambda)\|_{\infty,\Omega_\lambda}
		&\le K_0+C\gamma(1+K)^2,\\
		\sup_{\lambda}\|Y_{\rm new}(\lambda)-\widetilde Y_{\rm new}(\lambda)\|_{\infty,\Omega_\lambda}
		&\le C\gamma(1+K)\sup_s\|Y_{\rm old}(s)-\widetilde Y_{\rm old}(s)\|_{\infty,\Omega_s}.
	\end{align*}
	Here $Y$ denotes the four scaled unknowns. In the second inequality the difference of the speeds multiplies the spatial derivative of the second new iterate. A continuity argument for the first estimate, together with the bound $K_0+C\gamma$ for the functions, gives the required ball. Choose $\gamma$ so that $C_0\gamma<R_0/2$ and the coefficient in the second estimate is less than $1/2$. This proves existence, uniqueness on a smaller disk and holomorphic dependence on $h$. One can first integrate to $\lambda>0$ and then let $\lambda\downarrow0$. The boundedness of the right hand sides and of the first derivatives gives uniform convergence up to zero.
	In particular the evolved slopes have
	\begin{equation}\label{c.pfin}
		|p-p_*|+|q-q_*|\le C k |h|^\alpha
	\end{equation}
	on the smaller disk throughout the short interval. The positions satisfy the corresponding estimate in \eqref{c.near} by direct integration. Compatibility of the position derivatives with the evolved tangents follows by differentiating the velocity equations. The differences $Z_x-p,W_x-q$ have zero initial value and satisfy homogeneous linear ordinary equations at fixed spatial coordinate, by \eqref{c.transport}. Equivalently this follows by uniqueness from the identification below.
\end{proof}

\begin{lemma}\label{Lem.rootchoice}
	For $h>0$ the germ at $x=-2\ii c_*h$ given by Lemma~\ref{Lem.lastdisk} at $a=0$ continues the germ on the negative real arm, through the lower half-plane. The square root for $b/\sqrt h$ near $\ii$ is the one obtained from the incoming solution.
\end{lemma}

\begin{proof}
	Fix $h>0$ real in the last construction and take $a=\gamma h$ real. On the spatial disk select a point
	\[x=-2\ii c_* h\e^{-\ii\eta_1}\]
	with $\eta_1>0$ so small that $\eta_1\ll c_3,c_4,c_5,.01$; choose $\eta_0\ll\eta_1$ and the label aperture parameter $\chi$ in Section~\ref{Sec.sine} much smaller still, before choosing $\eps$. All the arguments work on a disk of radius $c\eta_1 h$ about this point. The reference inverse has $b^2=a/2-h\e^{-\ii\eta_1}$ with the square root of positive imaginary part. The root is strictly inside the original incoming sector since the ratio of real to imaginary parts is close to $\tan(\eta_1/2)$ for small $\gamma$.

	To compare the germs at fixed real $a$, reach this label by the segment $b'=t b$, $0\le t\le1$. For the reference inverse $v'=a-(b')^2$ stays in $-.03<\Arg v'\le0$. The normalized label is in the thickened second family with a small margin. Indeed write $(b')^2=-u\e^{-\ii\omega}$, $0\le\omega\le2\eta_1$. The argument of $u\e^{-\ii\omega}/(a+u\e^{-\ii\omega})$ lies between $-3\eta_1 a/(a+u)$ and zero, whereas $\log(|a+u\e^{-\ii\omega}|/u)\ge (\cos\omega)a/(a+u)$. To check the cutoff $t^2\le 1-\gamma$ in \eqref{c.star} put
	\[L_1=\log(|a+u\e^{-\ii\omega}|/u),\qquad L_2=-\log(1-\gamma).\]
	For $L_1\ge 2L_2$ the angular range with $l=L_1-L_2$ is sufficient since $3\eta_1/\cos\omega<.02$. Take the square root on the branch starting in the second family. If $L_1<2L_2$, the angle is $O(\eta_1\gamma)$ and the modulus of the quotient is at most $1-\gamma+O(\gamma^2+\eta_1^2\gamma)$ by evaluating at the largest $u$ on the segment. For the central target the latter bound follows directly from $v'=a/2+h\e^{-\ii\eta_1}$ at the endpoint. Hence the normalized square root lies within the $c_3\gamma$ thickening of the radial segment. The same holds on shrinking the open disk of targets, since a relative perturbation $O(\eta_1)$ at that endpoint changes the quotient by $O(\eta_1\gamma)$. Choose $\eta_1$ small compared with $c_3$ and then $\gamma$ small. The actual inverse is in the same open set by the small perturbation estimate and compactness in these scaled variables. In particular $a(b',v')=a$ can be solved along the segment by the same local inversion, with $n$ close to one. In Section~\ref{Sec.sine} this segment belongs to the retained labels up to the given real time. Near the tip it lies strictly to the right of the angular edge, and its image remains on the lower side: the real part of the quadratic increment in the $X$ coordinate is negative, and the linear error $O_\eps(a |b'|)$ is $o(a)$ on this segment. For the two-tip case use $|\arg H_j|$ much smaller than $\eta_1$ by reducing $\eps$. The characteristic center satisfies $X(t,\alpha_j)=(T_0-t)/2-\ii x_j-c_*a+O_\eps(a^{3/2})$, so the same argument applies. The same statements hold in a sufficiently small connected neighborhood of the segment. Both constructions are holomorphic there in $b'$ at fixed $a$ and agree near zero by real initialization. Hence they agree at the selected point and in a neighborhood. Taking the geometrical smallness choices in order is possible: the thickness $c_3$, the transverse spatial radius and the small bound for $\gamma$ use the contour geometry only, whereas the smallness of the perturbation in the inverse can be imposed afterwards by shrinking $d_0$.

	From $a=\gamma h$ to zero the real incoming chart is available throughout a smaller disk there by Lemma~\ref{geo} and Proposition~\ref{sector}. In fact the direction of the lower displacement stays away from the cut by a fixed multiple of $\eta_1$ as $a$ decreases. Take $\gamma$ much smaller than $\eta_1$ and use the uniform edge expansion of Section~\ref{Sec.sine} at earlier times. For real $h$ the source contours of the short evolution can be deformed to the physical ones without touching this disk. Local uniqueness for the two transported logarithms and the two positions identifies the solution there up to zero, shrinking the disk by $O(\gamma h)$. Thus the terminal germs agree on an open portion of the spatial disk. The same holds for the projection $\PP$ by the ordinary deformation of the parameter Cauchy integral there.

	The solution on this last disk is jointly holomorphic in $h$ and the scaled spatial target. For real $h$ the construction at every admissible nearby positive scale agrees on overlapping disks by the preceding identification (use a chain of sufficiently close scales). Consequently the germ at $x=-2\ii c_* h$ is the continuation of the incoming germ. Formally the derivative at fixed $x$ with respect to $h$ vanishes on the preceding open overlap by the real-edge identity, then on the entire disk by the identity theorem, and finally throughout the parameter region by holomorphy. This argument also applies to the terminal projection. In making this comparison one need only use very small negative arguments of $h$, where the bounded-angle construction is available. This selects the sign of the uniformizing variable without imposing an identification between its two sheets.

\end{proof}

We can now complete the induction in the argument of $r$.

\begin{proposition}[Uniform angular step]\label{c.step}
	The inequalities \eqref{c.boot} on $\D_\Psi$, $\Psi\ge\Psi_0$, imply the same inequalities on $\D_{\Psi+.10}$ without decreasing $d_0$ or increasing $k$. On each newly covered part one also has
	\begin{equation}\label{c.newU}
		U(0,x_j-r)-U(0,x_j)=\delta C_j\sqrt{\ii r}+O_\eps(|r|L(r)^3).
	\end{equation}
	The constant in the last formula is independent of the angular cutoff.
\end{proposition}

\begin{proof}[Proof of Proposition~\ref{c.step}]
	On the terminal patch let $x=-r=-2\ii c_* h$. The angle of $r$ is $\pi/2+\Arg h$. On a backward $A$ characteristic starting at this target at $a=0$, integration of $\partial_a x=-\ii c$ and the tangent estimate on the last patch give
	\[x(\gamma h)=-\ii c_*(2+\gamma)h+O(k|h|^{3/2}).\]
	Using \eqref{c.logm} in the inverse at $a=\gamma h$ gives $b^2=-h+O_\eps(|h|^{3/2}L(h))$ and hence
	\[b=\ii\sqrt h+O_\eps(|h|L(h)).\]
	The sign is fixed by Lemma~\ref{Lem.rootchoice} and persists by continuity on the connected domain of \eqref{Eq.angleh}. Integrate \eqref{c.gain} up to $a=0$ at cost $O(k^2 |h| L(h)^2)$. At the target $A-A_*=\ell+O(k^2|h|)$. It follows from \eqref{c.Uvalue} that
	\[
		U(0,x_j-r)=U(0,x_j)+\delta C_j\sqrt{\ii r}
		+O_\eps(|r| L(r)^3),
	\]
	since $d_j^0=\delta C_j\sqrt{2c_*}$ and the continued root of $\ii r$ equals $\ii\sqrt{2c_*}\sqrt h$. Here $U$ at the target is defined by $\ell-\PP$. The identification in Lemma~\ref{Lem.rootchoice} gives precisely the terminal germ and hence the continuation of the older values by uniqueness. The two covering margins used are
	\begin{equation}\label{c.margins}
		\Psi+.10-\pi/2<\Psi-1.45,\qquad
		2.12<.452\,(2c_*)\e^{\pi/2-.01}.
	\end{equation}
	In verifying the overlap we only use $-.01<\Arg h<0$ and take $\eta_0<.005$. The second inequality in \eqref{c.margins} then gives the full radial range on this overlap. For example $|2c_*-1|<.002$ suffices. Since $\delta |C_j|$ is small, the second line of \eqref{c.boot} follows upon a single decrease of $d_0$.

	Denote the mark $-x_j$ modulo $2\pi$ by $x_{j'}$. The other projection is
	\[\PP(0,x_j-r)=U(0,x_{j'}+r).\]
	For $0\le\Arg r\le\pi$ the right side is available in the closed upper half plane. For $\Arg r>\pi$ write $r'=-r$ with $\Arg r'=\Arg r-\pi$. The earlier induction hypothesis applies at $x_{j'}-r'$ since $\rho(r')=\e^{-\pi}\rho(r)$. Both descriptions agree by uniqueness on the real germ and continuation near the transition. In particular this uses no identification of two arbitrary turns. Subtracting the center values gives $|\ell(0,x_j-r)|\le(k/5)\sqrt{|r|}$. The exact functional for $F'(x_j-r)-F'(x_j)$ is $(\Delta p-\ii\Delta q)/(2(1-\ii))$. Its difference from $\ell$ costs at most $C|p_*-1|k\sqrt{|r|}$ by \eqref{c.pfin}. Making $\delta$ small gives the first line of \eqref{c.boot}. This proves the step.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{Thm.cover}]
	By Proposition~\ref{c.step}, every finite value of the argument is reached after finitely many steps with the same $k$ and $d_0$. We first prove \eqref{Eq.pos.trace} with $\alpha=1/2$. In fact, Lemmas~\ref{Lem.lastdisk} and \ref{Lem.rootchoice} give \eqref{c.pfin} on the part added at each step. This estimate holds for the full tangents $p,q$. Together with Proposition~\ref{sector}, reflection in the argument and the change of $x_j$ into $-x_j$ by oddness, it gives
	\[
		|p(0,x_j\pm r)-p_*|+|q(0,x_j\pm r)-q_*|\le Ck\sqrt{|r|},
		\qquad \log|r|+|\Arg r|<\log d_0 .
	\]
	On each ray integrate the tangent starting from $z_j$. The integrals on a circular arc connecting two fixed rays tend to zero with the radius. Hence the primitives agree with the original germs. This proves \eqref{Eq.pos.trace} before we use any estimate for the term after $r^{3/2}$. Also \eqref{time} gives
	\[|z(T,x)-z(T,y)|\ge(1-C\delta)|x-y|,\]
	and the remaining arcs are analytic by Theorem~\ref{main}.

	We next determine the coefficient in \eqref{c.exp} with an estimate for the remainder on the covering. Initially, on the real axis and in the known fixed sectors,
	\begin{equation}\label{c.ellreal}
		\ell(0,x_j+x)=\delta\big(C_j\sqrt{-\ii x}+\overline{C_j}\sqrt{\ii x}\big)
		+O_\eps(|x|L(x)^4).
	\end{equation}
	Indeed differentiate the incoming expansion and use \eqref{c.ell}. To identify the projection on the closed upper half plane, first compare $\Pi_+\ell$ with $\Pi_+ A$. On the real axis $A-A_*-\ell$ is quadratic in the two tangent deviations. Its size near each mark is $O_\eps(|x|)$, and its derivative there is $O_\eps(1)$ by the physical $|x|^{-1/2}$ derivative bound. Thus it is Lipschitz. Its projected variation is $O_\eps(|x|L(x))$. For a direct verification split the Cauchy integral at distance $4|x|$ from the mark. On the near arc subtract the value at the real part of the target before integrating. The integrated constant on that arc is bounded by the ratio of the endpoint distances and the bounded change of argument. On the complement subtract the value at the mark and use $C_\eps |x|\int_{4|x|}^{1/2}\dd s/s$ and the regular kernel bound. This also gives the estimate on the edge.
	For $\Pi_+A$, the estimate on the imaginary diameter in the proof of Proposition~\ref{sector} gives the leading square root with derivative error $O_\eps(L(x)^4)$. For clarity, put $w=-\ii x$ in the right half plane and subtract $\delta C_j/(2\sqrt w)$ from its $w$ derivative. Divide by $(1-\log w)^4$ and multiply by $\exp(-b w^{-3/4})$, $b>0$. The crude bound $O_\eps(|w|^{-1/2})$ for the derivative follows from the physical derivative estimate and the Cauchy or Poisson formula. The exponential kills this power on the small semicircle uniformly in angle. Apply the maximum principle, then let $b\downarrow0$. Integration gives the projected error $O_\eps(|x|L(x)^4)$ up to the closed upper half plane. On the initial lower sector subtract the reflected projection from \eqref{c.ellreal}. Now use \eqref{c.newU} and the preceding reduction by $\pi$ in the other sectors. This proves \eqref{c.ellreal} on the logarithmic cover on both arms. The root on the reflected arm uses $C_{j'}=\bar C_j$.

	It remains to estimate
	\[\ell_B=\frac{(p-p_*)/p_*+\ii(q-q_*)/q_*}{2(1+\ii)} .\]
	We give the details for this term. The component in \eqref{c.fg} uses the tangent of the flat sheet, whereas the definition of $\ell_B$ uses $p_*,q_*$. By the calculation preceding \eqref{c.shell}, on the real line we have
	\[
		(\partial_a+\sigma\ii c_*\partial_x)\Pi_\sigma\ell_B
		=\partial_x\Pi_\sigma \mathcal R_B,\qquad \sigma=\pm1,
	\]
	where $\mathcal R_B$ denotes the corresponding constant linear combination of the quadratic velocity remainders. Integrate from the earlier time $D$ to zero. The homogeneous contribution is analytic near the mark. In the integral for the derivative use the time path of the mixed construction with targets $x_j+x+\sigma\ii c_*s$ and $x_j+\sigma\ii c_*s$, $x=\pm h X_0(.45)$. Here we use the contours after the angular induction has been completed. For each finite angle above $\arg X_*$ take $\Psi$ larger than that angle by two, with the same $k,d_0$. In fact $\rho(h)=\rho(x)/\rho(X_*)<d_0$ on the right, and on the left we use $-x$. By Lemma~\ref{Lem.negshift} at $\lambda=0$ the separation for both targets is at least $c_0|s|$. The shift changes by $|c_*-1/2||s|$, and we take $|c_*-1/2|<c_0/2$. Holomorphy and the real-edge identification follow as in Step 2 of Proposition~\ref{Prop.negintegration}. At a different mark there is a fixed distance in the source variable, so its contribution obeys the same far bound.

	Put $R=|x|$ and $u=|s|$. The time length element is at most $2\dd u$. For $u<R^2$ use the uniform $C^{1/2}$ estimate on $\mathcal R_B$ and the derivative bound $C u^{-1/2}$ from Lemma~\ref{Lem.negCauchy}. For $R^2\le u\le C_5R$, \eqref{c.shell} at radius $C R$ gives $C R L(R)/u$ for the local differentiated integral after subtraction of the value at the mark. The other shells give $C L(R)^2$. For $u>C_5 R$ both targets lie on one segment with separation at least $c u$. The second derivative on that segment costs $C L(u)/u$ by \eqref{c.shell} at scale $u$ and summation of the outer shells. On the final real interval the inner graph can be smaller than $u$; use the real tangent modulus at time $u$ in \eqref{c.shell}. For the bounded-angle part take the real-time wedge graph through the mark and the target. Thus the integrated difference is at most
	\[
		C\left(\int_0^{R^2}u^{-1/2}\dd u+
		\int_{R^2}^{C_5R}\left(\frac{R L(R)}{u}+L(R)^2\right)\dd u+
		R\int_{C_5R}^{D}\frac{L(u)}{u}\dd u\right)
		\le C' R L(R)^2 .
	\]
	Since $\ell_B(0,x_j)=0$, this proves the required estimate for the stable derivative. Finally $(p-p_*)/p_*=(1-\ii)\ell+(1+\ii)\ell_B$. Integrate radially, using $\int_0^R s L(s)^4\dd s\le C R^2L(R)^4$, to obtain \eqref{c.exp}.
\end{proof}


\section{Linearization about a two-center spiral}\label{Sec.linear}
\subsection{Geometry of the spiral}\label{Sub.478}

We shall use two estimates from \cite{SWZexist}. We recall the hypotheses, since in Theorem~\ref{Thm.pos} the profile need not be the one constructed in that paper.
\begin{lemma}[\cite{SWZexist}, Lemma 8.3]\label{Lem.laurent}
	Let $Z$ be odd and bounded on bounded sets. Suppose that \eqref{Eq.profile} holds for $|Q|>M$ and that
	\begin{equation}\label{Eq.weakfar}
		Z(Q)-Q=O(Q^{-2}),\qquad Q^{5/2}(Z'-1),\, QZ''\in L^2(M,\infty)
	\end{equation}
	for some $M>0$. There exist $R>M$ and $a_{2j-1}\in\C$ such that
	\begin{equation}\label{Eq.laurent}
		Z(Q)=Q+\sum_{j\ge2}a_{2j-1}Q^{1-2j}\qquad (|Q|>R).
	\end{equation}
	The series converges absolutely. In particular, the conclusion holds under \eqref{Eq.far}.
\end{lemma}

In fact \eqref{Eq.far} gives $Q^{5/2}(Z'-1)=O(Q^{-3/2})$ and $QZ''=O(Q^{-4})$. In the matching argument we use \eqref{Eq.laurent} also for complex $Q$.
Hereafter $D_{QS}=Z(Q)-Z(S)$, $V=Z'$, $\zeta=Z-c$ on the positive half-line and $L_Q=1+|\log Q|$ for $Q>0$. Write $\theta(Q)=B/\Gamma^{-1}(Q)$ near $Q=0+$. If $S\sim Q$, we mean $Q/2\le S\le 2Q$. For a function $f$ of the circulation variable, we use the norm
\begin{equation}\label{Eq.shortnorm}
	\|f\|_{\delta,Q}=\|f(Q+Q^3\,\cdot)\|_{C^\delta([-1,1])}.
\end{equation}
The interval $[-1,1]$ in \eqref{Eq.shortnorm} can be replaced by any fixed larger interval at the expense of estimating the same norm at a finite number of points comparable to $Q$.

\begin{lemma}[\cite{SWZexist}, Lemma 4.1]\leavevmode\label{Lem.chords}
	Suppose that {\rm (i)-(iii)} of Definition~\ref{Def.profile} hold. There exists $a_0>0$ such that $|D_{QS}|\ge a_0|Q-S|$ for all nonzero $Q,S$. For $Q>0$ sufficiently small and $S\sim Q$ there hold
	\begin{align}
		|D_{QS}|&\asymp |Q-S|+Q\dist(\theta(Q)-\theta(S),2\pi\Z),\notag\\
		|D_{QS}|<c_1 Q^2&\quad\Longrightarrow\quad |Q-S|\le C Q|D_{QS}|,\notag\\
		\int_{S\sim Q,\ |S-Q|>bQ^3}\frac{\dd S}{|D_{QS}|^j}
		&\le C_b\begin{cases}1,&j=1,\\ Q^{-1}L_Q,&j=2,\\ Q^{-3},&j=3,\end{cases}\qquad b>0,\label{Eq.geo}
	\end{align}
	where $c_1>0$ is fixed for the given profile. Also
	\begin{equation}\label{Eq.growth}
		(Z_\#\dd Q)(B(\xi,r))\le 2r/a_0\qquad(\xi\in\R^2,\ r>0).
	\end{equation}
\end{lemma}

The estimates use only the comparison of chords in \eqref{Eq.coregraph}, the disjointness of the two arms and the bounds at infinity. Here we need in addition the following two estimates for derivatives on a single turn.
For later use we recall a simple estimate for the Cauchy integral.

\begin{lemma}\label{Lem.Cauchy}
	Let $J'\Subset J$ be two bounded intervals, $0<\delta<1$ and $W\in C^{1,\delta}(\bar J)$ satisfy $|W(x)-W(y)|\ge a_0|x-y|$. Then
	\begin{equation}\label{Eq.cauchy}
		T_W f(x):=\pv\int_J\frac{f(y)}{W(x)-W(y)}\dd y,\qquad \|T_Wf\|_{C^\delta(J')}\le C\|f\|_{C^\delta(J)}.
	\end{equation}
	The constant depends only on $\delta,J,J',a_0$ and an upper bound of $\|W'\|_{C^\delta}$. The map $(W,f)\mapsto T_W f$ is analytic. If $\chi$ is smooth and supported in $J'$, $[\chi,T_W]$ maps $L^1(J)$ to $C^\delta(J')$.
\end{lemma}

\begin{proof}
	Write $f=W' g$. After subtracting $g(x)$ we have to consider $T_WW'$ and the kernel $W'(y)/(W(x)-W(y))$ acting on $g(y)-g(x)$. For the first term, divide $W(x)-W(y)$ by $x-y$ and choose a continuous logarithm of the quotient on the closed square. Integrating the logarithmic derivative in $y$, we get the difference of the two endpoint values, including the contribution from $\log|x-y|$. Its derivative in $x$ on $J'$ involves only the two endpoint kernels times $W'(x)$. Symmetric truncations are uniformly bounded, also by subtracting $1/(x-y)$ from the kernel.

	For the second term compare the values at $x$ and $x'$ with $l=|x-x'|$. The integrals over $|y-x|<3l$ are at most $C\|g\|_{C^\delta}l^\delta$. On the complement the difference of the kernels gives $C\|g\|_{C^\delta}l\int_{3l}^\infty s^{\delta-2}\dd s$, and $g(x)-g(x')$ only multiplies a bounded truncated integral. This proves \eqref{Eq.cauchy}. On a complex ball preserving half of the chord bound the estimates are uniform. At fixed $x$ subtract $f(x)/(W'(x)(x-y))$ at the pole. The remainder is bounded by $C|x-y|^{\delta-1}$, so that the value depends holomorphically on each complex line in this ball. Cauchy's formula on these lines, applied also to the differences of the values, bounds the $n$-th Taylor coefficient in $C^\delta(J')$ by $C r^{-n}$ on the unit ball of directions, with $r>0$ independent of $n$. By polarization the Taylor series converges in this norm. This gives the analyticity assertion. The commutator kernel is the quotient of two averaged derivatives, with denominator of modulus at least $a_0$. This proves the last assertion.
\end{proof}

\begin{lemma}\label{Lem.V}
	For $Q>0$ sufficiently small we have
	\begin{align}
		\|V\|_{1/4,Q}&\le C/Q,\qquad \|V'\|_{1/4,Q}\le C Q^{-3}L_Q,\notag\\
		|QV(Q)-SV(S)|&\le C\left(Q+|D_{QS}|L_Q/Q\right),\qquad S\sim Q,\quad |D_{QS}|\ge c_1Q^2.\label{Eq.geoV}
	\end{align}
\end{lemma}

\begin{proof}
	Let $W(x)=Q^{-2}(Z(Q+Q^3x)-Z(Q))$ on $|x|\le8$. It follows from \eqref{Eq.corelimits}-\eqref{Eq.coregraph} that $|W'|\asymp1$ and $\|W'\|_{H^1(-8,8)}\le C$. Indeed, for $p\sim Q$ we have
	\[|V'(\Gamma(p))|\le C p^{-3}+Cp^{-1}\left(|\Gamma''|+\left|\left(Y'/Y_0'\right)'\right|\right).\]
	Integrate its square on the corresponding interval of length $O(Q^3)$ and multiply by $Q^5$. Also $W$ has a uniform chord lower bound by \eqref{Eq.geo}. This proves the estimate for $V$.

	Let $\psi\in C_c^\infty(-8,8)$ be one on $[-6,6]$. In \eqref{Eq.profile} at $Q+Q^3x$ the local integral is $QT_W\psi/(2\pi\ii)$. Differentiate in $x$ and integrate by parts in the local integral. The derivative of the left hand side is $-(1+Q^2x)\ol{W''}$. The derivative of $T_W\psi$ is $W'T_W((\psi/W')')$. Indeed, on differentiating with a symmetric interval removed and integrating by parts in the source variable, the endpoint terms are a difference at $y=x\pm\epsilon$ of
	\[\frac{\psi(y)}{W(x)-W(y)}\left(1-\frac{W'(x)}{W'(y)}\right).\]
	They tend to zero in the limit, since for fixed $Q$ the arc is smooth. On $[-4,4]$ the derivative of the remaining field has $C^{1/4}$ norm at most $CQL_Q$. In fact, the two integrals used to estimate this derivative and its difference are bounded by $C Q^2 Q^{-1}L_Q$ and $CQ^4 Q^{-3}$ by \eqref{Eq.geo}. Sources with $S$ outside a fixed enlargement of $[Q/2,2Q]$ contribute at most $CQ$, by the chord lower bound and separation from the other arm.

	Take $\chi\in C_c^\infty(-3,3)$ equal to one on $[-1,1]$. Commute $\chi$ through $T_W$ in the differentiated equation. In fact, $\chi(\psi/W')'=-\chi W''/(W')^2$. The commutator applied to $(\psi/W')'$ is bounded by its $L^1$ norm. Apply Lemma~\ref{Lem.Cauchy} on $[-4,4]$ and extend $\chi W''$ by zero. Since $\|W'\|_{C^{1/2}}+\|W''\|_{L^1}\le C$, we obtain
	\[\|\chi W''\|_{C^{1/4}}\le CQ\|\chi W''\|_{C^{1/4}}+CQL_Q.\]
	We apply the estimate to a smooth arc at fixed $Q$ before absorbing the first term. Since $W''=Q^4 V'(Q+Q^3x)$, this gives the desired estimate.

	For the last inequality, remove at each target an interval of length $2bQ^3$ centered there. Choose $b$ so small that the images have diameters at most $c_1Q^2/4$. Each local integral is $O(Q)$ by \eqref{Eq.cauchy}, and the same bound holds for its contribution at the other target. On the remaining set $\Omega$ the difference of the two kernels has integral at most
	\[\frac{|D_{QS}|}2\int_\Omega\left(\frac1{|D_{QP}|^2}+\frac1{|D_{SP}|^2}\right)\dd P\le C |D_{QS}| Q^{-1}L_Q\]
	by \eqref{Eq.geo} and the global lower bound for the chords. Now \eqref{Eq.profile} gives \eqref{Eq.geoV}.
\end{proof}
\subsection{Linearization in the circulation variable}\label{Sub.612}

Let $0<\beta<\sqrt3-1$. Recall $A_\eta$ and the two spaces in \eqref{Eq.pencil}-\eqref{Eq.Ybeta}. We work in either of the subspaces $h(-Q)=\tau h(Q)$, $\tau=\pm1$. Since $D_{-Q,-S}=-D_{QS}$, $A_\eta$ preserves both subspaces.

\begin{lemma}\label{Lem.index}
	The family $A_\eta:X_\beta\to Y_\beta$ is holomorphic and Fredholm of index zero for $\Re\eta>\beta$ on either parity class.
\end{lemma}

\begin{proof}
	Apply \cite[Lemma 4.2]{SWZexist} with $X=Z$. The residual is zero by \eqref{Eq.profile}, while \eqref{Eq.far} gives $Q^4Z''=O(Q^{-1})$ at infinity. With $h_c=0$ and the constant $f_c$ in the range left free, the index is $-2$.

	Let $\chi_c$ be a smooth cutoff equal to one near zero on the positive arm. Extend $\chi_ch_c$ by the prescribed parity. In the integral of \eqref{Eq.pencil} the numerator vanishes when both points are near the same center. Hence near $0+$ the image is a holomorphic function of $Z(Q)-c$. After subtraction of its value at zero the function is $O(Q)$ and its primitive in the definition of $I_f$ is $O(Q^2)$. Indeed the latter is the imaginary part of a holomorphic primitive vanishing to second order at $c$. At infinity the image is $O(Q^{-2})$. Thus the two columns belong to $Y_\beta$. Since a nonzero constant is not in $L^2_\beta$ near zero, the two columns in the domain are independent modulo $h_c=0$. Restoring them increases the index by two. Finally $A_{\eta'}-A_\eta=(\eta'-\eta)\mathsf C$ is bounded from $X_\beta$ to $Y_\beta$ by \eqref{Eq.road.primitive} near zero and the definition of the norms away from zero. This proves the lemma.
\end{proof}

We recall the formulas needed when $|\eta|$ is large. For $h_c=0$, write $u=h/V$ and
\[C_\tau g(Q)=\pv\int_0^\infty\left(\frac1{Z(Q)-Z(S)}+\frac{\tau}{Z(Q)+Z(S)}\right)g(S)\dd S.\]
By \cite[(4.8)]{SWZexist} with zero residual,
\begin{equation}\label{Eq.material}
	VA_\eta h=|V|^2((1+\eta)\ol u-Q\ol{u'})+QV\ol{V'}(u-\ol u)+\frac{V}{2\pi\ii}C_{-\tau}u'.
\end{equation}
At the spiral end use the variables
\begin{equation}\label{Eq.xtheta}
	Q=\Gamma(p),\quad x=\log(B/p),\quad \theta=\e^x,\quad D=\partial_x,\quad u(\Gamma(p))=p w(x),\quad w=b+\ii d,\quad z=\theta d .
\end{equation}
On $x>x_0$ we use the measure $\e^{2\beta x}\dd x$. Denote
\begin{equation}\label{Eq.FJ}
	F=\frac{2\pi}B pY'(p)f_0(\Gamma(p)),\qquad J=\theta D^{-1}\Im F,\qquad D^{-1}g(x)=-\int_x^\infty g(y)\dd y .
\end{equation}
Thus $J=-(2\pi/p)I_f(\Gamma(p))$. For $h_c=0$ the norms at this end are equivalent to the norms of $(w,Dw,z)$ and $(F,J)$ in $L^2_\beta$, respectively, with $|f_c|$ added in the range. Put $P=(1-D)w$ and
\[M=\frac{2\pi}B p^2\Gamma'|V(\Gamma)|^2,\qquad r_1=\frac{\Gamma}{p\Gamma'},\qquad R=(D-1)^{-1}.\]
Then $\Gamma'u'(\Gamma)=P$ and the local terms in the imaginary part of \eqref{Eq.material} give $QA'-(1+\eta)A$ with $A(\Gamma)=Mz/(2\pi\Gamma')$. Their contribution to $J$ is
\begin{equation}\label{Eq.Jpart}
	-r_1Mz-(2+\eta)R(Mz).
\end{equation}
On the whole line with weight $\e^{2\beta x}\dd x$ we define
\begin{equation}\label{Eq.Sn}
	U_n f=\e^{\ii n\theta} f,\qquad R_n=(D+n-1)^{-1},\qquad S_n=U_n R_n U_n^{-1},\qquad n\in\Z .
\end{equation}
Thus $R_0=R$ and
\[
	R_n f(x)=\begin{cases}
		-\displaystyle\int_x^\infty\e^{(n-1)(y-x)}f(y)\dd y,&n\le1,\\
		\displaystyle\int_{-\infty}^x\e^{(n-1)(y-x)}f(y)\dd y,&n\ge2.
	\end{cases}
\]
Set
\[K=\sum_{n\ne0}S_n,\qquad L=\sum_{n\ne0}\frac{S_n}n .\]
Here the kernel of $K$ is taken in the principal value sense after summing the geometric series off the diagonal. We only use the compression of $K$ to $x>x_0$. In particular, no convergence in operator norm on the whole line is implied.

\begin{lemma}[\cite{SWZexist}, Lemma 4.3]\label{Lem.high}
	Write $P_l=\mathbf1_{\{x>l\}}$. For any integer $m>2(\beta+2)$ and $l\ge x_0$ we have
	\begin{align}
		\left\|P_l\left(K-\sum_{0<|n|\le m}S_n\right)P_l\right\|&\le C_\beta\left(\frac{1+\log m}{m}+(1+m)\e^{-l}\right),\label{Eq.high}\\
		\left\|L-\sum_{0<|n|\le m}S_n/n\right\|&\le C_\beta/m .\notag
	\end{align}
	The symmetric sums defining $K$ converge in distributions on compactly supported smooth inputs.
\end{lemma}

For later use we also recall the kernel of the first remainder. Put $h=|x-y|$, $\epsilon=\sgn(y-x)$ and $v=h-\ii|\e^x-\e^y|$. Conjugating by $\e^{\beta x}$ and summing the geometric series for $x\ne y$, we get
	\begin{equation}\label{Eq.tail}
		-\epsilon\e^{-(1+\beta)(y-x)}\frac{\e^{-(m+1)v}}{1-\e^{-v}}.
	\end{equation}

For two operators on the end $x>x_0$, we write $A_1\simeq A_2$ if the norm of their difference tends to zero when both the source and the target are restricted to $x>l$, $l\to\infty$. In the domain we use functions supported in $x>l$ whose extensions by zero are in the domain. In particular, a cutoff of $w$ here will always be taken smooth.

\begin{lemma}[\cite{SWZexist}, Lemma 4.4]\label{Lem.comparison}
	For a fixed $\eta$, after subtracting the constant term of the output of $A_\eta$ we have
	\begin{align}
		F&\simeq\ol{Dw}+\eta\ol w-2z-w+KP,\label{Eq.endF}\\
		J&\simeq-z-R((3+\eta)z+b)-\Re LP.\label{Eq.endJ}
	\end{align}
	For estimates uniform in $\eta$ we keep the two parameter terms $\eta M\ol w$ and $-\eta R(Mz)$ exactly as in \cite[(4.12)]{SWZexist} and \eqref{Eq.Jpart}. The remainders are then independent of $\eta$. A source on a fixed exterior interval gives a compact operator on the separated end after subtraction of the constant term.
\end{lemma}

The term $-\eta R(Mz)$ in \eqref{Eq.Jpart} accounts for the distinction between the fixed parameter in Lemma~\ref{Lem.index} and the uniform estimates below. The convergence $M\to1$ by itself gives no estimate for $\eta R((M-1)z)$ uniform in $\eta$.
\subsection{The inverse at a large parameter}\label{Sub.890}

For the ensuing estimates we take $\beta=1/4$. Recall $k_*$ in \eqref{Eq.subcritical} and let
\[\Sigma_b=\{\eta\in\C:\Re\eta>0,\ |\Im\eta|\le b\Re\eta\},\qquad 0<b<1/k_*.\]
The fact that we can take $b>1$ will be used when we prescribe the trace coming from a solution for negative times. The estimate below is also valid for a profile satisfying only {\rm (i)-(iii)} of Definition~\ref{Def.profile}, with $b$ sufficiently small.

\begin{proposition}\label{Prop.weak}
	For some $N_b>0$ the operator $A_\eta:X_\beta\to Y_\beta$ is invertible for $\eta\in\Sigma_b$, $|\eta|\ge N_b$. Moreover,
	\begin{equation}\label{Eq.weak}
		\|h\|_{X_\beta}+|\eta|\|\mathsf Ch\|_{Y_\beta}\le C_b\|A_\eta h\|_{Y_\beta}.
	\end{equation}
	The inverse is meromorphic on $\Re\eta>\beta$ and each negative Laurent coefficient at a pole has finite rank.
\end{proposition}

We prove \eqref{Eq.weak} by contradiction. In view of Lemma~\ref{Lem.index} we only need to exclude sequences for which
\begin{equation}\label{Eq.bad}
	\eta\in\Sigma_b,\qquad |\eta|\to\infty,\qquad \|h\|_{X_\beta}+|\eta|\|\mathsf Ch\|_{Y_\beta}=1,\qquad A_\eta h=o_{Y_\beta}(1).
\end{equation}
We suppress the index of the sequence. We may assume that $\arg\eta\to\phi$. The two parity projections are bounded on both spaces, so it suffices to exclude \eqref{Eq.bad} on each parity class, after renormalization. Every weak limit in $X_\beta$ is zero, since $\mathsf Ch\to0$ in $Y_\beta$ and $\mathsf C:X_\beta\to Y_\beta$ is injective and continuous. Thus $h\rightharpoonup0$ in $X_\beta$. The identity $\eta\mathsf Ch=A_\eta h-A_0 h$ implies that $\eta\mathsf Ch\rightharpoonup0$ in $Y_\beta$. In particular $\eta h_c\to0$ since the constant component is finite dimensional. The cutoff column with value $h_c$ at the center is $o(1/|\eta|)$ in $X_\beta$, so its image by $A_\eta$ is $o(1)$ in $Y_\beta$. Subtracting this column and renormalizing, we can assume $h_c=0$.

\begin{lemma}\label{Lem.loc}
	Under \eqref{Eq.bad}, for every $a>0$ we have
	\begin{equation}\label{Eq.loc}
		\|Qh'\|_{L^2(Q>a)}+|\eta|\|h\|_{L^2(Q>a)}=o(1).
	\end{equation}
\end{lemma}

\begin{proof}
	Let $H=\psi h$ for a cutoff supported in a compact subinterval of $0<Q<\infty$. We extend $H$ by zero. Let $\mathscr H$ be the Hilbert transform with kernel $1/(\pi(Q-S))$. We have $\mathscr H\partial_Q=|D_Q|$. By the localization in the proof of \cite[Lemma 4.2]{SWZexist}, on a slightly larger interval we have
	\begin{equation}\label{Eq.compactsymbol}
		(1+\eta)H-QH'+P(Q)|D_Q|H=o_{L^2}(1),\qquad P(Q)v=\frac{\ii}{2\ol{V(Q)}^{\,2}}\mathsf Cv .
	\end{equation}
	In fact in \eqref{Eq.material}, after division by $V$, the principal integral is $(2\ii V)^{-1}\mathscr H u'$. On a compact regular arc the difference of $V(Q)/D_{QS}$ and $1/(Q-S)$ is bounded. After localization its kernel is square integrable, as are the commutator kernels for the cutoff and $1/V$. Moreover $u'-h'/V=-hV'/V^2$ tends to zero in $L^2$ there by compactness. The separated terms are compact by the same argument as in \cite[Lemma 4.2]{SWZexist}. Applying $\mathsf C$ then gives \eqref{Eq.compactsymbol}. The real symmetric matrix $P(Q_0)$ has eigenvalues $\pm1/(2|V(Q_0)|^2)$. With the coefficients frozen at $Q_0$, the symbols are
	\begin{equation}\label{Eq.frozen}
		s_\pm=1+\eta-\ii Q_0\xi\pm\frac{|\xi|}{2|V(Q_0)|^2}.
	\end{equation}
	Set $a_1=\Re(1+\eta)$, $y=Q_0\xi$. By the definition of $k_*$, $a_1\le |s_\pm|+k_*|y|$ and $|y|\le |s_\pm|+ba_1$. Thus
	\begin{equation}\label{Eq.elliptic}
		|s_\pm|\ge c_b(1+|\eta|+|Q_0\xi|).
	\end{equation}
	By Plancherel's identity, we can absorb the variation of the coefficients if the enlarged interval is sufficiently small. Outside this interval $|D_Q|H$ tends to zero in $L^2$ by separation and $\|H\|_2\to0$. A finite covering proves \eqref{Eq.loc} on compact subintervals. To treat infinity fix $M$ large. In \eqref{Eq.material} after division by $V$, the contribution of $C_{-\tau} u'$ on $Q>M$ from $S<M/2$ is compact. For $S>M/2$ the tangent kernel gives $CM^{-1}\|Su'\|_{L^2(S>M/2)}$. For the difference kernel and the contribution from the opposite arm, the square of the Hilbert-Schmidt norm from $L^2(S^2\dd S)$ to $L^2(\dd Q)$ is at most
	\[
	C\int_{M/4}^\infty |V'(s)|^2\frac{\dd s}{s}
	+C\int_M^\infty\int_{M/2}^\infty\frac{\dd S\dd Q}{S^2(Q+S)^2}=o(1)
	\]
	by the proof of \cite[Lemma 4.2]{SWZexist}. In returning to $h$ the additional terms involving $V'$ have norm bounded by $C\|Q^{1/2}V'\|_{L^2(Q>M)}$. These bounds go to zero as $M\to\infty$, uniformly in the sequence. For a fixed cutoff $\psi$ supported away from zero and equal to one near infinity, we conclude by the compact interval estimate and then $M\to\infty$ that $(1+\eta-Q\partial_Q)H=o_{L^2}(1)$ for $H=\psi h$. Use
	\[\Re\langle(1+\eta-Q\partial_Q)H,H\rangle=(3/2+\Re\eta)\|H\|_2^2.\]
	The integration by parts is justified by a cutoff at infinity, whose derivative contributes at most $C\|H\|_{L^2(Q>M)}^2$ as $M\to\infty$. Since $|\eta|\le C_b\Re\eta$, this proves $|\eta|\|H\|_2=o(1)$. We then use the equation to control $\|QH'\|_2$.
\end{proof}

Near the center we use the coordinates in \eqref{Eq.xtheta}. Multiply $w$ by a smooth cutoff which is zero for $x<l_0+1$ and one for $x>l_0+2$, where $l_0$ is sufficiently large and fixed. We still use $w$ for the extension by zero. Put $g=Dw$. In the following, the norms are taken in $L^2_\beta$ on the whole line and we use $P_{l_0} K P_{l_0}$ for $K$.

\begin{lemma}\label{Lem.reduction}
	Under \eqref{Eq.bad} we have
	\begin{align}
		z&=B_\eta\Re Lg+o(1),\label{Eq.reducedz}\\
		g&=C_\eta\big(2B_\eta\Re Lg+\mathsf C Kg\big)+o(1),\label{Eq.reducedg}\\
		B_\eta&=(D-1)(D+\eta+2)^{-1},\qquad C_\eta=D(D+\eta)^{-1}.\notag
	\end{align}
	Moreover $\liminf\|g\|_{L^2_\beta}>0$.
\end{lemma}

\begin{proof}
	We have uniform bounds for $\eta w,Dw,z$ by \eqref{Eq.bad} and $|pV|\asymp1$. By Lemma~\ref{Lem.loc} all three tend to zero in norm on each fixed left half-line. Extend $M$ boundedly to the left of $l_0$. From \eqref{Eq.endF}-\eqref{Eq.endJ} with $P=w-g$, we get
	\begin{equation}\label{Eq.beforeB}
		(D+\eta)w=2z+\mathsf C Kg+o(1),\qquad (I+(\eta+3)R)Mz=\Re Lg+o(1).
	\end{equation}
	We explain the passage to \eqref{Eq.beforeB}. Use first the equations before the cutoff on the right half-line. The terms in \eqref{Eq.endF}-\eqref{Eq.endJ} containing $\eta$ are replaced by $\eta M\ol w$ and $-\eta R(Mz)$ as in Lemma~\ref{Lem.comparison}. For any fixed $l>l_0+2$, the contribution to the $\eta$-independent terms from the part of the input cut off on $x<l+1$ tends to zero in norm by \eqref{Eq.loc} and boundedness of $A_0$. For the rest take a smooth cutoff supported in $x>l+1$ and equal to one on $x>l+2$. On $x>l$ the error has arbitrarily small norm for $l$ large by Lemma~\ref{Lem.comparison}. On $l_0<x<l$ the kernels with separated variables are compact, both for the original integral after subtraction and for the comparison operators. In the latter case this follows for $K$ by the geometric series and for $L$ by its norm convergent expansion. The same holds for $R,L$ from $y>l+1$ to the whole half-line $x<l$ by their exponentially decaying weighted kernels. Thus after first passing to the limit along the sequence and then letting $l\to\infty$ we can use the comparison formulas with error $o(1)$.

	The part involving $w$ in $P=w-g$ gives $o(1)$, since $\|w\|=O(1/|\eta|)$ and $K,L$ are bounded on the indicated spaces. Also $(M-1)\eta w,(M-1)z=o(1)$ by \eqref{Eq.loc} and $M\to1$. The primitive equation now reads
	\[-z-3Rz-\eta R(Mz)+\Re Lg=o(1).\]
	We may replace $z+3Rz$ by $Mz+3R(Mz)$ here. We cannot use this argument for $\eta R(Mz)$.

	It remains to justify the cutoff for this last term. Before the cutoff, $\eta R(Mz)$ is the negative of the primitive component $J$ of $\eta\mathsf Ch$ and hence tends weakly to zero. On compact intervals $D(\eta R(Mz))=\eta R(Mz)+\eta Mz$, where $\eta Mz$ tends strongly to zero there by \eqref{Eq.loc}. Thus $\eta R(Mz)$ tends locally uniformly to zero by compactness. For the fixed cutoff $\chi$ use $[R,\chi]=-R\chi'R$, whose contribution is bounded by $C\|\chi'\eta R(Mz)\|=o(1)$. This also gives convergence of the exponential tail to the left of the cutoff. The derivative of $\chi$ in the first equation only multiplies $w$. This proves \eqref{Eq.beforeB} on the whole line.

	The two multipliers $B_\eta,C_\eta$ have uniformly bounded norms and $\|B_\eta-C_\eta\|\le C_b/|\eta|$. Indeed, for $\lambda=-\beta+\ii\xi$ we have $|\lambda+\eta|\ge c_b(|\eta|+|\xi|)$ for large $\eta\in\Sigma_b$ and
	\[\frac{\lambda-1}{\lambda+\eta+2}-\frac{\lambda}{\lambda+\eta} =-\frac{3\lambda+\eta}{(\lambda+\eta+2)(\lambda+\eta)}.\] Invert the second equation of \eqref{Eq.beforeB} for $Mz$ and then use $(M-1)z=o(1)$. This gives \eqref{Eq.reducedz}. The first equation gives \eqref{Eq.reducedg}. If $\|g\|_{L^2_\beta}\to0$ along a subsequence, then $z,\eta w$ and $\eta R(Mz)$ also tend to zero by \eqref{Eq.reducedz} and \eqref{Eq.beforeB}. Together with \eqref{Eq.loc} this contradicts \eqref{Eq.bad}.
	\end{proof}

	We now consider $\theta$ comparable to $|\eta|$. One cannot use either limiting equation corresponding to $\theta/|\eta|\to0$ or $\theta/|\eta|\to\infty$ throughout this region. Since $\theta=\e^x$, the ratio changes by a fixed factor on an interval of length one in $x$.

	Represent a complexified plane vector by its two components $g_1,g_2$ in the coordinates which for real vectors give $g,\ol g$. For $n\ne0$ put
	\begin{align}
		c_n&=\frac{\ii n\e^x}{\eta+\ii n\e^x},\qquad
		Y_n=\begin{pmatrix}R_n U_n^{-1}g_1\\ R_{-n}U_n^{-1}g_2\end{pmatrix},\label{Eq.Yn}\\
		H_n&=\begin{pmatrix}c_n^2/n&c_n-c_n^2/n\\ c_n+c_n^2/n&-c_n^2/n\end{pmatrix},\qquad
		L_n=\operatorname{diag}(1-n,1+n).\label{Eq.Hn}
	\end{align}
	Here $U_n$ in both entries acts by multiplication by the same scalar phase. The sign change in the second resolvent has already accounted for the second component.

	\begin{lemma}\label{Lem.pair}
		For every fixed integer $n\ne0$,
		\begin{equation}\label{Eq.pair}
			Y_n=\operatorname{diag}(R_n,R_{-n})H_nY_n+o_{L^2_\beta}(1).
		\end{equation}
	\end{lemma}

	\begin{proof}
		If $f$ is bounded in $H^1_\beta$ then
		\begin{equation}\label{Eq.capprox}
			C_\eta U_n f=U_n c_n f+o_{L^2_\beta}(1).
		\end{equation}
		Indeed, applying $D+\eta$ to the difference gives $U_nD((1-c_n)f)$. Both $c_n$ and $Dc_n$ are bounded, and $(D+\eta)^{-1}$ has norm $O_b(1/|\eta|)$. The identity follows by density from the case of smooth compactly supported functions. The same estimate holds for $B_\eta$. Moreover, if $f$ is bounded in $H^1_\beta$ and tends strongly to zero in $L^2_\beta$ on every fixed left half-line, then $R_n U_{k-n}f=o_{L^2_\beta}(1)$ for $k\ne n$. For this assertion let $\chi_l$ be a translate of a smooth function vanishing to the left of zero and equal to one to the right of one. We have
		\[\ii(k-n)U_{k-n}\chi_l f =D(U_{k-n}\e^{-x}\chi_l f)-U_{k-n}D(\e^{-x}\chi_l f).\]
		Apply $R_n$ to this identity and use boundedness of $R_nD$. More precisely, using $R_nD=I-(n-1)R_n$ and $|D\chi_l|\le C$, we obtain
		\begin{equation}\label{Eq.phase.separate}
			\|R_n U_{k-n}f\|_{L^2_\beta}\le C_n\|f\|_{L^2_\beta(x<l+1)}
				+\frac{C_n\e^{-l}}{|k-n|}\|f\|_{H^1_\beta}.
		\end{equation}
		For $R_{-n}$ the same argument gives \eqref{Eq.phase.separate} with $C_{-n}$. We need this estimate only for finitely many $k$ at a time.

		First truncate the sums for $K,L$ at $0<|k|\le m$. For each such $k$, $Y_k$ is bounded in $H^1_\beta$ and tends strongly to zero on every fixed left half-line by the exponential kernels of $R_{\pm k}$. The term with phase $U_n$ in $2\Re Lg$ is $U_n(Y_{n,1}-Y_{n,2})/n$ in both components. The corresponding term in $\mathsf C Kg$ is $U_n(Y_{n,2},Y_{n,1})^t$. Thus applying \eqref{Eq.capprox} twice in \eqref{Eq.reducedg} and then $\operatorname{diag}(R_n,R_{-n})U_n^{-1}$ gives exactly the matrix in \eqref{Eq.pair}. In these applications the functions $c_kY_{k,i}$ remain bounded in $H^1_\beta$ and tend to zero on each fixed left half-line. For a fixed truncation the compression of $K$ can be dropped, with error $o(1)$ since the finitely many $Y_k$ tend to zero on $x<l_0$. To remove the truncation, use \eqref{Eq.high} on $x>l$ after removing the part of $g$ on $x<l+1$. At fixed $l$ the removed term tends to zero and the part of the output on $x<l$ tends to zero by separation. All the operators acting after the truncated sum have uniformly bounded norm for fixed $n$. Letting $l$ and then $m$ tend to infinity completes the proof.
	\end{proof}

	Write $H_n^\phi$ for the matrix in \eqref{Eq.Hn} with $c_n$ replaced by
	\[c_n^\phi(x)=(1-\ii\e^{\ii\phi-x}/n)^{-1}=c_n^0(x-\ii\phi).\]
	Here $c_n^0$ denotes the function with $\phi=0$. After the isometry $Y_n(x)\mapsto|\eta|^\beta Y_n(x+\log|\eta|)$ the coefficients in \eqref{Eq.pair} converge uniformly to those of $H_n^\phi$.

	\begin{lemma}\label{Lem.layer}
		For any $n\ne0$ and $|\phi|<\pi/2$ we have
		\begin{equation}\label{Eq.layer}
			\|Y\|_{H^1_\beta}\le C_{n,\phi}\|(D-L_n-H_n^\phi)Y\|_{L^2_\beta}.
		\end{equation}
	\end{lemma}

	\begin{proof}
		The limiting matrices at the two ends are
		\[L_n,\qquad L_n+\begin{pmatrix}1/n&1-1/n\\1+1/n&-1/n\end{pmatrix},\]
		with eigenvalues $1\pm n$ and $1\pm\sqrt{n^2-1}$, respectively. None has real part $-\beta$. For either limiting matrix $M$ the inverse of $(-\beta+\ii\xi)I-M$ has norm bounded by $C_n/(1+|\xi|)$, by continuity for bounded $\xi$ and expansion for $|\xi|$ large. Thus Plancherel's theorem gives \eqref{Eq.layer} for this constant matrix. Apply it with smooth cutoffs on each end, absorbing the difference from the limiting matrix there. The errors from differentiating the cutoffs and the remaining interval give an additional term $C_{n,\phi}\|Y\|_{L^2(-l,l)}$ on the right hand side for some $l>0$. By compactness of $H^1(-l,l)$ in $L^2(-l,l)$ it suffices to prove that the kernel is trivial.

		The matrix $L_n+H_n^0$ is holomorphic in $|\Im x|<\pi/2$ and bounded in each closed substrip. A solution on $\Im x=-\phi$ continues to the real axis, with a growth factor at most $\exp(C_{n,\phi}|\phi|)$ on vertical segments. Thus the continued solution still belongs to $L^2_\beta$ and hence to $H^1_\beta$. We may assume $\phi=0$. Since $c_{-n}^0=\ol{c_n^0}$, by interchanging the components and taking the complex conjugate we may also assume $n>0$.

		For $n=1$ the two eigenvalues at $+\infty$ are both one. The backward evolution of the limiting equation from $s$ to $x\le s$ has norm at most $C(1+s-x)\e^{x-s}$. Since $Y=O(\e^{-\beta x})$, we can integrate from $+\infty$ with source $(H_n^0(x)-H_n^0(+\infty))Y$. More precisely,
		\[\sup_{x>l}|Y(x)|\le C\sup_{x>l}|H_1^0(x)-H_1^0(+\infty)|\int_0^\infty(1+s)\e^{-s}\dd s\sup_{x>l}|Y(x)|.\]
		Choose $l$ large, so that the factor is less than one. This gives $Y=0$ there and then everywhere by uniqueness.

		If $n\ge2$, at the left end $H_n^0Y=O(\e^{(1-\beta)x})$. Integrate the first equation from $-\infty$ and the second one backwards from zero. The homogeneous solution $\e^{(1-n)x}$ of the first equation is excluded by the weight. We obtain $Y=O(\e^{(1-\beta)x})$, and substituting this estimate once more gives $Y=O(\e^{(2-\beta)x})$ at $-\infty$. Write $W=\e^{-x}Y$ and $J_0=\operatorname{diag}(1,-1)$. Then $W$ tends to zero at both ends and
		\[\frac12 D(W^*J_0W)=-n|W|^2+\Re(W^*J_0H_n^0W).\]
		For $a=\Re((c_n^0)^2)/n$, $b_1=\Im c_n^0$, the Hermitian part of $J_0H_n^0$ is
		\[
			\begin{pmatrix}a&-a+\ii b_1\\ -a-\ii b_1&a\end{pmatrix}.
		\]
		Its largest eigenvalue is $a+\sqrt{a^2+b_1^2}\le 1/2+1/\sqrt2<n$ since $|c_n^0|\le1$ and $|b_1|\le1/2$. Integrating on $\R$ gives $W=0$.
	\end{proof}

	\begin{proof}[Proof of Proposition~\ref{Prop.weak}]
		After the above translation denote by $Y_*$ the main term on the right hand side of \eqref{Eq.pair}, with $H_n^\phi$ replacing the translated matrix. Then
		\[(D-L_n-H_n^\phi)Y_*=H_n^\phi(Y_n-Y_*)=o_{L^2_\beta}(1).\]
		By \eqref{Eq.layer}, $Y_*\to0$, so $Y_n\to0$ for each fixed $n$. We did not differentiate the error in \eqref{Eq.pair}. For clarity, the two limits used in summing the harmonics are taken in the following order. First fix $m$ and $l$. For $0<|n|\le m$ the terms tend to zero by the preceding argument. In the remaining sum cut off the part of $g$ on $x<l+1$, which tends to zero in norm. For $x<l$, $y>l+1$ the square of the kernel in \eqref{Eq.tail} has integral at most
		\begin{equation}\label{Eq.tail.separated}
			C\int_{-\infty}^l\int_{l+1}^\infty\e^{-2(m+2+\beta)(y-x)}\dd y\dd x
			=\frac{C\e^{-2(m+2+\beta)}}{4(m+2+\beta)^2} .
		\end{equation}
		The same bound holds with the extra factors $1/n$ by summing absolute values on this region. Thus the separated operators are compact. The inputs converge weakly to zero by boundedness and strong convergence on fixed left half-lines. Thus for the sequence $g_j$ in the argument by contradiction, \eqref{Eq.high} gives
		\begin{equation}\label{eq:tail-order}
		 \limsup_{j\to\infty}\big(\|Kg_j\|_{L^2_\beta}+\|Lg_j\|_{L^2_\beta}\big)
		 \le C\left(\frac{1+\log m}{m}+(1+m)\e^{-l}\right).
		\end{equation}
		Let $l\to\infty$ and then $m\to\infty$. This gives $Kg_j,Lg_j\to0$. This contradicts Lemma~\ref{Lem.reduction} and proves \eqref{Eq.weak}. The index zero assertion implies surjectivity. For meromorphicity, near any parameter split off complementary subspaces to the kernel and range. Elimination of the invertible block gives a holomorphic finite square matrix. Starting from a large real parameter and using overlapping neighborhoods along paths in $\Re\eta>\beta$, its determinant cannot vanish identically. In each neighborhood the inverse is a sum of a holomorphic map and the product of holomorphic maps with the inverse of that finite matrix. Expanding these factors, each negative Laurent coefficient is a finite sum of operators factoring through a finite dimensional space. This proves the proposition.
	\end{proof}

Proposition~\ref{Prop.weak} controls a weighted integral in circulation. For the nonlinear problem we also need the relative displacement of nearby points on different turns. Two such points can be $O(Q^2)$ apart even when the intervening arc has length of order $Q$. We take a primitive of one component of the equation and compare its values at points with the same argument about the center.

For the ensuing estimates we take
\[\beta=\frac14,\qquad\mu_1=\frac7{32},\qquad\lambda=\frac5{16}.\]
Recall $X_\beta,Y_\beta,u,A,f_0,I_f$ in \eqref{Eq.weakvariables}-\eqref{Eq.Ybeta} and the norm \eqref{Eq.shortnorm}. We give the additional conditions at $0+$. At $0-$ we use reflection. In the estimates of differences we always take $0<Q,Q'<4r$, $Q'\sim Q$ and
\[d_*=|D_{QQ'}|\ge c_1 Q^2,\]
where $c_1$ is as in Lemma~\ref{Lem.chords}. The norm in $Y_*$ is the sum of the norm in $Y_\beta$, the $C^\beta$ norm of $f$ on $|Q|\ge2r$ and the least constant $C$ such that
\begin{equation}\label{Eq.Ystar}
	\|f_0\|_{\beta,Q}\le C Q^\lambda,\qquad |I_f(Q)|\le C Q^{1+\lambda},\qquad |I_f(Q)-I_f(Q')|\le C d_*Q^\lambda.
\end{equation}
The norm in $X_*$ is the sum of the norm in $X_\beta$, the $C^{1,\beta}$ norm of $h$ on $|Q|\ge2r$ and the least constant $C$ such that
\begin{align}
	\|u/Q\|_{\beta,Q}+\|u'\|_{\beta,Q}+\|A\|_{\beta,Q}+Q^2\|A'\|_{\beta,Q}&\le C Q^{\mu_1},\notag\\
	|A(Q)-A(Q')|&\le C d_* Q^{\mu_1-1}.\label{Eq.Xstar}
\end{align}
We may decrease $c_1$ without changing these spaces. In fact if $d_*<c_1 Q^2$ then $|Q-Q'|\le C Qd_*$ by \eqref{Eq.geo}. Integration of $I_f'=\Im(Vf_0)$ or $A'$ gives the corresponding difference inequality from the pointwise bounds.

For time derivatives we use the weaker norm
\begin{equation}\label{Eq.Ustar}
	\|h\|_{U_*}=\|\mathsf C h\|_{Y_\beta}+\|h\|_{C^\beta(2r\le|Q|\le6r)} +\sum_\pm\left(|h_c|+\sup_{0<Q<4r} Q^{-\mu_1}\|u/Q\|_{\beta,Q}\right),
\end{equation}
where the summands refer to the two restrictions. We have $X_*\hookrightarrow U_*$ by Lemma~\ref{Lem.index} and \eqref{Eq.Xstar}.

Let $J=\{x\in\R:1/2\le|x|\le2\}$. We denote by $X_{\rm d},Y_{\rm d},U_{\rm d}$ the spaces obtained by adding to the norms of $X_*,\mathsf C Y_*,U_*$, respectively, the following quantities
\begin{equation}\label{Eq.dyadic}
	\sup_{p\ge1}\sqrt p\,\|h(p\,\cdot)\|_{C^{1,\beta}(J)},\quad \sup_{p\ge1}\sqrt p\,\|f(p\,\cdot)\|_{C^\beta(J)},\quad \sup_{p\ge1}\sqrt p\,\|h(p\,\cdot)\|_{C^\beta(J)}.
\end{equation}
For $U_{\rm d}$ we also include $\|h\|_{C^\beta(2r\le|Q|\le2)}$. Note the conjugation in the definition of $Y_{\rm d}$. We use $A_\eta$ for the equation with right hand side in $Y_*$ and $\mathcal L_\eta$ for the equation with right hand side in $Y_{\rm d}$. Inverses below always mean restrictions of the inverse in Proposition~\ref{Prop.weak} to these right hand sides, using $\mathcal L_\eta^{-1}=A_\eta^{-1}\mathsf C$. We need no assertion that $A_\eta$ maps all of $X_*$ to $Y_*$.

\begin{proposition}\label{Prop.resolvent}
	Let $0<b<1/k_*$. For $\eta\in\Sigma_b$ with $|\eta|$ sufficiently large we have
	\begin{align}
		\|A_\eta^{-1} f\|_{X_*}+(1+|\eta|)\|A_\eta^{-1} f\|_{U_*}&\le C_b\|f\|_{Y_*},\label{Eq.strong}\\
		\|\mathcal L_\eta^{-1} f\|_{X_{\rm d}}+(1+|\eta|)\|\mathcal L_\eta^{-1} f\|_{U_{\rm d}}&\le C_b\|f\|_{Y_{\rm d}}.\label{Eq.strongd}
	\end{align}
	These inverses are meromorphic in $\Re\eta>\beta$ as operators between the indicated spaces. Their poles are among the poles in Proposition~\ref{Prop.weak}, with finite rank principal parts. On each compact subset of $\{\Re\eta>\beta\}$ avoiding the latter poles, \eqref{Eq.strong} and \eqref{Eq.strongd} hold with a constant depending on this subset.
\end{proposition}

Let $N=1+|\eta|$. We first prove estimates under the normalization
\begin{equation}\label{Eq.weak1}
	A_\eta h=f,\qquad \|h\|_{X_\beta}+N\|\mathsf C h\|_{Y_\beta}+\|f\|_{Y_*}\le1 .
\end{equation}
Here and below, the constants may depend on $b$, or on the compact set in Proposition~\ref{Prop.resolvent}.

\begin{lemma}\label{Lem.outerreg}
	For every $a>0$ we have
	\begin{equation}\label{Eq.outerreg}
		\|h\|_{C^{1,\beta}(|Q|\ge a)}+N\|h/(1+|Q|)\|_{C^\beta(|Q|\ge a)}\le C_a.
	\end{equation}
	If $\|\mathsf C f\|_{Y_{\rm d}}\le1$, the first and third quantities in \eqref{Eq.dyadic} for $h$ and $Nh$, respectively, are bounded by $C$.
\end{lemma}

\begin{proof}
	Apply $\mathsf C$ to the equation in \eqref{Eq.weak1}. On $|Q|\ge a/2$ the $C^\beta$ norm of $f$ and the $H^1$ norm of $h$ are bounded by $C_a$ by a finite covering of the intervening compact subarcs using \eqref{Eq.Ystar} and \eqref{Eq.Xbeta}. For $|Q|\ge a/2$, the terms of order one in $(\eta,\partial_Q)$ are
	\begin{equation}\label{Eq.principal}
		\eta h-Qh'+P(Q)|\partial_Q|h,\qquad P(Q)w=\frac\ii2\ol{V(Q)^{-2}w},
	\end{equation}
	where $|\partial_Q|$ is the Fourier multiplier with symbol $|\xi|$. To see this, for $S=Q+x$ and $|x|$ small use
	\[\frac1{D_{QS}^2}=\frac1{V(Q)^2x^2}+\frac{(V^{-2})'(Q)}{2x}+O_a(1).\]
	The remainder and its derivative in $Q$ for fixed $x$ are bounded by smoothness and Lemma~\ref{Lem.laurent}. In the first term we use
	\[\pv\int_\R\frac{h(Q)-h(S)}{(Q-S)^2}\dd S=\pi|\partial_Q|h(Q)\]
	after localizing $h$, which follows by integration by parts and the Hilbert transform formula. The contribution of the second term is bounded in $C^\beta$ by the $H^1$ estimate for the localized Hilbert transform and the embedding $H^1\hookrightarrow C^{1/2}$. The same conclusion holds for the remainder by translation of $h$. For the separated integral, the term containing $h(Q)$ has a bounded smooth coefficient and for the term containing $h(S)$ use the Cauchy-Schwarz inequality on the kernel and its first target derivative. Here $\|h\|_2\le C$ by \eqref{Eq.Xbeta} and $|V|\le C/Q$ near zero. Finally, commuting a smooth cutoff $\psi$ through $|\partial_Q|$ gives the kernel $(\psi(Q)-\psi(S))/(\pi(Q-S)^2)$ up to sign. Its principal part is a smooth multiple of the Hilbert transform, giving the same bound after localization.

	Fix $|Q_0|\ge a$ and divide the equation by $l=|Q_0|$. For $K>0$ the frozen operator with $K$ added has eigenvalues
	\begin{equation}\label{Eq.eigouter}
		K+\frac{\eta}l-\ii\sgn(Q_0)\xi\pm\frac{|\xi|}{2l|V(Q_0)|^2}.
	\end{equation}
	The eigenspaces have orthogonal projections since $P(Q_0)$ is real symmetric. For large parameters the moduli in \eqref{Eq.eigouter} are bounded from below by $c_b(K+N/l+|\xi|)$. Indeed, cancellation in the imaginary part would require $|\xi|\le b\Re\eta/l$ and then the negative real summand has modulus at most $k_*b\Re\eta/l$. The quantitative bound follows by homogeneity and compactness. For bounded parameters choose $K$ large depending on $a$ and the parameter bound, so that the same lower bound holds. We put $K$ times the localized solution on the right hand side.

	On the frequency interval $|\xi|\asymp2^j$, $j\ge1$, the kernel of the localized inverse has $L^1$ norm at most $C_a/(1+N/l+2^j)$. This follows by rescaling and integrating by parts twice. For the lowest block the same argument on the two half-lines gives $C_a/(1+N/l)$, including the jump of the derivative at zero. To see the resulting H\"older estimate, use a smooth dyadic partition of unity. For input $g\in C^\beta$ the $j$-th enlarged annular block has supremum norm at most $C2^{-j\beta}\|g\|_{C^\beta}$ by the zero integral of its kernel. Hence the first derivative of the $j$-th solution block, as well as the block itself multiplied by $N/l$, has the same bound. A further derivative costs at most $C2^j$. For points at distance $d<1$ sum the differences with the extra factor $\min\{2^j d,1\}$ and use the low frequency estimate. This proves that the frozen inverse maps $C^\beta$ to $C^{1,\beta}$ and to $C^\beta$ with factor $N/l$ on the left. By Plancherel's theorem we have the corresponding bounds from $L^2$ to $H^1$ and to $L^2$ with the same factor.

	Let $v$ be $h$ multiplied by a cutoff on an interval of radius $\delta<a/8$ about $Q_0$. Denote the frozen operator by $E_0$. On the whole line we can write
	\[E_0v=g+b_1v'+b_2|\partial_Q|v,\qquad \|g\|_{L^2\cap C^\beta}\le C_{a,\delta},\qquad \|b_1\|_{C^\beta}+\|b_2\|_{C^\beta}\le C_a\delta^{1-\beta}.\]
	Indeed, multiply the differences of the coefficients by a second cutoff equal to one on the interval of radius $3\delta/2$ and zero outside the interval of radius $2\delta$. This gives the bound for $b_1,b_2$ by interpolation of the supremum and Lipschitz norms. Outside the smaller of these two intervals $|\partial_Q|v$ is a separated integral bounded in $L^2$ and $C^\beta$ by $C_{a,\delta}\|v\|_2$. Its contribution to $g$ is therefore already bounded by \eqref{Eq.weak1}. The remaining terms were estimated above.

	Now $|\partial_Q|$ maps $C^{1,\beta}$ boundedly to $C^\beta$, by the same dyadic argument or by the localized Hilbert transform estimate. Taking $\delta$ small, the map $v\mapsto E_0^{-1}(b_1v'+b_2|\partial_Q|v)$ has norm less than $1/2$ both on $H^1$ and on $C^{1,\beta}$. Since $g\in L^2\cap C^\beta$, the same Neumann series converges in the two spaces, with the limits agreeing in distributions. Applying the estimate with the factor $N/l$ to the whole right hand side gives the second bound for $v$. This proves the estimates for the original $H^1$ solution. A covering by intervals of fixed radius gives \eqref{Eq.outerreg}.

	For the last assertion let $Q=px$ with $p$ large. By \eqref{Eq.dyadic} and a finite covering, $\sqrt p\, f(p\,\cdot)$ is uniformly bounded in $C^\beta(1/4\le|x|\le4)$. On $1/4<|x|<4$ we have
	\[\sqrt p\,\|h(p\,\cdot)\|_{H^1}+N\sqrt p\,\|h(p\,\cdot)\|_{L^2}\le C.\]
	The scaled curve $Z(px)/p$ equals $x+O(p^{-4})$ with any fixed number of derivatives by Lemma~\ref{Lem.laurent}. The integral operator has the extra factor $1/p$. For targets in $J$, the part over separated sources acting on $h(S)$ has scaled $C^\beta$ norm at most $Cp^{-3/2}\|h\|_2$, by integrating $|Q-S|^{-4}$ and using the same argument for one scaled derivative. The coefficient of $h(Q)$ in this part is $O(1/p)$. Apply the preceding argument to $\sqrt p\,h(px)$. The symbols now are $K+\eta-\ii x_0\xi\pm|\xi|/(2p|V(px_0)|^2)$ for $x_0\in J$. All the constants are independent of $p$. The bounded range of $p$ follows from \eqref{Eq.outerreg}.
\end{proof}

By \eqref{Eq.weak1} and the Sobolev embedding on the intervals $[Q/2,2Q]$,
\begin{equation}\label{Eq.shortweak}
	|u(Q)|\le C Q^{1+\beta},\qquad \|u'\|_{L^2_\beta(0,4r)}+\|A\|_{L^2_\beta(0,4r)}\le1.
\end{equation}
Cut off $u$ in $0<Q<r_0$ so that $u$ is unchanged for $0<Q<r_0/2$. We keep the notation $u$ for the new function and put $\nu=\Im u$. For $0<Q\ll r_0$, by \eqref{Eq.material} we have
\begin{align}
	&(1+\eta)|V|^2\ol u-Q|V|^2\ol{u'}+QV\ol{V'}(u-\ol u)\notag\\
	&\qquad+\frac V{2\pi\ii}\pv\int_0^{r_0}\left(\frac1{D_{QS}}+\frac1{\zeta(S)}\right)u'(S)\dd S=V f_*(Q).\label{Eq.shortlin}
\end{align}
Here $f_*(Q)=f_0(Q)+F(Z(Q))$, where $F$ is holomorphic and uniformly bounded in a fixed neighborhood of $c$ and $F(c)=0$. For complexified data this statement applies by linearity to the two real plane vectors separately. Indeed, first subtract the constant displacement $h_c$ on the whole sheet. Apply \eqref{Eq.material} to the localized displacement extended by zero on the other arm. The remaining displacement vanishes near the positive center. It contributes a holomorphic function of the target in the original integral. Subtracting the value at $c$ of the integral of $u'$ gives the second kernel in \eqref{Eq.shortlin}. The constants cancel by uniqueness of the constant part in $Y_\beta$ for the localized displacement, using the formula for $f_c$ following \eqref{Eq.Jpart}. More explicitly, if $h^{\rm loc}=Vu$ on $0<Q<r_0$ and is zero elsewhere, the contribution from $h-h_c-h^{\rm loc}$ near the center is
\[-\frac1{2\pi\ii}\int_\R\frac{h(S)-h_c-h^{\rm loc}(S)}{(Z(Q)-Z(S))^2}\dd S.\]
The numerator vanishes near $0+$. The integral with $Z(Q)$ replaced by an independent target is holomorphic and uniformly bounded on a fixed disc about $c$, by separation and \eqref{Eq.weak1}. The constant displacement contributes $(1+\eta)\mathsf C h_c$. Removing these terms and the constant of the localized displacement gives the asserted $f_*$. The holomorphic term satisfies \eqref{Eq.Ystar}, since a primitive of $VF(Z)$ is a holomorphic function of $Z$ vanishing to order two at $c$ and $|Z(Q)-c|\le C Q$.

Taking the primitive of the imaginary component of \eqref{Eq.shortlin}, we obtain
\begin{align}
	QA(Q)&=(2+\eta)\int_0^Q A(S)\dd S+QH(Q),\label{Eq.AH}\\
	QH(Q)&=I_{f_*}(Q)+\frac1{2\pi}\Re\int_0^{r_0}\Psi(Q,S)u'(S)\dd S,\label{Eq.Hdef}\\
	\Psi(Q,S)&=\log\left(1-\frac{\zeta(Q)}{\zeta(S)}\right)+\frac{\zeta(Q)}{\zeta(S)}.\notag
\end{align}
We continue the logarithm from $Q=0$. At $Q=S$ we separate $\log|Q-S|$ and continue the remaining part without an argument jump. In particular, its derivative gives the principal value without a point mass. In fact $\partial_Q\Psi=V(Q)(D_{QS}^{-1}+\zeta(S)^{-1})$ with this convention. The term $QV\ol{V'}(u-\ol u)$ contributes $Q(|V|^2)'\nu$, which combines with $Q|V|^2\nu'$ to give $QA'$. The following proof shows that $QH(Q)$ tends to zero. Since $QA(Q)$ tends to zero along a sequence by \eqref{Eq.shortweak}, the integration constant in \eqref{Eq.AH} is zero.

\begin{lemma}\label{Lem.primitive}
	Under \eqref{Eq.weak1}, for $Q>0$ sufficiently small we have
	\begin{align}
		|A(Q)|+|H(Q)|&\le C Q^\beta,\label{Eq.Apoint}\\
		\|u'\|_{\beta,Q}+N\|u/Q\|_{\beta,Q}+Q^2\|A'\|_{\beta,Q}&\le C Q^\beta L_Q.\label{Eq.ppoint}
	\end{align}
\end{lemma}

\begin{proof}
	For $S>C_0Q$ with $C_0$ sufficiently large, $|\Psi|\le C Q^2/S^2$. For $S<Q/C_0$, the last term in $\Psi$ is bounded by $CQ/S$ and the real part of the logarithm is bounded by $C(1+\log(Q/S))$. On $Q/C_0\le S\le C_0Q$ the $L^2(\dd S)$ norm of the real part is at most $C\sqrt Q$ by the lower bound $|D_{QS}|\ge a_0|Q-S|$. By the Cauchy-Schwarz inequality and \eqref{Eq.shortweak} the integrals with these bounds are at most $C Q^{1+\beta}$. For example, the large source bound is
	\[CQ^2\left(\int_{C_0Q}^{r_0} S^{2\beta-3}\dd S\right)^{1/2}\|u'\|_{L^2_\beta(0,r_0)}\le C Q^{1+\beta}.\]

	For $S\le C_0Q$ let $\phi$ be a continuous argument of $\zeta$. We claim
	\begin{equation}\label{Eq.arglog}
		\Im\log(1-\zeta(Q)/\zeta(S))=\mathbf1_{\{S<Q\}}(\phi(Q)-\phi(S))+O(1).
	\end{equation}
	For $Y_0$ in \eqref{Eq.clock} this follows by factoring out the term of larger modulus. On crossing the diagonal the two arguments so obtained differ by a bounded correction fixed by the convention for $\log|Q-S|$. For $Y$ the difference of the two logarithms is a sum of the logarithm of the chord quotient in \eqref{Eq.coregraph} and a logarithm of the quotient of the radii with their phases. They have bounded continuous branches, by \eqref{Eq.coregraph} and \eqref{Eq.corelimits}. The unbounded term in \eqref{Eq.arglog} is paired only with $\nu'$. Integrating by parts we have
	\[\left|\int_0^Q(\phi(Q)-\phi(S))\nu'(S)\dd S\right|\le C\int_0^Q S^{-2}|\nu(S)|\dd S\le C\int_0^Q |A(S)|\dd S\le C Q^{1+\beta}.\]
	Here $|\phi'|\le C S^{-2}$, $|\phi(S)|\le C/S$ and the boundary term at zero vanishes by \eqref{Eq.shortweak}. Together with \eqref{Eq.Ystar}, since $\lambda>\beta$, this proves the bound for $H$. These estimates justify \eqref{Eq.Hdef} also in distributions. Indeed, truncate at $S=\epsilon$ near zero and work on a compact interval of targets. The tails tend uniformly to zero in the real integral defining the primitive by the preceding integration by parts. In the differentiated integral the tails tend uniformly to zero by $\int_0^\epsilon |u'|/S\dd S\le C\epsilon^\beta$. The diagonal logarithm is locally integrable and differentiates to the principal value by our branch convention.

	For a fixed small $l>0$, solve \eqref{Eq.AH} for $\int_0^Q A$ backwards from $l$. We get
	\begin{equation}\label{Eq.Avol}
		A(Q)=H(Q)+(Q/l)^{1+\eta}(A(l)-H(l))-(2+\eta)\int_Q^l (Q/S)^{1+\eta}H(S)\frac{\dd S}S .
	\end{equation}
	The boundary value is bounded by Lemma~\ref{Lem.outerreg}. In particular the factor $2+\eta$ does not lead to a loss, since
	\begin{equation}\label{eq:primitive-transport}
	 |2+\eta|\int_Q^l(Q/S)^{1+\Re\eta}S^\beta\frac{\dd S}{S}
	 \le \frac{2+|\eta|}{1+\Re\eta-\beta}Q^\beta\le C Q^\beta .
	\end{equation}
	This gives \eqref{Eq.Apoint}.

	On the short interval $Q+Q^3[-8,8]$, the $L^2$ norm of $u'(Q+Q^3\,\cdot)$ is bounded by $C Q^{\beta-1}$ by \eqref{Eq.shortweak}. Thus the $1/2$-H\"older seminorm of $u(Q+Q^3\,\cdot)$ is at most $C Q^{2+\beta}$. Together with $|\nu|=|A|/|V|^2$ and \eqref{Eq.Apoint} this gives
	\begin{equation}\label{Eq.nushort}
		\|u\|_{\beta,Q}\le C Q^{1+\beta},\qquad \|\nu\|_{\beta,Q}\le C Q^{2+\beta}.
	\end{equation}
	Write \eqref{Eq.shortlin} as
	\begin{equation}\label{Eq.transport}
		u'-(1+\eta)u/Q=G.
	\end{equation}
	More explicitly,
	\[\mathsf C G=\frac{\ol{V'}}{\ol V}(u-\ol u)+\frac1{Q\ol V}\left(\frac1{2\pi\ii}\pv\int_0^{r_0} \left(\frac1{D_{QS}}+\frac1{\zeta(S)}\right)u'(S)\dd S-f_*(Q)\right).\]
	We show that
	\begin{equation}\label{Eq.Gshort}
		\|G\|_{\beta,Q}\le C Q^\beta L_Q+C Q\|u'(Q+Q^3\,\cdot)\|_{C^\beta([-6,6])}.
	\end{equation}
	Indeed, the local product involving $V'$ satisfies the first bound by \eqref{Eq.geoV} and \eqref{Eq.nushort}. In the integral outside the short interval, for $S\sim Q$ the Cauchy-Schwarz inequality and \eqref{Eq.geo} give
	\[\|u'\|_{L^2(S\sim Q)}(C L_Q/Q)^{1/2}\le C Q^\beta\sqrt{L_Q}.\]
	For a derivative in the scaled target variable the new kernel is bounded by $C Q^2/|D_{QS}|^2\le C/|D_{QS}|$ there. The small and large sources are estimated in the same way with $C/S$ and $CQ/S^2$, respectively, using the subtraction in the kernel for large $S$. On the short interval $\dd S=Q^3\dd y$ and $D_{Q+Q^3x,Q+Q^3y}=Q^2(W(x)-W(y))$ for $W$ in the proof of Lemma~\ref{Lem.V}. The Cauchy operator thus has a factor $Q$. The subtracted kernel there has an additional factor of order $Q$ and is independent of the target. Since $1/(Q\ol V)$ has bounded scaled $C^\beta$ norm, Lemma~\ref{Lem.Cauchy} gives \eqref{Eq.Gshort}.

	To justify this estimate before knowing the H\"older regularity of $u'$, first fix $\eta$. Multiply \eqref{Eq.transport} in the scaled variable by an interior cutoff $\chi$ equal to one on $[-1,1]$ and supported on $[-2,2]$. Commute $\chi$ through the local Cauchy integral over $[-6,6]$. By Lemma~\ref{Lem.Cauchy} the commutator is bounded in $C^\beta$ on $[-4,4]$ by $C Q\|u'(Q+Q^3\,\cdot)\|_2\le C Q^\beta$. A second cutoff supported in $[-4,4]$ and equal to one on $\supp\chi$ keeps the target in the interior. Thus the equation for $\chi u'(Q+Q^3\,\cdot)$ is the identity minus an operator of norm $O(Q)$ in both $C^\beta$ and $L^2$. For the latter estimate subtract the tangent kernel from the Cauchy kernel and use the integrable bound $C|x-y|^{\beta-1}$. The other terms are bounded by $C N Q^\beta L_Q$ in both norms, using \eqref{Eq.nushort} for the term $(1+\eta)u/Q$. The same iteration in the two spaces gives
	\begin{equation}\label{Eq.nonuniform}
		\|u'\|_{\beta,Q}\le CN Q^\beta L_Q .
	\end{equation}

	For large $N$ write $w=u/Q$. Since $Qw'-\eta w=G$, we have
	\[w(Q)=(Q/l)^\eta w(l)-\int_0^{\log(l/Q)}\e^{-\eta y}G(Q\e^y)\dd y.\]
	Extend $G$ from $l$ to $2l$ with a smooth cutoff, using its uniform $C^\beta$ bound there by Lemma~\ref{Lem.outerreg}. Replacing the upper limit by $\infty$ changes the coefficient of $(Q/l)^\eta$ by at most $C_l/N$. The homogeneous term times $N$ is bounded by $C_l Q^\beta$ in the norm \eqref{Eq.shortnorm} for $Q<l/2$, by differentiating once and using $\Re\eta\ge c_bN$. A displacement $Q^3 x$ becomes $Q^3\e^y x$ in the integral. Since $Q^3\e^y\le(Q\e^y)^3$ for $y\ge0$, by \eqref{Eq.Gshort}, \eqref{Eq.transport} and $N/(\Re\eta-\beta)\le C_b$ we get
	\[\sup_{Q<l/2}\frac{\|u'\|_{\beta,Q}+N\|w\|_{\beta,Q}}{Q^\beta L_Q} \le C_l+C l\sup_{Q<l/2}\frac{\|u'\|_{\beta,Q}}{Q^\beta L_Q}.\]
	In this estimate we used $(Q\e^y)^\beta L_{Q\e^y}\le Q^\beta L_Q\e^{\beta y}$ for $Q\e^y<2l<1$. The norm on $[-6,6]$ in \eqref{Eq.Gshort} can be estimated by a fixed number of neighboring short norms. Those with centers at least $l/2$ are bounded by Lemma~\ref{Lem.outerreg} and included in $C_l$. Thus the coefficient $C$ of $l$ is independent of $l$. The supremum on the right is finite by \eqref{Eq.nonuniform}. Taking $l$ small gives the desired uniform estimate. For bounded $N$, \eqref{Eq.nonuniform} and \eqref{Eq.nushort} already suffice. Finally,
	\[Q^2\|A'\|_{\beta,Q}\le C Q^2\left(Q^{-4}L_Q\|\nu\|_{\beta,Q}+Q^{-2}\|u'\|_{\beta,Q}\right)\]
	by \eqref{Eq.geoV}. This proves \eqref{Eq.ppoint}.
\end{proof}

\begin{lemma}\label{Lem.twoturn}
	For $Q'\sim Q$ and $d_*=|D_{QQ'}|\ge c_1Q^2$, under \eqref{Eq.weak1} we have
	\begin{equation}\label{Eq.twoturn}
		|A(Q)-A(Q')|\le C d_* Q^{\beta-1} L_Q^2.
	\end{equation}
\end{lemma}

\begin{proof}
	We first prove \eqref{Eq.twoturn} with $H$ in place of $A$. Integrating by parts in $S$ in the imaginary part of the kernel, we have
	\begin{equation}\label{Eq.splitpsi}
		\Re\int\Psi u'\dd S=\int\Re\Psi\Re u'\dd S+\Im\pv\int\frac{\zeta(Q)^2 V(S)\nu(S)}{\zeta(S)^2(\zeta(S)-\zeta(Q))}\dd S .
	\end{equation}
	Here $\partial_S\Psi=\zeta(Q)^2 V(S)/(\zeta(S)^2(\zeta(S)-\zeta(Q)))$. There is no jump of the argument in \eqref{Eq.splitpsi} by our choice at the diagonal. To see this also when varying $S$, subtract $\log|Q-S|$ on a small square about the diagonal. The remaining logarithm is a continuous branch on this square, since the quotient of the chord by $Q-S$ is nonzero there. At zero the boundary term vanishes by \eqref{Eq.nushort} and \eqref{Eq.arglog}. The upper endpoint contributes nothing since $u$ was cut off there.

	For $S<Q/C_0$, the differences of the two kernels multiplying $\Re u'$ and $V\nu$ in \eqref{Eq.splitpsi} are bounded by $C d_*/S$ and $C d_*/S^2$, respectively. For $S>C_0Q$ they are bounded by $C d_*Q/S^2$ and $C d_*Q/S^3$. For example, the second kernel is $z^2/(w^2(w-z))$ with $z=\zeta(Q)$ and $w=\zeta(S)$. Subtract the two fractions using $z^2/(w-z)=-z-w+w^2/(w-z)$ for small $S$, and the original expression for large $S$. Since $|V\nu|\le C S^{1+\beta}$ and $|u'|\le C S^\beta L_S$, integration gives at most $C d_*Q^\beta L_Q$. For the comparable sources remove short intervals of lengths $2b_0Q^3$ about both targets, with $b_0$ so small that each image has diameter less than $c_1Q^2/4$. Outside these intervals the difference of the real logarithms is bounded by $d_*(|D_{QS}|^{-1}+|D_{Q'S}|^{-1})$. The second kernel difference is bounded by
	\[C d_*\left(\frac1{|D_{QS}||D_{Q'S}|}+\frac1{Q|D_{QS}|}+\frac1{Q|D_{Q'S}|}\right).\]
	The linear term in $\Re\Psi$ has difference bounded by $C d_*/Q$. By \eqref{Eq.geo}, \eqref{Eq.ppoint} and \eqref{Eq.nushort}, we obtain the same integral bound. Indeed the product of inverse chords has integral at most $C Q^{-1}L_Q$ by the Cauchy-Schwarz inequality. The estimates in \eqref{Eq.geo} extend to fixed enlargements of the comparable range by the lower bound of the chords. On a short interval the real logarithm term is bounded in integral by $C Q^{3+\beta}L_Q^2$. In the principal value term the Cauchy operator gives a factor $Q$ on scaling and $\|V\nu\|_{\beta,Q}\le C Q^{1+\beta}$. Thus the integral is bounded by $C Q^{2+\beta}$. The integral over this short interval for the other target satisfies the same bound by separation. It follows from \eqref{Eq.Ystar} and \eqref{Eq.Hdef} that
	\[|QH(Q)-Q'H(Q')|\le C d_* Q^\beta L_Q^2.\]
	This proves the required bound for $H$ by $|Q-Q'|\le C d_*$ and \eqref{Eq.Apoint}. For bounded $\eta$, \eqref{Eq.twoturn} now follows directly from \eqref{Eq.AH}.

	For large $|\eta|$ we compare the integrals in \eqref{Eq.Avol} at two consecutive intersections of a ray from $c$ with the sheet. In fact, with the argument $\phi$ used in \eqref{Eq.arglog}, we have
	\[\phi'=-\frac{\Im(\zeta\ol V)}{|\zeta|^2},\qquad \lim_{Q\to0+}\Im(\zeta\ol V)=a^2 B>0.\]
	Define $T(S)>S$ by $\phi(T(S))=\phi(S)-2\pi$. We claim
	\begin{equation}\label{Eq.turnmap}
		T(S)-S\asymp S^2,\qquad |\zeta(T(S))-\zeta(S)|\asymp S^2,\qquad T'(S)=1+O(S L_S).
	\end{equation}
	The first estimate follows by integrating $\phi'$. To prove the upper bound of the chord, first take $S_1>S$ defined by $\theta(S_1)=\theta(S)-2\pi$. By \eqref{Eq.coregraph}, $|D_{SS_1}|\le C S^2$. Dividing by $|\zeta(S)|\asymp S$, we see that the distance of $\phi(S_1)-\phi(S)$ from $2\pi\Z$ is $O(S)$. Since $\phi-\theta$ has a limit and $\theta(S_1)-\theta(S)=-2\pi$, the relevant multiple is $-2\pi$. Thus $|T(S)-S_1|\le C S^3$ and $|D_{S_1T(S)}|\le C S^2$. The lower bound follows from Lemma~\ref{Lem.chords}. Decreasing $c_1$ if necessary, \eqref{Eq.geoV} gives $|SV(S)-T(S)V(T(S))|\le C S L_S$. Substitution in $T'(S)=\phi'(S)/\phi'(T(S))$ proves \eqref{Eq.turnmap}.

	Change the variable in the integral for $A(T(Q))$ in \eqref{Eq.Avol} to $T(S)$. By \eqref{Eq.turnmap},
	\[\frac{ST'(S)}{T(S)}=1+O(SL_S),\qquad \left|\log\frac{T(S)}{T(Q)}-\log\frac SQ\right|\le C S L_S\log(S/Q).\]
	Both logarithms are at least $\frac12\log(S/Q)$. For $Q<l/2$ the change in the upper endpoint at $l$ and the homogeneous terms contribute at most $C_l Q^{1+\beta}$. For the other terms use the difference bound already obtained for $H$, and integrate the derivative of the exponential on the segment between the two logarithms. Including the factor $2+\eta$, the bound is
	\[C N\int_Q^l (Q/S)^{c_bN} S^{1+\beta}L_S^2(1+N\log(S/Q))\frac{\dd S}S\le C Q^{1+\beta}L_Q^2.\]
	Indeed, set $y=N\log(S/Q)$ and use $L_S\le L_Q$. For $N\ge2(1+\beta)/c_b$ the integral, including the factor $N$, is bounded by
	\[
	 C Q^{1+\beta} L_Q^2\int_0^\infty (1+y)\e^{-c_b y/2}\dd y .
	\]
	Consequently $|A(T(Q))-A(Q)|\le C Q^{1+\beta}L_Q^2$.

	For arbitrary $Q'\sim Q$ choose an integer $k$ nearest to $(\phi(Q)-\phi(Q'))/(2\pi)$ and put $\widehat Q=T^k(Q)$, using the inverse for negative $k$. All intermediate circulation values are comparable to $Q$, since the complete turns between the targets stay in the interval with those endpoints and at most one additional turn is needed. We have $|k|\le C(1+d_*/Q^2)$ by \eqref{Eq.turnmap} and $|Q-Q'|\le C d_*$. Consequently $|D_{Q\widehat Q}|\le C |k|Q^2\le C d_*$ and the remaining arc from $\widehat Q$ to $Q'$ has angular size at most $\pi$. The chord of the last arc has length at most $C d_*$, so its angular size is at most $C d_*/Q$ and its length in the circulation variable is at most $C Q d_*$. By the estimate of $A'$ in \eqref{Eq.ppoint} the contribution of this arc is at most $C d_* Q^{\beta-1} L_Q$. Summing up gives \eqref{Eq.twoturn}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{Prop.resolvent}]
	Proposition~\ref{Prop.weak} gives \eqref{Eq.weak1} uniformly for $\|f\|_{Y_*}\le1$ at large parameters. It also gives a bound on each compact set avoiding the poles. Now Lemmas~\ref{Lem.outerreg}, \ref{Lem.primitive} and \ref{Lem.twoturn} give both estimates since $\mu_1<\beta$. To see the meromorphic dependence in these norms, take a circle about any parameter in $\Re\eta>\beta$ enclosing no other pole and avoiding poles on the circle. Form the Laurent coefficients first in the weak norms of Proposition~\ref{Prop.weak}. The closed balls for the stronger norms are closed under convergence in the weak norms, by compactness on every closed subarc away from the centers and passage to the limit in the inequalities for point values and difference quotients. Approximation by Riemann sums transfers the Cauchy estimates to the stronger norms. Indeed, for a circle of radius $r_0$ with the inverse bounded by $M_0$ in one of the strong operator norms, the coefficient of degree $j$ has norm at most $M_0r_0^{-j}$ by applying this argument to each fixed right hand side. The coefficients below the weak principal part vanish and the negative coefficients have finite rank by the injective embeddings. The resulting series converges in the strong operator norm on each smaller punctured disc and agrees with the weak inverse. This finishes the proof.
\end{proof}
\begin{proof}[Proof of Proposition~\ref{Prop.road.linear}]
Proposition~\ref{Prop.weak} gives meromorphicity and the bound on the poles at large modulus. Fix $1<m<b$ and take a closed interval of positive length
\[
 I\subset (1/4,\min\{\alpha,1/2\}).
\]
For $\eta_0\in I$ all the poles in the closed sectors between the rays belong to a fixed compact subset of $\Re\eta>1/4$. Hence only finitely many poles need to be considered. The only value excluded by a pole $\eta_j$ is $\Re\eta_j-|\Im\eta_j|/m$. Fix $\eta_0$ outside this finite set. Every pole strictly inside the sector satisfies $\Re\eta_j-|\Im\eta_j|/m>\eta_0$. Thus we may take $\vartheta$ strictly between $\eta_0$ and the least of $\alpha,1/2$ and these finitely many numbers for the interior poles.
\end{proof}


\section{Continuation of an admissible vortex sheet}\label{Sec.rollup}
\subsection{Variation of the enclosed area and evolution in logarithmic time}\label{Sub.1243}

The variable $Q$ is circulation divided by time for the profile. A tangential displacement measured at fixed $Q$ can exceed the distance between consecutive turns. In addition, when taking a primitive of the nonlinear equation we need an extra power of $Q$ in the term containing $t\partial_t h$. The following change of circulation treats both terms.

Recall the notation $V=Z'$, $D_{QS}=Z(Q)-Z(S)$. We use the spaces $X_*,Y_*,U_*$ in \eqref{Eq.Ystar}-\eqref{Eq.Ustar} and the operator $A_\eta$ in \eqref{Eq.pencil}. In particular, $\beta=1/4$ is the local H\"older exponent, $\mu_1=7/32$, and $\lambda=5/16$. Put $\mu=3/16$, so that
\[\mu<\mu_1<\beta<\lambda<2\mu<1.\]
All the formulae below are first written for plane vectors. For complex time we use their complexifications. In particular, $\ol h=\mathsf C h$ is complex linear with respect to the complex time parameter.

Let $r>0$ be as in the definition of the spaces, decreasing it if necessary, and let $\chi$ be a smooth even function equal to $1$ for $|Q|\le r$ and $0$ for $|Q|\ge 2r$. On the positive half-line recall
\begin{equation}\label{Eq.pos.d}
	\zeta=Z-c,\qquad d_Z=\Im(\zeta\ol V),\qquad h=h_c+Vu,\qquad A=|V|^2\Im u.
\end{equation}
It follows from Definition~\ref{Def.profile} that $d_Z\to1/(2\pi)$ as $Q\to0+$. We take $r$ small enough so that $d_Z\ge1/(4\pi)$ on $(0,4r)$. Put
\begin{align}
	\lambda_1&=\frac{A}{d_Z},\qquad \lambda_2=\sqrt{1+2\lambda_1}-1,\qquad g=\chi\left(\Re\left(\frac{\zeta}{V}\right)\lambda_1-\Re u\right),\label{Eq.pos.gauge}\\
	Y&=h+Vg+\chi\zeta(\lambda_2-\lambda_1),\qquad W=Z+Y,\qquad \Lambda=Q+g.\label{Eq.pos.displ}
\end{align}
Outside the support of $\chi$ we simply take $g=0$, $Y=h$. We use the same definition on the negative half-line by changing the signs of $Q,Z,h,g,Y$. In particular, the constants $h_c$ on the two half-lines are independent. We do not assume that the perturbation is odd.

Since $\Im(\zeta/V)=d_Z/|V|^2$, for $0<Q<r$ we have
\begin{equation}\label{Eq.pos.radial}
	Y=h_c+y,\qquad y=\zeta\lambda_2,\qquad W=c+h_c+\zeta(1+\lambda_2).
\end{equation}
We write $y_1=\zeta\lambda_1$ and $y_2=y-y_1$. Here $Y$ denotes the displacement, and we will write $Z(\Gamma(p))$ for the function in \eqref{Eq.clock}. We denote by a dot the derivative in the direction $k$, where $k$ will be $t\partial_t h$ at fixed $Q$. In particular $\dot h=k$. We use the norm in \eqref{Eq.shortnorm}.

\begin{lemma}\label{Lem.pos.chord}
	Let $\|h\|_{X_*}$ be sufficiently small and $k\in U_*$. For $0<Q<r$ we have
	\begin{align}
		\|g/Q\|_{\beta,Q}+\|g'\|_{\beta,Q}&\le C\|h\|_{X_*}Q^\mu,\label{Eq.pos.gchord}\\
		\|y_j/Q\|_{\beta,Q}+\|y_j'/V\|_{\beta,Q}&\le C\|h\|_{X_*}^jQ^{j\mu},\qquad j=1,2,\label{Eq.pos.ychord}\\
		|y_j(Q)-y_j(S)|&\le C\|h\|_{X_*}^jQ^{j\mu}|D_{QS}|,\qquad 0<S<Q,\quad j=1,2.\label{Eq.pos.diffchord}
	\end{align}
	Moreover,
	\begin{equation}\label{Eq.pos.area}
		\|\dot g/Q\|_{\beta,Q}+\|\dot y\|_{\beta,Q}\le C\|k\|_{U_*}Q^\mu,\qquad \Im(W'\ol{\dot y})=-\dot A.
	\end{equation}
	The maps in \eqref{Eq.pos.gauge} and \eqref{Eq.pos.displ} are real analytic with respect to the above norms and the usual $C^{1,\beta}$ norm away from the centers.
\end{lemma}

\begin{proof}
	Write $L_Q=1+|\log Q|$. By \eqref{Eq.geoV} and $|\zeta|\le CQ$ we have
	\begin{equation*}
		\|d_Z'\|_{\beta,Q}\le CQ^{-2}L_Q,\qquad \|\zeta/V\|_{\beta,Q}\le CQ^2,\qquad \|(\zeta/V)'\|_{\beta,Q}\le CL_Q.
	\end{equation*}
	For $S\in[Q/2,Q]$, $|D_{QS}|\ge c_1Q^2$, again by \eqref{Eq.geoV} we have
	\[|d_Z(Q)-d_Z(S)|\le C Q^{-1}L_Q |D_{QS}|.\]
	In fact, in estimating $\zeta(S)(\ol V(Q)-\ol V(S))$, we use $|Q-S|\le C|D_{QS}|$. It follows from the definition of $X_*$ that
	\begin{align*}
		\|\lambda_1\|_{\beta,Q}+Q^2\|\lambda_1'\|_{\beta,Q}&\le C\|h\|_{X_*} Q^{\mu_1}L_Q,\\
		|\lambda_1(Q)-\lambda_1(S)|&\le C\|h\|_{X_*} Q^{\mu_1-1}L_Q |D_{QS}|.
	\end{align*}
	In the estimate of $\|\lambda_1\|_{\beta,Q}$ alone we can omit $L_Q$ by \eqref{Eq.Xstar} and the lower bound on $d_Z$. Since $\lambda_2-\lambda_1$ vanishes to the second order in $\lambda_1$, the same estimates hold for $\lambda_2-\lambda_1$ with an additional factor $C\|h\|_{X_*}Q^{\mu_1}$. Plugging these estimates into \eqref{Eq.pos.gauge} and \eqref{Eq.pos.radial}, we obtain \eqref{Eq.pos.gchord}, \eqref{Eq.pos.ychord} and \eqref{Eq.pos.diffchord} in the above range, where we have used $Q^{\mu_1}L_Q\le C Q^\mu$. For $|D_{QS}|<c_1Q^2$ we have $|Q-S|\le CQ|D_{QS}|$ by \eqref{Eq.geo}. Thus \eqref{Eq.pos.diffchord} follows from \eqref{Eq.pos.ychord}. For $S<Q/2$ we use $|D_{QS}|\ge cQ$.

	By the definition of $U_*$, $\|(\dot u/Q)\|_{\beta,Q}\le C\|k\|_{U_*}Q^{\mu_1}$. Hence $\|\dot A\|_{\beta,Q}\le C\|k\|_{U_*}Q^{\mu_1-1}$. This gives the first estimate in \eqref{Eq.pos.area}. To prove the second one, by \eqref{Eq.pos.radial} we compute
	\[\Im(W'\ol{\dot y})=(1+\lambda_2)\dot\lambda_2\Im(V\ol\zeta)=-d_Z(1+\lambda_2)\dot\lambda_2=-\dot A,\]
	where we have used $\lambda_2+\lambda_2^2/2=A/d_Z$. All the estimates hold in a small complex ball by expanding the square root at $1$. This also gives the analyticity.
\end{proof}

Define
\begin{align}
	\mathscr B(W,\Lambda)(Q)&=\frac1{2\pi\ii}\pv\int_\R\frac{1+g'(S)}{W(Q)-W(S)}\dd S,\qquad \mathscr B_0=\mathscr B(Z,\id),\label{Eq.pos.B}\\
	\mathscr P(W,\Lambda)&=\ol{W+\dot W}-(Q+g+\dot g)\frac{\ol{W'}}{1+g'},\qquad E=\mathscr P(W,\Lambda)-\mathscr B(W,\Lambda)-F(W).\label{Eq.pos.P}
\end{align}
In \eqref{Eq.pos.B} the principal value at infinity is taken by pairing $S$ and $-S$. The given field $F$ is holomorphic on two fixed disjoint discs about the two centers and is allowed to depend on the time. For now the equation containing $F$ is considered only on the parts of the two arms lying in the concentric discs of half the radii. We take $r$ smaller if necessary. If $\gamma=t\Lambda(t,Q)$ and $z(t,\gamma)=tW(t,Q)$, then
\[\ol{\partial_t z(t,\gamma)}=\mathscr P(W,\Lambda)(t,Q).\]
For fixed $Q\ne0$, changing variables in the integral in \eqref{Eq.pos.B} preserves the principal value, since $\Lambda'\ge1/2$ and the ratio of the lengths of the two deleted intervals tends to $1$.

For the positive arm let
\begin{equation}\label{Eq.pos.bc}
	b_c=\frac1{2\pi\ii}\int_\R\left(\frac{1+g'(S)}{c+h_c-W(S)}-\frac1{c-Z(S)}\right)\dd S,\quad E_c=\ol{h_c+k_c}-b_c-F(c+h_c).
\end{equation}
The integral in \eqref{Eq.pos.bc} is absolutely convergent. In fact, the difference of the two kernels is bounded by $C\|h\|_{X_*} S^{\mu-1}$ near $S=0+$ and by $C\|h\|_{X_*}(1+|S|)^{-2}$ at infinity. The field $\mathscr B_0$ itself need not have a limit as $Q\to0+$. Define $E_c$ similarly for the negative arm. We introduce
\begin{equation}\label{Eq.pos.normal}
	\mathscr R=E+\chi(Q)\frac{Y'}V(E-E_c).
\end{equation}
The reason for introducing the second term in \eqref{Eq.pos.normal} is that $V(\mathscr R-E_c)=W'(E-E_c)$ for $0<|Q|<r$. This allows us to use the last identity in \eqref{Eq.pos.area}.

\begin{proposition}\label{Prop.pos.residual}
	Let $F=0$, and let $h\in X_{\rm d}$, $k\in U_{\rm d}$ have sufficiently small norms. On every fixed bounded interval, with the norms restricted to that interval, we have
	\begin{equation}\label{Eq.pos.analytic}
		\mathscr R=A_0h+\ol k+\mathcal N(h,k),\qquad \mathcal N(0,0)=0,\qquad D\mathcal N(0,0)=0.
	\end{equation}
	Here $\mathcal N$ is real analytic with values in $Y_*$. If the additional term $F$ is present near the centers, then on these neighborhoods the additional contribution to $\mathscr R$ is real analytic with values in $Y_*$ as a function of $h,F$, where for $F$ we take the supremum norm on the two discs. Moreover $\mathscr R=0$ is equivalent to $E=0$ on a neighborhood of each center.
\end{proposition}

We emphasize that the stronger norm in Proposition~\ref{Prop.pos.residual} is asserted only for the nonlinear part. The term $A_0h+\ol k$ need only belong to $Y_\beta$. We will use the proposition on a bounded interval whose length is fixed before we choose the existence time.

\begin{proof}[Proof of Proposition~\ref{Prop.pos.residual}. The local H\"older estimates]
	In the proof we use $[\,\cdot\,]_{\ge j}$ for the sum of terms of degree at least $j$ in $h,k$. Write $\epsilon=\|h\|_{X_{\rm d}}+\|k\|_{U_{\rm d}}$. Let $F=0$. We first compute the linear part. At fixed $\Lambda$ the variation of $W$ is $Y_{\rm lin}-Vg=h$. The variation obtained by changing the target from $\Lambda$ to $Q$ is $g$ times the derivative of the residual at $Z$, which vanishes by \eqref{Eq.profile}. More explicitly, the variation of $\mathscr B(W,\Lambda)$ is
	\begin{align*}
		&\frac1{2\pi\ii}\pv\int_\R\left(\frac{g'(S)}{D_{QS}}-\frac{h(Q)-h(S)+V(Q)g(Q)-V(S)g(S)}{D_{QS}^2}\right)\dd S\\
		&=g(Q)\mathscr B_0'(Q)-\frac1{2\pi\ii}\pv\int_\R\frac{h(Q)-h(S)}{D_{QS}^2}\dd S.
	\end{align*}
	This follows by integration by parts on the truncated intervals. At $S=0$ the boundary terms vanish by \eqref{Eq.pos.gchord}. At $S=Q$ the two singular endpoint terms combine with the derivative of the moving endpoints in $\mathscr B_0'$. Equivalently, one can write $g(S)=(g(S)-g(Q))+g(Q)$ near $Q$ before integrating by parts. The variation of $\mathscr P$ is $\ol{h+k-Qh'}+g(\ol{Z-QV})'$. This proves the linear part of \eqref{Eq.pos.analytic}.

	By Lemma~\ref{Lem.pos.chord} and the separation of the two arms,
	\begin{equation}\label{Eq.pos.ratio}
		H(Q,S)=\frac{Y(Q)-Y(S)}{D_{QS}},\qquad \sup_{Q\ne S}|H(Q,S)|\le C\epsilon.
	\end{equation}
	We take $C\epsilon<1/2$. Thus
	\begin{equation}\label{Eq.pos.dB}
		\mathscr B(W,\Lambda)-\mathscr B_0=\frac1{2\pi\ii}\pv\int_\R\left(\frac{1+g'(S)}{1+H(Q,S)}-1\right)\frac{\dd S}{D_{QS}}.
	\end{equation}
	For $j=1,2$ we claim that
	\begin{equation}\label{Eq.pos.dBc}
		\left\|[\mathscr B(W,\Lambda)-\mathscr B_0-b_c]_{\ge j}\right\|_{\beta,Q}\le C\epsilon^j Q^{j\mu},\qquad 0<Q<r.
	\end{equation}

	Fix a large $C_0$. In $0<S<C_0 Q$ we first consider $|S-Q|\le4Q^3$. Use $\widetilde Q=Q+Q^3 x$, $S=Q+Q^3 y$ with $|x|\le1$, $|y|\le4$. The curve $(Z(Q+Q^3 y)-Z(Q))/Q^2$ has uniformly bounded $C^{1,\beta}$ norm and a uniform lower bound for the chord quotient by \eqref{Eq.geo} and \eqref{Eq.geoV}. The perturbation in this norm is bounded by $C\epsilon Q^\mu$ after subtracting its value at $y=0$. Its quadratic part is bounded by $C\epsilon^2Q^{2\mu}$. The density changes by $O(\epsilon Q^\mu)$ in $C^\beta$. The rescaled integral has a factor $Q$. Applying Lemma~\ref{Lem.Cauchy} and its Taylor estimate gives a bound $C\epsilon^jQ^{1+j\mu}$ for this part.

	For $Q/C_0<S<C_0Q$ outside the short interval, the absolute value of the integrand of order at least $j$ in \eqref{Eq.pos.dB} is bounded by $C\epsilon^j Q^{j\mu}/|D_{\widetilde Q S}|$. For the $x$ derivative of this integrand the bound is
	\[C\epsilon^j Q^{j\mu}Q^2 |D_{\widetilde Q S}|^{-2}.\]
	Indeed, $\partial_xZ(\widetilde Q)=O(Q^2)$ and $\partial_x [y(\widetilde Q)]_{\ge j}=O(\epsilon^jQ^{2+j\mu})$. Now we use \eqref{Eq.geo}, in particular $Q^2\int |D_{\widetilde Q S}|^{-2}\dd S\le C Q L_Q$ on this region. On $0<S<Q/C_0$ the denominator has size at least $cQ$, so that the same integral bound follows. For the center value the integrand is bounded by $C\epsilon^j S^{j\mu-1}$ on $0<S<C_0Q$.

	On $C_0Q<S<r$ the two denominators for the target and the center are bounded below by $cS$. Replacing $\zeta(\widetilde Q)$ and $y(\widetilde Q)$ by zero in \eqref{Eq.pos.dB} gives, in the $C^\beta_x$ norm, an error in the integrand bounded by $C\epsilon^j Q S^{j\mu-2}$. To see this, the change in $H$ in order at least $j$ is bounded by $C\epsilon^jQ S^{j\mu-1}$ by \eqref{Eq.pos.diffchord}, and each remaining factor of degree one contributes at most $C\epsilon S^\mu$. Since $2\mu<1$, integration in $S$ gives the desired bound. The remaining sources have a positive distance from the center. Their contribution to the difference is bounded by $C\epsilon^j Q$, using also $|D_{\widetilde Q S}|\ge c|S|$ at infinity. These estimates prove \eqref{Eq.pos.dBc} for $Q$ sufficiently small. On fixed compact intervals off the centers use Lemma~\ref{Lem.Cauchy}.

	In \eqref{Eq.pos.P}, $\dot y=\zeta\dot A/(d_Z(1+\lambda_2))$. After the linear term has been subtracted, \eqref{Eq.pos.area} gives a bound $C\epsilon Q^\mu$ for the linear factor $\zeta\dot A/d_Z$, and $(1+\lambda_2)^{-1}-1$ gives another factor $C\epsilon Q^\mu$. By \eqref{Eq.pos.gchord} and \eqref{Eq.pos.ychord}, the same gain holds in every product of two perturbations from $(Q+g+\dot g)\ol{W'}/(1+g')$. Hence
	\[\|[\mathscr P(W,\Lambda)-\mathscr B_0-\ol{h_c+k_c}]_{\ge j}\|_{\beta,Q}\le C\epsilon^jQ^{j\mu},\qquad j=1,2.\]
	In view of \eqref{Eq.pos.dBc} this proves the pointwise and local H\"older estimates for the nonlinear part in $Y_*$. In the presence of $F$ the field $F(W)-F(c+h_c)$ is $O(Q)$ in the same local norm. In particular $\lim_{Q\to0+} E(Q)=\lim_{Q\to0+}\mathscr R(Q)=E_c$. Thus $\mathscr R=0$ implies $E_c=0$, and then $E=0$ since $|1+\chi Y'/V|\ge1/2$. The converse follows in the same way.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{Prop.pos.residual} continued]
	It remains to estimate the primitive of $\Im(V(\mathscr R-E_c))$ after subtracting the linear term. By \eqref{Eq.pos.area}, \eqref{Eq.pos.P} and \eqref{Eq.pos.normal} we have
	\begin{align}
		\Im\big(V(\mathscr R-E_c)\big)&=\Im\big(W'(\ol Z+\ol y)\big)-\dot A-\Im\big(W'(\mathscr B(W,\Lambda)-b_c)\big)\notag\\
		&\quad-\Im\big(W'(F(W)-F(c+h_c))\big),\qquad 0<Q<r.\label{Eq.pos.identity}
	\end{align}
	In fact, $(Q+g+\dot g)|W'|^2/(1+g')$ is real. The only time derivative in \eqref{Eq.pos.identity} is linear. This is the main point of the choice \eqref{Eq.pos.gauge}.

	For the last term in \eqref{Eq.pos.identity}, let $\Phi'=F$ on the disc. The primitive, up to taking the imaginary part and sign, is
	\[\Phi(W)-\Phi(c+h_c)-F(c+h_c)(W-c-h_c).\]
	Its absolute value is bounded by $C\|F\|_\infty Q^2$. At two points $Q,Q'$ with $Q/2\le Q'\le2Q$, its difference is bounded by $C\|F\|_\infty Q d_*$, where $d_*=|D_{QQ'}|$. For the first term the nonlinear part is
	\[\Im(y_2'\ol c+y_2'\ol\zeta+V\ol{y_2}+y'\ol y).\]
	We integrate the first summand exactly. By \eqref{Eq.pos.ychord} and \eqref{Eq.pos.diffchord}, the absolute value of the primitive from $0$ to $Q$ is bounded by $C\epsilon^2 Q^{1+2\mu}$ and the difference between $Q$ and $Q'$ is bounded by $C\epsilon^2d_*Q^{2\mu}$. Here we used $|Q-Q'|\le Cd_*$.

	To deal with the integral in \eqref{Eq.pos.identity}, let $H_2=[H]_{\ge2}$ and define
	\begin{equation}\label{Eq.pos.logprimitive}
		P(Q)=\frac1{2\pi\ii}\int_\R\big\{ H_2+\log(1+H)-H+g'(S)\log(1+H)\big\}\dd S .
	\end{equation}
	Here $H=H(Q,S)$ is given by \eqref{Eq.pos.ratio}. At infinity the only term requiring symmetric integration is the leading term $-y_2(Q)/S$ of $H_2$. By differentiating the logarithm of $(W(Q)-W(S))/D_{QS}$ we get
	\begin{equation}\label{Eq.pos.logderiv}
		P'(Q)=[W'(Q)\mathscr B(W,\Lambda)(Q)]_{\ge2}.
	\end{equation}
	Indeed, the integrand in \eqref{Eq.pos.logprimitive} is $[(1+g'(S))\log(1+H)]_{\ge2}$. Before taking the terms of degree at least two, differentiation gives
	\[
	 (1+g'(S))\left\{
	 \frac{W'(Q)}{W(Q)-W(S)}-\frac{V(Q)}{D_{QS}}\right\}.
	\]
	The last fraction multiplied by $1+g'(S)$ has degree at most one, since $g$ is linear in $h$. One may first delete $|Q-S|<b$. The two endpoint terms have difference $O_Q(b^\beta)$ as $b\downarrow0$. The differentiated expressions converge locally uniformly away from the centers by the subtraction used in Lemma~\ref{Lem.Cauchy}. We conclude that
	\begin{equation}\label{Eq.pos.P2}
		P_2=P(Q)-P(0+)-[b_c]_{\ge2}\zeta(Q)-b_c y(Q)
	\end{equation}
	is a primitive of $[W'(\mathscr B(W,\Lambda)-b_c)]_{\ge2}$. The notation $P(0+)$ means that the target values $Z(Q),Y(Q)$ in the integral are replaced by $c,h_c$, respectively. We will show that
	\begin{align}
		|P_2(Q)|&\le C\epsilon^2 Q^{1+2\mu}L_Q,\label{Eq.pos.P2a}\\
		|P_2(Q)-P_2(Q')|&\le C\epsilon^2 d_*Q^{2\mu}L_Q,\qquad Q/2\le Q'\le2Q,\quad d_*\ge c_1Q^2.\label{Eq.pos.P2b}
	\end{align}
	In particular the primitive in \eqref{Eq.pos.P2} vanishes at the center.

	We first consider $0<S<C_0 Q$. By \eqref{Eq.pos.gchord} and \eqref{Eq.pos.diffchord}, the integrand in \eqref{Eq.pos.logprimitive} is bounded by $C\epsilon^2Q^{2\mu}$ both for the target $Q$ and for the center. Subtracting the quotients at $Q,Q'$ we have
	\[|H(Q,S)-H(Q',S)|\le C\epsilon Q^\mu\frac{d_*}{|D_{QS}|},\quad |H_2(Q,S)-H_2(Q',S)|\le C\epsilon^2 Q^{2\mu}\frac{d_*}{|D_{QS}|}.\]
	In particular we do not need a lower bound for $|D_{Q'S}|$ in these estimates, since we can use the bound for $H(Q',S)$ or $H_2(Q',S)$ in the difference of the fractions. On $|S-Q|>Q^3$, integrate by using \eqref{Eq.geo}. On $|S-Q|\le Q^3$ use the original bound on the integrand and $Q^3\le C d_*$. This gives \eqref{Eq.pos.P2a} and \eqref{Eq.pos.P2b} for this part of $P$. The corresponding two subtractions in \eqref{Eq.pos.P2} involve kernels bounded by $C\epsilon^2 S^{2\mu-1}$ and $C\epsilon S^{\mu-1}$, respectively. Multiplication by $\zeta,y$ and use of \eqref{Eq.pos.diffchord} give the same estimates.

	Let $C_0 Q<S<r$, where $C_0$ is large enough. Write $\xi=\zeta(Q)$, $v=y(Q)$, $D=\xi-\zeta(S)$. Split off $y_2(Q)/D$ from $H_2$ in \eqref{Eq.pos.logprimitive}. Its integral satisfies \eqref{Eq.pos.P2a} and \eqref{Eq.pos.P2b} by \eqref{Eq.pos.diffchord} and $|D|\ge c S$. The remaining integrand can be written as
	\[M(\xi,v;S)=-\frac{y_2(S)}D+(1+g'(S))\log\left(1+\frac{v-y(S)}D\right)-\frac{v-y(S)}D .\]
	The partial derivatives $\partial_\xi M(0,0;S)$, $\partial_v M(0,0;S)$ are exactly the integrands of $[b_c]_{\ge2}$ and $b_c$ in \eqref{Eq.pos.bc}, respectively, up to the common factor $(2\pi\ii)^{-1}$. Indeed, $\partial_v M=(1+g'(S))/(D+v-y(S))-1/D$, while at $(0,0)$ the derivative in $\xi$ subtracts from this expression the linear terms $g'(S)/D+y_1(S)/D^2$. On the convex hull of $(0,0),(\zeta(Q),y(Q)),(\zeta(Q'),y(Q'))$ we have
	\begin{equation*}
		|\partial_\xi^2M|\le C\epsilon^2 S^{2\mu-2},\qquad |\partial_\xi\partial_v M|\le C\epsilon S^{\mu-2},\qquad |\partial_v^2M|\le CS^{-2}.
	\end{equation*}
	This follows directly by using $|v-y(S)|\le C\epsilon S^{1+\mu}$ and $|D|\ge cS$. After subtracting the constant and linear terms at $(0,0)$ the two first derivatives are bounded by $C\epsilon^2Q S^{2\mu-2}$ and $C\epsilon Q S^{\mu-2}$. Integrating along the line segments and using \eqref{Eq.pos.diffchord}, we get the claimed estimates thanks to
	\[Q\int_{C_0Q}^r S^{j\mu-2}\dd S\le C Q^{j\mu},\qquad j=1,2.\]

	For the remaining sources, replace $\zeta(S),y(S)$ in $M$ by $Z(S)-c,Y(S)-h_c$ and use their corresponding nonlinear parts. On a bounded set of separated sources the same computation applies with $S$ replaced by $1$ in the bounds. At infinity the Hessian bounds acquire at least a factor $|S|^{-2}$. The term split off from $H_2$ is integrated by pairing $S,-S$. This completes the proof of \eqref{Eq.pos.P2a} and \eqref{Eq.pos.P2b}.

	For $\mu=3/16$, $\lambda=5/16$ and $\beta=1/4$, the factor $Q^{2\mu-\lambda}L_Q$ is bounded. In particular $Q^{-1-\lambda}|P_2(Q)|$ and $Q^{-\lambda}|P_2(Q)-P_2(Q')|/d_*$ are bounded by $C\epsilon^2$ in the indicated ranges. Squaring the bound for $P_2/Q$ with weight $Q^{-2\beta}\dd Q/Q$ gives a convergent integral. This proves the estimates of the primitive in $Y_*$. All the estimates remain valid for the complexified variables in a sufficiently small ball. The square root and logarithm are taken near $1$. Applying Cauchy's formula on each complex line to the functions, their differences and their primitives gives geometric bounds in the indicated norms for all the homogeneous polynomials. Polarization gives the required analyticity. This finishes the proof.
\end{proof}

Let $L$ denote the logarithm of time, up to an additive real constant. Taking the plane conjugate of the linear part of \eqref{Eq.pos.analytic} gives
\begin{equation}\label{Eq.pos.linevol}
	(\partial_L+\mathcal L_0)v=f,\qquad\mathcal L_\eta=\mathsf C A_\eta=\eta+1-Q\partial_Q+\mathcal T.
\end{equation}
Here $\mathcal T$ is the integral part of $\mathcal L_\eta$. A Fourier transform in $\Im L$ or $\Re L$ alone would require estimates on a whole line of spectral parameters. The estimate in Proposition~\ref{Prop.resolvent} for large $|\eta|$ holds in a sector about the positive real axis. We will use the two rays on the boundary of a smaller sector. The opening of the new sector also determines the domain on which the initial sheet has to be continued.

Fix
\begin{equation}\label{Eq.pos.parameters}
	1<m<b<1/k_*,\qquad \rho=1/8,\qquad \sigma=\rho+\beta=3/8,\qquad \mathcal D_m=\{L\in\C\mid\Re L<-m|\Im L|\}.
\end{equation}
We will use the exponent $\alpha$ in Definition~\ref{Def.trace}. By Propositions~\ref{Prop.road.linear} and \ref{Prop.resolvent}, we may choose $\eta_0\in(1/4,\min\{\alpha,1/2\})$ such that
\begin{equation}\label{Eq.pos.rays}
	\eta=\eta_0+p\nu_\pm,\qquad \nu_\pm=1\mp\ii m,\qquad p\ge0,
\end{equation}
do not contain any pole of $B(\eta)=\mathcal L_\eta^{-1}$ in the weak spaces, and hence also in the strong spaces. Denote by $\eta_j$ the finitely many poles strictly between the rays. Choose $\vartheta$ such that
\begin{equation}\label{Eq.pos.gap}
	\eta_0<\vartheta<\min\{\alpha,1/2\},\qquad \Re\eta_j-\vartheta-\frac{|\Im\eta_j|}{m}>0\quad\text{for every }j.
\end{equation}
Indeed, each pole strictly between the rays has $\Re\eta_j-\eta_0-|\Im\eta_j|/m>0$. If there are poles, choose $\vartheta-\eta_0$ smaller than half the minimum of these finitely many positive numbers and than $\min\{\alpha,1/2\}-\eta_0$. If there are none, only the latter restriction is needed.

For a Banach space $D$ we denote by $\mathcal A^\rho_\vartheta(D)$ the space of holomorphic functions $f:\mathcal D_m\to D$ with
\begin{equation*}
	\|f\|_{\mathcal A^\rho_\vartheta(D)}=\|\e^{-\vartheta L} f(L)\|_{C^\rho(\ol{\mathcal D_m};D)}<\infty.
\end{equation*}
All the H\"older norms include the supremum norm. We take differences of points at distance at most $1$. If $D$ is real, we use its complexification and require $f(\ol L)$ to be the complex conjugate of $f(L)$ with respect to this real space. We recall that this conjugation differs from the plane conjugation $\mathsf C$.

\begin{proposition}\label{Prop.pos.rightinverse}
	There is a right inverse $\mathcal H$ of $\partial_L+\mathcal L_0$ such that
	\begin{equation}\label{Eq.pos.right}
		\|\mathcal H f\|_{\mathcal A^\rho_\vartheta(X_{\rm d})}+\|\partial_L\mathcal H f\|_{\mathcal A^\rho_\vartheta(U_{\rm d})}\le C\|f\|_{\mathcal A^\rho_\vartheta(Y_{\rm d})}.
	\end{equation}
	Let $\chi_0$ be a smooth even function equal to $1$ on $[-1/4,1/4]$ and $0$ outside $(-1/2,1/2)$. For any $R$ sufficiently large, the operator
	\begin{equation}\label{Eq.pos.cut}
		P_0+\chi_0(Q/R)\mathcal T,\qquad P_0=\partial_L+1-Q\partial_Q,
	\end{equation}
	has a right inverse $\mathcal H_R$ satisfying \eqref{Eq.pos.right} with $C$ independent of $R$. Moreover, if $f=0$ for $|Q|>R$, then $\mathcal H_Rf=0$ for $|Q|>R$.
\end{proposition}

\begin{proof}
	We first construct the right inverse. Write $d_0=\vartheta-\eta_0>0$. For $\Re(\nu_\pm w)>0$, define
	\begin{equation}\label{Eq.pos.kernels}
		K_\pm(w)=\int_0^\infty \e^{(d_0-p\nu_\pm)w} B(\eta_0+p\nu_\pm)\nu_\pm\dd p .
	\end{equation}
	For $g(L)=\e^{-\vartheta L}f(L)$ let
	\begin{equation}\label{Eq.pos.rep}
		u(L)=\frac1{2\pi\ii}\int_{\partial\mathcal D_m} K_\pm(z-L)g(z)\dd z,\qquad \mathcal H f(L)=\e^{\vartheta L}u(L).
	\end{equation}
	We integrate on the upper ray from $0$ to infinity using $K_+$ and on the lower ray from infinity to $0$ using $K_-$. Then $\Re(\nu_\pm(z-L))=-\Re(\nu_\pm L)>0$ on the corresponding ray. For fixed $L\in\mathcal D_m$ the integral is absolutely convergent. By \eqref{Eq.pos.linevol}, acting on the integrand with $\partial_L+\mathcal L_\vartheta$ amounts to applying $\mathcal L_{\eta_0+p\nu_\pm}$ to $B(\eta_0+p\nu_\pm)$. Thus
	\[(\partial_L+\mathcal L_\vartheta)u(L)=\frac1{2\pi\ii}\int_{\partial\mathcal D_m}\frac{\e^{d_0(z-L)}}{z-L}g(z)\dd z=g(L).\]
	The operator identity here holds in $\mathsf C Y_\beta$. Indeed $\mathcal L_0:X_{\rm d}\to\mathsf C Y_\beta$ is bounded since $\mathcal L_0=\mathcal L_1-\id$, by Lemma~\ref{Lem.index} at $\eta=1$ and \eqref{Eq.road.primitive}. At every interior point the factor $\exp(p\Re(\nu_\pm L))$ allows an extra factor $1+p$ under the integral. For the last equality we used Cauchy's formula, since $\Re z\le-c_m |z|$ on the closing arc at infinity.

	Next we prove the estimates. We claim that, for $j=0,1,2$,
	\begin{equation}\label{Eq.pos.kbound}
		\|\partial_w^j K_\pm(w)\|_{Y_{\rm d}\to X_{\rm d}}+\|\partial_w^{j+1}K_\pm(w)\|_{Y_{\rm d}\to U_{\rm d}} \le C_j\e^{d_0\Re w}(1+|w|^{-1-j}).
	\end{equation}
	By \eqref{Eq.strongd} and Cauchy's formula on discs of radii comparable to $1+p$ centered at $\eta$ in \eqref{Eq.pos.rays}, we obtain
	\begin{equation}\label{Eq.pos.sym}
		\|\partial_\eta^l B(\eta)\|_{Y_{\rm d}\to X_{\rm d}}+(1+p)\|\partial_\eta^l B(\eta)\|_{Y_{\rm d}\to U_{\rm d}}\le C_l(1+p)^{-l}.
	\end{equation}
	Here the radii can be chosen by the gap $b-m>0$ for large $p$ and the absence of poles on the remaining compact segments. We split the $p$ integral into the part $p\le2$ and smooth dyadic pieces $p\sim P$ for $P\ge1$. The first part is bounded directly. For the dyadic pieces we integrate by parts $j+3$ times against $\e^{-p\nu_\pm w}$ when $P|w|\ge1$. By \eqref{Eq.pos.sym}, we obtain a bound
	\[C_j\e^{d_0\Re w} P^{1+j}(1+P|w|)^{-3-j}\]
	for each piece in \eqref{Eq.pos.kbound}. Summing over $P$ proves the claim.

	For $\Re w>m|\Im w|$, we rotate the spectral ray in \eqref{Eq.pos.kernels}. By the residue theorem,
	\begin{equation}\label{Eq.pos.jump}
		K_+(w)-K_-(w)=\sum_j\e^{-(\eta_j-\vartheta)w}P_j(w)=:J(w),
	\end{equation}
	where $P_j$ are operator-valued polynomials of finite degree. The large circular arc gives zero in the limit by the estimates in the larger sector. In particular $J$ extends to an entire function, and for $\Re w\ge m|\Im w|$ we have $\Re((\eta_j-\vartheta)w)\ge(\Re\eta_j-\vartheta-|\Im\eta_j|/m)\Re w$. Absorbing the polynomial factors in half of this exponential decay gives
	\begin{equation}\label{Eq.pos.Jdecay}
		\sum_{k=0}^2\|\partial_w^k J(w)\|_{Y_{\rm d}\to X_{\rm d}}\le C\e^{-c\Re w},\qquad\Re w\ge m|\Im w|.
	\end{equation}
	The identity holds in the strong norms by Proposition~\ref{Prop.resolvent}, using the uniform estimates on small circles avoiding the weak poles. In particular, possible poles at nonreal parameters have been included in \eqref{Eq.pos.jump}.

	Fix $L\in\mathcal D_m$ and let
	\[a=\tfrac14\min\{1,-\Re L-m|\Im L|\},\qquad z_0=L+a .\]
	Move the vertex of the two rays in \eqref{Eq.pos.rep} from $0$ to $z_0$, keeping the directions unchanged. By Cauchy's theorem the integral over the original boundary equals the integral over the new boundary plus
	\[\frac1{2\pi\ii}\int_0^{z_0}J(z-L)g(z)\dd z .\]
	Indeed, on each of the two regions swept out under translation the appropriate kernel is holomorphic, and the integrals at infinity vanish. To differentiate at $L$ we keep the new vertex fixed. On the joining segment, $\Re(z-L)\ge a+m|\Im(z-L)|$ and $\Re(z-L)\ge a+c_m|z-z_0|$. Thus the extra integral and its first two derivatives are uniformly bounded by $C\|g\|_{C^\rho}$ by \eqref{Eq.pos.Jdecay}.

	On the translated rays write $z-L=a+(-m\pm\ii)y$, $y\ge0$. Subtract the constant $g(L)$, keeping this value fixed when we differentiate. The integral of the constant can be estimated by moving the vertex again to $L+1$, since the constant has an entire extension. The new joining segment is horizontal, so \eqref{Eq.pos.Jdecay} still applies. By \eqref{Eq.pos.kbound}, the integral of the difference satisfies, for $j=0,1$,
	\begin{align*}
		\|\partial_L^ju(L)\|_{X_{\rm d}}+\|\partial_L^{j+1}u(L)\|_{U_{\rm d}}
		&\le C\|g\|_{C^\rho}\left(1+\int_0^\infty \e^{-d_0my}\frac{\min\{(a+y)^\rho,1\}}{(a+y)^{1+j}}\dd y\right)\\
		&\le C\|g\|_{C^\rho}\big(1+a^{\rho-j}\big),
	\end{align*}
	where we have included the constant and joining terms. To estimate the difference between two points at distance $l\le1$, first translate both points to the left by $2l$, then join the translated points. Integrating the derivative bound along these three segments gives $C\|g\|_{C^\rho}l^\rho$. Since $X_{\rm d}$ embeds into $U_{\rm d}$, this proves \eqref{Eq.pos.right} up to the boundary. If $\mathfrak c$ denotes conjugation with respect to the real space of plane vectors, then $B(\ol\eta)=\mathfrak c B(\eta)\mathfrak c$ by uniqueness of the weak inverse. Thus the conjugation symmetry of the two rays preserves the real structure.

	To prove the second assertion we use
	\begin{equation}\label{Eq.pos.tail}
		\|(1-\chi_0(Q/R))\mathcal T v\|_{Y_{\rm d}}\le C R^{-1}\|v\|_{X_{\rm d}}.
	\end{equation}
	Here is a direct verification. On a dyadic interval $|Q|\sim p\ge R/8$ use $Q=px$. For the local part of the integral the scaled curve $Z(px)/p$ is uniformly regular by \eqref{Eq.far}, and there is a factor $p^{-1}$ in front of the linearized integral. Differentiating the analytic map in Lemma~\ref{Lem.Cauchy} with respect to this curve gives a bound $C p^{-1}\|v(p\,\cdot)\|_{C^{1,\beta}}$ on a slightly enlarged interval. For the separated part the term containing $v(Q)$ is multiplied by a function whose scaled $C^\beta$ norm is bounded by $C/p$. For the other term we use the Cauchy-Schwarz inequality and
	\[\left(\int_{|Q-S|>c p}\frac{\dd S}{|Q-S|^4}\right)^{1/2}\le Cp^{-3/2}.\]
	The same bound holds for the kernel after one differentiation in $x$ with a smooth cutoff in $(Q-S)/p$. Consequently, the scaled $C^\beta$ norm on each interval is bounded by $Cp^{-3/2}\|v\|_{X_{\rm d}}$. The $L^2$ norm on that interval is bounded by $Cp^{-1}\|v\|_{X_{\rm d}}$. Summation gives \eqref{Eq.pos.tail}.

	For $R$ large, by \eqref{Eq.pos.right} and \eqref{Eq.pos.tail} the equation
	\[v=\mathcal H\big(f+(1-\chi_0(Q/R))\mathcal T v\big)\]
	has a unique fixed point, denoted by $\mathcal H_Rf$. Its norm and the norm of the derivative satisfy \eqref{Eq.pos.right}. If $f=0$ on $|Q|>R$, then $P_0v=0$ there. For $s>0$ we get $v(L,Q)=\e^{-s}v(L-s,Q\e^s)$. Letting $s\to\infty$ gives $v(L,Q)=0$. This completes the proof.
\end{proof}

The right inverse in Proposition~\ref{Prop.pos.rightinverse} gives $C^\rho$ regularity in $L$ with values in a space involving $C^{1,\beta}$ regularity in $Q$. In a neighborhood of $|Q|=R$ we will need the first derivatives in $L,Q/R$ to be jointly $C^\sigma$. The cutoff in \eqref{Eq.pos.cut} makes this possible without any stronger estimate on the resolvent.

Let $0<d<1$ and let $\omega$ be a smooth even function equal to $0$ on $[-1/2,1/2]$ and $1$ for $|x|\ge3/4$. We will take $d$ small after fixing $R$. Define the following norms for functions supported in $|Q|\le R$,
\begin{align}
	\|v\|_{\mathcal I_{R,d}}&=d^{-\vartheta}R^{-3/2}\left(\|v\|_{\mathcal A^\rho_\vartheta(X_{\rm d})}+\|\partial_L v\|_{\mathcal A^\rho_\vartheta(U_{\rm d})}\right)
	+\left\|\frac{\omega(x)v(L,Rx)}{R d^{\vartheta}\e^{\vartheta L}}\right\|_{C^{1,\sigma}_{L,x}},\label{Eq.pos.Inorm}\\
	\|f\|_{\mathcal J_{R,d}}&=d^{-\vartheta}R^{-3/2}\|f\|_{\mathcal A^\rho_\vartheta(Y_{\rm d})}
	+\left\|\frac{\omega(x)f(L,Rx)}{R d^{\vartheta}\e^{\vartheta L}}\right\|_{C^\sigma_{L,x}}.\label{Eq.pos.Jnorm}
\end{align}
Here $C^{j,\sigma}_{L,x}$ denotes the joint norm on $\ol{\mathcal D_m}\times\R$ in the two real coordinates of $L$ and the real variable $x$. We denote by $\mathcal J^-_{R,d}$ the same space of right hand sides restricted to $|Q|\le R$, with all the intervals defining the norms intersected with $[-R,R]$. In particular, a function in $\mathcal J^-_{R,d}$ need not vanish on the boundary. The functions in $\mathcal I_{R,d}$ are required to be holomorphic in $L$ in $\mathcal D_m$, as in the definition of $\mathcal A^\rho_\vartheta$.

\begin{lemma}\label{Lem.pos.join}
	For $R$ sufficiently large we have
	\begin{equation}\label{Eq.pos.join}
		\|\mathcal H_R f\|_{\mathcal I_{R,d}}\le C\|f\|_{\mathcal J_{R,d}}
	\end{equation}
	with $C$ independent of $d,R$.
\end{lemma}

\begin{proof}
	Let $v=\mathcal H_Rf$, $\|f\|_{\mathcal J_{R,d}}\le1$. By \eqref{Eq.pos.right} the first term in \eqref{Eq.pos.Inorm} is bounded. Put $u(L,x)=\omega(x)v(L,Rx)/R$. Since $\omega\chi_0=0$, we have
	\begin{equation}\label{Eq.pos.trans}
		(\partial_L+1-x\partial_x)u=\omega(x)f(L,Rx)/R-x\omega'(x)v(L,Rx)/R=:G.
	\end{equation}
	We claim that $\|d^{-\vartheta}\e^{-\vartheta L}G\|_{C^\sigma_{L,x}}\le C$. For the second term it suffices to use the uniform bounds for the first derivatives of $v(L,Rx)/(R d^\vartheta\e^{\vartheta L})$ on $1/4\le|x|\le2$. These bounds follow from the norms in \eqref{Eq.dyadic}. The first term is controlled by \eqref{Eq.pos.Jnorm}.

	It follows from \eqref{Eq.pos.trans} that
	\[u(L,x)=\int_0^\infty\e^{-s}G(L-s,x\e^s)\dd s .\]
	It suffices to take $1/4\le|x|\le2$, so that the upper limit can be replaced by $\log4$. Set $a=\min\{1,-\Re L-m|\Im L|\}$. Since $G$ is holomorphic in $L$, by subtracting its value at the center in Cauchy's formula we have
	\[|\partial_L^j G(L-s,x\e^s)|\le Cd^\vartheta \e^{\vartheta\Re L}(a+s)^{\sigma-j},\qquad j=1,2,\quad 0<s<\log4.\]
	Thus $|u_L|\le Cd^\vartheta\e^{\vartheta\Re L}$ and $|u_{LL}|\le Cd^\vartheta\e^{\vartheta\Re L}a^{\sigma-1}$. Equation \eqref{Eq.pos.trans} gives the same two estimates for $u_x$ and $u_{xL}$, respectively. To estimate the difference of the normalized $u_L$ at $(L_1,x_1)$ and $(L_2,x_2)$, we move both points to the left in $L$ by twice the distance and use the two derivative estimates as in Proposition~\ref{Prop.pos.rightinverse}. This gives the joint $C^\sigma$ bound. Applying \eqref{Eq.pos.trans} once more gives the same bound for the normalized $u_x$, proving \eqref{Eq.pos.join}.
\end{proof}

We record two consequences of the choice $\sigma=\rho+\beta$. On any fixed interval in $x$, joint $C^\sigma$ regularity implies $C^\rho_L C^\beta_x$ regularity, since the mixed difference is bounded by the smaller of the two estimates in $L$ and in $x$, and
\begin{equation}\label{Eq.pos.mixed}
	\min\{a^\sigma,b^\sigma\}\le a^\rho b^\beta,\qquad a,b\ge0.
\end{equation}
Also, if $f\in\mathcal J^-_{R,d}$ and $f(L,\pm R)=0$, then its extension by zero belongs to $\mathcal J_{R,d}$ with norm at most $C\|f\|_{\mathcal J^-_{R,d}}$. Indeed, on $3/4\le|x|\le1$ the zero extension preserves the joint $C^\sigma$ norm, and \eqref{Eq.pos.mixed} gives the required mixed norm. All the other terms in \eqref{Eq.pos.Jnorm} are unchanged up to uniform constants.
\subsection{Matching the inner and outer arcs}\label{Sub.1564}

In the outer region the circulation must also be complexified. Integration in time at fixed circulation requires one spatial derivative of the displacement. Moreover the two endpoints of the inner interval rotate in the complex circulation plane as $L$ follows the boundary of $\mathcal D_m$ towards $-\infty$. A fixed real contour cannot follow these endpoints.

Let $z_j,v_j,U_j$ be given in Definition~\ref{Def.trace} and Theorem~\ref{Thm.pos}. At the $j$-th point we use
\begin{equation}\label{Eq.pos.scale}
	a_j=|v_j|^2,\qquad t_j=t/a_j,\qquad d_j=d/a_j,\qquad \delta=\gamma-\gamma_j,\qquad L=\log(Rt/d).
\end{equation}
Thus $t=(d/R)\e^L$. For real times we take $0<t<d/R$. The length of the inner interval on each side of $\gamma_j$ is $Rt_j$. Its position, in the variables of Subsection~\ref{Sub.1243}, will be
\begin{equation}\label{Eq.pos.inposition}
	z=z_j+tU_j+v_jt_j W_j(L,Q),\qquad \delta=t_j\Lambda_j(L,Q),\qquad |Q|\le R,\quad Q\ne0.
\end{equation}
For the two outer intervals adjacent to $\gamma_j$ put
\begin{equation}\label{Eq.pos.log}
	\delta=\pm d_j\e^s,\qquad Q=\frac{\delta}{t_j}=\pm R\e^\xi,\qquad s=L+\xi.
\end{equation}
We seek $z$ in the form
\begin{align}
	z&=z_*(\gamma)+tU_j+v_jt_j\big(Z(Q)-Q\big)+v_j\delta e_{j,\pm}(s,\xi)\notag\\
	&=z_j+tU_j+v_jt_j\big(Z(Q)+QE_{j,\pm}(s,\xi)\big),\label{Eq.pos.outposition}\\
	E_{j,\pm}(s,\xi)&=b_{j,\pm}(s)+e_{j,\pm}(s,\xi),\qquad b_{j,\pm}(s)=\frac{z_*(\gamma_j+\delta)-z_j}{v_j\delta}-1.\label{Eq.pos.b}
\end{align}
The Laurent expansion of Lemma~\ref{Lem.laurent} will be used for $|Q|\ge R/4$ with $R$ large enough. In particular, for every fixed $l$,
\begin{equation}\label{Eq.pos.Zbound}
	\big|\partial_\xi^l(Z(\pm R\e^\xi)/(\pm R\e^\xi)-1)\big|\le C_l(R\e^{\Re\xi})^{-4},\qquad \Re\xi\ge-\log4.
\end{equation}

In what follows the subscript $j$ and the sign are often omitted in the local coordinates. Write $\gamma_{N+1}=\gamma_1+P$. In each interval of length $l=\gamma_{j+1}-\gamma_j$ between consecutive points, the two outer representations from its endpoints are used up to the distance $3l/4$ from their respective endpoints. They will be required to give the same position in the overlap. Fix $r_0>0$ smaller than $1/16$ of the minimum of these lengths, and put
\begin{equation}\label{Eq.pos.kappa}
	\kappa=2/3,\qquad \epsilon=1/6,\qquad \vartheta<\kappa<1-\epsilon.
\end{equation}
Choose $\tau_*>0$ such that $\tau_*a_j^\epsilon<1/2$ for every $j$. Take $h_*>0$ sufficiently small compared with $r_0$. For $x=\Re\xi$ and $r_\gamma=|\delta|=d_j\e^{\Re s}$, define
\begin{align}
	h(L)&=h_*\big(1-\tau_*(d/r_0)^\epsilon\e^{\epsilon\Re L}\big),\notag\\
	A_j(L,x)&=
	\begin{cases}
		\displaystyle\frac{(-\Re s)_+}{m}+
		\arcsin\left(\frac{h_*}{r_0}(1-\tau_* a_j^\epsilon\e^{-\epsilon x})\right), & r_\gamma\le r_0,\\[3pt]
		\arcsin\big(h(L)/r_\gamma\big),&r_\gamma>r_0 .
	\end{cases}\label{Eq.pos.aperture}
\end{align}
The two expressions agree at $r_\gamma=r_0$ if $d_j<r_0$. The domain $\mathcal P_{j,\pm}$ is given by
\begin{equation}\label{Eq.pos.chart}
	L=s-\xi\in\mathcal D_m,\qquad x>m|\Im\xi|,\qquad |\Im s|<A_j(L,x),\qquad r_\gamma<3l/4.
\end{equation}
For $r_\gamma>r_0$ the last angular condition means $|\Im\gamma|<h(L)$ on the branch with small argument. Also $x>m|\Im\xi|$ holds automatically in this region for $d$ sufficiently small. Thus on the overlap both domains have the same width in the imaginary part of $\gamma$. If $N=1$, the two representations are based at $\gamma_1$ and $\gamma_1+P$, and the position in the second one is translated by $p$ as prescribed in \eqref{Eq.pos.br}.

For $i=0,1$ and $\delta_0\ge0$ define $\mathcal O^i_{\delta_0}$ to be the space of functions holomorphic in \eqref{Eq.pos.chart}, with the joint $C^{i,\sigma}$ norm on the closure weighted by
\begin{equation}\label{Eq.pos.weight}
	M_j(s)\e^{-\delta_0x},\qquad M_j(s)=\min\{1,(d_j\e^{\Re s})^\vartheta\}.
\end{equation}
More precisely, in the norm we divide each derivative of order up to $i$ and each H\"older quotient of order $i$ by the weight at the first point. We compare only points at distance at most $1$, for which the weights are comparable. We also use $\mathcal O^i_{\delta_0}$ for the finite product over all the outer intervals, with the sum of the norms. We require the real structure in the two plane components as in Subsection~\ref{Sub.1243}. In particular, at complex values of $(s,\xi)$ the holomorphic extension of $\ol z$ is $\ol{z(\ol s,\ol\xi)}$ if $z$ is written as a scalar complex function on the real slice.

We explain a point concerning first order expansions in these norms. Two sufficiently close points of the chart can be joined in it by a path of length bounded by $C_*$ times their distance. Indeed, use the coordinates $(L,\xi)$ and write $b_0$ for the distance. The restrictions other than $|\Im s|<A_j(L,x)$ are convex. The aperture depends only on the real parts, is uniformly Lipschitz there and has a positive lower bound independent of $R,d$. Thus on the segment the excess of $|\Im s|$ over the aperture is at most $C_*b_0$. If the segment meets the upper boundary, at least one of $\Im L,\Im\xi$ is positive and bounded away from zero throughout the segment. Reduce this component at both ends by $2C_*b_0$, join the new endpoints by a segment, and return along the same coordinate direction. This preserves both sector conditions and brings the middle segment below the upper boundary. For the lower boundary use the opposite change. The same argument works on the closure. In particular the first order Taylor remainder of a function in $\mathcal O^1_{\delta_0}$ is bounded by $C_* b_0^{1+\sigma}$ times the local weight and the norm, by integration of the difference of the first derivatives along this path.

We choose $r_0,h_*$ sufficiently small, then $R$ sufficiently large and finally $d$ sufficiently small. The constants denoted by $C_*$ below may depend on $Z$, the initial data, the marked points and the fixed parameters including $r_0,h_*$, but are independent of $R,d$ and the radius $M$ of the ball for the unknown functions. A term $o_{R,M}(1)$ tends to zero as $d\downarrow0$ for $R,M$ fixed. We will use
\begin{align}
	\big|\partial_s^n b_{j,\pm}(s)\big|&\le C_* M_j(s),\qquad 0\le n\le 2,\label{Eq.pos.bbound}\\
	\e^{-\kappa x} M_j(L+\xi)&\le d_j^\vartheta \e^{\vartheta\Re L}\e^{-(\kappa-\vartheta)x}.\label{Eq.pos.ew}
\end{align}
Indeed, for $\Re s\le0$,
\[\log d_j+\Re s+|\Im s|\le \log d_j+(1-1/m)\Re s+\arcsin(h_*/r_0).\]
Since $m>1$, for small $d$ the right hand side is strictly less than $\log d_*$ with a fixed margin. The same holds for $0\le\Re s\le\log(r_0/d_j)$ by taking $r_0$ small enough. Thus on $r_\gamma\le r_0$ we can use \eqref{Eq.pos.trace} and Cauchy's estimates, and even get $C_*r_\gamma^\alpha$ in \eqref{Eq.pos.bbound}. In the remaining part use real analyticity on compact arcs and decrease $h_*$ if necessary. This proves \eqref{Eq.pos.bbound} and $\|b\|_{\mathcal O^1_0}\le C_*$. Inequality \eqref{Eq.pos.ew} is immediate.

We will use the following integration operator at fixed $s$,
\begin{equation}\label{Eq.pos.I}
	I(G)(s,\xi)=\int_0^\infty\e^{-\xi-y}G(s,\xi+y)\dd y .
\end{equation}
Increasing $\Re\xi$ while keeping $s$ fixed preserves \eqref{Eq.pos.chart}. In fact, for $y>0$ the distance from $(s,\xi+y)$ to the boundary, except for the artificial boundary $r_\gamma=3l/4$, is at least
\begin{equation}\label{Eq.pos.gain}
	c_* \e^{-\epsilon x}\min\{y,1\}.
\end{equation}
Here and below $c_*$ denotes a positive constant with the same allowed dependencies as $C_*$. To see \eqref{Eq.pos.gain}, the first two inequalities in \eqref{Eq.pos.chart} gain $y$. In the third inequality, $A_j(L-y,x+y)-A_j(L,x)$ is bounded below by the expression in \eqref{Eq.pos.gain}, using \eqref{Eq.pos.aperture}. In the second case of \eqref{Eq.pos.aperture} we use $(d/r_0)^\epsilon\e^{\epsilon\Re L}=(a_j r_\gamma/r_0)^\epsilon\e^{-\epsilon x}$. The defining functions are uniformly Lipschitz.

\begin{lemma}\label{Lem.pos.integration}
	If $G\in\mathcal O^0_0$, then
	\begin{equation}\label{Eq.pos.integration}
		\partial_\xi I(G)=-\e^{-\xi}G,\qquad \|I(G)\|_{\mathcal O^1_\kappa(r_\gamma\le5l/8)}\le C_*\|G\|_{\mathcal O^0_0}.
	\end{equation}
	The pointwise estimate $|I(G)|\le \e^{-x} M_j(s)\|G\|_{\mathcal O^0_0}$ holds on the entire domain.
\end{lemma}

\begin{proof}
	The pointwise bound and the identity for $\partial_\xi$ at fixed $s$ follow from \eqref{Eq.pos.I}. Take $\|G\|_{\mathcal O^0_0}\le1$. On $r_\gamma\le5l/8$ we get from \eqref{Eq.pos.gain} and Cauchy's estimates, after subtracting the value of $G$ at the center of the polydisc,
	\[|\nabla^i G(s,\xi+y)|\le C_* M_j(s)(\e^{-\epsilon x}\min\{y,1\})^{\sigma-i},\qquad i=1,2.\]
	The estimate for $i=1$ is integrable against $\e^{-y}\dd y$. For points at distance $b_0\le1$, split the integral for $\partial_s I(G)$ at $y=C_* b_0\e^{\epsilon x}$. When this number is less than $1$, use the first derivative on the shorter initial interval and the second derivative times $b_0$ on the rest. In the latter estimate the connecting segment lies in a polydisc of half the radius in \eqref{Eq.pos.gain} if $C_*$ is chosen large. If $C_*b_0\e^{\epsilon x}\ge1$, use the first derivative everywhere. Both estimates give
	\[|\Delta\partial_s I(G)|\le C_* M_j(s)\e^{-(1-\epsilon)x}b_0^\sigma.\]
	The derivative in $\xi$ satisfies the required bound directly by \eqref{Eq.pos.integration}. Since $\kappa<1-\epsilon$, the proof is complete.
\end{proof}

In the overlap of the outer intervals based at $\gamma_j$ and $\gamma_k$, with the prescribed translations at the endpoints of a period understood, we impose
\begin{align}
	tU_j+W_j^0(t,\gamma-\gamma_j)+v_j(\gamma-\gamma_j)e_j
	&=tU_k+W_k^0(t,\gamma-\gamma_k)+v_k(\gamma-\gamma_k)e_k,\label{Eq.pos.affine}\\
	W_j^0(t,\delta)&=v_j t_j\big(Z(\delta/t_j)-\delta/t_j\big).\notag
\end{align}
The variables of the two functions $e_j,e_k$ are as in \eqref{Eq.pos.log}, with the same $L$. This is a closed affine condition in $\mathcal O^1_\kappa$. To see that the affine space is nonempty, take a $P$-periodic trigonometric polynomial $A_*$ with $A_*(\gamma_j)=U_j$, for instance by interpolation in $\e^{2\pi\ii\gamma/P}$. In the outer intervals define
\begin{equation}\label{Eq.pos.seed}
	z^0(t,\gamma)=z_*(\gamma)+t A_*(\gamma)+\sum_{k=1}^N\sum_{n\in\Z} W_k^0(t,\gamma-\gamma_k-nP).
\end{equation}
For the interval based at $\gamma_j$, the sum of all terms except the one centered there is $O_*(|t|^4)$ with its first two derivatives in $s,\xi$. This follows from \eqref{Eq.pos.Zbound} and the absolute convergence of $\sum_{n\ne0}|n|^{-3}$. Hence \eqref{Eq.pos.outposition} defines $e_j^0$ such that \eqref{Eq.pos.affine} holds. By $A_*(\gamma)-U_j=O_*(|\delta|)$,
\begin{equation}\label{Eq.pos.seedbound}
	\sum_{i=0}^2|\nabla^i e_j^0|\le C_*(|t|+|t|^4/r_\gamma),\qquad \|e^0\|_{\mathcal O^1_\kappa}\le C_*d^{1-\kappa}.
\end{equation}
Indeed, $|t|=a_j r_\gamma\e^{-x}/R$ and $\kappa>\vartheta$. The estimates for differences follow by the same bounds on a slightly enlarged local domain. This sum over the images is used only to construct an element of the affine space, even in the case of a closed sheet.

On an overlap, $|\delta|$ in both coordinate systems has upper and lower bounds by positive constants, the weights are comparable and the first two derivatives of both coordinate changes are bounded. In particular, if $r_\gamma\ge5l/8$ and $h_*$ is sufficiently small, the point lies in the other interval at a distance between $l/5$ and $l/2$ from the other endpoint. For a collection satisfying \eqref{Eq.pos.affine}, subtract \eqref{Eq.pos.seed} in the form \eqref{Eq.pos.outposition} to obtain a homogeneous relation. The entire $\mathcal O^1_\kappa$ norm is then controlled by the sum of the norms on $r_\gamma\le5l/8$ and $\|e^0\|_{\mathcal O^1_\kappa}$. This explains the restriction on the domain in Lemma~\ref{Lem.pos.integration}. For two close points on opposite sides of the boundary $r_\gamma=5l/8$, the second representation is valid for both of them with a fixed margin.

We next describe the integration paths of the circulation variable at a fixed $L\in\mathcal D_m$. In the inner intervals we use real $Q$ in \eqref{Eq.pos.inposition}. In each gap between two consecutive marked points we join the two outer intervals at a real point in the overlap, which we call a cut. We choose the cut at a distance between $3l/8$ and $5l/8$ from either endpoint. For an outer target we choose a representation at distance at most $9l/16$ from the corresponding marked point and take the cut at distance $5l/8$ on that side. These choices can be made in a neighborhood of a given target with a uniform positive margin, by first taking the closer endpoint and using $h_*\ll l$. In particular the cut stays a fixed distance from the target. When the target is in the inner interval or close to a marked point, we may also cut the two neighboring outer integrals at the same small fixed radius on either side of that point and continue with the remaining real arcs. In this last convention we place the small cuts at a radius at least $r_0$.

\begin{lemma}\label{Lem.pos.paths}
	From $\xi=0$ to the cut in each outer interval there is a path of the form
	\begin{align}
		\xi(x)&=x+\ii y(x),\qquad y(0)=0,\quad y(x_a)=-\Im L,\notag\\
		|y(x)-y(x')|&\le |x-x'|/m,\qquad x_a=\log(r_a/d_j)-\Re L,\label{Eq.pos.path}
	\end{align}
	where $r_a$ is the distance from the marked point to the cut. We have $(L+\xi(x),\xi(x))\in\ol{\mathcal P_{j,\pm}}$. The path can be chosen to pass through a prescribed outer target. The two paths based at the same point can be taken equal in $\xi$ for $r_\gamma\le r_0$. For two sets of parameters $(L,\xi_*)$ at distance $b_0$ sufficiently small, where $\xi_*$ is the target if prescribed, we may choose the paths with the same cuts so that
	\begin{equation}\label{Eq.pos.pathchange}
		\sup_{0\le x\le\min\{x_{a,1},x_{a,2}\}} |y_1(x)-y_2(x)|\le C_*b_0 .
	\end{equation}
\end{lemma}

\begin{proof}
	On the side of a prescribed target $\xi_*=x_*+\ii y_*$, we take the intersection of the following four closed intervals,
	\begin{align}
		&[-x/m,x/m],\qquad -\Im L+[-A_j(L,x),A_j(L,x)],\notag\\
		&y_*+[-|x-x_*|/m,|x-x_*|/m],\qquad
		-\Im L+[-(x_a-x)/m,(x_a-x)/m].\label{Eq.pos.intersection}
	\end{align}
	Omit the third one if the target is not prescribed. We check that the intervals intersect pairwise. The first and second intersect at $x=0$, and the third intersects the first two at $x=x_*$. Now use the fact that $x\mapsto A_j(L,x)$ is $1/m$-Lipschitz. This follows from \eqref{Eq.pos.aperture} if $h_*/r_0$ is small. The first and last intersect by $x_a\ge m|\Im L|$. The last and third intersect thanks to
	\[|\Im L+y_*|\le (x_a-x_*)/m .\]
	In fact, if $\Re s_*\le0$, use \eqref{Eq.pos.aperture} and take $\log(r_a/d_j)$ large. Otherwise $x_a-x_*$ has a fixed positive lower bound by the choice of the cut, so we can take $h_*/r_0$ small.

	Intervals in $\R$ which intersect pairwise have a common point. Project $-\Im L$ onto their intersection to define $y(x)$. The endpoints of the intersection are obtained by maxima and minima of $1/m$-Lipschitz functions of $x$ and are uniformly Lipschitz in the parameters. This proves \eqref{Eq.pos.path} and \eqref{Eq.pos.pathchange}. On the opposite side use this graph up to $r_\gamma=r_0$ and apply the same construction starting there with its prescribed value. Feasibility of the endpoint condition follows from $h_*/r_0$ small and the fixed ratio between the cut and $r_0$. When using small symmetric cuts one can take the same graph throughout. Changing $L$ moves the starting point of the new interval by at most $b_0$, so the common Lipschitz bound gives \eqref{Eq.pos.pathchange} also in this case.

	For an interior target and $L\in\mathcal D_m$ the paths, except for the endpoint at $\xi=0$, may be taken in the open domain. Indeed, on the fixed finite interval the Lipschitz constant of the aperture is strictly less than $1/m$. In the above construction one can slightly decrease the aperture and replace $1/m$ by a slightly smaller number in the other intervals. All the inequalities at the prescribed points have a strict margin. The closed paths in the lemma can be obtained as limits of interior paths, or by taking convex combinations with the latter at the same $L$.
\end{proof}

For later use we note that on a common graph, extended by $\xi(x)=x$ on $-1/4\le x<0$, one has
\begin{align}
	|\e^{\xi(x)}-\e^{\xi(y)}|&\ge c_m\e^{\max\{x,y\}}\min\{1,|x-y|\},\notag\\
	|\e^{\xi(x)}+\e^{\xi(y)}|&\ge c_m\e^{\max\{x,y\}}.\label{Eq.pos.pathsep}
\end{align}
The first inequality follows by comparing the moduli. For the second one use the same argument when $|x-y|$ is bounded below, and $|\Im(\xi(x)-\xi(y))|\le |x-y|/m$ otherwise.

We give a local estimate for the principal value when the target and the path move simultaneously. The derivative of the graph in Lemma~\ref{Lem.pos.paths} need not be continuous in the parameters. Taking an absolute value of the difference of the two line elements would therefore lose the estimate.

Let $v=\xi(x)$ be as in \eqref{Eq.pos.path}, extended to negative $x$ as above, and write $z=\xi(x_*)$. Work on a short interval $[l_1,l_2]$ in $x$, with the target a fixed positive distance from its endpoints. We allow the interval to cross $x=0$. Let $a(v)$ be smooth on the real part and holomorphic on the outer part, with uniformly bounded first two derivatives. Let $B(L,v)$ be holomorphic in $L$, and holomorphic in $v$ on the outer part. We assume that $a,B$ are jointly $C^{1,\sigma}$ with matching first derivatives at $v=0$ and
\begin{equation}\label{Eq.pos.chordloc}
	|B(L,\xi(x))-B(L,\xi(y))|\ge c|x-y|.
\end{equation}
The intervals may be translated, and $a,B$ can be divided by a common local scale. All bounds refer to these normalized functions.

\begin{lemma}\label{Lem.pos.local}
	The integral
	\begin{equation}\label{Eq.pos.pvpath}
		\pv\int_{l_1}^{l_2}\frac{\mathrm d\,a(\xi(x))}{B(L,z)-B(L,\xi(x))}
	\end{equation}
	is jointly $C^\sigma$ in $(L,z)$ along the paths of Lemma~\ref{Lem.pos.paths}, provided the endpoints vary in a Lipschitz way. Its bound depends only on the preceding constants and the distance of the target from the endpoints. It depends analytically on $B$ in a small ball with these bounds. For a real interval the same result holds after multiplication by a smooth weight $\omega(x_*)$ if $B$ is continuously differentiable with bounded first derivatives in $L,x$, $B_x$ is uniformly $C^\beta$ in $x$, and $\omega B$ has the joint $C^{1,\sigma}$ bound.
\end{lemma}

In \eqref{Eq.pos.pvpath}, subtract $a'(z)/B_v(L,z)$ times $\mathrm d B(L,\xi(x))$ in the numerator. For the subtracted part use the difference of the two endpoint logarithms continued from the real principal value. More explicitly, if $v_i=\xi(l_i)$, the integral with numerator $\mathrm d B$ is
\[\log(z-v_1)-\log(v_2-z) +\log\frac{B(L,z)-B(L,v_1)}{z-v_1}-\log\frac{B(L,z)-B(L,v_2)}{z-v_2}.\]
We take the branches on the right half-plane in the first two terms. On a sufficiently short interval the last two quotients lie in one disc separated from $0$, by \eqref{Eq.pos.chordloc} and the continuity of the derivatives. This definition agrees with the ordinary principal value on the real axis and is invariant under a deformation through admissible paths with fixed endpoints and target, provided the integrand is holomorphic between the paths away from the diagonal.

\begin{proof}
	The endpoint expression is uniformly bounded and is Lipschitz in the parameters. The remaining integrand is bounded by $C|x-x_*|^{\sigma-1}$, so it suffices to estimate the difference of two integrals. Write $b_0=|L_1-L_2|+|z_1-z_2|$. We may assume $b_0$ is small. A change of the endpoints by $O(b_0)$ gives an error of that order. Use the same coefficient $A=a'(z_1)/B_v(L_1,z_1)$ in both subtractions, and denote $P_i(x)=a(\xi_i(x))-A B(L_i,\xi_i(x))$ for $i=1,2$. In the region $|x-x_{*,1}|<C_0 b_0$, with $C_0$ large, subtract the respective coefficients at the two targets. The remainders have integrals bounded by $C b_0^\sigma$. The change of coefficient in the second integral costs at most $C b_0^\sigma$ since the endpoint logarithm on the short interval is bounded independently of $b_0$.

	On the complement let $r_1=|x-x_{*,1}|$. The difference of the two reciprocal denominators is bounded by $C b_0/r_1^2$ by \eqref{Eq.pos.pathchange} and \eqref{Eq.pos.chordloc}. Also $|P_1'|\le Cr_1^\sigma$ almost everywhere. To estimate the term containing $P_1'-P_2'$ we claim
	\begin{equation}\label{Eq.pos.primitive}
		|P_1(x)-P_2(x)-P_1(x_{*,1})+P_2(x_{*,1})|\le C b_0 r_1^\sigma .
	\end{equation}
	In fact, compare the values at the same $x$. In the first order expansion of $a(v)-A B(L,v)$ the coefficient of $\Delta v$ at $(L_1,z_1)$ is zero, and at $(L_1,\xi_1(x))$ it is bounded by $Cr_1^\sigma$. The coefficients of $\Delta L$ differ by at most $Cr_1^\sigma$. The remainders are bounded by $C b_0^{1+\sigma}$. This proves \eqref{Eq.pos.primitive}.

	For completeness, the preceding Taylor estimates hold also near the boundary of \eqref{Eq.pos.chart}. At fixed $x\ge0$ we can join the two points by a path of length $C b_0$ in the closed domain. First move the real part of each $L_i$ to the smaller real part, then join the points by a line segment in $(\Im L,\Im v)$ and reverse the translation at the endpoint. This is possible since $A_j(L,x)$ is nonincreasing in $\Re L$ for fixed $x$. In the inner interval use convexity of $\mathcal D_m$. When comparing along a graph across the junction, integrate up to $0$ and use the matching of the derivatives there.

	We integrate by parts using \eqref{Eq.pos.primitive} to put the derivative on the reciprocal denominator, whose derivative is bounded by $C/r_1^2$. The boundary terms and both integrals on the complement are bounded by
	\[C b_0^\sigma+C b_0\int_{C_0 b_0}^{C} r_1^{\sigma-2}\dd r_1\le C b_0^\sigma.\]
	The asserted analyticity follows by Cauchy's formula on a small ball as in Lemma~\ref{Lem.Cauchy}.

	For the weighted version the unweighted integral is bounded by Lemma~\ref{Lem.Cauchy}. Freeze the factor $\omega$ at the first target, since the change of this factor costs at most $C b_0$. For each first derivative $D_1$ of $B$ we have
	\[|\omega(x_*)|\,|D_1 B(L,x)-D_1 B(L_*,x_*)|\le C\big(|L-L_*|+|x-x_*|\big)^\sigma.\]
	This follows by writing $\omega D_1B=D_1(\omega B)-(D_1\omega)B$ and using boundedness of $D_1B$. With this estimate each of the preceding bounds for the remainder and its primitive holds after multiplication by $\omega(x_{*,1})$. In the short interval for the second integral one can replace $\omega(x_{*,1})$ by $\omega(x_{*,2})$ at cost $C b_0$, using the unweighted $C^\beta$ estimate there. This proves the last assertion.
\end{proof}

The unknowns will be $w_j\in\mathcal I_{R,d}$ on the inner intervals and $e_{j,\pm}\in\mathcal O^1_\kappa$ satisfying \eqref{Eq.pos.affine} on the outer intervals. For the moment suppose that
\begin{equation}\label{Eq.pos.ball}
	\sum_j\|w_j\|_{\mathcal I_{R,d}}+\|e-e^0\|_{\mathcal O^1_\kappa}\le M .
\end{equation}
We will estimate the values at $(0,e^0)$ and the derivatives on the entire ball, always in directions satisfying the homogeneous version of \eqref{Eq.pos.affine}. We denote any such derivative in a direction of norm at most $1$ by $D$.

Recall that $E=b+e$ in \eqref{Eq.pos.b}. In the inner interval based at $\gamma_j$ write
\[a_\pm(L)=E_\pm(L,0),\qquad a_\pm^1(L)=\partial_\xi E_\pm(L,0),\]
where the derivative is taken at fixed $s$. Take a smooth even function $\psi$ equal to $0$ on $[-3/4,3/4]$ and $1$ on $|x|\ge7/8$. We define
\begin{equation}\label{Eq.pos.lift}
	P_R E(L,Q)=Q\psi(Q/R)\left(a_\pm(L+\xi)+\int_0^\xi a_\pm^1(L+y)\dd y\right),\qquad \xi=\log(|Q|/R)\le0 .
\end{equation}
Here and below the sign is that of $Q$. The formula is motivated by the fact that $a_\pm^1$ has only $C^\sigma$ regularity on the boundary of $\mathcal D_m$. Both $a_\pm$ and $a_\pm^1$ are holomorphic in $L$. In fact they are locally uniform limits in $\mathcal D_m$ of $E_\pm(L+x,x)$ and $(\partial_\xi E_\pm)(L+x,x)$ as $x\downarrow0$. Thus
\[\partial_L\int_0^\xi a_\pm^1(L+y)\dd y=a_\pm^1(L+\xi)-a_\pm^1(L).\]
Consequently $P_R E/R$ is jointly $C^{1,\sigma}$ in $L,Q/R$ up to the boundary after dividing by $d^\vartheta\e^{\vartheta L}$. For $h=w+P_R E$ we define $W,\Lambda$ in \eqref{Eq.pos.inposition} by \eqref{Eq.pos.gauge} and \eqref{Eq.pos.displ}. In particular $W=Z+w+P_R E$ near $|Q|=R$. By \eqref{Eq.pos.lift}, at $|Q|=R$ the value and the derivatives in $L$ and $\xi$ agree with those of
\[W=Z(Q)+Q E_\pm(L+\xi,\xi),\qquad \Lambda=Q,\qquad \Re\xi\ge0.\]
Here we have used the fact that $w$ and its first derivatives vanish at $|Q|=R$. The bounds in \eqref{Eq.pos.Inorm}, \eqref{Eq.pos.Jnorm} give
\begin{align}
	\left\|\frac{P_R E(L,Rx)}{R d^\vartheta\e^{\vartheta L}}\right\|_{C^{1,\sigma}_{L,x}(|x|\le1)}
	+\|P_0P_R E\|_{\mathcal J^-_{R,d}}
	&\le C_*(\|b\|_{\mathcal O^1_0}+\|e\|_{\mathcal O^1_\kappa}).\label{Eq.pos.liftbound}
\end{align}
Indeed, the support has length at most $2R$ and the dyadic weight on each interval meeting the support is at most $C\sqrt R$. This explains the factor $R^{-3/2}$ in \eqref{Eq.pos.Jnorm}. To obtain the mixed norm, use \eqref{Eq.pos.mixed}.

Let $\mathcal B^{\rm all}$ be the integral in \eqref{Eq.pos.kernel} evaluated on the curves just constructed. More precisely, the source in the $k$-th inner interval has line element $t_k\Lambda_k'(L,S)\dd S$ in the circulation plane. The outer source has line element $\mathrm d\gamma'$ on the paths in Lemma~\ref{Lem.pos.paths}, oriented in the direction of increasing real circulation on the real slice. Thus, for the two outer intervals of the $k$-th point with both paths traversed outwards in $\xi$, the line element in the integral is $Rt_k\e^\xi\dd\xi$ on either side. We use the principal value in Lemma~\ref{Lem.pos.local} at a target on or outside the junction. Define the scaled fields and their remainders by
\begin{equation}\label{Eq.pos.G}
	B_j=v_j\mathcal B^{\rm all},\qquad G_j=\mathsf C(B_j-\mathscr B_0(Q))-\ol v_j U_j .
\end{equation}
In particular, when both the target and source are in the $j$-th interval, the part of $B_j$ corresponding to the kernel $1/w$ is given by the integral in \eqref{Eq.pos.B} using the local coordinates of this interval. The remaining part of $K_p$ at zero is holomorphic.

\begin{lemma}\label{Lem.pos.geometric}
	For $R$ large and $d$ sufficiently small depending on $R,M$, the integrals in \eqref{Eq.pos.G} have no singularities on the chosen paths except for the pole at the target. Their principal values are independent of the admissible deformations of the paths and of the cuts. They are holomorphic in $L$ for a fixed real inner variable $Q\ne0$, and in $(s,\xi)$ in each open outer domain.
\end{lemma}

\begin{proof}
	We first verify the separation of the paths. First take $2r_0\e^2<d_*$ and $h_*/r_0<1/10$. For $r_\gamma\le 2r_0$ the initial curve in local coordinates satisfies $|b|+|b'|+|b''|\le C_1 r_\gamma^\alpha$ with $C_1$ independent of $r_0,h_*$ by \eqref{Eq.pos.trace}, since we can use discs of a fixed radius in the logarithmic variable. Thus for two outer sources or targets at the same marked point, of radii at most $2r_0$, we have
	\begin{align}
		|W(\pm R\e^{\xi(x)})-W(\pm R\e^{\xi(y)})|&\ge c_*R\e^{\max\{x,y\}}\min\{1,|x-y|\},\notag\\
		|W(\pm R\e^{\xi(x)})-W(\mp R\e^{\xi(y)})|&\ge c_*R\e^{\max\{x,y\}}.\label{Eq.pos.sep}
	\end{align}
	Indeed, on such a graph, at fixed $L$, we have almost everywhere
	\[\frac{\mathrm d W}{\mathrm d x}=Q\xi'(x)(Z'(Q)+E+\partial_s E+\partial_\xi E),\qquad |\xi'(x)|\le1+1/m.\]
	Thus $|W/Q-1|+|Z'(Q)-1+E+\partial_s E+\partial_\xi E|$ is at most
	\[C_2r_0^\alpha+C R^{-4}+C_*(1+M)d^\vartheta\]
	by \eqref{Eq.pos.Zbound}, \eqref{Eq.pos.ew} and \eqref{Eq.pos.seedbound}. The first constant $C_2$ is independent of $r_0,h_*$. Choose $r_0$ small and then $R$ large and $d$ small. Integrating the derivative of $W-Q$ between $x$ and $y$ bounds its increment by the preceding small number times $(1+1/m)R\e^{\max\{x,y\}}\min\{1,|x-y|\}$. Now apply \eqref{Eq.pos.pathsep}. If the two paths on opposite sides have ceased to be identical, either the ratio of the radii is bounded away from $1$ or both physical arguments are small. This gives the second inequality also in that case. The same proof applies across the junction on $-1/4\le x\le0$, since there the weighted first derivatives are bounded by \eqref{Eq.pos.Inorm} and \eqref{Eq.pos.liftbound}.

	In $|Q|\le R$ the perturbation has size $O_{R,M}(d^\vartheta\e^{\vartheta\Re L})$ in the norms of Lemma~\ref{Lem.pos.chord}, and in the $C^{1,\beta}$ norm on every fixed compact interval away from $0$. On the same arm use \eqref{Eq.pos.diffchord} near the center. On the rest use the lower chord bound for $Z$ and the separation of the two arms. This gives a lower bound $c|Z(Q)-Z(S)|$ for the perturbed distance. If an inner and an outer point are separated from the junction relative to the junction scale, compare the moduli using $Z(Q)-Q=O(1)$ and \eqref{Eq.pos.sep}. In particular, for $|Q|\le3R/4$ and an outer point at $x\ge0$ the distance is at least $cR\e^x$ as long as both points lie in the small physical neighborhood.

	We next verify the comparison on the regular arcs in the physical circulation variable. For $r_\gamma\ge r_0/2$ we have $|\Im\gamma|\le h_*$ and $|\Im s|\le C h_*/r_0$. Along a graph,
	\[\left|\frac{\mathrm d\gamma}{\mathrm d x}\right|\le (1+1/m)r_\gamma,\qquad \pm\frac{\mathrm d\Re\gamma}{\mathrm d x}=r_\gamma(\cos(\Im s)-y'(x)\sin(\Im s))\ge r_\gamma/2.\]
	Consequently the length of the path between two nearby points on this regular part is bounded by a fixed multiple of the difference of the real parts of the circulations. This holds also across a cut because the two graphs are traversed with the same orientation in $\Re\gamma$. By \eqref{Eq.pos.outposition} at fixed $L$,
	\begin{align}
		\partial_\gamma(z-z_*)&=v_j(Z'(Q)-1+e+\partial_s e+\partial_\xi e),\notag\\
		|\partial_\gamma(z-z_*)|&\le C_*\left((R\e^x)^{-4}+(1+M)\e^{-\kappa x}M_j(s)\right).\label{Eq.pos.graphder}
	\end{align}
	This tends uniformly to zero with $d$ on $r_\gamma\ge r_0/2$. In particular the perturbation has small Lipschitz constant on the physical paths, also for a pair of points on opposite sides of a cut by \eqref{Eq.pos.affine}. For the initial curve apply Taylor's formula on a slightly wider neighborhood of the compact regular arcs. Since its derivative is bounded away from zero there, the required separation follows for close pairs.

	For points separated in the real circulation variable use \eqref{Eq.pos.initialchord} and take $h_*$ sufficiently small. Indeed for $d_j\le r_\gamma\le r_0$ we still have $|\Im\gamma|\le h_*$ and the initial position is within $C h_*$ of the position at $\Re\gamma$ by \eqref{Eq.pos.trace} and the derivative bound for $b$. When $r_\gamma<d_j$ the argument can be large, but the physical position is then within $O_*(d)$ of $z_j$, as is also the case on the inner interval. A pair with one radius less than $r_0/2$ and the other greater than $2r_0$ is separated by a fixed distance in real circulation. These comparisons cover all remaining pairs and also separate the translates by $np$ in the periodic case. The same arguments apply to the holomorphic continuation of the conjugate component by reflection of the paths.

	At fixed $L$ deform one graph into another by linear interpolation of their heights, keeping the target fixed. These paths satisfy \eqref{Eq.pos.path}. The preceding separation estimates hold throughout the deformation. For the local principal value first subtract the simple pole as in Lemma~\ref{Lem.pos.local}. Cauchy's theorem then proves the independence of the paths. When a cut moves on the same side of the target, the additional real segment can be included in either integral by \eqref{Eq.pos.affine}. Translation by a period in \eqref{Eq.pos.kernel} does not change the integrand.

	We verify that we get the same answer if we use the representations from the two different endpoints for a target near the middle of a gap. Write $\gamma=\gamma_j+u_*+\ii v_*$ and suppose that both representations can be used to choose the cut as above. Then $7l/16\le u_*\le9l/16$. Join the two possible cuts by
	\[\gamma'=\gamma_j+u+\ii v_*\varphi(u/l),\qquad 3l/8\le u\le5l/8,\]
	where $\varphi$ is smooth, supported in $(3/8,5/8)$, equals $1$ on $[7/16,9/16]$ and takes values in $[0,1]$. This part of the path is in the common strip. In the logarithmic coordinate from either endpoint the real part is strictly monotone and the slope is bounded by $C h_*/l<1/m$ if $h_*$ is small. This follows by differentiating the logarithm of the distance vector from the endpoint. Thus we can include this segment in either of the two graphs, taking the parts up to the nearer cuts independent of this choice. At the target the principal values agree since the coordinate change has a nonvanishing derivative and the quotient of the two lengths in a symmetric deletion tends to $1$. Hence the integrals agree also in this case.

	To prove holomorphy, fix an interior target. We may take the paths strictly in the open domains except at $\xi=0$, by Lemma~\ref{Lem.pos.paths}. For an outer target we avoid the pole by a small fixed arc in the $\xi$ plane and add the corresponding half-residue. For an inner target we subtract the singularity on a short real interval as in Lemma~\ref{Lem.Cauchy}. For nearby $L$ the paths can be kept fixed in $\xi$ near $0$ and fixed in the physical circulation variable near the cuts, with the intermediate endpoints joined in the open domain. On the fixed interior pieces and the short joining segments the resulting integrals are holomorphic by the usual parameter integral, taking the short segments with endpoints holomorphic in $L$. The integrals at the two centers have bounded integrands for a fixed separated target. The boundary limits needed below follow from the uniform estimates of the next two subsections. Notice also that the imaginary parts of $(s,\xi)$ can be taken to zero along a straight line keeping the real parts fixed in \eqref{Eq.pos.chart}. The real slice is convex in the logarithmic variables. Thus the domain is connected, and the continued integrals are determined by their values on the real slice.
\end{proof}

For the outer target denote $G_j$ in \eqref{Eq.pos.G} by $G_{j,\pm}^{\rm out}(s,\xi)$. We use the following convention for bounds of the velocity and its variations. A bound asserted for the value means the bound at $(w,e)=(0,e^0)$, and a bound for the derivative means the bound for $D$ on \eqref{Eq.pos.ball}. A bound for both gives a bound on the ball for the value with an extra factor $1+M$ by integration along the segment from $(0,e^0)$.

\begin{lemma}\label{Lem.pos.outer}
	The map $(w,e)\mapsto G^{\rm out}$ is real analytic on a neighborhood of \eqref{Eq.pos.ball} in the affine space. We have
	\begin{equation}\label{Eq.pos.outer}
		\|G^{\rm out}(0,e^0)\|_{\mathcal O^0_0}+\|D G^{\rm out}\|_{\mathcal O^0_0}\le C_*+o_{R,M}(1).
	\end{equation}
\end{lemma}

We first estimate the contribution from the neighboring sources. When the target is at a small physical distance from $\gamma_j$, the subtraction of $\ol v_jU_j$ in \eqref{Eq.pos.G} is important. Taking an absolute value before making this subtraction would not give the factor $M_j(s)$ in the velocity estimate.

\begin{proof}[Proof of Lemma~\ref{Lem.pos.outer}. The sources near $\gamma_j$]
	For simplicity we omit the subscript $j$ in the local coordinates. We suppose first that $r_\gamma$ is smaller than a sufficiently small fixed multiple of $r_0$, and split the local kernel $1/w$ at the symmetric cuts of radius $r_0$. The comparison field $\mathscr B_0$ on this part is computed on the same paths in $S$. Outside the cuts take $S=\delta'/t_j$ with real $|\delta'|\ge r_0$. This representation of $\mathscr B_0$ agrees with \eqref{Eq.profile} for real arguments. For complex arguments we use the Laurent continuation on the outer intervals, the symmetry of the two tails and Lemma~\ref{Lem.pos.geometric} for the unperturbed paths. In particular the two residues used at an outer target are those of the corresponding simple poles of the actual and the comparison integrands.

	Write $x=\Re\xi$, $\xi_y=\xi(y)$ on either source graph and $s_y=L+\xi_y$. In the region $|y-x|\le C_0$ the two weights $M_j(s_y),M_j(s)$ are comparable. Near the diagonal divide positions and source differentials by $R\e^x$. In the resulting variables the perturbation of the curve at $(0,e^0)$ and its first variation are bounded in $C^{1,\sigma}$ by
	\begin{equation}\label{Eq.pos.localpert}
		(C_*+o_{R,M}(1)) M_j(s).
	\end{equation}
	For outer points this follows from \eqref{Eq.pos.bbound}, \eqref{Eq.pos.ew} and \eqref{Eq.pos.seedbound}. On the inner side take a sufficiently short part of the interval $|Q|\ge3R/4$, and use \eqref{Eq.pos.Inorm} and \eqref{Eq.pos.liftbound}. Here $\omega(Q/R)=1$. On the entire ball the perturbation due to the unknowns is small in the unweighted norm by \eqref{Eq.pos.ew} and \eqref{Eq.pos.Inorm}. For the part from $b$, take $r_0$ small. Lemma~\ref{Lem.pos.local} and its analyticity assertion give the same bound as \eqref{Eq.pos.localpert} in the joint $C^\sigma$ norm for the difference of the local velocities and for the derivative. In applying that lemma to two close targets, use the same normalizing factor for both. The rest of the region of comparable radii with separated denominators satisfies the same estimates by direct subtraction. We detail the estimate for separated inner sources below.

	For $0\le y<x-C_0$, with $C_0$ large, subtraction of the two outer kernels and multiplication by the source differential give the bound
	\[C_*\e^{y-x}\big(M_j(s)+\e^{y-x} M_j(s_y)\big)\dd y\]
	for the value and the derivative. In fact the denominators have size at least $cR\e^x$ and the position variations are bounded by the corresponding radii times the weights. This integrates to $C_* M_j(s)$. For $y>x+C_0$ subtract from the difference of the two kernels
	\begin{equation}\label{Eq.pos.driftintegrand}
		\frac1S-\frac1{S(1+b_\pm(s_y))},\qquad S=\pm R\e^{\xi_y}.
	\end{equation}
	The resulting bound per unit $y$ is
	\begin{equation}\label{Eq.pos.farkernel}
		C_*\left(\e^{x-y}(M_j(s)+M_j(s_y))+ \big(\e^{-\kappa y}+(R\e^y)^{-4}\big)M_j(s_y)\right).
	\end{equation}
	Indeed, first set both targets to $0$ in the two kernels. The error in their difference is bounded by the first term by the separation and the equality
	\[\frac1{W(Q)-W(S)}+\frac1{W(S)}=\frac{W(Q)}{W(S)(W(Q)-W(S))}.\]
	Next replace $Z(S)/S$ by $1$ and $E_\pm$ by $b_\pm$ in the remaining difference. The error from the latter replacement gives the factor $\e^{-\kappa y}$. For the former use
	\[\frac1a-\frac1{a+b}=\frac{b}{a(a+b)},\qquad a=Z(S)/S,\qquad b=b_\pm(s_y),\]
	and \eqref{Eq.pos.Zbound}. This proves \eqref{Eq.pos.farkernel} also for the derivative. Its integral is bounded by $C_* M_j(s)$ since $M_j(s_y)\le\e^{\vartheta(y-x)}M_j(s)$ and $\vartheta<\kappa<1$.

	By $\delta'=t_j S$, \eqref{Eq.pos.driftintegrand} times $\dd S$ is
	\[\left(\frac1{\delta'}+\frac{v_j}{z_j-z_*(\gamma_j+\delta')}\right)\dd\delta' .\]
	Thus its integral up to the two cuts, after multiplication by $(2\pi\ii)^{-1}$, cancels the corresponding part of $v_j\ol U_j$ in the conjugate velocity except for the integrals from $0$ to the lower endpoints at $y=x+C_0$. In making this comparison the added $1/\delta'$ has zero principal value on the real symmetric interval. In logarithmic coordinates the integrand of the remainder, up to a sign, is $b_\pm(s')/(1+b_\pm(s'))$. We integrate it from $\Re s'=-\infty$ along the horizontal line ending at $s'=s_{x+C_0}$. This is allowed by \eqref{Eq.pos.trace} and the fixed margin in the proof of \eqref{Eq.pos.bbound}. For each fixed $L$ the vertical segment used in closing the path at $-\infty$ has a finite length and its integral tends to zero. The primitive and its derivative at the upper endpoint are bounded by $C_*M_j(s)$. Here we took $r_\gamma$ small enough so that $x+C_0$ occurs before the cuts.

	We explain the estimates for differences in $(s,\xi)$ on the separated outer intervals. For two sets of parameters at distance $b_0$ choose the paths in Lemma~\ref{Lem.pos.paths}. At a fixed $y$ the arguments of the source differ by at most $C_*b_0$. As in the proof of \eqref{Eq.pos.primitive}, we can join these arguments at fixed $y$ by a path of length at most $C_* b_0$. For two target arguments of different real parts in $\xi$, move each $\Re\xi$ to the larger of the two, keeping $s$ fixed, then compare at this common $\Re\xi$ by the preceding fixed-$y$ construction. All these paths have length $O_*(b_0)$ and remain in the corresponding closed domain. The derivatives of the subtracted kernels with respect to the target and source coordinates satisfy the same bounds as the kernels, by \eqref{Eq.pos.localpert} and the differentiated identities above. Hence the difference costs at most $C_* b_0$ times the same majorants.

	The remaining difference of the line elements is $\mathrm d(\xi_{y,1}-\xi_{y,2})$. Integrate it by parts against the coefficient of $\dd\xi_y$. The derivative of the coefficient along one graph satisfies the same majorants, since $|\xi_y'|\le 1+1/m$ almost everywhere. The endpoints in $y$ move by at most $C_*b_0$. Their contributions are thus bounded by $C_* b_0 M_j(s)$. The same conclusions hold after variation with respect to the unknowns. This proves the joint estimates for the separated outer sources.

	Finally, we consider the inner sources separated from the target by at least $c_* R\e^x$. At the linear level a variation $H$ of $h=w+P_R E$ gives a position variation $H+Vg(H)$ and a density variation $g'(H)$, where $g(H)$ is the linear expression in \eqref{Eq.pos.gauge}. The two terms involving $g(H)$ combine into a derivative in the source variable and give zero after integration. We include the entire support of $\chi$ in this separated part. By \eqref{Eq.pos.Inorm}, \eqref{Eq.pos.liftbound} and the Cauchy-Schwarz inequality,
	\begin{equation}\label{Eq.pos.Lone}
		\int_{|S|\le R}(|H|+|\partial_L H|)\dd S\le C_* R^2 d^\vartheta\e^{\vartheta\Re L}.
	\end{equation}
	This holds for the initial lift and for unit variations. In fact, for $w$ or $\partial_Lw$ we use the embedding of $X_{\rm d},U_{\rm d}$ into $L^2$, and for the lift we use its pointwise bound. Multiplying \eqref{Eq.pos.Lone} by $C(R\e^x)^{-2}$ bounds the separated contribution by $C_* M_j(s)$. The change in the target alone is bounded by $C_* R(R\e^x)^{-1}M_j(s)$. Both estimates hold also for first derivatives in the logarithmic variables.

	To justify the linearization just used for a possibly nonzero target perturbation, keep the target fixed in the separated region and expand in the source only. At fixed $R,M$ the inner displacements are $O_{R,M}(d^\vartheta\e^{\vartheta\Re L})$ in Lemma~\ref{Lem.pos.chord}. The terms of order at least two, and their variations in unit directions of \eqref{Eq.pos.ball}, are $O_{R,M}((d^\vartheta\e^{\vartheta\Re L})^2)$, also for the first derivatives of the field. When the time derivative hits the density, integrate $\partial_Lg'$ by parts. There is no endpoint contribution at the centers since $|\dot g|\le C\|k\|_{U_*}|S|^{1+\mu}$, and the resulting product with $W'=O(1/|S|)$ is integrable. One can first do this on $|S|\ge b_0$ and then let $b_0\to0$. Division by $M_j(s)$ therefore gives $o_{R,M}(1)$ for these remainders. This proves the estimates for the local part of the velocity.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{Lem.pos.outer} continued]
	There are three more contributions for a target near $\gamma_j$. The first one comes from the two tails of the comparison field outside the symmetric cuts. By \eqref{Eq.pos.Zbound} and the cancellation of $1/S$ for opposite signs, for any target $W_0$ with $|t_j W_0|\le r_0/2$,
	\begin{equation}\label{Eq.pos.basetail}
		\left|\int_{|\delta'|\ge r_0}\frac{\dd\delta'}{t_j W_0-t_j Z(\delta'/t_j)}\right|\le C_*(|t_j W_0|+|t_j|^4).
	\end{equation}
	Indeed, the difference after adding $1/\delta'$ is bounded by $C_*(|t_jW_0|/|\delta'|^2+|t_j|^4/|\delta'|^5)$. The same bound holds after a logarithmic derivative in $t_j$ at fixed $W_0$, and the derivative in $W_0$ is bounded after integration by $C_*|t_j|$. For $W_0=Z(Q)$ this gives $C_*r_\gamma$, also for first derivatives in $s,\xi$.

	The second contribution is the integral of $K_p(w)-1/w$ from the sources in the local interval, and the third one is the integral of $K_p$ over the rest of the sheet. Both are holomorphic in a fixed neighborhood of the target and of the respective source positions, by the separation proved in Lemma~\ref{Lem.pos.geometric}. We subtract their initial values at $z_j$, which accounts for the remaining part of $v_j\ol U_j$. We claim that the resulting differences and their variations are bounded by
	\begin{equation}\label{Eq.pos.remote}
		C_*\big(r_\gamma+R|t|+(R|t|)^\kappa\big)+o_{R,M}(1) M_j(s).
	\end{equation}
	The same bound holds for their local $C^\sigma$ norms. To see this, for an outer source near $\gamma_k$ put $r'=|\gamma'-\gamma_k|=R|t_k|\e^y$. Its displacement from the initial curve, and its unit variation, satisfy at the base point and on the ball, respectively,
	\begin{equation}\label{Eq.pos.remotesource}
		|z(t,\gamma')-z_*(\gamma')|\le C_*\big(|t|+r'\e^{-\kappa y}M_k(s_y)\big).
	\end{equation}
	For the value at a general point of the ball include a factor $1+M$. This follows from \eqref{Eq.pos.outposition} and \eqref{Eq.pos.seedbound}, and the same holds for the derivatives in the logarithmic variables. The contribution after integration is bounded by $C_*(|t|+(R|t|)^\kappa)$, since
	\[\int_0^{x_a}(r')^2\e^{-\kappa y}\dd y=(R|t_k|)^\kappa\int_{R|t_k|}^{r_a}(r')^{1-\kappa}\dd r'\le C_*(R|t|)^\kappa.\]
	For the initial field we can deform each outer source path to the real interval leaving out only the short parts of size $O_*(R|t|)$ at the centers. Indeed, first continue radially to $0$ with the fixed argument of the endpoint and close the path at a smaller radius. The integrand is bounded there with respect to the physical line element and \eqref{Eq.pos.trace} applies. The omitted radial integrals are $O_*(R|t|)$ independently of the argument. Each inner source has total variation of circulation bounded by $C_*R|t|$ and has bounded position. The target differs from $z_j$ by $O_*(r_\gamma+|t|)$. This proves \eqref{Eq.pos.remote}. For differences use the same integration by parts in the path differential and in $\partial_Lg'$ as in the local estimate. The omitted radial integrals have logarithmic derivatives of order $O_*(R|t|)$ by differentiating their endpoints. Corrections involving the inner area variables can contribute constants depending on $R,M$ multiplied by $R|t|$ and therefore are $o_{R,M}(1) M_j(s)$. Since $\kappa>\vartheta$ and $R|t|=a_jr_\gamma\e^{-x}$, the bound in \eqref{Eq.pos.remote} suffices.

	If the target stays away from the marked points, $M_j(s)$ has a positive lower bound. In a fixed neighborhood of such a target the first derivatives of the physical curve are uniformly $C^\sigma$ in the outer coordinates. The perturbation due to the unknowns is small in this norm at fixed $R,M$ by \eqref{Eq.pos.ew}. Use Lemma~\ref{Lem.pos.local} with the physical circulation as the scale. The part from separated sources is bounded as above without subtracting the initial field. The comparison field is bounded by \eqref{Eq.pos.Zbound} and \eqref{Eq.profile}. This gives the required bounds also on the overlap, by \eqref{Eq.pos.affine}. All the local estimates at close targets imply the corresponding full weighted bounds since the chosen neighborhoods have fixed size in the indicated coordinates. Analyticity follows by taking small complex perturbations of the unknowns preserving \eqref{Eq.pos.affine} and applying Cauchy's formula to the bounded difference quotients. This proves \eqref{Eq.pos.outer}.
\end{proof}

We go back to the notation in \eqref{Eq.pos.B}-\eqref{Eq.pos.P}. In the inner interval of the $j$-th point set
\begin{align}
	E_j^{\rm in}&=\mathscr P(W_j,\Lambda_j)-B_j+v_j\ol U_j,\qquad E_{j,c}^{\rm in}=\lim_{Q\to0\pm}E_j^{\rm in},\label{Eq.pos.innerE}\\
	\mathscr R_j&=E_j^{\rm in}+\chi(Q)\frac{Y_j'}V(E_j^{\rm in}-E_{j,c}^{\rm in}),\notag\\
	f_j^{\rm in}&=P_0h_j+\chi_0(Q/R)\mathcal T w_j-\mathsf C\mathscr R_j,\qquad h_j=w_j+P_R E_j.\label{Eq.pos.innerf}
\end{align}
These identities first define the functions pointwise away from $Q=0$. In particular, we need no estimate on $Q\partial_Q h_j$ and $\mathcal T w_j$ separately in $\mathsf C Y_\beta$ at a center. Here the sign in $E_{j,c}^{\rm in}$ depends on the half-line. The existence of these limits will follow in the proof of the next lemma. Since $\Lambda_j=Q$ and $Y_j=h_j$ outside the support of $\chi$, by \eqref{Eq.profile} and \eqref{Eq.pos.G},
\begin{equation}\label{Eq.pos.outerband}
	f_j^{\rm in}=G_j+\chi_0(Q/R)\mathcal T w_j,\qquad R/8\le|Q|\le R .
\end{equation}

\begin{lemma}\label{Lem.pos.inner}
	The map $(w,e)\mapsto f^{\rm in}$ is real analytic on a neighborhood of \eqref{Eq.pos.ball}, and
	\begin{equation}\label{Eq.pos.inner}
		\sum_j\left(\|f_j^{\rm in}(0,e^0)\|_{\mathcal J^-_{R,d}}+\|D f_j^{\rm in}\|_{\mathcal J^-_{R,d}}\right)\le C_*R^{-1}+o_{R,M}(1).
	\end{equation}
\end{lemma}

\begin{proof}
	We first consider $|Q|\le R/8$. Denote by $W^c,\Lambda^c$ the functions on the whole line given by \eqref{Eq.pos.gauge}-\eqref{Eq.pos.displ} with $h=w_j$, where $w_j$ is zero outside $[-R,R]$. Thus $W^c=W_j$, $\Lambda^c=\Lambda_j$ on $|Q|\le3R/4$. We claim that
	\begin{equation}\label{Eq.pos.Frep}
		B_j-v_j\ol U_j=\mathscr B(W^c,\Lambda^c)(Q)+F_j(L,W_j(Q)),\qquad |Q|\le R/8,
	\end{equation}
	where $F_j(L,\eta)$ is holomorphic in $|\eta|<R/4$, and for the value and the first variation we have
	\begin{equation}\label{Eq.pos.Festimate}
		\sup_{|\eta|<R/4}(|F_j|+|\partial_L F_j|)(L,\eta)\le (C_*+o_{R,M}(1))d^\vartheta\e^{\vartheta\Re L}.
	\end{equation}

	To see this, use the target $z_j+tU_j+v_jt_j\eta$ in $B_j$ and the target $\eta$ in the integral for $\mathscr B(W^c,\Lambda^c)$. Before integration cancel the two terms with the kernel $1/w$ on $|S|\le3R/4$. All remaining denominators are separated from zero, after removing the removable singularity in $K_p(w)-1/w$. On $3R/4<|S|\le R$ the two positions differ by $P_RE_j$ and the densities are $1$. The distances to the target have size at least $cR$, so \eqref{Eq.pos.liftbound} gives the claimed estimate from this interval. Terms from differentiating the denominators, including the derivative in $L$, satisfy the same estimate since the scaled perturbations and their derivatives are small. For $|S|>R$ the comparison position is $Z(S)$. We may use the outer paths of Lemma~\ref{Lem.pos.paths} up to the symmetric cuts and the two rays $S=\delta'/t_j$ afterwards. For this deformation at infinity, first add $1/S$ to the integrand. Its integral is zero on the two opposite paths and the remaining expression is $O_R(|S|^{-2})$ at infinity. Hence the deformation follows from \eqref{Eq.pos.Zbound} and Cauchy's theorem. We can take identical paths on both sides up to the two cuts.

	The estimates for the outer sources in Lemma~\ref{Lem.pos.outer} apply with $x=0$ and both targets equal to $\eta$. More explicitly, the bound on $0\le y\le C_0$ follows from the distance $cR\e^y$ and \eqref{Eq.pos.localpert}. For $y>C_0$ we use \eqref{Eq.pos.farkernel} with $M_j(L)$ in place of $M_j(s)$. The integral of \eqref{Eq.pos.driftintegrand} cancels the local part of $v_j\ol U_j$ with a remainder bounded by $C_*M_j(L)$. By \eqref{Eq.pos.basetail} and \eqref{Eq.pos.remote} the other contributions are bounded by $C_*((R|t|)^\kappa+R|t|)+o_{R,M}(1)M_j(L)$. As in the proof of Lemma~\ref{Lem.pos.outer}, on these separated paths the estimates hold for the first differences divided by the distance in $L$. Holomorphy in $L$ thus gives \eqref{Eq.pos.Festimate}. This proves the claim.

	Now use Proposition~\ref{Prop.pos.residual} with $F=F_j$. It gives the two limits in \eqref{Eq.pos.innerE}. By \eqref{Eq.pos.analytic} we obtain on $|Q|\le R/8$
	\begin{align*}
		f_j^{\rm in}
		&=-\mathsf C\mathcal N(w_j,\partial_Lw_j)+\mathsf C F_j(L,W^c)\\
		&\quad+\mathsf C\left\{\chi(Q)\frac{Y_j'}V\big(F_j(L,W^c)-F_j(L,W^c(0\pm))\big)\right\}.
	\end{align*}
	In particular the linear terms which may only belong to $Y_\beta$ have disappeared. Except for $\mathsf C F_j(L,Z(Q))$, the right hand side is at least quadratic in $(w_j,\partial_Lw_j,F_j)$. On this fixed interval its norm and the norm of its first variation in $\mathcal A^\rho_\vartheta(Y_{\rm d})$ are bounded by $C_{R,M}d^{2\vartheta}$. Indeed, we apply the analytic estimates of Proposition~\ref{Prop.pos.residual} near the centers and the ordinary $C^\beta$ estimates on the complementary compact intervals. The same estimates with $C^\rho$ dependence on $L$ follow from the product inequality in $C^\rho$ for bounded multilinear maps, putting the weight $\e^{-\vartheta L}$ on one factor. Thus these terms give $o_{R,M}(1)$ in \eqref{Eq.pos.inner}.

	For the term $\mathsf C F_j(L,Z(Q))$ the norm in $\mathcal A^\rho_\vartheta(Y_{\rm d})$ on $|Q|\le R/8$ is bounded by
	\[(C_*+o_{R,M}(1))\sqrt R\,d^\vartheta .\]
	In fact, on the fixed neighborhoods of the centers use the holomorphic primitive in the proof of Proposition~\ref{Prop.pos.residual}. Elsewhere use \eqref{Eq.pos.Festimate} and Cauchy's estimate in discs of radius $cR$ about $Z(Q)$. The scaled $C^\beta$ norm on each dyadic interval is bounded by $(C_*+o_{R,M}(1))d^\vartheta$ after multiplication by $\e^{-\vartheta L}$, also for one derivative in $L$. The dyadic weights are at most $C\sqrt R$, and the same factor suffices for the $L^2$ norm. Indeed, the sum of the squares of the $L^2$ bounds over the dyadic intervals of lengths $2^k\le R$ is bounded by $C d^{2\vartheta}\sum_{2^k\le R}2^k\le 2CR d^{2\vartheta}$. The coefficient of the first norm in \eqref{Eq.pos.Jnorm} is $d^{-\vartheta}R^{-3/2}$ and the second term is absent in this region. This gives $C_*/R+o_{R,M}(1)$.

	It remains to prove \eqref{Eq.pos.inner} on $R/8\le|Q|\le R$. The integral term in \eqref{Eq.pos.outerband} vanishes on the support of $\omega(Q/R)$. By \eqref{Eq.pos.tail} with $R$ replaced by $R/8$, its contribution to \eqref{Eq.pos.inner} is bounded by $C/R$. For $G_j$ we claim that
	\begin{equation}\label{Eq.pos.Gband}
		H_j(L,x)=\frac{G_j(L,Rx)}{d^\vartheta\e^{\vartheta L}},\qquad \|H_j\|_{C^\rho_L C^\beta_x}+\|\omega H_j\|_{C^\sigma_{L,x}}\le C_*+o_{R,M}(1)
	\end{equation}
	on $1/8\le|x|\le1$, for the value and the derivative. As in Lemma~\ref{Lem.pos.outer} subtract the comparison kernel on the same paths and subtract the drift. Near $|x|=1$ the estimate follows from Lemma~\ref{Lem.pos.local}, \eqref{Eq.pos.mixed} and \eqref{Eq.pos.localpert} applied across the junction. On a compact subinterval of $1/8\le|x|<1$, the scaled displacement
	\[\frac{w_j(L,Rx)+P_R E_j(L,Rx)}{R d^\vartheta\e^{\vartheta L}}\]
	satisfies a $C^\rho_L C^{1,\beta}_x$ bound and a joint Lipschitz bound by \eqref{Eq.pos.Inorm} and \eqref{Eq.pos.liftbound}. After multiplication by $\omega$ it satisfies the joint $C^{1,\sigma}$ bound. Hence Lemma~\ref{Lem.Cauchy} gives the first bound in \eqref{Eq.pos.Gband} on the local real interval, and the weighted assertion of Lemma~\ref{Lem.pos.local} gives the second one. The estimates for the difference from the unperturbed curve and for the variation follow by differentiating the analytic maps in the two lemmas.

	For the separated sources the proof for $x=0$ in the logarithmic coordinate of Lemma~\ref{Lem.pos.outer} applies without change in the constants except for the fixed lower bound $1/8$ on the scaled target radius. In particular, in \eqref{Eq.pos.Lone} one takes the whole support of $g$ in the separated interval and uses a lower bound $cR$ on the two denominators. All the estimates for the separated sources hold for first derivatives in $L,x$ in the present coordinates. This proves \eqref{Eq.pos.Gband}. The $L^2$ norm and the weighted dyadic norms in \eqref{Eq.pos.Jnorm} now cost a factor at most $C\sqrt R$. Division by $R^{3/2}$ gives the result. The estimates on the two parts of the interval combine by taking differences through their common endpoint, also for the mixed norms. The pointwise holomorphy in $L$ gives holomorphy with values in the indicated spatial spaces. Indeed, by the estimates just proved, the function is continuous in the spatial norm. Its integral over a triangle in $\mathcal D_m$ vanishes at every $Q\ne0$ and hence in this norm. We can therefore apply Morera's theorem. To obtain analyticity in the unknowns apply the same estimates on small complex balls and use Cauchy's formula as in Proposition~\ref{Prop.pos.residual}.
\end{proof}
\subsection{Solution of the nonlinear equation and its first correction}\label{Sub.1957}

We first solve the outer equation with a given right hand side. By \eqref{Eq.pos.outposition}, the derivative at a fixed circulation multiplied by $\ol v_j$ is
\[\ol v_j U_j+Z(Q)-QZ'(Q)-Q\partial_\xi e_{j,\pm}.\]
Here the derivative in $\xi$ is taken at fixed $s$. Accordingly, define
\begin{equation}\label{Eq.pos.updateouter}
	\widetilde e_{j,\pm}=\frac{\pm1}R I(G_{j,\pm}^{\rm out}),\qquad \widetilde E_{j,\pm}=b_{j,\pm}+\widetilde e_{j,\pm}.
\end{equation}
By \eqref{Eq.pos.integration} and \eqref{Eq.profile},
\begin{align}
	-Q\partial_\xi\widetilde e_{j,\pm}&=G_{j,\pm}^{\rm out},\label{Eq.pos.outeqn}\\
	tU_j+W_j^0(t,\delta)+v_j\delta\widetilde e_{j,\pm}
	&=\int_0^\infty t\e^{-y}\mathsf C\mathcal B^{\rm all}(t\e^{-y},\gamma)\dd y.\label{Eq.pos.timeprimitive}
\end{align}
In fact, $\ol v_j\partial_t W_j^0=Z-QZ'=\mathsf C\mathscr B_0$ and $W_j^0$ tends to $0$ as $y\to\infty$ with $t$ replaced by $t\e^{-y}$. The same holds for the displacement due to $\widetilde e$ by Lemma~\ref{Lem.pos.integration}. The right hand side of \eqref{Eq.pos.timeprimitive} agrees in the two representations in each overlap, by Lemma~\ref{Lem.pos.geometric}. Thus $\widetilde e$ satisfies \eqref{Eq.pos.affine}. In particular by Lemmas~\ref{Lem.pos.integration} and \ref{Lem.pos.outer} and the comparison on the overlaps following \eqref{Eq.pos.seedbound}, we obtain
\begin{equation}\label{Eq.pos.etilde}
	\|\widetilde e(0,e^0)-e^0\|_{\mathcal O^1_\kappa}+\|D\widetilde e\|_{\mathcal O^1_\kappa}\le C_*/R+o_{R,M}(1).
\end{equation}

For the inner equation put
\begin{equation}\label{Eq.pos.updateinner}
	f_j=\begin{cases}
		f_j^{\rm in}-P_0P_R\widetilde E_j,& |Q|\le R,\\
		0,& |Q|>R,
	\end{cases}
	\qquad \widetilde w_j=\mathcal H_R f_j .
\end{equation}
We point out that it is important to use the new value $\widetilde E_j$ in this formula. Indeed at $Q=\pm R$, by \eqref{Eq.pos.lift}, \eqref{Eq.pos.outeqn} and \eqref{Eq.pos.outerband},
\begin{equation*}
	P_0P_R\widetilde E_j=-Q\partial_\xi\widetilde E_{j,\pm}(L,0)=G^{\rm out}_{j,\pm}(L,0)=f_j^{\rm in}(L,\pm R).
\end{equation*}
Hence the extension by zero is bounded from $\mathcal J^-_{R,d}$ to $\mathcal J_{R,d}$ on these differences. For instance, if $x$ is inside $[-1,1]$, $y$ is outside and $x_0$ is the intervening endpoint, the difference between the extended values is bounded by the seminorm on the interval times $|x-x_0|^\sigma\le |x-y|^\sigma$ in the scaled boundary norm. The same argument applies with exponent $\beta$ to the dyadic intervals. The boundary identity also holds after taking the first variation or the difference at two values of $L$. Thus no constant depending on $R$ is introduced by extension. By \eqref{Eq.pos.liftbound}, \eqref{Eq.pos.inner}, \eqref{Eq.pos.etilde} and Lemma~\ref{Lem.pos.join}, we have
\begin{align}
	\sum_j\|\widetilde w_j(0,e^0)\|_{\mathcal I_{R,d}}&\le C_*+o_{R,M}(1),\notag\\
	\sum_j\|D\widetilde w_j\|_{\mathcal I_{R,d}}&\le C_*/R+o_{R,M}(1).\label{Eq.pos.wtilde}
\end{align}
The term of order $1$ in the first inequality is allowed because $P_0P_R b_j$ does not depend on the unknown functions.

Choose $M$ larger than $4(C_*+1)$ for a common constant in \eqref{Eq.pos.etilde} and \eqref{Eq.pos.wtilde}. With $M$ fixed, take $R$ so large that $C_*/R<1/16$. With $M,R$ fixed, decrease $d$ until the remainders in both estimates are less than $1/16$. The image of the center is then at distance less than $M/2$ from the center, and the sum of the two derivative bounds is at most $1/4$. In particular the map $(w,e)\mapsto(\widetilde w,\widetilde e)$ is a contraction with constant at most $1/2$ from the closed ball \eqref{Eq.pos.ball} into itself. All the spaces are complete with the above norms. For example, a Cauchy sequence in the inner space converges on compact subsets together with its $L$ derivative in $U_{\rm d}$, and the stronger norm of the function is preserved by convergence in $X_{\rm d}$. The affine relations are closed. We obtain a fixed point.

\begin{proof}[Proof of Theorem~\ref{Thm.pos}]
	Define $z$ by \eqref{Eq.pos.inposition} and \eqref{Eq.pos.outposition} at the fixed point, for $0<t<T_+=d/R$. On the real axis, $\Lambda_j$ is increasing and its derivative is between $1/2$ and $2$ by \eqref{Eq.pos.gchord}. Its one-sided limits at $0$ are $0$. Thus \eqref{Eq.pos.inposition} defines the position at the actual circulation $\gamma$. The values and the first derivatives agree at the two junctions for each $j$ by \eqref{Eq.pos.lift}. This proves the regularity assertion. The singular integral in the physical circulation variable is exactly $\mathcal B^{\rm all}$, since we may take the outer paths real and the change of circulation in the inner intervals preserves the principal value.

	On the outer intervals, \eqref{Eq.pos.br} follows from \eqref{Eq.pos.outeqn}. On the inner intervals, applying the operator in \eqref{Eq.pos.cut} to the fixed point equation \eqref{Eq.pos.updateinner} and using \eqref{Eq.pos.innerf}, we get $\mathscr R_j=0$. By Proposition~\ref{Prop.pos.residual} and \eqref{Eq.pos.Frep} we have $E_j^{\rm in}=0$. Indeed, $E_{j,c}^{\rm in}=0$ on each arm and $1+\chi Y_j'/V$ does not vanish. At fixed $\gamma$,
	\[t\partial_t Q=-\frac{Q+g+\dot g}{1+g'},\qquad v_j\ol{\partial_t z}=v_j\ol U_j+\mathscr P(W_j,\Lambda_j).\]
	Thus \eqref{Eq.pos.br} holds also in the inner intervals.

	In the inner intervals $\mathscr P$ is bounded. In fact $Q V$ is bounded at the centers, and the perturbations and their derivatives in \eqref{Eq.pos.P} satisfy \eqref{Eq.pos.gchord}-\eqref{Eq.pos.area}. On the outer intervals use \eqref{Eq.pos.Zbound}, \eqref{Eq.pos.outer} and \eqref{Eq.pos.G}. Thus $\partial_t z$ is uniformly bounded. For each fixed $\gamma$ outside the marked points the position tends to $z_*(\gamma)$ as $t\downarrow0$ by \eqref{Eq.pos.outposition} and \eqref{Eq.pos.ew}. Integrating the bound for $\partial_t z$ at each such $\gamma$ proves \eqref{Eq.pos.motion}.

	We prove \eqref{Eq.pos.regular}. Every compact interval disjoint from the marked points has a fixed complex neighborhood covered by the outer representations for real $t$ sufficiently small. By \eqref{Eq.pos.Zbound}, \eqref{Eq.pos.outposition} and the pointwise estimate of Lemma~\ref{Lem.pos.integration} in \eqref{Eq.pos.updateouter}, the displacement from $z_*$ is bounded there by $C_J t$. Thus all its spatial derivatives are $O_{J,k}(t)$ on a slightly smaller neighborhood. In the velocity integral, take a short fixed arc containing the target in its interior and subtract the simple pole there. On this arc the integrand after subtraction is a smooth function of the first chord quotient, the tangent at the target and
	\[\frac{z(t,\gamma)-z(t,\gamma')-z_\gamma(t,\gamma)(\gamma-\gamma')}{(\gamma-\gamma')^2}.\]
	These expressions differ from their initial values by $O_{J,k}(t)$ in $C^k$ by Taylor's formula. The principal value of the simple pole is given by the difference of the endpoint logarithms times its coefficient. On the separated part of the integral use \eqref{Eq.pos.motion} at the sources and differentiate at the target. It follows that $\partial_t z-m_*=O_{J,k}(t)$ in $C^k(J)$. Integration in $t$ proves \eqref{Eq.pos.regular}.

	We next verify the lower chord bound. In an inner interval use the estimate $|W_j(Q)-W_j(S)|\ge c_*|Z(Q)-Z(S)|$ in the proof of Lemma~\ref{Lem.pos.geometric}, the lower chord bound for $Z$ and $|\Lambda_j'|\le2$. The estimates in \eqref{Eq.pos.sep} on the real axis give the same lower bound in physical variables up to the fixed radius $r_0$, including across the junctions. For a point with $|Q|\le3R/4$ and one outside the inner interval, use the lower bound $c_*R\e^x$ in that proof. Away from the marked points use the uniform convergence of the first derivatives on compact subarcs, by \eqref{Eq.pos.Zbound} and \eqref{Eq.pos.ew}. All remaining pairs, separated by a fixed distance in $d_p$, are treated by \eqref{Eq.pos.initialchord} and \eqref{Eq.pos.motion}. This also proves separation of the limiting endpoints from the points of different circulation. The two endpoints corresponding to the same circulation are distinct by the following calculation.

	For fixed $R,d$ the estimates for the solution give a bound $C t^\vartheta$ on $w_j,P_R E_j$ in the spatial norms restricted to $|Q|\le R$. In particular, on the positive side,
	\begin{align}
		|\Lambda_j'-1|+|\Lambda_j/Q-1|&\le Ct^\vartheta Q^\mu,\notag\\
		|Y_j(L,Q)-Y_j(L,S)|&\le Ct^\vartheta Q^\mu |Z(Q)-Z(S)|,\qquad 0<S<Q<r.\label{Eq.pos.distortion}
	\end{align}
	The same estimates hold on the negative side after reflection. Thus $W_j(0\pm)=\pm c+O(t^\vartheta)$, which gives \eqref{Eq.pos.centers}. On compact subintervals of the punctured inner interval, the change of variable and its inverse differ from the identity by $O(t^\vartheta)$ in $C^{1,\beta}$. For the inverse use $(\Lambda_j^{-1})'=1/(\Lambda_j'\circ\Lambda_j^{-1})$ and the lower bound on $\Lambda_j'$. Thus $W_j\circ\Lambda_j^{-1}-Z=O(t^\vartheta)$ in this norm by smoothness of $Z$ there. On each fixed bounded interval of outer $Q$ the error $QE_{j,\pm}$ is also $O(t^\vartheta)$ in $C^{1,\beta}$ by \eqref{Eq.pos.bbound}, \eqref{Eq.pos.ew} and the outer norm of $e$. Since the first derivatives agree at the junctions this proves \eqref{Eq.pos.asymptotic}.

	In the next formula $p$ is the parameter in \eqref{Eq.clock}. Take $Q=\pm\Gamma(p)$, $p\downarrow0$. By \eqref{Eq.corelimits} and \eqref{Eq.pos.distortion},
	\[z(t,\gamma_j+t_j\Lambda_j(L,Q))-C_j^\pm(t) =\pm\frac{t}{\ol v_j}\,ap\e^{\ii(B/p+\theta_0)}(1+o(1)).\]
	Here $t$ is fixed. The factor $1+o(1)$ has an argument tending to $0$. Hence any continuous argument of the left hand side equals $B/p+O_t(1)$ and \eqref{Eq.pos.angle} follows from $aB=\sqrt{B/(2\pi)}$.

	Finally, if one more marked point varies in a compact subarc as in the theorem, all separations between the prescribed circulations have a uniform positive lower bound. The analytic bounds at the new point follow from analyticity on a fixed neighborhood. The numbers $v_j,U_j$ are uniformly bounded and $|v_j|$ is bounded from below. For $U_j$ use the subtraction of $1/(v_j(\gamma-\gamma'))$ near the target and the $C^{1,\alpha}$ norm of the trace. Thus the choices above, including $T_+$, are uniform.

	To see that two choices give different vorticities, fix one of the extra points and call it $\gamma_a$. The second solution is regular in a fixed neighborhood of $\gamma_a$, and converges there in $C^1$ to $z_*$. In a small fixed ball about $z_*(\gamma_a)$ the support of its vorticity is contained in a finite length arc for all sufficiently small $t$, by \eqref{Eq.pos.motion} and \eqref{Eq.pos.initialchord}. In the same ball the first sheet has an arm of infinite length by \eqref{Eq.pos.distortion} and \eqref{Eq.corelimits}. Indeed $|W_j'|\ge|V|/2$ near the endpoint and $|V(Q)|\ge c/|Q|$. The support of the circulation measure contains every point of this arm, since every open neighborhood has a preimage containing an interval. Its one-dimensional Hausdorff measure in the ball is infinite, by applying the length formula on compact embedded subarcs and letting their endpoints tend to the center. This proves the last assertion.
\end{proof}

We give two extensions of Theorem~\ref{Thm.pos}. In the first one the vortices on different components can have different signs. We use the absolute circulation as the parameter of each component. This allows us, for instance, to prescribe a total circulation equal to zero.

\begin{corollary}\label{Cor.posfinite}
	Let $P_l>0$, $\tau_l\in\{1,-1\}$, $\T_l=\R/(P_l\Z)$, $1\le l\le n$. Suppose that the closed curves $z_{l,*}:\T_l\to\C$ are pairwise disjoint and satisfy Definition~\ref{Def.trace} with $p=0$. We allow a component with no marked point, in which case $z_{l,*}$ is real analytic on the whole circle and satisfies \eqref{Eq.pos.initialchord}. Write $l(j)$ for the component containing the marked point $\gamma_j$. Set $\mathsf C_j=\id$ for $\tau_{l(j)}=1$ and $\mathsf C_j=\mathsf C$ for $\tau_{l(j)}=-1$.

	For $Z$ as in Definition~\ref{Def.profile}, there is a solution of
	\begin{equation}\label{Eq.pos.system}
		\ol{\partial_t z_l(t,\gamma)} =\frac1{2\pi\ii}\sum_{k=1}^n\tau_k\pv\int_{\T_k} \frac{\dd s}{z_l(t,\gamma)-z_k(t,s)},\qquad 0<t<T_+,
	\end{equation}
	at all unmarked circulations, with the properties of Theorem~\ref{Thm.pos} on each component. The components remain at a positive distance from one another. Denote by $\ol{m_{l,*}(\gamma)}$ the right hand side of \eqref{Eq.pos.system} evaluated on the initial curves. In \eqref{Eq.pos.regular} take $m_*=m_{l,*}$. In \eqref{Eq.pos.asymptotic} and \eqref{Eq.pos.centers} take $U_j=m_{l(j),*}(\gamma_j)$ and replace $Z,c$ by $\mathsf C_j Z,\mathsf C_j c$, respectively. In \eqref{Eq.pos.angle} replace $\theta_j^\pm$ by $\tau_{l(j)}\theta_j^\pm$.
\end{corollary}

\begin{proof}
	Consider first the components with marked points. At $\gamma_j$ use the coordinates
	\[t_j=t/|v_j|^2,\qquad \widetilde z=\mathsf C_j((z-z_j)/v_j),\qquad \widetilde U_j=\mathsf C_j(\ol v_j U_j).\]
	In the equation for $\ol{\partial_{t_j}\widetilde z}$ the contribution from this component is the ordinary Birkhoff-Rott integral of $\widetilde z$ with positive sign. Indeed, when $\tau_{l(j)}=-1$ the change of sign of $1/\ii$ under conjugation cancels $\tau_{l(j)}$. All other components give a holomorphic field in the target $\widetilde z$. For the negative sign this follows by conjugating both the coefficient and the denominator of the kernel. For complex time use the complexified plane coordinates as before.

	Use \eqref{Eq.pos.inposition}-\eqref{Eq.pos.b} in these coordinates. Thus, for example, the outer position in the original coordinates is
	\[z_{l,*}(\gamma)+tU_j+v_jt_j\mathsf C_j(Z(Q)-Q)+v_j\delta\mathsf C_j e_j(s,\xi).\]
	The overlap condition is again equality of the two positions. For the seed \eqref{Eq.pos.seed} sum over the marked points of the same component only, using the reflected correction for negative circulation. Use the sum of the preceding norms on all the components. The different components are separated by a fixed positive distance, including on the complex paths, by first choosing $r_0,h_*$ small and then taking $d$ small for fixed $R,M$. Thus on each component with marked points all contributions from the other such components satisfy the estimates for the separated sources in \eqref{Eq.pos.remote}. In particular subtracting the value at the initial center removes the constant term. In the inner target disc of \eqref{Eq.pos.Frep}, the right hand side of \eqref{Eq.pos.remote} is taken with $r_\gamma$ replaced by $C_*R|t|$.

	On a component without marked points we write $z_l=z_{l,*}+D_l$. We take $D_l$ periodic and holomorphic in
	\[L\in\mathcal D_m,\qquad |\Im\gamma|<h_*(1-(d\e^{\Re L})^\epsilon),\]
	with the joint $C^{1,\sigma}$ norm weighted by $(d\e^{\Re L})^\kappa$ as in \eqref{Eq.pos.weight}. The initial element of this space is $0$. The change in the field on any other component due to this displacement is bounded by $C_*M(R|t|)^\kappa$. This holds also for the first derivatives in $L$ and in the target position, and for variations with $M$ replaced by $1$. Indeed, here we can integrate the source on its original real circle. After division by the small weight in \eqref{Eq.pos.Festimate} this contribution is at most $C_* M d^{\kappa-\vartheta}$.

	Denote by $V_l$ the velocity on this unmarked component, computed using all the old positions in \eqref{Eq.pos.system}. On the above domain $V_l$ is holomorphic and
	\[\|V_l\|_{C^\sigma}+\|D V_l\|_{C^\sigma}\le C_{R,M}.\]
	For the self-interaction take the source $\gamma'=\gamma+s$, $-P_l/2\le s\le P_l/2$. On this horizontal line the lower chord bound holds uniformly by analyticity of the initial curve and smallness of $D_l$ in the unweighted $C^1$ norm. For a short interval use the proof of Lemma~\ref{Lem.pos.local} with fixed real path in $s$, smooth numerator $s$ and parameters $(L,\gamma)$ in $B=z_l(L,\gamma+s)$. The proof applies since joining nearby parameters after decreasing $\Re L$ as in \eqref{Eq.pos.primitive} gives the same Taylor bounds. Subtraction of the simple pole gives holomorphy. The rest of the same component is separated. For other components apply the estimates of the separated sources in Lemma~\ref{Lem.pos.outer}, including the integration by parts for the time derivative of the circulation density.

	The new displacement is
	\begin{equation}\label{Eq.pos.Dupdate}
		\widetilde D_l(L,\gamma)=\frac dR\int_0^\infty\e^{L-y}V_l(L-y,\gamma)\dd y .
	\end{equation}
	Its weighted norm and the operator norm of its variation are bounded by $C_{R,M}d^{1-\epsilon-\kappa}$. To see this, put $b_1=d\e^{\Re L}$. At $(L-y,\gamma)$ the distance to the boundary is at least $c_* b_1^\epsilon\min\{1,y\}$. The derivatives of order $i=1,2$ of $V_l$ at this point are bounded by $C_{R,M}(b_1^\epsilon\min\{1,y\})^{\sigma-i}$ by Cauchy's formula. For a difference of size $b_0$, split the integral at $y=C_* b_0 b_1^{-\epsilon}$ as in Lemma~\ref{Lem.pos.integration}, using the first derivative bound before the splitting point and $C b_0$ times the second derivative bound afterwards if the splitting point is less than $1$. Otherwise use the first derivative bound throughout. This gives $C_{R,M}b_1^{1-\epsilon}b_0^\sigma$ for the difference of the first derivatives of \eqref{Eq.pos.Dupdate}. Since $1-\epsilon-\kappa>0$, the claim follows.

	Thus \eqref{Eq.pos.etilde} and \eqref{Eq.pos.wtilde} hold on the product space, with the norm of the new displacements included on the left. The same contraction argument gives the solution. If no point is marked on any component use just \eqref{Eq.pos.Dupdate}. For these components the equation and the bounds follow from \eqref{Eq.pos.Dupdate} by differentiating at fixed $\gamma$. In particular \eqref{Eq.pos.Dupdate} gives an $O(t)$ bound on $D_l$ on a fixed complex strip for real $t$, so the proof of \eqref{Eq.pos.regular} applies. For the others apply the proof of Theorem~\ref{Thm.pos} in the indicated coordinates. Separation of distinct components follows from the uniform bound \eqref{Eq.pos.motion} and the initial separation. To verify \eqref{Eq.pos.regular} for the interaction of the $l$-th and $k$-th components with $l\ne k$, put $w=z_l(t,\gamma)-z_k(t,s)$ and $w_*=z_{l,*}(\gamma)-z_{k,*}(s)$. Then
	\[
		\sup_{s\in\T_k}\left\|\frac1w-\frac1{w_*}\right\|_{C^q(J)}
		=\sup_{s\in\T_k}\left\|\frac{w_*-w}{w w_*}\right\|_{C^q(J)}\le C_{J,q}t.
	\]
	Indeed, for the derivatives at the target use the $O(t)$ estimate on a fixed complex neighborhood of $J$, while at the sources we only need \eqref{Eq.pos.motion}. Integration in $s$ and then in time gives the required estimate. This also allows the same argument for distinct vorticities on adding a marked point.
\end{proof}

\begin{corollary}\label{Cor.posline}
	Let $z_*:\R\to\C$ and $\gamma_1<\cdots<\gamma_N$ satisfy the assumptions of Definition~\ref{Def.trace} on $\R$ without any periodicity, using $d_p(\gamma,\gamma')=|\gamma-\gamma'|$. Suppose that for some $A>0$, $a_0>0$ and $\delta_1>0$ the two functions $z_*(\pm\e^s)$ are holomorphic on $\Re s>A$, $|\Im s|<a_0$, and satisfy
	\begin{equation}\label{Eq.pos.infinity}
		\left|\frac{z_*(\pm\e^s)}{\pm\e^s}-1\right|\le C\e^{-\delta_1\Re s}.
	\end{equation}
	Then Theorem~\ref{Thm.pos} holds with the Birkhoff-Rott integral in \eqref{Eq.pos.kernel} replaced by
	\[\frac1{2\pi\ii}\lim_{H\to\infty}\pv\int_{-H}^H\frac{\dd\gamma'}{z(\gamma)-z(\gamma')}.\]
	We use the same limit on the initial curve in the definitions of $\ol{m_*}$ and $\ol U_j$.
\end{corollary}

\begin{proof}
	We can assume $\delta_1<1$. For the two unbounded intervals use the first formula of \eqref{Eq.pos.aperture} for all $r_\gamma$, with no upper bound on $r_\gamma$ in \eqref{Eq.pos.chart}. By \eqref{Eq.pos.infinity} and analyticity on the compact regular arcs, $h_*/r_0$ can be chosen small enough to give \eqref{Eq.pos.bbound} throughout, by Cauchy's formula. We keep the bound by $1$ in the definition of $M_j(s)$. In particular, $b_j$ can tend to the nonzero constant $1/v_j-1$ on an unbounded interval. The proof of Lemma~\ref{Lem.pos.integration} applies on the entire domain of such an interval. In \eqref{Eq.pos.seed} sum only over $1\le k\le N$, without images, and use an interpolation function $A_*(\gamma)=P_*(\gamma)/(1+\gamma^2)^N$ with $\deg P_*<N$. Its poles are avoided by our domains if $h_*/r_0,d$ are small enough. On $r_\gamma\ge1$ the bound in \eqref{Eq.pos.seedbound} for the value and the derivatives can be replaced by $C_*|t|/r_\gamma$. Thus the conclusion of \eqref{Eq.pos.seedbound} is unchanged.

	We give the details of the estimates on the unbounded intervals. For bounded targets take the two paths real in physical circulation for $|\gamma'|$ sufficiently large. For an unbounded target $\gamma$ take the paths real for $|\gamma'|>C_0(1+|\gamma|)$, where $C_0$ is a sufficiently large fixed constant. Indeed, in Lemma~\ref{Lem.pos.paths} use this radius for the final cut and continue by $y(x)=-\Im L$. The cut can be fixed for any two sufficiently close target parameters, increasing $C_0$ by a fixed factor if necessary. On each such ray Cauchy's estimates for \eqref{Eq.pos.infinity} and \eqref{Eq.pos.outposition} give
	\begin{align}
		|z(t,\gamma')-\gamma'|
		&\le C_*\big(|\gamma'|^{1-\delta_1}+|t|+(1+M)(R|t|)^\kappa|\gamma'|^{1-\kappa}\big),\label{Eq.pos.long}\\
		|D z(t,\gamma')|&\le C_*(R|t|)^\kappa|\gamma'|^{1-\kappa}.\notag
	\end{align}
	These bounds hold also for the joint $C^{1,\sigma}$ norms in local logarithmic coordinates on the tails, including in the two small complex sectors. Here the variation is at a fixed circulation and time. On these ends we bound $|\Im s|$ by $C h_*/r_0$ and hence $|\Im\gamma|$ by $C h_*r_\gamma/r_0$. On any fixed bounded part of the ends we may decrease $h_*/r_0$ to lie in the prescribed analytic neighborhood. The length comparison preceding \eqref{Eq.pos.graphder} holds throughout since it only uses the small argument. The lower chord bound for large comparable radii on either graph follows by scaling by the target radius and comparing the curve with the straight line in $C^1$. For radii with large ratio it follows by comparing the moduli. Points on opposite tails have a fixed angular separation in physical space.

	In the original coordinates we have, for $|\gamma'|>C_0(1+|\gamma|)$,
	\begin{align}
		\left|\frac1{z(t,\gamma)-z(t,\gamma')}+\frac1{\gamma'}\right|
		\le C_*\left(\frac{1+|\gamma|}{|\gamma'|^2}
		+|\gamma'|^{-1-\delta_1}+(R|t|)^\kappa|\gamma'|^{-1-\kappa}\right).\label{Eq.pos.paired}
	\end{align}
	As in \eqref{Eq.pos.localpert}, this bound is for the value at the initial element and for the variation on the ball. It holds for derivatives in the outer logarithmic variables of the target and in $L$ with an inner target of size $O(R|t|)$ relative to $z_j$. For the latter derivatives one can include an $O_{R,M}(|t|/|\gamma'|^2)$ term. This follows by \eqref{Eq.pos.long} and the lower bound $c|\gamma'|$ for the distance. The added kernel has integral zero under symmetric truncation. Thus these estimates are integrable with a uniform bound, and the tail deformation is legitimate. In particular we have not integrated the two expressions involving $b_j$ at the two infinite ends separately as functions of $\log|\gamma'|$.

	For targets close to a marked point, subtract the initial field at $z_j$. On these rays the difference is bounded after integration by
	\[C_*\int_{C_0}^\infty\left((r_\gamma+R|t|)u^{-2}+(R|t|)^\kappa u^{-1-\kappa}\right)\dd u ,\]
	for outer targets, with $r_\gamma$ replaced by $C_*R|t|$ for the inner disc of \eqref{Eq.pos.Frep}. Indeed the initial source position is subtracted at the same real circulation, so \eqref{Eq.pos.outposition} gives the last two terms on the right hand side of \eqref{Eq.pos.long} for the source displacement. The same estimates hold for the variation and the logarithmic derivatives as above. This is precisely the estimate used in \eqref{Eq.pos.remote}.

	Finally let the target radius be large. For sources of comparable radii on the same tail use Lemma~\ref{Lem.pos.local} near the target after scaling by its radius. The scaled curve is uniformly $C^{1,\sigma}$ by \eqref{Eq.pos.long}, and all remaining sources of comparable radii have distance at least a fixed multiple of the target radius. The sources of radii less than half the target radius have total variation of circulation at most $C_*(1+|\gamma|)$ and distance at least $c_*|\gamma|$. These estimates give a uniform bound for the field and for its variation. For close targets use the argument following \eqref{Eq.pos.farkernel}. Integration by parts in the line element of each graph costs at most $C_* b_0$ since, for a source of radius $r'$ smaller than half the target radius, the coefficient of its logarithmic differential and the derivative of this coefficient are bounded by $C_*r'/|\gamma|$. For inner sources use the same integration by parts in $\partial_L g'$ as in Lemma~\ref{Lem.pos.outer}. Together with \eqref{Eq.pos.paired} this proves \eqref{Eq.pos.outer} and \eqref{Eq.pos.inner}.

	The fixed point argument is now identical. While the ball used in the iteration only gives \eqref{Eq.pos.long}, the solution itself satisfies \eqref{Eq.pos.motion} on the entire real line, by the uniform velocity bound and integration at fixed $\gamma$. In particular, for $\gamma\in J$ and $|\gamma'|$ sufficiently large the difference of the kernels at $t$ and at $0$ is $O_{J,k}(t|\gamma'|^{-2})$ in $C^k(J)$, by subtraction of the two fractions and the local analytic bound on the displacement at the target. Thus the proof of \eqref{Eq.pos.regular} applies to these tails as well. All the remaining assertions follow as in Theorem~\ref{Thm.pos}.
\end{proof}

\begin{remark}
	In Corollary~\ref{Cor.posline} we may prescribe the two first coefficients of a singular expansion independently on either side. For example, let $B_\pm,A_\pm\in\C$ be given. Set $z_*(0)=0$ and
	\[z_*(\gamma)=\gamma+\frac{B_\pm|\gamma|^{3/2}+A_\pm|\gamma|^2}{(1+|\gamma|/a)^2},\qquad \pm\gamma>0 .\]
	Then $\|z_*'-1\|_\infty\le C\max_\pm(|B_\pm|\sqrt a+|A_\pm|a)$, by scaling. For small $a>0$ the chord bound follows. Conditions \eqref{Eq.pos.trace} and \eqref{Eq.pos.infinity} hold with $\alpha=1/2$ and $\delta_1=1$. On each side with $\Im B_\pm\ne0$ the signed curvature is $\tfrac34\Im B_\pm|\gamma|^{-1/2}+O(1)$. The common drift in \eqref{Eq.pos.centers} is computed from the whole initial curve.
\end{remark}

The first two terms in \eqref{Eq.pos.asymptotic} use only $z_j$, $v_j$, the mean velocity $U_j$ and the profile $Z$. We determine the next term when the initial displacement from the tangent is of order $3/2$. The linearized equation will be the same as in Subsection~\ref{Sub.612}, with a different condition at infinity. In particular, we need to subtract the change in the drift before computing the integral in this equation.

Consider a sheet as in Theorem~\ref{Thm.pos}, Corollary~\ref{Cor.posfinite} or Corollary~\ref{Cor.posline}. For a single sheet with positive circulation take $\mathsf C_j=\id$. At each marked point assume, in addition to the hypotheses there, that
\begin{equation}\label{Eq.firstdata}
	\mathsf C_j\left(\frac{z_*(\gamma_j\pm\e^s)-z_j}{v_j}\right) =\pm\e^s+B_{j,\pm}\e^{3s/2}+O(\e^{2\Re s}),\qquad \Re s+|\Im s|<\log d_*.
\end{equation}
Here and below the conjugation of a plane vector is continued from the real axis as in Subsection~\ref{Sub.1243}. For example, \eqref{Eq.firstdata} holds if we have convergent series in half-integer powers on the two sides with the same tangent. We allow $B_{j,+}$ or $B_{j,-}$ to be zero. These are the coefficients of the normalized position, before division by the signed circulation increment.

For the expansion at a fixed mark $j$, write $B_\pm=B_{j,\pm}$ and $B(S)=B_\pm$ for $\pm S>0$. These coefficients are unrelated to the number $B$ in \eqref{Eq.clock}. For $0<\Re\eta<1$ set
\begin{equation}\label{Eq.firstB}
	\mathcal B_\eta^B H(Q)=\frac1{2\pi\ii}\pv\int_\R \left(\frac{H(Q)-H(S)}{D_{QS}^2}+B(S)|S|^{\eta-1}\right)\dd S .
\end{equation}
At infinity the two terms in the parentheses are always taken together. We continue to use $\mathsf C$ for plane conjugation, so that $\mathsf C(\eta h)=\eta\mathsf C h$.

\begin{theorem}\label{Thm.first}
	Assume that $Z$ is as in Definition~\ref{Def.profile} and that \eqref{Eq.firstdata} holds at all marked points. For any $1/2<\nu<1$ one can choose a solution in Theorem~\ref{Thm.pos} or the corresponding corollary with the following properties. Put
	\[t_j=t/|v_j|^2,\qquad \ell_j=\log t_j,\qquad W_{j,t}(q)=\mathsf C_j\left(\frac{z(t,\gamma_j+t_j q)-z_j-tU_j}{v_j t_j}\right).\]
	At each marked point there is a polynomial $H(\ell,Q)$ in $\ell$, depending only on $Z$ and $B_\pm$, such that for each $J\Subset\R\setminus\{0\}$,
	\begin{equation}\label{Eq.firstexp}
		W_{j,t}(Q)=Z(Q)+\sqrt{t_j}\,H(\ell_j,Q)+O_J(t^\nu),\qquad Q\in J .
	\end{equation}
	It satisfies
	\begin{equation}\label{Eq.firsteq}
		\mathsf C\left((3/2+\partial_\ell)H-Q\partial_Q H\right)+\mathcal B_{1/2}^B H=0 .
	\end{equation}
	As $Q\to\pm\infty$, coefficient by coefficient in $\ell$,
	\begin{equation}\label{Eq.firsttail}
		H(\ell,Q)=B_\pm|Q|^{3/2}-\frac{3\ii}4\ol{B_\mp}|Q|^{1/2} -\frac3{32} B_\pm |Q|^{-1/2}+o(|Q|^{-1/2}).
	\end{equation}
	If $1/2$ is a regular point of the inverse in Proposition~\ref{Prop.weak} on both parity classes, $H$ is independent of $\ell$.

	For the estimate up to the two centers take $g_1(\ell,Q)=g(H(\ell,\cdot))(Q)$ from \eqref{Eq.pos.gauge} and $Y_1=H+Vg_1$. Let $\Lambda_j$ be the change of circulation in \eqref{Eq.pos.inposition}, extended by $\Lambda_j=Q$ outside the inner interval. For each fixed $M>0$, on $0<|Q|\le M$ we have
	\begin{align}
		\Lambda_j(L,Q)&=Q+\sqrt{t_j}\,g_1(\ell_j,Q)+R_g(t,Q),\notag\\
		W_{j,t}(\Lambda_j(L,Q))&=Z(Q)+\sqrt{t_j}\,Y_1(\ell_j,Q)+R_Y(t,Q),\label{Eq.firstmoving}
	\end{align}
	where $|R_g|+|R_Y|\le C_M t^\nu$. With $\mu=3/16$, for $0<S<Q<r$ we have
	\begin{equation}\label{Eq.firstchords}
		|R_g/Q|+|\partial_Q R_g|+\frac{|R_Y(t,Q)-R_Y(t,S)|}{|D_{QS}|}\le C t^\nu Q^\mu,
	\end{equation}
	and similarly on the negative side. In particular, with $H_c^\pm(\ell)=H(\ell,0\pm)$,
	\begin{equation}\label{Eq.firstcenters}
		C_j^\pm(t)=z_j+tU_j+v_jt_j\mathsf C_j\left(\pm c+\sqrt{t_j}\,H_c^\pm(\ell_j)\right)+O(t^{1+\nu}).
	\end{equation}
\end{theorem}

We do not assume the absence of a pole at $1/2$. We also do not assert this expansion for every continuation in Theorem~\ref{Thm.pos}. We will first construct one solution of \eqref{Eq.firsteq} with the required behavior at infinity and then solve the nonlinear equation for the remainder. In the last step the choice of the right inverse can depend on $\nu$.

Let $\eta$ be in a small complex disc about $1/2$. For $\eta$ away from the poles in Proposition~\ref{Prop.weak} we consider
\begin{equation}\label{Eq.firstpencil}
	\mathsf C\left((1+\eta)H_\eta-Q H_\eta'\right)+\mathcal B_\eta^B H_\eta=0.
\end{equation}
Fix a smooth cutoff $\chi_\infty$ equal to $0$ near $0$ and $1$ near both ends of the real line.

\begin{lemma}\label{Lem.firstreal}
	There exist holomorphic vectors $D_\pm(\eta),E_\pm(\eta)$ with
	\[D_\pm(1/2)=-\frac{3\ii}4\ol{B_\mp},\qquad E_\pm(1/2)=-\frac3{32}B_\pm,\]
	such that, on setting
	\begin{equation}\label{Eq.firstbase}
		H_\eta^b(Q)=\chi_\infty(Q)\left(B_\pm|Q|^{1+\eta}+D_\pm(\eta)|Q|^\eta +E_\pm(\eta)|Q|^{\eta-1}\right),
	\end{equation}
	there is a unique solution of \eqref{Eq.firstpencil} with $H_\eta-H_\eta^b\in X_\beta$ at each regular parameter. Moreover, $H_\eta-H_\eta^b$ is meromorphic with values in $X_{\rm d}$, with pole order at most that of the weak inverse.
\end{lemma}

\begin{proof}
	First replace $Z(Q)$ by $Q$ in \eqref{Eq.firstB}. For a pair $C_\pm$ consider $C_\pm |Q|^q$ on the two half-lines. Use the compensation $C_\pm |S|^{q-2}$ if $1<\Re q<2$, and no compensation if $0<\Re q<1$. The result is $|Q|^{q-1}$ times a linear map $M(q)$ on the pair. On the odd and even subspaces, respectively, this map is multiplication by
	\begin{equation}\label{Eq.firstM}
		\frac{q}{2\ii}\cot\frac{\pi q}2,\qquad \frac{q}{2\ii}\cot\frac{\pi(q+1)}2 .
	\end{equation}
	Here multiplication by $\ii$ is in the physical plane. To see this take $Q>0$ and integrate by parts in $[-A,A]$ outside a symmetric interval about $Q$. For either power $h$ the terms from the two inner endpoints cancel in the limit. Before compensation the identity is
	\begin{equation}\label{Eq.first.cut}
		\pv\int_{-A}^A\frac{h(Q)-h(S)}{(Q-S)^2}\dd S=\left[\frac{h(Q)-h(S)}{Q-S}\right]_{-A}^{A}+\pv\int_{-A}^A\frac{h'(S)}{Q-S}\dd S .
	\end{equation}
	The endpoint term is $O_Q(A^{\Re q-2}+A^{-1})$ for the odd power. For the even power it is $2A^{q-1}+O_Q(A^{\Re q-3}+A^{-1})$. For $h(S)=\sgn(S)|S|^q$ the boundary terms tend to zero and the remaining integral before the factor $(2\pi\ii)^{-1}$ is
	\[2q Q\pv\int_0^\infty\frac{S^{q-1}}{Q^2-S^2}\dd S.\]
	For $h(S)=|S|^q$ the corresponding integral up to $A$ is $2q\pv\int_0^A S^q/(Q^2-S^2)\dd S$. When $\Re q>1$ write $S^q/(Q^2-S^2)=-S^{q-2}+Q^2 S^{q-2}/(Q^2-S^2)$. The first term, the endpoint term and the compensation give
	\[\left(-\frac{2q}{q-1}+2+\frac2{q-1}\right)A^{q-1}+o(1)=o(1).\]
	Changing variables to $s=S^2/Q^2$ gives \eqref{Eq.firstM} by
	\[\pv\int_0^\infty\frac{s^{a-1}}{1-s}\dd s=\pi\cot(\pi a),\qquad 0<\Re a<1.\]
	For example, the last formula follows by sending $s$ to $1/s$ on $(1,\infty)$ and integrating the geometric series on $(0,1)$, using the partial fraction expansion of the cotangent.

	The transport coefficients of the three powers in \eqref{Eq.firstbase} are $0,1,2$. Thus we choose, in pair notation,
	\begin{equation}\label{Eq.firstrecursion}
		D(\eta)=-\mathsf C M(1+\eta) B,\qquad E(\eta)=-\tfrac12\mathsf C M(\eta)D(\eta).
	\end{equation}
	By \eqref{Eq.firstM}, $M(3/2)$ interchanges the components and multiplies by $-3\ii/4$, and $M(1/2)$ interchanges them and multiplies by $\ii/4$. In particular, with $J(B_+,B_-)=(B_-,B_+)$, the two cancellations at the real parameter are
	\begin{equation}\label{Eq.firstsigns}
		D=-\frac{3\ii}4J\ol B,\qquad E=-\frac12\mathsf C\left(\frac{\ii}4JD\right)=-\frac3{32}B.
	\end{equation}
	Here $\mathsf C$ conjugates $\ii$ and commutes with the interchange of the arms. In particular both signs of the circulation give the same coefficient of $B_\pm$ in $E_\pm$. The last power in \eqref{Eq.firstbase} has exponent with real part between $-1$ and $0$. The integral for this power is locally integrable at the source $0$, and by scaling is $O(|Q|^{\Re\eta-2})$ at infinity. These estimates hold also in the scaled $C^\beta$ norm on each half-line. Inserting the cutoff changes the integral for large targets by $O(|Q|^{-2})$ since the change of the source is integrable and compactly supported.

	We now put $Z$ back in the kernel. For $|Q|$ large and $|Q-S|>c|Q|$ the difference of the two inverse squares is bounded by
	\[C_c\frac{|Q|^{-3}+(1+|S|)^{-3}}{(|Q|+|S|)^3}.\]
	The same estimate holds for one scaled derivative in $Q$ away from the diagonal. Multiplying by $C(|Q|^{1+\Re\eta}+(1+|S|)^{1+\Re\eta})$ and integrating gives $O(|Q|^{\Re\eta-2})$. On the remaining region scale by $|Q|$ and use Lemma~\ref{Lem.laurent}. The scaled curve differs from the identity by $O(|Q|^{-4})$ in every fixed $C^k$ norm. The integral with numerator $H_\eta^b(Q)-H_\eta^b(S)$ is a first variation of the Cauchy integral. Its change is bounded by $C|Q|^{\Re\eta-4}$ in the scaled $C^\beta$ norm by Lemma~\ref{Lem.Cauchy}, using a smooth partition between the two regions.

	Consequently the left hand side of \eqref{Eq.firstpencil} at $H_\eta^b$ belongs to $\mathsf C Y_{\rm d}$ at infinity. Near a center it is a holomorphic function of the target position since $H_\eta^b$ vanishes there. For the tail of this field the leading term $-B(S)|S|^{\eta-1}$ cancels the compensation, leaving an integrable bound $C|S|^{\Re\eta-2}$ on a fixed disc about the center. The primitive estimate follows by integrating this holomorphic function in the target position, as in the proof of Proposition~\ref{Prop.pos.residual}. On the intervening compact intervals use Lemma~\ref{Lem.Cauchy}. The bounds are uniform on slightly larger closed discs in $\eta$ with $0<\Re\eta<1$. Cauchy's formula in $\eta$ thus gives holomorphy with values in $\mathsf C Y_{\rm d}$. Solve for the difference $H_\eta-H_\eta^b$ by Proposition~\ref{Prop.resolvent}. Uniqueness and the assertion on the pole order follow from Proposition~\ref{Prop.weak}. The equation holds pointwise on both open half-lines since the two sides are continuous there. The solution is independent of the choice of $\chi_\infty$, as the difference of the two corresponding expressions in \eqref{Eq.firstbase} is smooth and compactly supported away from $0$.
\end{proof}

The solution of Lemma~\ref{Lem.firstreal} is defined on the real axis. In the proof of Theorem~\ref{Thm.pos} we have to integrate on paths turning around the marked points in the complex circulation plane. The expansion of the real solution to any finite order as $|Q|\to\infty$ would not justify this step.

We specify the parameters for the remainder equation. Keep $1<m<b<1/k_*$, $\beta=1/4$, $\rho=1/8$ and $\sigma=3/8$. This time choose
\begin{equation}\label{Eq.firstparams}
	\nu<\eta_0<\vartheta<\kappa<1-\epsilon<1,\qquad 0<\delta<(1-\kappa)/4,\quad \lambda_0=1/2-\delta,\quad b_*=1/2+\delta .
\end{equation}
In particular $2\lambda_0>\kappa$. We take $\eta_0,\vartheta$ satisfying the conditions on the poles in \eqref{Eq.pos.rays} and \eqref{Eq.pos.gap}. To do so, first vary $\eta_0$ on a compact subinterval of $(\nu,1)$ of positive length. Only finitely many poles can occur between the rays with these vertices by Proposition~\ref{Prop.weak}. Exclude the finitely many forbidden choices and take $\vartheta>\eta_0$ sufficiently close to $\eta_0$. The proof of Proposition~\ref{Prop.pos.rightinverse} and Lemma~\ref{Lem.pos.join} applies since only $\vartheta>\eta_0$ and \eqref{Eq.pos.gap} for the poles were needed there.

Take a small circle $\mathcal C_1=\{\eta\mid|\eta-1/2|=r_1\}$ avoiding all poles, with $1/2$ the only possible pole inside it, and $r_1(1+1/m)<\delta/2$. On the cone
\[\Xi=\{\xi\in\C\mid \Re\xi>m|\Im\xi|\},\qquad Q=\pm A\e^\xi,\]
we interpret the continuation of $|Q|^q$ as $\exp(q(\log A+\xi))$. In estimates of absolute values $|Q|$ still denotes the modulus. In particular, for $\eta\in\mathcal C_1$ and $\xi\in\ol\Xi$ we have
\[|\exp((\eta-1/2)\xi)|\le \exp(r_1(1+1/m)\Re\xi)\le \exp((\delta/2)\Re\xi).\]
Thus in continuing the powers from the real axis we lose at most $\delta/2$ in the exponent. In a norm on this cone the notation $C^{k,\beta}_{\loc}$ at $\xi$ will refer to the intersection of the closed cone with a disc of radius $1$ about $\xi$.

\begin{lemma}\label{Lem.firstcone}
	There is $A>0$ such that, on $\mathcal C_1$, the solutions of Lemma~\ref{Lem.firstreal} admit holomorphic continuations
	\begin{equation}\label{Eq.firstcone}
		H_\eta(\pm A\e^\xi)=B_\pm(A\e^\xi)^{1+\eta}+(\pm A\e^\xi)p_{\eta,\pm}(\xi),\qquad \xi\in\Xi ,
	\end{equation}
	with $\|p_{\eta,\pm}\|_{C^{1,\beta}_{\loc}}\le C_A\e^{-\lambda_0\Re\xi}$, uniformly in $\eta$. The functions are continuous in $\eta$ on $\mathcal C_1$ at each $\xi$. Replacing $A$ by $R\ge2A$ in \eqref{Eq.firstcone}, we have the same assertion with $C_A$ replaced by $C_{R,k}$ and $C^{1,\beta}$ by $C^k$ for any fixed $k$.
\end{lemma}

\begin{proof}
	We use the known solution on the real inner interval. To make an iteration on the outer intervals we will have to change this solution temporarily near the endpoints of the inner interval. The uniqueness assertion which we use to identify the continuation will only be for this outer iteration.

	Choose $A$ large, for the moment arbitrary. Denote the restriction of $p_{\eta,\pm}$ given by \eqref{Eq.firstcone} for real $\xi\ge0$ by $p_\pm^0$. These functions have the asserted bound on the real half-line by Lemma~\ref{Lem.firstreal} and \eqref{Eq.dyadic}. For a pair of trial functions $p_\pm$ holomorphic on $\Xi$ set
	\[\|p\|=\sum_\pm\sup_{\xi\in\ol\Xi}\e^{\lambda_0\Re\xi}\|p_\pm\|_{C^{1,\beta}_{\loc}}.\]
	Use \eqref{Eq.firstcone} with $p_\pm$ on the right to define $h$ on the two outer intervals. For $0<|Q|\le A$ take
	\begin{equation*}
		h(Q)=H_\eta(Q)+Q\psi(Q/A)\left((p_\pm-p_\pm^0)(0)
		+(p_\pm-p_\pm^0)'(0)\log(|Q|/A)\right),
	\end{equation*}
	where $\psi$ is the cutoff in \eqref{Eq.pos.lift}. The values and first derivatives in the logarithmic variable match at the two junctions. The correction on the inner interval divided by $A$ is bounded in $C^{1,\beta}$ in $Q/A$ by $C\|p-p^0\|$, with $C$ independent of $A$.

	For an outer target let $G_\eta=-\mathsf C\mathcal B_\eta^B h$. We compute the integral on real inner intervals and the two graphs $S=\pm A\e^{\xi(y)}$ in the cone as in Lemma~\ref{Lem.pos.paths}. Here the graphs need only start at $0$ in the $\xi$ plane, have slope at most $1/m$ and be horizontal for large $y$. For the target $\xi=x+\ii z$ take the same graph on the two sides, of height equal to the projection of $z$ on $[-y/m,y/m]$ at $y\ge0$. This graph passes through the target and satisfies \eqref{Eq.pos.pathchange}. The continuation of the compensation has the sign of the branch prescribed by $B_\pm$ and the power $(A\e^{\xi(y)})^{\eta-1}$. For $\mathsf C$ we use the pair of continued plane components. Thus in the component involving $\ol Z$ the continued curve is $\ol{Z(\ol Q)}$.

	We claim that $G_\eta$ is holomorphic in the target $\xi$ and satisfies
	\begin{align}
		\|G_\eta\|_{C^\beta_{\loc}}&\le \e^{b_*x}\big(C_A(|B_+|+|B_-|)+C\|p\|\big),\notag\\
		\|\Delta G_\eta\|_{C^\beta_{\loc}}&\le C\e^{b_*x}\|\Delta p\|,\label{Eq.firstGest}
	\end{align}
	where $\Delta$ denotes the difference at two trial functions. On a short interval about the target, divide positions by $A\e^x$. The part of the integral with denominator $D_{QS}^2$ is the negative of the first variation of the Cauchy integral on this scaled interval. Lemma~\ref{Lem.pos.local} applies with $\beta$ in place of $\sigma$. Its proof holds for every exponent strictly between $0$ and $1$. The bound for this variation follows from the scaled $C^{1,\beta}$ bound of $h$, at most $C_A(|B_+|+|B_-|)\e^{b_*x}+C\|p\|$. This also applies at the junction, by the choice of the correction to $h$. For the separated comparable sources the same bound holds by the lower bound for the chord. The constant for the dependence on $p$ is uniform since for $|Q|\ge3A/4$ the scaled derivatives of the unperturbed curve are uniformly bounded by Lemma~\ref{Lem.laurent}.

	For clarity, write $B_0=|B_+|+|B_-|$. On $0\le y<x-C_0$ the bound per unit $y$ is
	\[C_A B_0\big(\e^{y-x}\e^{b_*x}+\e^{b_*y}\big)+C\|p\|\e^{y-x} .\]
	The second term in the parentheses includes the compensation. For the separated inner sources use the bound of $H_\eta$ on $|S|\le A$ from Lemma~\ref{Lem.firstreal}, and integrate the compensation directly since $\Re\eta>0$. A change of the inner correction has size at most $C A\|\Delta p\|$ and support of length at most $2A$, with distance to the target at least $c A\e^x$ on the separated part. Thus its contribution is at most $C\|\Delta p\|$.

	For $y>x+C_0$ subtract the leading term of $-h(S)/S^2$ by using the compensation. Since
	\[\left|\frac{S^2}{D_{QS}^2}-1\right|\le C\big(\e^{x-y}+(A\e^y)^{-4}\big),\]
	the resulting bound per unit $y$ is
	\begin{equation}\label{Eq.firstfar}
		C_A B_0\left(\e^{x-y}(\e^{b_*x}+\e^{b_*y})+(A\e^y)^{-4}\e^{b_*y}\right) +C\|p\|\left(\e^{x-y}+\e^{-\lambda_0 y}\right).
	\end{equation}
	All these bounds are integrable and give \eqref{Eq.firstGest}. For differences between close targets, the same majorants hold after one logarithmic derivative in the target or the source on the separated parts. Indeed the bounds on the powers follow from $|\Im\xi(y)|\le y/m$ and the choice of $r_1$, and the derivative of $S^2/D_{QS}^2-1$ satisfies the same bound by \eqref{Eq.pos.Zbound}. Integrate the difference of the two line elements by parts as in the proof of Lemma~\ref{Lem.pos.outer}. The endpoint at infinity gives zero by \eqref{Eq.firstfar}. In each of these estimates the terms involving $B_0$ drop out upon taking a difference in $p$.

	To verify independence of the path, deform the graphs at fixed target and truncate at $y=Y$. The vertical closing segments have length $O(Y)$ in the logarithmic coordinate and their contributions tend to zero by \eqref{Eq.firstfar}, since $b_*<1$. At a pole use the variation of \eqref{Eq.pos.pvpath}. Equivalently, on any fixed short interval one can differentiate the deformed Cauchy integral in a small neighborhood of the unperturbed curve, with the target value deformed by the same displacement. For the unbounded part we used only the linearized integrand. We do not require that $Z+\epsilon_1 h$ satisfy a uniform chord bound at infinity for any fixed nonzero $\epsilon_1$. Holomorphy follows by a local detour of the pole as in Lemma~\ref{Lem.pos.geometric}. For an interior target the graph can be taken in the open cone except at the initial point by decreasing its slope bound slightly.

	Now put
	\begin{equation}\label{Eq.firstint}
		\widetilde p_\pm(\xi)=\frac{\pm1}A\int_0^\infty\e^{-\xi-(1+\eta)y} G_\eta(\pm A\e^{\xi+y})\dd y .
	\end{equation}
	Here we view $G_\eta$ as a function of the target on the corresponding branch. By differentiation along a horizontal line we get
	\[(\eta-\partial_\xi)\widetilde p_\pm(\xi)=\frac{\pm1}{A}\e^{-\xi}G_\eta(\pm A\e^\xi).\]
	As $1-b_*=\lambda_0$, \eqref{Eq.firstGest} first bounds the value and then, by this identity, the derivative and its local $C^\beta$ norm. In particular $\|\Delta\widetilde p\|\le (C/A)\|\Delta p\|$. More explicitly, for $x=\Re\xi$, the estimate for the difference in \eqref{Eq.firstint} is
	\begin{equation}\label{Eq.firstloss}
		\e^{\lambda_0 x}|\Delta\widetilde p_\pm(\xi)|
		\le\frac CA\|\Delta p\|\int_0^\infty\e^{-(1+\Re\eta-b_*)y}\dd y
		=\frac{C\|\Delta p\|}{A(\Re\eta+\lambda_0)} .
	\end{equation}
	The same bound up to a fixed factor holds for the local $C^\beta$ norm by taking differences in the integral and using \eqref{Eq.firstGest}. The differential identity then bounds the first derivative in that norm. Only the second line of \eqref{Eq.firstGest} enters this calculation, so $C$ is independent of $A$. This proves contraction for large $A$ uniformly on $\mathcal C_1$. The iterates from zero are continuous at each $\eta$ together with their first derivatives in $\xi$. This follows inductively by the integral bounds above, subtracting the pole on the local interval and using dominated convergence, and then using the derivative identity. Uniform convergence proves the same assertion for the fixed point.

	For real $\xi\ge0$ all paths may be taken real. The same contraction estimate holds for the operator on the real half-line, using only the real restrictions of the functions. The pair $p^0$ is a fixed point of this operator. Indeed its inner correction vanishes, and \eqref{Eq.firstpencil} gives the preceding differential equation for $p^0$. Integration to $+\infty$ gives \eqref{Eq.firstint} by the bound on $p^0$. Uniqueness in the real interval problem proves that the holomorphic solution restricts to $p^0$. Finally replace $\xi$ by $\xi+\log(R/A)$. For $R\ge2A$ a disc of fixed positive radius about this translated point lies in $\Xi$, so the last assertion follows by Cauchy's estimates.
\end{proof}

Define the finite part
\begin{equation}\label{Eq.firstfinite}
	H(\ell,Q)=\frac1{2\pi\ii_{\rm e}}\int_{\mathcal C_1} \e^{(\eta-1/2)\ell}H_\eta(Q)\frac{\dd\eta}{\eta-1/2} ,
\end{equation}
with positive orientation. Here $\ii_{\rm e}$ denotes the imaginary unit in the spectral parameter. On the real line this is a polynomial in $\ell$ of degree at most the pole order in Lemma~\ref{Lem.firstreal}. It is real as a plane vector for real $\ell$, by uniqueness at conjugate parameters and the real structure of the equation. To see which coefficients solve the homogeneous problem, write $H_\eta=\sum_{k\ge-n}(\eta-1/2)^k H_k$ and put $H_{-n-1}=0$. The three terms of $H_\eta^b$ are holomorphic in the parameter. Hence the negative Laurent coefficients belong to $X_\beta$. For $1\le j\le n$ comparison of coefficients in the equation gives
\begin{equation}\label{Eq.first.chain}
	A_{1/2}H_{-j}=-\mathsf C H_{-j-1},\qquad H(\ell,\cdot)=H_0+\sum_{j=1}^n\frac{\ell^j}{j!}H_{-j}.
\end{equation}
The compensation is holomorphic in the parameter after combining it with the growing part of the kernel. Thus it occurs only in the equation of order zero among these equations. Acting by $3/2+\partial_\ell$ inserts $1+\eta$ in the integral. Thus \eqref{Eq.firstpencil} implies \eqref{Eq.firsteq}. For the compensation the finite part is just $B(S)|S|^{-1/2}$. Interchange of integrations follows by first subtracting the simple pole at $S=Q$ and keeping the compensation inside the tail integral as in \eqref{Eq.firstfar}. By \eqref{Eq.firstbase} the remainder after the three terms in \eqref{Eq.firsttail} belongs to $X_\beta$ at infinity coefficient by coefficient. In fact, the three coefficients in \eqref{Eq.firstbase} are holomorphic at $1/2$. Multiplication by $\e^{(\eta-1/2)\ell}$ leaves their constant Laurent coefficients unchanged. For each coefficient $w$ of the remaining polynomial the one dimensional Sobolev inequality gives
\begin{equation}\label{Eq.firstlittle}
	\sqrt P\sup_{P\le|Q|\le2P}|w(Q)|\le C\left(\int_{P\le|Q|\le2P}(|w|^2+|Qw'|^2)\dd Q\right)^{1/2}=o(1).
\end{equation}
Here we used \eqref{Eq.Xbeta} separately on the two arms. This proves the little $o$ in \eqref{Eq.firsttail} without a logarithmic loss in $Q$.

On the complex cone the same expression \eqref{Eq.firstfinite} is a polynomial. Indeed, each higher Taylor coefficient in $\ell$ is holomorphic in $\xi$ and vanishes for real $\xi>0$. By Lemma~\ref{Lem.firstcone}, for $R\ge2A$,
\begin{equation}\label{Eq.firstp}
	H(\ell,\pm R\e^\xi)=B_\pm(R\e^\xi)^{3/2}+(\pm R\e^\xi)p_\pm(\ell,\xi),\qquad p_\pm(\ell,\xi)=\sum_{k=0}^{k_0}\ell^k p_{\pm,k}(\xi),
\end{equation}
where for any fixed $l$, $|\partial_\xi^l p_{\pm,k}|\le C_{R,l}\e^{-\lambda_0\Re\xi}$. Equation \eqref{Eq.firsteq} holds also for these targets on the graphs of Lemma~\ref{Lem.firstcone}, by the identity theorem. The inner integration interval can be increased from $[-A,A]$ to $[-R,R]$ by starting the graph on the real axis.

We use the domains in Subsection~\ref{Sub.1564} with the parameters \eqref{Eq.firstparams}. Take $R\ge8A$ sufficiently large. For simplicity of notation we first write the formulae on a positive component, with the sign change for the other components as in Corollary~\ref{Cor.posfinite}. We use the following weights in the norms \eqref{Eq.pos.Inorm}, \eqref{Eq.pos.Jnorm} and \eqref{Eq.pos.weight},
\begin{equation}\label{Eq.firstweights}
	a=d\e^{\Re L},\qquad a_j^0=d_j\e^{\Re L}=R|t_j|,\qquad r_\gamma=a_j^0\e^x,\qquad a^\vartheta,\quad r_\gamma^\vartheta,\quad \e^{-\kappa x}r_\gamma^\vartheta,\qquad x=\Re\xi .
\end{equation}
The last three quantities are the weights for the inner problem, the outer velocity and the outer displacement, respectively. Here $a$ is the time scale in the outer estimate. We use $r_\gamma^\vartheta$ also on the unbounded intervals for $r_\gamma>1$. We keep the notation $\mathcal O^0_0,\mathcal O^1_\kappa$ with this convention. The proofs of Lemma~\ref{Lem.pos.integration} and \eqref{Eq.pos.liftbound} still apply. In \eqref{Eq.pos.aperture} we choose $\tau_*,h_*$ anew for this $\epsilon>0$. Indeed the weights are locally comparable, and
\[\e^{-\kappa x}r_\gamma^\vartheta=(a_j^0)^\vartheta\e^{-(\kappa-\vartheta)x}.\]

For each $j$ take $\ell_j=L+\log(d_j/R)$. Use the following terms in the outer and inner intervals of the $j$-th point, omitting the subscript $j$ on local functions,
\begin{align}
	b^1_\pm(s)&=\pm B_\pm d_j^{1/2}\e^{s/2},\qquad
	e^1_\pm(s,\xi)=\sqrt{t_j}\,p_\pm(\ell_j,\xi),\qquad E^1=b^1+e^1,\notag\\
	h^1(L,Q)&=\sqrt{t_j}\,H(\ell_j,Q),\qquad
	w^1=h^1-P_R E^1\quad (|Q|\le R).\label{Eq.firstpieces}
\end{align}
Here $\sqrt{t_j}=\exp(\ell_j/2)$. By \eqref{Eq.firstp}, $h^1=QE^1$ on the outer intervals. Thus $w^1$ and its first derivatives vanish at $|Q|=R$. We extend $w^1$ by zero. Since $|\Im L|\le-\Re L/m$, powers of $|\ell_j|$ can be absorbed using the factor $a^\delta$ in $|\sqrt{t_j}|$. We obtain
\begin{align}
	\|h^1\|_{X_{\rm d}(|Q|\le R)}+\|w^1\|_{X_{\rm d}}&\le C_R a^{\lambda_0},\notag\\
	\|e^1_\pm\|_{C^{1,\sigma}_{\loc}(s,\xi)}&\le C_R a^{\lambda_0}\e^{-\lambda_0 x},\qquad
	\|b_\pm-b^1_\pm\|_{C^{1,\sigma}_{\loc}(s)}\le C_* r_\gamma^\vartheta .\label{Eq.firstsize}
\end{align}
The first estimate holds also for two $L$ derivatives and in the scaled $C^{1,\sigma}$ norm on $R/2\le|Q|\le R$. In fact for $h^1$ use Lemma~\ref{Lem.firstreal} and \eqref{Eq.firstp} near the two junctions, and then apply \eqref{Eq.pos.lift}. The last bound in \eqref{Eq.firstsize} is $C_*r_\gamma$ near the marked point by \eqref{Eq.firstdata} and Cauchy's formula with the margin used in \eqref{Eq.pos.bbound}. At infinity on the line $b_\pm$ is bounded with its derivatives and $b_\pm^1$ has growth $r_\gamma^{1/2}$. This explains the use of the unbounded weight in \eqref{Eq.firstweights}.

For the unknown functions set
\begin{align}
	e&=e^1+e^r,\qquad w=w^1+w^r,\notag\\
	h&=h^1+w^r+P_R(b-b^1+e^r).\label{Eq.firstunknown}
\end{align}
In particular, $h=w+P_R(b+e)$, as in Subsection~\ref{Sub.1564}. The full nonlinear change of circulation \eqref{Eq.pos.gauge}-\eqref{Eq.pos.displ} is made with $h$. The superscript $r$ stands for the remainder. We impose \eqref{Eq.pos.affine} on the sum $e^1+e^r$.

\begin{lemma}\label{Lem.firstseed}
	There is an element $e^{r,0}$ of this affine space with $\|e^{r,0}\|_{\mathcal O^1_\kappa}=o_R(1)$ as $d\to0$.
\end{lemma}

\begin{proof}
	For an unbounded end take $e^{r,0}=e^0$ from the proof of Corollary~\ref{Cor.posline}. The same bound \eqref{Eq.pos.seedbound} holds with the new parameters, since $\vartheta<\kappa<1$. On a finite gap from $\gamma_j$ to $\gamma_k$ start with the common position in \eqref{Eq.pos.seed}, or its counterpart on the line. The correction to this position at the left endpoint suggested by \eqref{Eq.firstpieces} is
	\[F_j(t,\gamma)=v_j(\gamma-\gamma_j)\mathsf C_j e_j^1(s,\xi).\]
	Define $F_k$ from the right endpoint. We point out that $F_k$ extends to the entire left chart, and $F_j$ to the entire right chart. Indeed, for example on the left chart, with $l=\gamma_k-\gamma_j$ we have
	\[\Re(\gamma_k-\gamma)\ge l/4,\qquad \xi_k=\log((\gamma_k-\gamma)/d_k)-L.\]
	Thus $\Re\xi_k-m|\Im\xi_k|\ge\log(l/(4d_k))-m\pi/2>1$ for small $d$. The formula \eqref{Eq.firstp} applies even beyond the original outer chart. Also on this set $F_k$ and all its derivatives up to any fixed order in $\gamma,L$ are bounded by $C_R a^{2\lambda_0}$, since $\e^{-\Re\xi_k}\le C_* a$. The same argument applies to $F_j$ on the other chart.

	Let $A_{jk}(t,\gamma)$ be affine in $\gamma$ with values $F_k(t,\gamma_j)$ and $F_j(t,\gamma_k)$ at the left and right endpoints. On this gap add to the common position the function
	\[F_j(t,\gamma)+F_k(t,\gamma)-A_{jk}(t,\gamma).\]
	On the left chart the additional remainder is obtained by dividing $F_k-A_{jk}$ by $v_j(\gamma-\gamma_j)$ and applying $\mathsf C_j$. It is bounded by $C_R a^{2\lambda_0}$ with its first two derivatives in $s,\xi$, since the numerator vanishes at $\gamma_j$. For these estimates one can use the segment from $\gamma_j$ to $\gamma$ in the extension of $F_k$. The same holds on the right chart. After division by the weight the bound is at most
	\[C_R a^{2\lambda_0-\kappa}r_\gamma^{\kappa-\vartheta}=o_R(1).\]
	All these bounds hold on fixed slightly larger neighborhoods in the logarithmic variables for the extended functions from the opposite endpoint. This gives the required difference estimates. The two positions agree on the overlap, including when the endpoints are two translates of the same marked point.
\end{proof}

Write $G,f^{\rm in}$ for the fields defined by \eqref{Eq.pos.G}, \eqref{Eq.pos.innerf} for the full unknowns \eqref{Eq.firstunknown}. Define
\begin{align}
	G^1&=-\sqrt{t_j}\,\mathsf C\mathcal B_{1/2}^B H(\ell_j,\cdot)=P_0 h^1,\notag\\
	f^1&=P_0h^1+\chi_0(Q/R)\mathcal T w^1\qquad (|Q|\le R).\label{Eq.firstlinear}
\end{align}
The identity for $G^1$ follows from \eqref{Eq.firsteq}. On the outer intervals $P_0h^1=-Q\partial_\xi e^1$ at fixed $s$. Indeed, $h^1=Q(b^1(s)+e^1(s,\xi))$, $s=L+\xi$. On the right hand side $\partial_L$ at fixed $Q$ differentiates $s$ and $Q\partial_Q$ differentiates both $s$ and $\xi$ as well as the factor $Q$. Therefore
\begin{equation}\label{Eq.first.characteristic}
	(1+\partial_L-Q\partial_Q)\big(Q(b^1(s)+e^1(s,\xi))\big)=-Q\partial_\xi e^1(s,\xi).
\end{equation} By \eqref{Eq.firstsize}, $e^1(s,\xi+y)\to0$ as $y\to+\infty$. Hence
\begin{equation}\label{Eq.firstlinint}
	e_\pm^1=\frac{\pm1}R I(G^1_\pm).
\end{equation}

\begin{lemma}\label{Lem.firsterror}
	Consider the ball
	\begin{equation}\label{Eq.firstball}
		\sum_j\|w_j^r\|_{\mathcal I_{R,d}}+\|e^r-e^{r,0}\|_{\mathcal O^1_\kappa}\le M_0
	\end{equation}
	with \eqref{Eq.firstweights} and the affine conditions above. For simplicity we write sums of the inner norms without the index $j$. At $(w^r,e^r)=(0,e^{r,0})$ we have
	\begin{equation}\label{Eq.firsterror}
		\|G^{\rm out}-G^1\|_{\mathcal O^0_0}+\|f^{\rm in}-f^1\|_{\mathcal J^-_{R,d}}\le C_R.
	\end{equation}
	For unit variations in the whole ball,
	\begin{equation}\label{Eq.firstder}
		\|DG^{\rm out}\|_{\mathcal O^0_0}+R\|Df^{\rm in}\|_{\mathcal J^-_{R,d}} \le C_*+o_{R,M_0}(1).
	\end{equation}
	Here $C_*$ is independent of $R,M_0$ and $C_R$ is independent of $M_0,d$.
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{Lem.firsterror}. The outer targets]
	We first estimate the value at $(0,e^{r,0})$. The coincidence of the two positions on the overlaps and the smallness estimates in \eqref{Eq.firstsize} and Lemma~\ref{Lem.firstseed} give Lemma~\ref{Lem.pos.geometric} for these positions. The same holds in the entire ball for fixed $R,M_0$ and small $d$. At infinity on an unbounded interval the estimate replacing \eqref{Eq.pos.long} for the displacement from the initial position is
	\begin{equation}\label{Eq.firstunbounded}
		C_*|t|+C_R a^{2\lambda_0}(r')^{1-\lambda_0} +C_*(1+M_0)a^\kappa(r')^{1+\vartheta-\kappa},\qquad r'=|\gamma'-\gamma_k|\ge1 .
	\end{equation}
	Indeed, in \eqref{Eq.pos.outposition} use \eqref{Eq.firstsize} and the weight for $e^r$. At the initial element take $M_0=0$ in \eqref{Eq.firstunbounded}. Dividing by $(r')^2$ gives an integrable bound at infinity since $\kappa>\vartheta$. In particular \eqref{Eq.pos.paired} works with these two powers of $r'$ in the last term, also for first derivatives in the logarithmic variables.

	Fix a marked point and work in the normalized variables there. For the outer target let $x=\Re\xi$ and $r_\gamma=a_j^0\e^x$ as in \eqref{Eq.firstweights}. For an outer source on either side write $S=\pm R\e^{\xi(y)}$, $s_y=L+\xi(y)$, $r_y=a_j^0\e^y$. On physical radii at most $r_0$ use identical paths for the two signs. In $G^1$ we can use the same paths and then continue on the rays with $\gamma'-\gamma_j=t_jS$ real outside the cuts at $r_0$, by Lemma~\ref{Lem.firstcone}. For the inner target we may likewise deform the outer sources from the real axis. In all the formulae for these deformations the powers of $\pm S$ use the continued logarithm.

	We explain more explicitly the subtraction of the drift. For the local kernel $1/w$, the initial field at $z_j$ in the normalized coordinates, up to the factor $(2\pi\ii)^{-1}$, is
	\begin{equation}\label{Eq.firstdrift}
		\int\frac{b_\pm(s_y)}{1+b_\pm(s_y)}\frac{\dd S}S .
	\end{equation}
	Here integrate from the negative cut to the positive cut in the orientation of increasing circulation, using $S$ real on the inner intervals and $s_y=L+\log(|S|/R)$ there. This follows by adding $1/(\gamma'-\gamma_j)$ on the symmetric real interval as in \eqref{Eq.pos.driftintegrand} and then deforming the resulting integrable expression. The path to $S=0$ is allowed by \eqref{Eq.firstdata}. The variable in \eqref{Eq.firstdrift} is independent of the moving change of circulation. There is no factor $1+g'$ in this integral. We have on both branches
	\begin{equation}\label{Eq.firstdirect}
		\frac{b_\pm^1(s_y)}S=\sqrt{t_j}\,B_\pm(\pm S)^{-1/2},\qquad \frac{b_\pm(s_y)}{1+b_\pm(s_y)}-b_\pm^1(s_y)=O_*(r_y).
	\end{equation}
	The second estimate holds up to the cuts by decreasing $r_0$. The first identity gives exactly the compensation in \eqref{Eq.firstlinear}, with a minus sign when the drift is subtracted. The integral of the error in \eqref{Eq.firstdirect} on $|S|\le R$ is $O_*(a)$.

	Suppose first that $r_\gamma$ is small compared to $r_0$. On an interval with $|y-x|\le C_0$ before the cuts, the scaled displacement from the profile is bounded in the local $C^{1,\sigma}$ norm by $C_R r_\gamma^{\lambda_0}$ on the outer parts. After subtraction of $QE^1$ the bound is $C_R r_\gamma^\vartheta$. This follows from \eqref{Eq.firstsize}, Lemma~\ref{Lem.firstseed} and comparability of $r_\gamma$ and $r_y$. At the junction the same estimates hold on the inner side where $\psi=1$ by \eqref{Eq.firstunknown} and \eqref{Eq.pos.lift}. In particular these bounds hold across the junction for the scaled functions and their first derivatives, since the two values and first derivatives match separately for the actual and the linearized positions. Apply the analytic estimate of Lemma~\ref{Lem.pos.local} to the short arc containing the target. Subtraction of the first variation at the profile in the direction $QE^1$ gives
	\begin{equation}\label{Eq.firstshort}
		C_R(r_\gamma^\vartheta+r_\gamma^{2\lambda_0})\le C_R r_\gamma^\vartheta
	\end{equation}
	in the local $C^\sigma$ norm for the velocity difference. The other comparable outer sources have separated denominators and give the same estimate by the second derivative bound of the kernel. The drift error on this interval is bounded by \eqref{Eq.firstdirect}.

	For separated inner sources the first variation of the two factors due to $g$ in the density and in the position is a total derivative, as in \eqref{Eq.pos.Lone}. Thus the first variation of the source is precisely that for $h^1(S)$ at fixed circulation. In taking this separated part include the entire support of $g$. The integral of the errors from the source alone is bounded by $C_R(a^\vartheta+a^{2\lambda_0})\e^{-2x}$, using the bound $cR\e^x$ on the distances, \eqref{Eq.firstsize} and the estimate for the lift in \eqref{Eq.firstunknown}. The change in the target is of relative size at most $C_R r_\gamma^{\lambda_0}$, with error after subtraction of its linear part bounded by $C_R r_\gamma^\vartheta$. Its own second order terms and its product with the first order change in the source are consequently bounded by \eqref{Eq.firstshort}. When the derivative in $L$ hits a density we integrate by parts as after \eqref{Eq.pos.Lone}. In particular $\partial_Lg$ vanishes at each center and its product with $W'$ is integrable there by \eqref{Eq.pos.area}.

	We detail the estimates for the separated outer sources. For $0\le y<x-C_0$ the difference of the kernels after subtraction of the linear part, including the source differential, is bounded by
	\[C_R \e^{y-x}(r_\gamma^\vartheta+r_y^\vartheta)\dd y.\]
	Indeed the relative changes of the target and the source are bounded by $C_Rr_\gamma^{\lambda_0}$ and $C_Rr_y^{\lambda_0}$, respectively, and $2\lambda_0>\vartheta$. In the second variation the extra factor $\e^{y-x}$ follows from the ratio of the source differential to the target radius. The error of \eqref{Eq.firstdrift} costs at most $C_*r_y^\vartheta\dd y$. Both bounds integrate to $C_Rr_\gamma^\vartheta$.

	For $y>x+C_0$ first subtract the kernel at the target position zero, in the normalized coordinates. The identity
	\[\frac1{A_1-A_2}+\frac1{A_2}=\frac{A_1}{A_2(A_1-A_2)}\]
	gives a bound $C_R \e^{x-y}(r_\gamma^\vartheta+r_y^\vartheta)\dd y$ for the error in this difference. In fact divide $A_1,A_2$ by the target and source radii, respectively. After multiplication by the source differential the resulting function is $\e^{x-y}$ times a function with two bounded derivatives of the normalized positions. Since $r_y=r_\gamma\e^{y-x}$, extending the positive majorant to infinity gives
	\begin{equation}\label{eq:first-far-integral}
	 \int_{x+C_0}^\infty\e^{x-y}(r_\gamma^\vartheta+r_y^\vartheta)\dd y
	 =r_\gamma^\vartheta\left(\e^{-C_0}+\frac{\e^{-(1-\vartheta)C_0}}{1-\vartheta}\right).
	\end{equation}
	This is where the strict inequality $\vartheta<1$ is needed.

	For the zero target term put $d_Z^0=Z(S)/S-1$, $b=b_\pm(s_y)$, $e=e_\pm(s_y,\xi(y))$. Before taking the plane conjugate, the difference after subtraction of the profile and the drift has, up to the common constant, coefficient
	\begin{equation}\label{Eq.firstzero}
		-\frac1{1+d_Z^0+b+e}+\frac1{1+d_Z^0}-\frac b{1+b}
	\end{equation}
	against $\dd S/S$. The linear term to be subtracted is $(b^1+e^1)/(1+d_Z^0)^2-b^1$. First take $e=e^1=0$ and write $D=1+d_Z^0$. The expression after both subtractions is exactly
	\begin{equation}\label{Eq.firstsubtract}
		(b-b^1)(D^{-2}-1)+b^2\left(\frac1{1+b}-\frac1{D^2(D+b)}\right).
	\end{equation}
	The cancellation at $D=1$ can also be seen from
	\begin{equation}\label{Eq.first.factor}
		\frac1{1+b}-\frac1{D^2(D+b)}
		=\frac{(D-1)\{D^2+D+1+b(D+1)\}}{(1+b)D^2(D+b)} .
	\end{equation}
	Both coefficients in \eqref{Eq.firstsubtract} vanish at $D=1$ for every small $b$. Since $D$ and $D+b$ stay away from zero, the error here is bounded by $C_*|d_Z^0|(|b-b^1|+|b|^2)$. In particular the quadratic term in $b$ retains the factor $\e^{-4y}$ even for large source radii within the cut. Restoring $e=e^1+e^r$ and the term $e^1/D^2$ in the first variation adds precisely
	\begin{equation}\label{Eq.firstrestore}
		\frac{e^r}{(D+b)(D+b+e)}-\frac{e^1\{D(2b+e)+b(b+e)\}}{D^2(D+b)(D+b+e)} .
	\end{equation}
	The first fraction is bounded by $C_R\e^{-\kappa y}r_y^\vartheta$ by \eqref{Eq.firstweights}. In the second one use $|b|\le C_*r_y^{1/2}$ and \eqref{Eq.firstsize}. The terms containing $e^r$ satisfy the same bound as the first fraction since $|e^1|+|b|$ is bounded. Thus the complete error is bounded by
	\begin{equation}\label{Eq.firstzerobound}
		C_R\left(\e^{-4y}r_y^\vartheta+\e^{-\kappa y}r_y^\vartheta +a^{\lambda_0}\e^{-\lambda_0 y}\big(r_y^{1/2}+a^{\lambda_0}\e^{-\lambda_0 y}\big)\right).
	\end{equation}
	All three terms are integrable up to the cuts with integral at most $C_R a^\vartheta$. In particular $r_y^{1/2}\le r_y^{\vartheta-\lambda_0}$ for $r_y\le1$, and
	\[a^{\lambda_0}\e^{-\lambda_0 y}r_y^{\vartheta-\lambda_0}\le C_* a^\vartheta\e^{-(2\lambda_0-\vartheta)y}.\]
	More precisely, the integral of the majorant inside the parentheses in \eqref{Eq.firstzerobound} over the range in question is bounded by
	\begin{equation}\label{eq:first-zero-integral}
	 \frac{(a_j^0)^\vartheta}{4-\vartheta}
	 +\frac{(a_j^0)^\vartheta}{\kappa-\vartheta}
	 +\frac{a^{\lambda_0}(a_j^0)^{\vartheta-\lambda_0}}{2\lambda_0-\vartheta}
	 +\frac{a^{2\lambda_0}}{2\lambda_0}.
	\end{equation}
	Here $a_j^0/a$ is fixed and $2\lambda_0>\kappa>\vartheta$. The first denominator comes from the factor $\e^{-4y}$ in the difference at target zero. Estimating the drift separately would lose this factor.

	It remains to estimate the terms outside the cuts. The linear comparison field includes in this part the two tails of \eqref{Eq.firstB}. For $r_y\ge r_0$, after the compensation, the bound per unit $y$ there is
	\begin{equation}\label{Eq.firstlong}
		C_R\left(\e^{x-y}(r_\gamma^{1/2}+a^{\lambda_0}\e^{-\lambda_0 x}+r_y^{1/2}) +\e^{-4y}r_y^{1/2}+a^{\lambda_0}\e^{-\lambda_0 y}\right).
	\end{equation}
	This follows as in \eqref{Eq.firstfar}, using the actual power $1/2$ and \eqref{Eq.firstsize}. The integral is at most $C_R(r_\gamma+a^{2\lambda_0})$ since $r_y=a_j^0\e^y\ge r_0$. For the unperturbed comparison field use \eqref{Eq.pos.basetail}. For the physical field after subtraction of its initial value at $z_j$ we have the bound
	\begin{equation}\label{Eq.firstremote}
		C_R(r_\gamma+a+a^\kappa+a^{2\lambda_0}).
	\end{equation}
	In fact on a bounded outer source interval at any marked point the bound \eqref{Eq.firstunbounded} for the displacement holds also at $r'<1$ by \eqref{Eq.firstsize} and \eqref{Eq.firstweights}. Integrating in $r'$ gives $C_R(a+a^\kappa+a^{2\lambda_0})$. On each inner interval the circulation has total variation $O_*(a)$, and deforming the initial integral from the real axis leaves segments of length $O_*(a)$ as in \eqref{Eq.pos.remote}. An unmarked component contributes a displacement $O_*(a^\kappa)$ in the iteration of \eqref{Eq.pos.Dupdate}. On unbounded intervals use \eqref{Eq.firstunbounded} divided by $(r')^2$. This proves \eqref{Eq.firstremote}, including the contribution from the smooth part of $K_p$ at zero. All these estimates are bounded by $C_R r_\gamma^\vartheta$.

	For a target away from the marked points the actual velocity is bounded as in Lemma~\ref{Lem.pos.outer} and Corollary~\ref{Cor.posline}, using \eqref{Eq.firstunbounded} for the unbounded tails. For the linear comparison velocity the local bound is $C_R(r_\gamma^{1/2}+a^{\lambda_0})$. Indeed on the comparable intervals use $b^1,e^1$ in Lemma~\ref{Lem.pos.local}, on the smaller sources integrate the bound $\e^{y-x}(r_\gamma^{1/2}+a^{\lambda_0})+r_y^{1/2}$ with a constant $C_R$, and on the larger sources integrate \eqref{Eq.firstlong} starting at $y=x+C_0$. The inner sources give at most $C_R(r_\gamma^{1/2}+a^{\lambda_0})$. Thus the bound by $C_Rr_\gamma^\vartheta$ holds also on unbounded intervals.

	We specify why the estimates for the separated integrals give joint H\"older estimates. In each Taylor remainder of degree two the derivative can fall on a coefficient of the kernel or on either of the two increments. In the scaled variables the coefficients and their derivatives are uniformly bounded on the separated regions, including the interpolating positions near the marked point. Each increment has the same bound for one logarithmic derivative by \eqref{Eq.firstsize} and the norm of $e^r$. In \eqref{Eq.firstzero} the vanishing when $d_Z^0=e=0$ is retained since $\partial_{\xi(y)}d_Z^0=O((R\e^y)^{-4})$. Thus the bounds through \eqref{Eq.firstremote} apply also to the differentiated coefficients. When comparing two paths in the same $y$ variable, use \eqref{Eq.pos.pathchange} and integration by parts in the difference of the differentials as in Lemma~\ref{Lem.pos.outer}. The resulting derivative along a graph is bounded by the logarithmic derivative times $1+1/m$. The boundary terms are bounded by the same integrable exponential bounds evaluated at the moving endpoints, times the distance between parameters. In particular they vanish at infinity. This gives the joint $C^\sigma$ bounds, and proves the outer estimate in \eqref{Eq.firsterror}.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{Lem.firsterror} continued]
	For $|Q|\le R/8$ use the holomorphic field $F_j$ in \eqref{Eq.pos.Frep}. To compare it with the linear term define, for $|\zeta|<R/4$,
	\begin{equation}\label{Eq.firstF}
		F_j^1(L,\zeta)=\frac1{2\pi\ii}\int_\R \left(\frac{h^1(L,S)-w^1(L,S)}{(\zeta-Z(S))^2} -\sqrt{t_j}\,B(S)|S|^{-1/2}\right)\dd S .
	\end{equation}
	In this formula the fraction is defined to be zero on $|S|\le3R/4$, where its numerator vanishes. There is no principal value in \eqref{Eq.firstF}. The integral converges by the compensation, and on $|Q|\le R/8$ we have
	\[f^1=\mathsf C F_j^1(L,Z(Q)).\]
	Indeed this is \eqref{Eq.firstlinear} since $\chi_0(Q/R)=1$ and $w^1(Q)=h^1(Q)$ in this region. The expression \eqref{Eq.firstF} is the change of the source with the target kept fixed. Evaluating a linearized kernel with the true displaced target before making this subtraction would give another term.

	We claim that at the initial element of \eqref{Eq.firstball},
	\begin{equation}\label{Eq.firstFbound}
		\sup_{|\zeta|<R/4}|F_j^1(L,\zeta)|\le C_R a^{\lambda_0},\qquad \sup_{|\zeta|<R/4}|F_j(L,\zeta)-F_j^1(L,\zeta)|\le C_R a^\vartheta ,
	\end{equation}
	also after one derivative in $L$. For the first bound use the first line of \eqref{Eq.firstsize} on a fixed interval and integrate the tail after writing $h^1=S(b^1+e^1)$. The remaining terms per unit $y$ are bounded by $C_R(\e^{-y}r_y^{1/2}+a^{\lambda_0}\e^{-\lambda_0y})$ for $y$ large, by the estimate of $S^2/(\zeta-Z(S))^2-1$. The same bound holds for the derivative. For the second bound use identical source paths in the two fields as above. On $|S|\le3R/4$ only the error in \eqref{Eq.firstdirect} remains for the local kernel, since the two positions in \eqref{Eq.pos.Frep} agree. On $3R/4<|S|\le R$ the local difference is
	\[\frac1{\zeta-Z(S)-w(S)-P_R E(S)}-\frac1{\zeta-Z(S)-w(S)}.\]
	Its linear term at $h^1,w^1$ is exactly the fraction in \eqref{Eq.firstF}. All denominators are bounded from below by $cR$ and the error is bounded after integration by $C_R(a^\vartheta+a^{2\lambda_0})$. For the outer sources up to the cuts use the separated estimates above with $x=0$ and with the same target $\zeta$ in both integrals. In particular the part at target zero is still given by \eqref{Eq.firstzero} and \eqref{Eq.firstzerobound}. For the remaining tails and physical sources use \eqref{Eq.firstlong}-\eqref{Eq.firstremote} with $r_\gamma$ replaced by $a_j^0$. All these estimates were for separated integrals, and give the same bounds for the first differences in $L$ divided by the distance. This proves \eqref{Eq.firstFbound}.

	Apply \eqref{Eq.pos.analytic} as in the proof of Lemma~\ref{Lem.pos.inner}. After subtracting $f^1$, the only term of first order left on $|Q|\le R/8$ is $\mathsf C(F_j-F_j^1)(L,Z(Q))$. It satisfies the inner bound in \eqref{Eq.firsterror} by the holomorphic primitive estimate and \eqref{Eq.firstFbound}. The remaining terms are bounded by $C_R a^{2\lambda_0}$ in the restricted $Y_{\rm d}$ norm, since $w,\partial_Lw$ and $F_j$ are bounded by $C_R a^{\lambda_0}$ in the respective norms. The same argument applies to the local $C^\rho$ norm in $L$, using \eqref{Eq.firstsize} and \eqref{Eq.firstFbound} before division by the weight. Here we use $2\lambda_0>\vartheta$.

	On $R/8\le|Q|\le R$, \eqref{Eq.pos.outerband} gives $f^{\rm in}-f^1=G-G^1$ at the initial element, since $w=w^1$ there. The preceding proof for the outer intervals applies to the separated integrals with all radii comparable to $R$ in the inner variables treated on a fixed scale. On the short real interval about such a target use Lemma~\ref{Lem.Cauchy} and the first variation at $h^1$, and across the junction use Lemma~\ref{Lem.pos.local}. To obtain the joint $C^\sigma$ estimate after multiplication by $\omega(Q/R)$ use the last assertion of the latter lemma on the real intervals. Indeed the joint weighted first derivative bounds follow from \eqref{Eq.firstsize} and the lift of $b-b^1+e^{r,0}$. The error estimate on each short interval is $C_R(a^\vartheta+a^{2\lambda_0})$ by the Taylor estimate of the analytic maps, also in the mixed norm as in \eqref{Eq.pos.Gband}. This proves \eqref{Eq.firsterror}.

	Finally we prove \eqref{Eq.firstder}. In this estimate $C_R$ in place of $C_*$ in the principal term would not suffice. We give the dependence on $R$ in the variations. At any point in \eqref{Eq.firstball} the unweighted norms of the changes from the profile in the inner interval, including the lift, are bounded by $C_{R,M_0} a^{\lambda_0}$. On the outer intervals $b$ is unchanged, and the correction $e$ in the unweighted local $C^{1,\sigma}$ norm is at most
	\[C_R a^{\lambda_0}\e^{-\lambda_0 x}+C_*(1+M_0)a^\vartheta\e^{-(\kappa-\vartheta)x}.\]
	In particular in \eqref{Eq.pos.graphder} the displacement term after the contribution from the profile is bounded by this last expression up to a uniform factor. Thus the same comparison of lengths gives a small Lipschitz constant for the physical perturbation on the regular source paths. The constants for the local Cauchy maps are uniform on taking $d$ small with $R,M_0$ fixed. For a unit variation the bound for $De$ is $C_*r_\gamma^\vartheta\e^{-\kappa x}$. On a short arc in the outer intervals or at a junction, after division of the position by $R\e^x$ the variation in the $C^{1,\sigma}$ norm is bounded by $C_*r_\gamma^\vartheta$ by \eqref{Eq.pos.Inorm} and \eqref{Eq.pos.liftbound}. The bound for the variation of the velocity is therefore $C_* r_\gamma^\vartheta$ there.

	For the separated outer sources on bounded arcs the estimates per unit $y$ for the derivative can be taken to be
	\begin{equation*}
		C_*\begin{cases}
			\e^{y-x}(r_\gamma^\vartheta+\e^{y-x}r_y^\vartheta\e^{-\kappa y}),&y<x-C_0,\\
			\e^{x-y}r_\gamma^\vartheta+\e^{-\kappa y}r_y^\vartheta,&y>x+C_0 .
		\end{cases}
	\end{equation*}
	These follow directly by differentiating the denominator since the drift is fixed. Indeed $r_y^\vartheta\e^{-\kappa y}=r_\gamma^\vartheta\e^{-\kappa x}\e^{-(\kappa-\vartheta)(y-x)}$. For $y>x+C_0$ the integral of this term is bounded by $r_\gamma^\vartheta/(\kappa-\vartheta)$. For $y<x-C_0$ it is multiplied by $\e^{2(y-x)}$, so the bound is $r_\gamma^\vartheta/(2+\vartheta-\kappa)$. Neither bound grows with $R$. On an unbounded tail the change due to a source of radius $r'$ is bounded by $C_*a^\kappa(r')^{1+\vartheta-\kappa}$ in the physical coordinates. This gives the same estimates by division by the square of the larger radius on the separated intervals. In particular at a fixed bounded target the integral from large sources costs at most $C_* a^\kappa$. The derivative bounds for all other physical components are as in \eqref{Eq.pos.remote} with $\kappa>\vartheta$. For separated inner sources, after cancellation of the variation of the circulation, \eqref{Eq.pos.Lone} gives $C_*R^2 a^\vartheta$ before multiplication by $C(R\e^x)^{-2}$. The nonlinear terms in this calculation and their variations are bounded at fixed $R,M_0$ by $C_{R,M_0}a^{\lambda_0+\vartheta}$, since one factor is a variation. These estimates also give the same difference bounds in the logarithmic variables by the preceding integration by parts.

	For the inner disc in \eqref{Eq.pos.Frep} the estimates just given at $x=0$ bound the field variation by $(C_*+o_{R,M_0}(1))a^\vartheta$ in the holomorphic norm, also for one derivative in $L$. In $3R/4<|S|\le R$ we used here the bound $C_* R a^\vartheta$ for the variation of the lift and the factor $C/R^2$ in the kernel. The only term that need not gain another factor $a^{\lambda_0}$ in the inner equation is $\mathsf C(DF_j)(L,Z(Q))$. Its norm before the normalization in \eqref{Eq.pos.Jnorm} costs at most $C_*\sqrt R$ times the field norm by the same proof as in Lemma~\ref{Lem.pos.inner}. On $R/8\le|Q|\le R$ use the variation of the scaled curve, bounded after division by $R$ by $C_*a^\vartheta$ in the mixed norm and in the joint norm with $\omega$. This gives the estimate of \eqref{Eq.pos.Gband} with the new weight. The term $\chi_0(Q/R)\mathcal T Dw$ is bounded there by \eqref{Eq.pos.tail}. Thus after division by $R^{3/2}$ the inner estimate has the additional factor $1/R$. This finishes the proof of \eqref{Eq.firstder}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{Thm.first}]
	Use the following updates, where the right hand side for $\mathcal H_R$ is extended by zero outside the inner interval,
	\begin{align}
		\widetilde e_\pm^r&=\frac{\pm1}R I(G_\pm^{\rm out}-G_\pm^1),\notag\\
		\widetilde w^r&=\mathcal H_R\left(f^{\rm in}-f^1-P_0P_R(b-b^1+\widetilde e^r)\right).\label{Eq.firstupdate}
	\end{align}
	For unmarked components use \eqref{Eq.pos.Dupdate} with the parameters \eqref{Eq.firstparams} and add the corresponding norms to \eqref{Eq.firstball}. By \eqref{Eq.firstlinint} the outer update for the sum $e^1+\widetilde e^r$ is exactly \eqref{Eq.pos.updateouter}. Thus \eqref{Eq.pos.affine} is preserved. Subtracting the affine seed of Lemma~\ref{Lem.firstseed}, we can use the comparison on the overlaps following \eqref{Eq.pos.seedbound}. At $|Q|=R$ we have
	\[P_0P_R(b-b^1+\widetilde e^r)=G^{\rm out}-G^1=f^{\rm in}-f^1.\]
	Hence the extension by zero in \eqref{Eq.firstupdate} is bounded also for variations. The functions being updated are holomorphic in the same variables as in the proof of Theorem~\ref{Thm.pos}. In particular the cutoffs in $Q$ occur only on the real inner intervals. On a moving outer path we used the continued $H$ of \eqref{Eq.firstp}.

	By Lemmas~\ref{Lem.pos.integration}, \ref{Lem.pos.join} and \ref{Lem.firsterror}, \eqref{Eq.pos.liftbound} and \eqref{Eq.firstsize}, the distance of the image of the initial element from that element is at most $C_R$ and the derivative of the update is bounded by $C_*/R+o_{R,M_0}(1)$. For \eqref{Eq.pos.Dupdate} the bound is $C_{R,M_0}d^{1-\epsilon-\kappa}$ as before. Take $R$ large first, then $M_0>4(1+C_R)$ and finally $d$ small enough. The contraction principle gives a fixed point. By \eqref{Eq.firstlinear},
	\[(P_0+\chi_0(Q/R)\mathcal T)w^1=f^1-P_0P_R E^1.\]
	Adding this equation to the equation for $w^r$ yields exactly the nonlinear equation of Subsection~\ref{Sub.1957}. The actual velocity is uniformly bounded. For bounded outer intervals this follows from \eqref{Eq.firsterror}, \eqref{Eq.firstder} and the bound $C_R(r_\gamma^{1/2}+a^{\lambda_0})$ for $G^1$. On the line for large targets use \eqref{Eq.firstunbounded} directly in the proof of Corollary~\ref{Cor.posline}. On the inner interval use \eqref{Eq.pos.P}. Thus \eqref{Eq.pos.motion} follows by integration at fixed circulation. For $r_\gamma$ small we now have $|G^{\rm out}|\le C_R r_\gamma^{\lambda_0}$ since $a\le C_*r_\gamma$. On every compact regular subarc \eqref{Eq.pos.timeprimitive} again gives an $O(t)$ bound for the displacement on a fixed complex neighborhood. The proof of \eqref{Eq.pos.regular} therefore applies. In the assertions of Theorem~\ref{Thm.pos} we can take any exponent in $(1/4,\lambda_0)$, reducing it further if required by $\alpha$. The remaining arguments on the geometry and variation of an additional regular marked point apply with the same uniformity, since at such a point $B_\pm=0$ and the bounds in \eqref{Eq.firstdata} are uniform.

	On every fixed inner interval the last two terms of \eqref{Eq.firstunknown} in the formula for $h$ are bounded by $C t^\vartheta$ in the restricted spatial norms. In the moving coordinates the two errors have the exact expressions
	\begin{equation}\label{Eq.first.movingerror}
		R_g=g(h-h^1),\qquad R_Y=(h-h^1)+Vg(h-h^1)+\chi y_2(h) .
	\end{equation}
	Here $y_2$ is the quadratic remainder in \eqref{Eq.pos.displ} on the center interval, extended by the same formula to the support of $\chi$. On the interval where $\chi=1$, the middle expression $(h-h^1)+Vg(h-h^1)$ is its center value plus $y_1(h-h^1)$. Taking a difference of two positions removes this constant. Consequently \eqref{Eq.pos.gchord} and \eqref{Eq.pos.diffchord} apply separately to the two errors, with the quadratic term gaining $Q^{2\mu}$. In fact the error in each of the quantities in \eqref{Eq.firstmoving} and \eqref{Eq.firstchords}, after removal of the displayed powers of $Q$, is at most $C(t^\vartheta+t^{2\lambda_0})$. This proves the estimates up to the centers and gives \eqref{Eq.firstcenters}. Away from $Q=0$ the inverse change of circulation differs from $Q-\sqrt{t_j}\,g_1(\ell_j,Q)$ by $O_J(t^\vartheta+t^{2\lambda_0})$ by the mean value theorem. The relation $Y_1-Vg_1=H$ gives \eqref{Eq.firstexp}. On a fixed bounded interval with $|Q|\ge R$ the assertion follows directly from \eqref{Eq.firstp}-\eqref{Eq.firstunknown}. Since $\vartheta>\nu$ and $2\lambda_0>\vartheta$, this completes the proof.
\end{proof}

\begin{lemma}\leavevmode\label{Lem.matchtransfer}
	Suppose that the hypotheses of Theorem~\ref{Thm.pos} hold with $\alpha=1/2$. At each marked point let
	\begin{equation}\label{Eq.matchrem}
		R_{j,\pm}(s)=\frac{z_*(\gamma_j\pm\e^s)-z_j}{v_j}\mp\e^s-B_{j,\pm}\e^{3s/2}.
	\end{equation}
	Let $1/2<\beta_0\le1$.
	\begin{enumerate}[label=\textup{(\roman*)}]
		\item If for some $1\le m_0<1/k_*$ and $d_1>0$ we have
		\begin{equation}\label{Eq.matchcone}
			|R_{j,\pm}(s)|\le C\e^{(1+\beta_0)\Re s},\qquad \Re s+m_0|\Im s|<\log d_1,
		\end{equation}
		then the conclusions of Theorem~\ref{Thm.first} hold for every $1/2<\nu<\beta_0$.
		\item If the estimate in \eqref{Eq.matchcone} is only assumed for real $s<\log d_1$, the same conclusions hold for
		\begin{equation}\label{Eq.matchrange}
			\frac12<\nu<\frac12+\left(\beta_0-\frac12\right)(1-k_*).
		\end{equation}
	\end{enumerate}
\end{lemma}

\begin{proof}
	For {\rm (i)} take $m_0<m<b<1/k_*$. In \eqref{Eq.firstparams} choose
	\[\nu<\eta_0<\vartheta<\kappa<\beta_0,\qquad \kappa<1-\epsilon,\qquad 0<\delta<(1-\kappa)/4.\]
	The interval for choosing $\eta_0$ still has positive length, so the exclusion of poles and the choice of $\vartheta$ in Subsection~\ref{Sub.1957} are unchanged. We verify where the estimate on the initial sheet is used in the proof.

	In the coordinates \eqref{Eq.pos.log} the argument in \eqref{Eq.matchrem} is $s'=s+\log d_j$. For $r_\gamma\le r_0$ we have by \eqref{Eq.pos.aperture}
	\[
		\Re s'+m_0|\Im s'|\le
		\begin{cases}
			\log d_j+(1-m_0/m)\Re s+m_0\arcsin(h_*/r_0), &\Re s\le0,\\
			\log r_0+m_0\arcsin(h_*/r_0), &\Re s\ge0 .
		\end{cases}
	\]
	These quantities are less than $\log d_1$ with a fixed margin for small $r_0,h_*/r_0$ and $d$. In the inner part of \eqref{Eq.firstdrift} take $s=L+\log(|S|/R)$, $0<|S|\le R$. The first bound still holds since $L\in\mathcal D_m$. The domain in \eqref{Eq.matchcone} is convex and invariant under translation to the left. Thus the integrals from $-\infty$ and the deformations in \eqref{Eq.firstdrift} stay in the same domain.

	By Cauchy's formula, with $b_\pm^1$ as in \eqref{Eq.firstpieces},
	\[|\partial_s^l(b_\pm-b_\pm^1)|\le C_* r_\gamma^{\beta_0},\qquad |\partial_s^l b_\pm|\le C_* r_\gamma^{1/2},\qquad 0\le l\le2.\]
	Consequently \eqref{Eq.firstsize} holds with the stated weight $r_\gamma^\vartheta$. In \eqref{Eq.firstdirect} the second error, also with one derivative, becomes $O_*(r_y^{\beta_0})$ by writing it as $b-b^1-b^2/(1+b)$. The integral of this error for $|S|\le R$ is $O_*(a^{\beta_0})$. Both estimates are sufficient in \eqref{Eq.firstshort} and \eqref{Eq.firstFbound}. For sources smaller than the target one integrates $r_y^{\beta_0}$ up to $y=x-C_0$, at a cost at most $C_* r_\gamma^\vartheta$. For larger sources, one must keep the cancellation in \eqref{Eq.firstzero}. The contribution at $e=0$ there is bounded by
	\[C_*|d_Z^0|(|b-b^1|+|b|^2)\le C_*\e^{-4y}r_y^\vartheta,\]
	also for one logarithmic derivative. The terms containing $e$ in \eqref{Eq.firstzerobound} only use $|b|\le C_*r_y^{1/2}$ and the same bound for its derivative. The remaining estimates for the integral away from the target use $r_y^\vartheta$ with $\vartheta<1$ or the boundedness on regular arcs. In the variation of the operator the initial curve is fixed. This gives \eqref{Eq.firsterror} and \eqref{Eq.firstder} with the new parameters. The linear solution, the affine condition on the overlaps and the updates \eqref{Eq.firstupdate} have not changed. The proof of Theorem~\ref{Thm.first} now gives {\rm (i)}.

	For {\rm (ii)} take a real number $s_0<\log\min(d_*,d_1)$ and write $w=s_0-s$. By \eqref{Eq.pos.trace} the function
	\[F(w)=\e^{-3s/2}R_{j,\pm}(s)\]
	is bounded on $\Re w\ge|\Im w|$. On the positive real axis it is bounded by $C\e^{-\delta_1 w}$ with $\delta_1=\beta_0-1/2$. For $\sigma=\pm1$ use the sector $0\le\sigma\Im w\le\Re w$. The function
	\[F(w)\exp\big(\delta_1(1+\sigma\ii)w-\delta_2 w^{3/2}\big)\]
	is bounded by $C$ on the two rays for every $\delta_2>0$. Here $\Re w^{3/2}\ge\cos(3\pi/8)|w|^{3/2}$ in the sector. Thus the function tends uniformly to zero on the large circular arc. By the maximum principle and then letting $\delta_2\downarrow0$,
	\[|F(w)|\le C\exp\big(-\delta_1(\Re w-|\Im w|)\big).\]
	On $\Re w>m_0|\Im w|$ this proves \eqref{Eq.matchcone} with $d_1$ replaced by $\e^{s_0}$ and exponent $\tfrac12+\delta_1(1-1/m_0)$ in place of $\beta_0$. More explicitly, with $\tau=(\nu-1/2)/\delta_1$, condition \eqref{Eq.matchrange} gives
	\begin{equation}\label{Eq.matchchoose}
		1<\frac1{1-\tau}<m_0<m<b<\frac1{k_*}
	\end{equation}
	for a suitable choice of $m_0,m,b$. Then $\nu<1/2+\delta_1(1-1/m_0)$, so {\rm (i)} applies. At equality in \eqref{Eq.matchrange} there would be no such choice.
\end{proof}


\section{Cauchy integrals on the deformed contours}\label{Sec.contour}

In this section we prove the assertions preceding \eqref{c.center} and the estimate \eqref{c.center}. The proof uses only the solution up to the first singular time obtained in Section~\ref{Sec.sine} and the induction hypothesis \eqref{c.boot} with a given finite $\Psi$. In particular, neither Proposition~\ref{c.chart} nor Proposition~\ref{c.step} is used to prove these assertions.

\subsection{The two boundary values in time}\label{Sub.mixed}

Recall that $a=T-t$ and that $f,g$ are defined by \eqref{c.fg}. Put $w=Z-x$, $\widetilde w=W-x$, $P_s=\exp(-s|\partial_x|/2)$ and $\Lambda=|\partial_x|$. By taking the average of the two boundary values for each plane Cauchy integral we get
\begin{equation}\label{Eq.neg.full}
	\begin{aligned}
		Z_a(a,x)&=\frac1{2\pi\ii}\pv\int_{\R}\frac{\dd y}{x-y+\widetilde w(a,x)-\widetilde w(a,y)},\\
		W_a(a,x)&=-\frac1{2\pi\ii}\pv\int_{\R}\frac{\dd y}{x-y+w(a,x)-w(a,y)} .
	\end{aligned}
\end{equation}
In \eqref{Eq.neg.full} we use the uncentered positions. For $Z_a$ the constant term is zero and the linear term is $\ii\Lambda\widetilde w/2$. Indeed,
\[\frac1{2\pi}\pv\int_\R\frac{\varphi(x)-\varphi(y)}{(x-y)^2}\dd y=\frac12\Lambda\varphi(x).\]
Similarly the linear term for $W_a$ is $-\ii\Lambda w/2$. We denote by $\mathcal N_f,\mathcal N_g$ the remainders in $f_a,g_a$ after subtracting $-\Lambda f/2,\Lambda g/2$, respectively. Since we know $F=f(0)$ and $g(D)$, we have
\begin{equation}\label{mixed}
	\begin{aligned}
		f(a)&=P_a F+\int_0^a P_{a-s}\mathcal N_f(s)\dd s,\\
		g(a)&=P_{D-a}g(D)-\int_a^D P_{s-a}\mathcal N_g(s)\dd s .
	\end{aligned}
\end{equation}
Both boundary values in \eqref{mixed} are those of the solution of \eqref{br}. We use \eqref{mixed} to find the analytic continuation of this solution on a family of curves. The choice of one boundary value at each end allows us to estimate both integrals without losing a derivative.

\begin{proposition}\label{Prop.mixed}
	Suppose that \eqref{c.boot} holds for some $\Psi\ge\Psi_0$. Let $k$ be sufficiently small, and let $\delta$ be sufficiently small depending on $k$ and the fixed geometric constants. Then for $d_0$ sufficiently small the displacements on the contours $\Gamma_{\lambda,h}$ defined below have $C^{1,1/2}$ norm at most $Ck$. Their values at a fixed inner parameter are holomorphic in $h$ in \eqref{c.time} and continuous up to the real edge, where they agree with the analytic continuation in $x$ of the solution of \eqref{br}. The same result holds without $c_1$ for $|\Arg h|<.87$ on a radius independent of $d_0$. The estimates and the holomorphy extend to the disks in \eqref{c.center}, with $x$ denoting the local coordinate and $x/a$ held fixed when varying $a$. The constants are independent of $\Psi$ and $d_0$.
\end{proposition}

Below $0<D<1$ is a fixed time before contact, measured in the variable $a$, at which we use the estimates of Lemma~\ref{geo}. We will give the estimates for $0<\alpha\le\nu<1$ whenever the proof is the same. In the application $\alpha=\nu=1/2$.
We first recall an estimate for Cauchy integrals, which will also be used on curves with a large variation of the argument. In a strip of the complex cylinder distances are taken modulo $2\pi$. Let $\Gamma$ be a piecewise smooth simple curve going once around the cylinder in the positive real direction and lying in a fixed bounded strip. Assume that the arclength distance on $\Gamma$ is less than or equal to $C_0$ times the distance on the cylinder. Denote by $+$ and $-$ the left and right sides, respectively, of the oriented curve. Put
\begin{equation}\label{Eq.neg.cauchy}
	(\Pi_\sigma n)(z)=\frac{\sigma}{4\pi\ii}\int_\Gamma\cot\frac{y-z}{2}\,n(y)\dd y,\qquad z\text{ on the $\sigma$ side of }\Gamma,\quad \sigma=\pm1 .
\end{equation}
On the real line the boundary values in \eqref{Eq.neg.cauchy} are the two Fourier projections with half the constant Fourier coefficient in each of them.

\begin{lemma}\label{Lem.negCauchy}
	Let $0<\nu<1$. For $n\in C^\nu(\Gamma)$ the functions $\Pi_\sigma n$ are $C^\nu$ up to the boundary on their respective sides and
	\begin{equation}\label{Eq.neg.cauchynorm}
		\Pi_+n+\Pi_-n=n\quad\text{on }\Gamma,\qquad \|\Pi_\sigma n\|_{C^\nu}\le C\|n\|_{C^\nu(\Gamma)} .
	\end{equation}
	The analogous estimates hold on a simple closed plane curve of bounded diameter with the same arclength condition, with the kernel $\sigma/(2\pi\ii(y-z))$. If $n$ has a holomorphic extension to an open set $O$ meeting $\Gamma$, the projection extends across $\Gamma$ in $O$ by $\Pi_\sigma n=n-\Pi_{-\sigma}n$ on the other side. If any two points in $\Gamma\cup O$ can be joined there by a path of length at most $C_1$ times their distance, then
	\begin{equation}\label{Eq.neg.cauchyextend}
		\|\Pi_\sigma n\|_{C^\nu(\Gamma\cup O)}\le C\|n\|_{C^\nu(\Gamma\cup O)}.
	\end{equation}
	In particular, if a disk of radius $r\le1$ lies on the prescribed side or in $O$, the derivatives of orders $j=1,2$ at its center are bounded by $C r^{\nu-j}\|n\|_{C^\nu(\Gamma\cup O)}$. The constants are uniform for fixed $\nu,C_0,C_1$ and the above size bounds.
\end{lemma}

\begin{proof}
	We give the details concerning uniformity. We may assume that $\|n\|_{C^\nu}=1$. By the arclength assumption,
	\begin{equation}\label{Eq.neg.length}
		\mathcal H^1(\Gamma\cap B(z,r))\le Cr .
	\end{equation}
	For $n=1$ the integrals on either side are constant and bounded, and their sum on the boundary is one. This follows from the index of a simple curve in the plane, and on the cylinder by deforming to a horizontal line at a point high above or far below $\Gamma$. We claim that the integral of the kernel for $n=1$ over $\Gamma\setminus B(x,r)$, with pole at $x\in\Gamma$, is bounded uniformly in $r$. For $r$ small choose $z\in B(x,r/2)$ with $\dist(z,\Gamma)\ge c r$. Indeed, in the arclength parametrization centered at $x$ all points of $\Gamma\cap B(x,r)$ have parameter between $-C_0r$ and $C_0r$. Thus this intersection lies on an arc of length at most $C r$. This arc can be covered by $C/c$ disks of radius $c r$ and the disks of twice the radius cannot cover $B(x,r/2)$ for small $c$. The integral over $B(x,r)$ with pole at $z$ is bounded by \eqref{Eq.neg.length}. In the complement the difference of the two kernels is bounded by $Cr/|y-x|^2$ locally. Summing over dyadic annuli proves the claim.

	Subtract $n(x)$ in the integral and add back the integral of the constant. The remaining integral converges absolutely at $x$, with contribution at most $Cr^\nu$ from $B(x,r)$. To compare $x$ and $x'$ on $\Gamma$ take $r=2|x-x'|$. For the far part use the preceding claim for the term containing $n(x)-n(x')$. The difference of the kernels gives at most $Cr\int_r^1 s^{\nu-2}\dd s+Cr\le Cr^\nu$. The same argument compares an off-curve point with a nearest point on $\Gamma$. For two off-curve points with separation less than half the distance to $\Gamma$, differentiate the kernel after subtracting the value of $n$ at a nearest point. The derivative is bounded by $C\dist(z,\Gamma)^{\nu-1}$ when this distance is small. These estimates give \eqref{Eq.neg.cauchynorm}, including the boundary values at corners. The sum formula follows by cancellation of the two absolutely convergent integrals.

	In $O$ the two expressions for a projection have the same continuous boundary values, so that the continuation is holomorphic by Morera's theorem. For two points on different sides we compare both with a point of $\Gamma$ on a connecting path. This proves \eqref{Eq.neg.cauchyextend}. The derivative bounds follow from the Cauchy integral formula after subtracting the value at the center.
\end{proof}

We write $\|u\|_{j,\nu;r}$ for the supremum of the $C^{j,\nu}$ norms on the lines $|\Im x|\le r$ of a function holomorphic in the open strip, with continuous boundary values of the function and its first $j$ derivatives. At $r=0$ this denotes the ordinary $C^{j,\nu}$ norm on $\T$. In the sequel the strip norms of a pair of functions mean the sum of the two norms.
We give the estimates for the integrals. On the real axis we have
\begin{equation}\label{Eq.neg.Pshift}
	(P_u n)(x)=\sum_{\sigma=\pm1}(\Pi_\sigma n)(x+\sigma\ii u/2),\qquad u\ge0.
\end{equation}
Suppose $n=n(s)$ is given in a strip of width $\ell(s)$, with $|\ell(s)-\ell(a)|\le|s-a|/4$. For $u=|a-s|$, $|\Im x|\le\ell(a)$, the point $x+\sigma\ii u/2$ is on the $\sigma$ side of the line $\Im y=-\sigma\ell(s)$ at a distance of at least $u/4$. We compute the corresponding projection on this line. By Lemma~\ref{Lem.negCauchy},
\begin{equation}\label{Eq.neg.smooth}
	\big|\partial_x^j(\Pi_\sigma n(s))(x+\sigma\ii u/2)\big| \le C u^{\nu-j}\|n(s)\|_{0,\nu;\ell(s)},\qquad j=1,2,\quad 0<u\le D .
\end{equation}
If the distance between the two targets is $r$, the difference of the first derivatives after integration is estimated, apart from a factor $C\sup_s\|n(s)\|_{0,\nu;\ell(s)}$, by
\begin{equation}\label{Eq.neg.holder}
	\int_0^{\min(Cr,D)}u^{\nu-1}\dd u +r\int_{\min(Cr,D)}^D u^{\nu-2}\dd u\le C D^{\nu-\alpha}r^\alpha,\qquad \alpha\le\nu<1 .
\end{equation}
For the second integral we used the second derivative in \eqref{Eq.neg.smooth}. More explicitly, if $Cr<D$ the sum is bounded by $C_\nu r^\nu$, and otherwise by $C_\nu D^\nu$. In the latter case $D^\nu\le C D^{\nu-\alpha}r^\alpha$. For the supremum norms of the function and its first derivative we get $CD$ and $CD^\nu$, respectively. This proves a gain of one derivative for $\nu=\alpha$. For right hand sides in $C^{1,\alpha}$ the estimate in the same space has the factor $CD$, by commuting the projections with $\partial_x$. For the terms $P_a F$ and $P_{D-a}g(D)$ without integration, use the same commutation. Real-axis continuity into $C^1$ follows by estimating the contribution from $|s-a|\le\eta$ to the derivative by $C\eta^\alpha$ and using continuity for the remaining integral. The homogeneous terms are continuous by the Poisson formula.

\subsection{Separation from the contours}\label{Sub.paths}

For the integral in $g$, even if the target lies very close to $x_j$, the time path goes back to $D$. We first describe the contours when $h$ has positive argument. For negative argument we use reflection and interchange the two projections. On every period, translate the following construction to each $x_j$. We take all the contours with the same $h$ and the same orientation. The part at distance at least $\e r_1$ from every $x_j$ on the real circle is left unchanged. Here $\e r_1$ is less than one tenth of the minimum separation of the $x_j$ and their translates. In particular the kernels between different neighborhoods in the following argument are regular. We give the formulas at the origin, with $x$ denoting the increment from one of the $x_j$.

Let $\psi=\Arg h$. In order to avoid confusion with the number $\delta=1/\sT$, in this section only we write $d_h=|h|\e^\psi$. We use
\begin{equation}\label{Eq.neg.h}
	h=d_h\e^{(-1+\ii)\psi},\qquad 0<d_h<d_0,\qquad 0\le\psi<\Psi-1.14,\qquad a=\lambda h,\quad 0\le\lambda\le1 .
\end{equation}
We choose $d_0<D$. For the integral in $f$ in \eqref{mixed} we take the segment from zero to $\lambda h$. For the integral in $g$ we use the segment from $\lambda h$ to $h$, then the curve
\begin{equation}\label{Eq.neg.timecurve}
	s=h\e^{(1-\ii)v},\qquad 0\le v\le\psi ,
\end{equation}
and finally the real interval from $d_h$ to $D$. In \eqref{Eq.neg.timecurve} the source at $s$ is represented by $(1,s)$.

In the straight part put $x=hX$. For the second integral in \eqref{mixed}, the shifted target along \eqref{Eq.neg.timecurve} divided by $s$ is given by
\begin{equation}\label{Eq.neg.Yflow}
	Y(v)=(X-\sigma\ii\lambda/2)\e^{(-1+\ii)v}+\sigma\ii/2,\qquad Y'=-(1-\ii)(Y-\sigma\ii/2).
\end{equation}
We choose the curve at $\lambda=1$ so that the two vector fields in \eqref{Eq.neg.Yflow} point to opposite sides of the curve.
Let $\beta=3/4$, $l_0=1.85$ and
\begin{equation}\label{Eq.neg.X}
	X(l)=\frac{\ii}{2}\big(\e^{(\beta-\ii)l}-1\big),\qquad R=|X(l_0)|,\quad \theta=\arg X(l_0),\qquad 0\le l\le l_0 .
\end{equation}
Take $c_1$ as in \eqref{Eq.contourIntro} and put
\begin{equation}\label{Eq.neg.Xlambda}
	X_\lambda(l)=X(l)+\ii(1-\lambda)c_1(l),\qquad X_*=X_0(.45),
\end{equation}
and extend $X_\lambda$ to $[-l_0,l_0]$ as an odd function. We use the same odd extension for $X$. The inner part $I_{\lambda,h}$ of $\Gamma_{\lambda,h}$ is $hX_\lambda(l)$, with $l$ increasing. Choose $R d_0<r_1\ll1$. Write $x_{j+m_0}=x_j+2\pi$, $r_{j,\pm}=|x_{j\pm1}-x_j|/2$. To the two ends at $x_j$ attach the curves $x=\pm r\e^{\ii\Theta_h(r)}$, $R|h|\le r\le r_{j,\pm}$, in coordinates centered at $x_j$. Here
\begin{equation}\label{Eq.neg.outer}
	\Theta_h(r)=
	\begin{cases}
		\theta+(\psi-\log(r/(R|h|)))_+,& R|h|\le r\le r_1,\\
		\theta(1-\log(r/r_1)),&r_1\le r\le\e r_1,\\
		0,&\e r_1\le r\le r_{j,\pm}.
	\end{cases}
\end{equation}
The left part is oriented towards the mark and the right part away from it. The curves at two successive marks join along the real axis at the midpoint of the intervening arc. We denote by $\Gamma_h^{\rm out}$ the union of all outer parts and by $I_{\lambda,h}$ the union of all translated inner parts. In each local calculation below the origin denotes the mark under consideration and the argument of $x$ on the left means the argument of $-x$ when we speak of the distance to the mark. With a view to solving the initial value problem in the outer region from $a=0$, we take
\begin{equation}\label{Eq.neg.tube}
	O_{\lambda,h}=\bigcup_{y\in\Gamma_h^{\rm out}}B(y,\epsilon_\lambda|h|),\qquad \epsilon_\lambda=.01+.52(1-\lambda),\qquad E_{\lambda,h}=I_{\lambda,h}\cup O_{\lambda,h}.
\end{equation}
Indeed, for $0\le\lambda'<\lambda$, $x\in O_{\lambda,h}$, we have
\begin{equation}\label{Eq.neg.tubeshift}
	\dist\big(x\pm\ii(\lambda-\lambda')h/2,O_{\lambda',h}^{\,c}\big) \ge .02(\lambda-\lambda')|h|.
\end{equation}
For later use we record the following elementary inequalities, where $\rho(X)=|X|\exp(\arg X)$ on the right,
\begin{align}
	2.193<R<2.195,\quad -.501<\theta<-.499,\quad
	&\Re X(l_0)>1.9,\quad \theta-\log(1+.51/R)>-.72,\label{Eq.neg.const}\\
	1.10<\arg X_*<1.11,\quad 2.06<\rho(X_*)&<2.07,\quad
	R\e^\theta\left(\frac{R}{R-.53}\right)^{\sqrt2}<2.01.\label{Eq.neg.gap}
\end{align}
Furthermore, for $0<l\le l_0$,
\begin{equation}\label{Eq.bumpnew}
	\arg X_0(l)<1.12,\qquad \rho(X_0(l))<2.10 .
\end{equation}
Indeed, $\Re X(l)=\e^{.75l}\sin l/2$ and $\Im X(l)=(\e^{.75l}\cos l-1)/2$. For the unperturbed curve $|X|$ is increasing and $\arg X$ is decreasing, as verified below. Bound the former at the right endpoint and the latter at the left endpoint on each of the intervals $[(j-1)/100,j/100]$, $1\le j\le185$, taking $\arctan(.75)$ at zero. This gives $\rho(X)<1.5$. On $[.449,.451]$, both $\arg(X+\ii y)$ and $\rho(X+\ii y)$ are increasing in $y$ for $0\le y\le.48$. Substitution of $y=.48$ gives \eqref{Eq.bumpnew}. The elementary enclosures can be obtained by Taylor's formula with rational endpoints, or by the interval calculation accompanying the paper. The two different constants $2.01$ and $2.06$ in \eqref{Eq.neg.gap} will be used to leave a fixed margin for Cauchy's formula in the outer disks.

\begin{lemma}\label{Lem.neggeometry}
	The arclength condition in Lemma~\ref{Lem.negCauchy} holds on $\Gamma_{\lambda,h}$ with a uniform constant. The sets $E_{\lambda,h}$ have the path length property in that lemma with a uniform constant. On the right outer part, if $x\in B(y,\epsilon_\lambda|h|)$ with $|y|\le R d_h$, then
	\begin{equation}\label{Eq.neg.extent}
		|x|\e^{\arg x}<2.01d_0,\qquad \arg x>-.8 .
	\end{equation}
	Here the argument is continued from \eqref{Eq.neg.outer}. If $|y|>R d_h$ and $|y|\le r_1$, then $|\arg x|<.8$. The corresponding assertions on the left follow on replacing $x$ by $-x$.
\end{lemma}

\begin{proof}
	First, $\Re X'(l)=\e^{\beta l}(\cos l+\beta\sin l)/2$ has a positive lower bound on $[0,l_0]$, and $|X(l)|$ is increasing since $\beta(\e^{\beta l}-\cos l)+\sin l>0$ for $l>0$. We have $|X_\lambda(l)|\le |X(.6)|+.48<1.1$ for $0\le l\le.6$. Thus the inner part is a fixed bounded family of graphs after dividing by $h$. On each outer part the radial difference controls arclength since $|r\Theta_h'(r)|\le1$. Between the two outer parts near zero, compare the radii if their ratio exceeds two. Otherwise the difference of the arguments deviates from $\pi$ by at most $\log 2$. At the two junctions use the strictly positive radial derivative of $|X|$ near $l_0$. Away from these junctions the inner and outer points are separated by a fixed fraction of the larger radius or of $|h|$. Near each midpoint the curve coincides with the real line. Distinct local constructions have disjoint neighborhoods of fixed size. For a pair separated by a fixed distance the estimate follows from the uniform total length bound. This proves the arclength estimate.

	We give details of the path length estimate since the derivatives on the inner part will be compared with those in the open disks. If two points have distance at least $.001|h|$, first join a point of a disk to its center and then use the curve. Let the distance be less than $.001|h|$. For an inner point $hX_\lambda(l)$ within this distance of the right outer disks, we have $|X_\lambda(l)|>R-.54$ and $l>1.5$ since $|X(1.5)|<R-.54$. Here and below we take $d_0$ so small that $(R+2)d_0<r_1$. For $1.5\le l\le l_0$, $\arg X(l)\ge\theta$. In fact, $X(l)=\tfrac12(1+\ii\beta)\int_0^l\e^{(\beta-\ii)u}\dd u$ has decreasing argument, as is seen by taking $\Im(X'(l)\ol{X(l)})$. The arguments of the nearby outer centers after division by $h$ start at $\theta$ and are nonincreasing, with variation bounded by $\log(1+1.1/R)<.42$. Consequently, the nearest center is the junction itself. Moreover, the tangents $X'$ on $[1.5,l_0]$ turn by at most $.35$, so the distance from the junction decreases at a rate bounded below by a positive constant as we approach it along this part. This proves that the inner point can be joined to the outer set with the required length bound. It also proves the equivalence
	\begin{equation}\label{Eq.neg.overlap}
		hX_\lambda(l)\in O_{\lambda,h}\quad\Longleftrightarrow\quad |X(l)-X(l_0)|<\epsilon_\lambda,\qquad 0\le l\le l_0 .
	\end{equation}

	It remains to join points of two outer disks of radius $s=\epsilon_\lambda|h|$ at distance $r<.001|h|\le s/10$. The disks can be taken on one outer part, identifying the real pieces at each midpoint. If their centers have separation at most $1.9s$, their intersection contains a disk of radius $.05s$ about the midpoint. Moving the two points a fraction $\min(1,20r/s)$ towards this midpoint allows us to join them inside the union by a path of length at most $Cr$. Indeed, after the move each disk contains a ball about the corresponding new point of radius at least $.05s$ times this fraction, and the two new points have separation at most $r$.

	Otherwise the separation of the centers lies between $1.9s$ and $2.1s$. For the part between the centers below $r_1$, the tangents have arguments in an interval of length at most $\pi/4+\log(1+2.1\cdot .53/R)<1.21$. Near and beyond $r_1$ the same bound follows by taking $d_0/r_1$ small, since there the angular derivative with respect to $\log r$ is either zero or $-\theta$. Taking the middle direction as horizontal, the centers between the two given centers form a graph with slope bounded by $.7$. The horizontal separation of the centers is at least $1.9s/\sqrt{1+.7^2}>1.5s$. The projections of both points therefore lie between the projections of the centers, since each point is at most $s$ from its own center and at most $1.1s$ from the other. Above this horizontal interval, the union of disks centered on the graph is the region between two graphs of slopes bounded by $.7$. Indeed its vertical sections are intervals, by connectedness of the centers contributing at each horizontal coordinate and continuity. Extend the center graph by constants at the two ends. This does not change the region over the interval, and the upper and lower boundaries are the upper and lower envelopes of translates of the extended graph. Each vertical section has length at least $2s$. Moving the two points vertically, if needed, by at most $3r$ into the common part of the sections over the intervening horizontal interval proves the desired bound. Together with the inner point argument this proves the path length assertion.

	Finally, for $|y|\le R d_h$ on the right outer part we have $|y|\e^{\arg y}=R d_h\e^\theta$. On its disk the change of $\log x$ has modulus at most $\log(R/(R-.53))$. Thus \eqref{Eq.neg.extent} follows from \eqref{Eq.neg.gap} and $\arcsin(.53/R)<.25$. Beyond $R d_h$ the argument of the center near zero is $\theta$. This completes the proof.
\end{proof}

\begin{lemma}\leavevmode\label{Lem.negshift}
	Let $x=hX_\lambda(l)$, $|l|\le l_0$, $\sigma=\pm1$. For $0\le\lambda'\le1$, $\lambda'\ne\lambda$, the point
	\begin{equation}\label{Eq.neg.line}
		x+\sigma\ii|\lambda-\lambda'|h/2
	\end{equation}
	lies on the $\sigma$ side of $\Gamma_{\lambda',h}$, at distance at least $c_0|\lambda-\lambda'||h|$. Along \eqref{Eq.neg.timecurve} the point
	\begin{equation}\label{Eq.neg.spiral}
		x+\sigma\ii(s-\lambda h)/2
	\end{equation}
	lies on the $\sigma$ side of $\Gamma_{1,s}$, at distance at least $c_0(|s|-\lambda|h|)$. The same conclusion holds for $d_h\le s\le D$ on using the fixed curve $\Gamma_{1,d_h}$. When the lower bound vanishes we take the corresponding boundary value.
\end{lemma}

\begin{proof}
	Divide \eqref{Eq.neg.line} by $h$. Over the same real coordinate $\Re X(l)$ the vertical separation from the graph of $X_{\lambda'}$ has the required sign and is at least $.02|\lambda-\lambda'|$, by the choice of $c_1$ in \eqref{Eq.neg.Xlambda}. The outer parts between the radii $R$ and $R+.51$ continue this graph with a uniform slope bound. In fact the angle of the tangent on the right, measured relative to $h$, has absolute value less than $.72+\pi/4<\pi/2$ by \eqref{Eq.neg.const}. All remaining points of the curve have distance at least $.01$ from the target in the scaled coordinates. This proves the first assertion.

	For \eqref{Eq.neg.spiral} divide by $s$. We get \eqref{Eq.neg.Yflow} with $X=X_\lambda(l)$. The inner curve is now the fixed graph of $X_1=X$. For $0\le l\le l_0$ we calculate
	\begin{align}
		\Im\frac{(1-\ii)(X+\ii/2)}{X'}&=\frac{1-\beta}{1+\beta^2}>0,\notag\\
		\Im\frac{(1-\ii)(X-\ii/2)}{X'}&=
		\frac{1-\beta-2\e^{-\beta l}((1+\beta)\sin l+(1-\beta)\cos l)}{1+\beta^2}<0 .\label{Eq.neg.transverse}
	\end{align}
	Indeed, the derivative of $\e^{-\beta l}((1+\beta)\sin l+(1-\beta)\cos l)$ is $(1+\beta^2)\e^{-\beta l}(\cos l-\sin l)$, and both endpoint values of the function are at least $1-\beta$. On the left half use the oddness of $X$. Thus each vector field points strictly to the required side along the entire inner graph.

	We next show that the trajectory stays over this graph. Integrating the derivative of $\e^{(-1+\ii)v}$ gives $|1-\e^{(-1+\ii)v}|\le\sqrt2(1-\e^{-v})$. Hence by \eqref{Eq.neg.Yflow},
	\[|Y(v)|\le \e^{-v}|Y(0)|+(1-\e^{-v})/\sqrt2\le R+.5 .\]
	If $|X_\lambda(l)|\le1.4$, then $|\Re Y(v)|\le1.9<\Re X(l_0)$. In the other case it suffices to take $l>0$. We have $l>1.3$ since $|X(1.3)|<1.4$, hence $X_\lambda(l)=X(l)$ and
	\[|\Im X(l)|+.5<\Re X(l).\]
	In fact, $\Im X<0$ and the minimum of $\Re X+\Im X$ on $[1.3,l_0]$ is attained at one of the two endpoints, with both values greater than $.5$. Thus the argument $\eta$ of $X(l)-\sigma\ii\lambda/2$ belongs to $(-\pi/4,\pi/4)$. Since $\sup_{v\ge0}\e^{-v}|\cos(\eta+v)|=\cos\eta$, we have $|\Re Y(v)|\le\Re X(l_0)$.

	Write the inner graph as $\Im X=J(\Re X)$. At the starting point,
	\begin{equation}\label{eq:initial-separation}
		\sigma\big(\Im Y(0)-J(\Re Y(0))\big)
		=(1-\lambda)\left(\frac12+\sigma c_1(l)\right)\ge .02(1-\lambda)
	\end{equation}
	with $c_1$ extended as an odd function. By \eqref{Eq.neg.transverse} its derivative is bounded below by a positive constant whenever the absolute value of this difference is sufficiently small. Here we used compactness and the fact that $J$ is $C^1$, also at zero. Thus the vertical difference is at least $c\min\{1,1-\lambda+v\}$. The outer graph up to radius $R+.51$ has a uniform slope bound as before. The remaining points are separated by at least $.01$. Multiplication by $|s|$ proves the second assertion since $1-\lambda\e^{-v}\le\min\{1,1-\lambda+v\}$. Finally, $\Gamma_{1,d_h}$ is a graph over the whole real line with a uniform slope bound. Moving vertically on the prescribed side adds $(s-d_h)/2$ to the signed vertical difference. This proves the lemma.
\end{proof}

\subsection{Estimates for the mixed problem}\label{Sub.contour}

In the contour argument $a$ is either real time in $[0,D]$ or the complex parameter $\lambda h$ in \eqref{Eq.neg.h}. At real times we consider the region
\begin{equation}\label{Eq.neg.realgraphs}
	\mathcal V=\{x:|\Im x|<\min(b_0,M_0\min_j\dist(\Re x,x_j+2\pi\Z))\}\cup\{x_1,\ldots,x_{m_0}\}
\end{equation}
on the cylinder. Here $M_0$ is fixed and large, $\arctan M_0>1.45$, and $b_0$ is small. We first choose $M_0$ larger than the maximum slope of the graphs $\Gamma_{\lambda,h}$ for positive real $h$, with a strict margin. We choose the opening parameter $\theta_{\rm in}$ in Proposition~\ref{sector} so that
\[\max\{\arctan M_0,1.52,\Psi_0\}<\theta_{\rm in}<\pi/2 .\]
The choice is possible even if the derivative of $c_1$ is large, since $M_0$ is fixed before the aperture of the incoming sector and the amplitude of the sine are chosen. We then take $b_0<D/8$, $r_1\ll b_0$ and $d_0\ll r_1$ so that $E_{\lambda,h}\subset\mathcal V$ for positive real $h$. This follows from the graph property in the proof of Lemma~\ref{Lem.negshift} and the bound $\arcsin(.53/R)<.25$ for the outer disks. When using the Cauchy projections at real time, we can take any piecewise smooth graph $\Im x=j(\Re x)$ in $\mathcal V$ with $j(x_i)=0$ for every $i$ and $|j'|\le M_0$. Such a graph can be drawn through any given point of $\mathcal V$.

We specify the functions used in the iteration. At real times a function $n(a,x)$ is holomorphic in the interior of $\mathcal V$ and continuous on $\mathcal V$. In addition, for each $\lambda,h$ it is given on $E_{\lambda,h}$. For fixed $\lambda,l$ the function
\begin{equation}\label{Eq.neg.hol}
	h\longmapsto n(\lambda h,hX_\lambda(l))
\end{equation}
is holomorphic in the open logarithmic region in \eqref{Eq.neg.h}. For fixed $\lambda$ and $x\in O_{\lambda,h}$ we require joint holomorphy in $(h,x)$. We require continuity in these representations up to the real edge $\psi=0$, where the values must agree with $n(\lambda h,x)$ on $\mathcal V$. We impose no identification between two interior representations of the same complex time. In an integral involving $n(\lambda' h,\cdot)$ we always use the representation $(\lambda',h)$, unless otherwise stated.

We use the norm
\begin{equation}\label{Eq.neg.liftnorm}
	\|n\|_{j,\nu}^*=\sup_{0\le a\le D}\|n(a)\|_{C^{j,\nu}(\mathcal V)} +\sup_{\lambda,h}\|n(\lambda h)\|_{C^{j,\nu}(E_{\lambda,h})},\qquad j=0,1 .
\end{equation}
In \eqref{Eq.neg.liftnorm} with $j=1$ we use the complex derivative. On the inner part this means that we differentiate with respect to $l$ and divide by $hX'_\lambda(l)$. At $0$ on the real-time region we require one common derivative. The functions and their derivatives are continuous in the indicated coordinates, with no derivative required for $j=0$. The space is complete for the norm \eqref{Eq.neg.liftnorm}. Indeed uniform convergence of functions and their indicated derivatives gives the asserted differentiation rules by integration along the curves, and holomorphy passes to the limit on compact subsets. The H\"older seminorm uses the distance on the cylinder. Recall that between two successive marks the interior of $\mathcal V$ is convex, and two points near zero on opposite sides can be joined through zero with length at most a fixed multiple of their distance. Consequently, by Lemma~\ref{Lem.neggeometry}, on each of the above sets and for nearby $x,y$ we have
\begin{equation}\label{Eq.neg.jet}
	|w(x)-w(y)-w'(y)(x-y)|\le C\|w\|_{1,\alpha}^*|x-y|^{1+\alpha}.
\end{equation}

\begin{lemma}\label{Lem.negoperators}
	On these sets the Cauchy projections on the contours and in the outer disks have the same holomorphy properties as their densities. For $0<\nu<1$ we have $\|\Pi_\sigma n\|_{0,\nu}^*\le C\|n\|_{0,\nu}^*$. Let $\mathcal N=(\mathcal N_f,\mathcal N_g)$ and $w=(w_1,w_2)$ be the two displacements in \eqref{Eq.neg.full}. In a sufficiently small ball,
	\begin{equation}\label{Eq.neg.LiftN}
		\|\mathcal N(w)-\mathcal N(w')\|_{0,\alpha}^*
		\le C(\|w\|_{1,\alpha}^*+\|w'\|_{1,\alpha}^*)\|w-w'\|_{1,\alpha}^*.
	\end{equation}
	The constants can be chosen independently of the radii $b_0,r_1,d_0$ and the upper bound for $\psi$.
\end{lemma}

\begin{proof}
	First consider real time. To evaluate a boundary projection we choose a graph through the target. Its value is independent of the graph. Indeed, one can first move the target slightly to the prescribed side in the vertical direction, interpolate the two graphs linearly and then take the boundary value. The contour integrals at zero can be treated by cutting out a small disk and taking the limit. At a point of the open region, deformation of a short piece of the graph and the jump relation give a holomorphic function. For the H\"older bound at two points of distance $r$ we may either join them on the same graph if possible or use the following observation. At an interior point $x$, the value at $x+\sigma\ii u$ for $u>0$ computed on a graph through $x$ is at distance at least $c u$ from its contour. The change from the boundary value is at most $Cu^\nu\|n\|_{0,\nu}^*$ by Lemma~\ref{Lem.negCauchy}. Taking $u=C_1r$ with $C_1$ large, we may compute both shifted values on the first graph, since the two graphs can be deformed into one another without passing through either shifted point. Applying Lemma~\ref{Lem.negCauchy} once more gives the desired estimate. This argument also applies if one point is zero.

	For the plane kernel in \eqref{Eq.neg.full}, $J(x)=x+w_i(x)$, $i=1,2$, is one-to-one on $\mathcal V$ with a uniform lower chord bound by \eqref{Eq.neg.jet}. The image of each graph is simple and satisfies the arclength condition. We can therefore use the same proof, shifting each image target a distance comparable to $u$ to the same side. More precisely, near a given pair of targets $x,x'$ use the vector $\sigma\ii u J'(x)$ to displace the two plane images. For $u=C_1|x-x'|$ small the distance from both displaced points to every intermediate image graph is at least $cu$. This follows by replacing $J$ by its affine part at $x$ in a disk of radius $C_2u$, using \eqref{Eq.neg.jet}, and by the lower chord bound outside this disk. Larger separations follow from the supremum bound. The same argument applies to both displacements.

	On $\Gamma_{\lambda,h}$ we apply Lemmas~\ref{Lem.neggeometry} and \ref{Lem.negCauchy}. By \eqref{Eq.neg.jet}, for $J(x)=x+w_i(x)$ we have upper and lower bounds for the quotient of the chords on $E_{\lambda,h}$, and the path length property passes to the image. In one period the kernel in \eqref{Eq.neg.full} is $\frac12\cot((J(x)-J(y))/2)$ and the density on the image curve is $1/J'$. In particular the averages of the two boundary values are bounded in $C^\alpha$. In each outer disk this average continues by taking one of the two integrals and adding the corresponding half jump. The continuation is unambiguous, since $J(x)=J(y)$ modulo $2\pi$ implies $x=y$ modulo $2\pi$. At a corner we always use the average of the two limiting Cauchy integrals, which agrees with the continued value on the preceding smooth arc.

	To get \eqref{Eq.neg.LiftN}, take the complex parameter in $J=\id+\zeta w_i$ with $|\zeta|\|w_i\|_{1,\alpha}^*$ small. After subtracting the density at the target, the bound near the diagonal is $C|x-y|^{\alpha-1}$. Hence the average is holomorphic in $\zeta$. The constant term is zero. Integration by parts gives the linear term in \eqref{Eq.neg.full} with $\Lambda=-\ii(\Pi_+-\Pi_-)\partial_x$, first on the real line and then by continuation. Cauchy's formula in the two parameters of $w+\zeta w^{(1)}+\zeta' w^{(2)}$ bounds the second derivative by $C\|w^{(1)}\|_{1,\alpha}^*\|w^{(2)}\|_{1,\alpha}^*$. Integrating this estimate twice proves \eqref{Eq.neg.LiftN}.
	We verify holomorphy in $h$. On the inner curve, with $l$ fixed, the spatial derivative is holomorphic in $h$ by taking difference quotients in $l$ and using their local uniform bounds. For the Cauchy integral subtract the density at the target. On a compact set of $h$ in the open logarithmic region, the contribution near an inner target is then bounded in absolute value by the integral of $C|l-l'|^{\alpha-1}$. The term for a constant density is fixed by the orientation. Although the outer curves in \eqref{Eq.neg.outer} depend on $|h|$, for $h$ close to a fixed $h_0$ we can keep the part outside the junctions fixed and connect each moving endpoint to the fixed curve by a short segment. In fact the outer curve varies continuously in a family of open disks and the integrand is holomorphic there. The endpoints $hX(\pm l_0)$ are holomorphic in $h$. If the target belongs to a disk where the source contour is changed, we first move the source contour to one side in that disk and add the boundary term. Thus all integrals depend holomorphically on $h$, jointly with $x$ in the outer disks. The same proof works for projections evaluated off the curve as long as the target stays on the prescribed side. Continuity at $\psi=0$ follows by the same subtractions. On this edge the curves are graphs, hence we have the required agreement with real time.
\end{proof}

Let $n$ be as in Lemma~\ref{Lem.negoperators}. For real $a$ put
\begin{equation}\label{Eq.neg.UW}
	U(a)=\int_0^a P_{a-s}n(s)\dd s,\qquad W(a)=\int_a^D P_{s-a}n(s)\dd s .
\end{equation}
In order to extend $W(a)$ into the outer disks, we will first extend $W(0)$ using only target points on the inner curve. This order is essential, since the projections with targets in the outer disks need not stay on the prescribed sides along \eqref{Eq.neg.timecurve}.

\begin{proposition}\label{Prop.negintegration}
	For $0<\alpha\le\nu<1$, the two integrals in \eqref{Eq.neg.UW} have extensions of the form \eqref{Eq.neg.hol} with
	\begin{equation}\label{Eq.neg.UWest}
		\|U\|_{1,\alpha}^*+\|W\|_{1,\alpha}^*\le C D^{\nu-\alpha}\|n\|_{0,\nu}^* .
	\end{equation}
	For the contour with $c_1(.45)=.48$ the two projections $W_\sigma=\Pi_\sigma W$ at $a=0$ extend on both sides of each mark, in local coordinates $x=\pm\e^\zeta$, to
	\begin{equation}\label{Eq.neg.cap}
		0\le\Im\zeta<\Psi-1.14+\arg X_*,\qquad \Re\zeta+\Im\zeta<\log(2.05d_0).
	\end{equation}
	There we have
	\begin{align}
		|W_\sigma(0,x)-W_\sigma(0,0)-x W_\sigma'(0,0)|
		&\le C D^{\nu-\alpha}\|n\|_{0,\nu}^* |x|^{1+\alpha},\notag\\
		|W_\sigma'(0,x)-W_\sigma'(0,0)|
		&\le C D^{\nu-\alpha}\|n\|_{0,\nu}^* |x|^\alpha .\label{Eq.neg.Wterm}
	\end{align}
	The primes denote spatial derivatives. The constants are uniform as in Lemma~\ref{Lem.negoperators}.
\end{proposition}

\begin{proof}
	We may assume $\|n\|_{0,\nu}^*=1$.

	\smallskip
	\noindent{\it Step 1. Real time.}
	For $x\in\mathcal V$ compute $\Pi_\sigma n(s)$ on a graph through $x$, and evaluate this projection at $x+\sigma\ii|a-s|/2$. As in Lemma~\ref{Lem.negoperators} the result is independent of the graph. The evaluation point has distance at least $c|a-s|$ from the graph. At fixed $s\ne a$ the graph can be kept fixed for $x'$ with $|x'-x|<c_1|a-s|$, where $c_1$ is small. Thus the integrand is holomorphic in $x$ in the interior of $\mathcal V$. Its first two derivatives satisfy \eqref{Eq.neg.smooth}. We can first delete $|a-s|<\eta$ and then let $\eta$ tend to zero. Both the integrals and their first derivatives converge uniformly. Using \eqref{Eq.neg.holder}, with the same graph for a pair of points when $|a-s|\ge C|x'-x|$, gives \eqref{Eq.neg.UWest} at real times. The limit of the derivatives is continuous at zero and is the common derivative there by integration along straight lines in $\mathcal V$. In particular these constructions give the desired continuations of the real-axis projections in \eqref{Eq.neg.Pshift}.

	\smallskip
	\noindent{\it Step 2. Inner points.}
	Let $x=hX_\lambda(l)$. For $U_\sigma=\Pi_\sigma U$ take
	\begin{equation}\label{Eq.neg.inU}
		\int_0^\lambda (\Pi_\sigma n)(\lambda'h,x+\sigma\ii(\lambda-\lambda')h/2)\,h\dd\lambda' .
	\end{equation}
	For $W_\sigma$ take the sum of
	\begin{equation}\label{Eq.neg.inW}
		\int_\lambda^1(\Pi_\sigma n)(\lambda'h,x+\sigma\ii(\lambda'-\lambda)h/2)\,h\dd\lambda'
	\end{equation}
	and
	\begin{equation}\label{Eq.neg.tail}
		\int_h^{d_h}(\Pi_\sigma n)(s,x+\sigma\ii(s-\lambda h)/2)\dd s +\int_{d_h}^D(\Pi_\sigma n)(s,x+\sigma\ii(s-\lambda h)/2)\dd s .
	\end{equation}
	The contours in \eqref{Eq.neg.inU} and \eqref{Eq.neg.inW} are $\Gamma_{\lambda',h}$. In the first integral of \eqref{Eq.neg.tail} we use \eqref{Eq.neg.timecurve} and $\Gamma_{1,s}$. In the last integral we use $\Gamma_{1,d_h}$. Lemma~\ref{Lem.negshift} ensures the required separation. In \eqref{Eq.neg.inU} and \eqref{Eq.neg.inW} put $u=|\lambda-\lambda'||h|$, and in \eqref{Eq.neg.tail} put $u=|s|-\lambda|h|$. In both cases the differential of arclength in time is at most $\sqrt2|\dd u|$, and $0\le u\le D$. We give the estimate for two inner targets a distance $r$ apart. For $u<C_1r$ use the bound $Cu^{\nu-1}$ at each target. For $u\ge C_1r$ the segment between the shifted targets stays at distance at least $cu/2$ from the source contour, if $C_1$ is sufficiently large. Indeed, the shifts are identical and the distance of the first target is at least $cu$ by Lemma~\ref{Lem.negshift}. The second derivative bound in \eqref{Eq.neg.smooth} therefore gives $Cru^{\nu-2}$ for the difference of the derivatives. Each piece of the time path has increasing or decreasing $u$. By \eqref{Eq.neg.holder}, its contribution to the difference is bounded by
	\[
		C\begin{cases}
			r^\nu,& C_1r\le D,\\
			D^\nu,& C_1r>D
		\end{cases}
		\ \le C D^{\nu-\alpha}r^\alpha .
	\]
	The supremum bounds follow by integrating $C$ and $Cu^{\nu-1}$, respectively. These estimates are uniform in $\lambda,h$, also as the number of turns of the time path tends to infinity. On the real edge the projections can be deformed to the graphs through $x$ used in Step 1. Indeed, by Lemma~\ref{Lem.negshift} the shifted point stays on the same side under linear interpolation of the graphs.

	The integrals \eqref{Eq.neg.inU} and \eqref{Eq.neg.inW} are holomorphic in $h$ for fixed $\lambda,l$, by Lemma~\ref{Lem.negoperators} and uniform convergence as the length of an omitted interval next to $\lambda$ tends to zero. In \eqref{Eq.neg.tail} the splitting point $d_h$ depends on $h$ nonholomorphically. We explain why the sum is holomorphic. Fix an interior $h_0$. On any closed subarc of the path from $h_0$ to its real endpoint, away from both ends, the integrand is holomorphic jointly in $s$ and $h$ near that subarc. Here the source at $s$ uses the representation $(1,s)$, and the target stays a positive distance from $\Gamma_{1,s}$. At the real endpoint the integrand is continuous and agrees on a real interval with the second integrand computed using a fixed real graph, by deformation of graphs. In a sufficiently small neighborhood of $h_0$ we can therefore keep this switching point fixed, by the Cauchy integral theorem, moving any pieces on the real edge into the interior and taking limits. Near the starting point take $s=h\e^{(1-\ii)v}$ for $0<v<v_0$ with $v_0$ fixed and small. The integral on this piece is holomorphic in $h$ by taking limits from $v>0$. On the remaining part of the path the starting point is holomorphic in $h$ and a fixed contour can be used except for a short segment at that point. This proves the asserted holomorphy. The same proof applies to the spatial derivatives by the integrable bound $Cu^{\nu-1}$.

	\smallskip
	\noindent{\it Step 3. The terminal projections.}
	Fix $\lambda=0$, $l=.45$. The sum of \eqref{Eq.neg.inW} and \eqref{Eq.neg.tail} gives a holomorphic function of $h$ whose real edge value is $W_\sigma(0,X_*h)$. The continuation from Step 1 already gives a function in $|\arg x|<1.45$ near zero on the right. To identify the branches, restrict first to an open segment of the positive real $h$ axis away from zero. In a disc about an interior point of that segment, subtract the Step 1 continuation from the Step 2 function in the upper half-disc, and set the difference to zero in the lower half-disc. This defines a continuous function. Integrals on triangles crossing the real edge vanish by splitting at the edge and passing to the limit from either side. Morera's theorem and the identity theorem give zero on the upper half-disc, and hence equality on the connected overlap adjacent to the edge. The same argument for $l=-.45$ applies on the left. Since $|X_*h|\exp(\arg X_*+\psi)=|X_*|\exp(\arg X_*)d_h$, the last inequality of \eqref{Eq.neg.gap} gives \eqref{Eq.neg.cap} up to the angle $\Psi-1.14+\arg X_*$. The part below $\arg X_*$ is covered in Step 1. The spatial derivative computed in Step 2 at this target agrees with the derivative of the continued function. They are holomorphic and coincide in the overlap, by applying the same boundary uniqueness argument to the formula for the spatial derivative from Step 1.

	At $\lambda=0$, $l=0$ the corresponding values of the function and its spatial derivative are independent of $h$ since they are constant on the real edge. Hence \eqref{Eq.neg.Wterm} follows from the $C^{1,\alpha}$ bound on $I_{0,h}$ by comparing $.45$ or $-.45$ with zero and integrating the difference of the derivatives. For the points covered only by Step 1 the same estimates follow there.

	\smallskip
	\noindent{\it Step 4. Outer points.}
	For $x\in O_{\lambda,h}$ use \eqref{Eq.neg.inU} for $U_\sigma$ and define $W_\sigma$ by
	\begin{equation}\label{Eq.neg.outW}
		W_\sigma(0,x-\sigma\ii\lambda h/2) -\int_0^\lambda(\Pi_\sigma n)(\lambda'h,x-\sigma\ii(\lambda-\lambda')h/2)\,h\dd\lambda' .
	\end{equation}
	Here the projections under the integrals are continued to the outer disks of $\Gamma_{\lambda',h}$. Put $u=(\lambda-\lambda')|h|$. The shift costs $u/2$ and the radius of the source disk increases by $0.52u$. Thus \eqref{Eq.neg.tubeshift} leaves a disk of radius $0.02u$ about the shifted target. In Cauchy's formula on the concentric disk of radius $0.01u$ we subtract the value of the continued projection at the center. By Lemma~\ref{Lem.negoperators} the resulting bounds for the first and second derivatives are $Cu^{\nu-1}$ and $Cu^{\nu-2}$. We may use the latter bound along the segment between two shifted points if their distance is at most $0.005u$. The other pairs use the sum of the two first derivative bounds. Integration as in \eqref{Eq.neg.holder} gives the required estimates. In the first term of \eqref{Eq.neg.outW} the new argument belongs to $O_{0,h}$ by \eqref{Eq.neg.tubeshift} for $\lambda>0$, and trivially for $\lambda=0$. By \eqref{Eq.neg.extent}, \eqref{Eq.neg.gap} and Step 3 it lies within the continuation region, with a fixed margin in logarithmic coordinates, when the argument winds around the origin. For bounded angles below zero and on the rest of the outer part we use Step 1.

	For clarity, write $q=x-\sigma\ii\lambda h/2$ on the right and use $-q$ on the left. If the center of its disk has radius at most $R d_h$ and $\arg q\ge0$, $\arg q\le\psi+\theta+\arcsin(.53/R)<\psi-.24$. Moreover, the distance from $\log q$ to the sloping boundary in \eqref{Eq.neg.cap} is at least
	\begin{equation}\label{Eq.neg.logmargin}
		\frac1{\sqrt2}\log\frac{2.05}{2.01}>0 .
	\end{equation}
	At radius $R d_h$ the argument of the center is $\theta$, and $|\arg q|<.8$. Here the continuation from Step 1 is available also in a neighborhood of the disk. It agrees with Step 3 on their common sector adjoining the real axis. Thus a change between the two descriptions at this radius does not change the function. Locally in $(h,x)$ one uses a fixed branch of $\log q$, even though $d_h$ in the description of the contours is not holomorphic in $h$.

	We verify the uniform $C^{1,\alpha}$ bound on this first term. Near zero \eqref{Eq.neg.Wterm} and the Cauchy integral formula give the second derivative bound $CD^{\nu-\alpha}|x|^{\alpha-1}$ on disks of radius $c|x|$ in a slightly smaller region. Two outer points whose distance is small compared with their smaller modulus use the same branch in such a disk. In fact the change of argument of the centers is bounded by the absolute difference of their logarithmic radii, and the angular radius of each disk in \eqref{Eq.neg.tube} is less than $.25$. Thus the lifted arguments at nearby points cannot differ by a whole turn. Integrating the second derivative for such points, and comparing both derivatives with the one at zero for the other pairs, gives the $C^\alpha$ estimate on the first derivative. Away from zero we have the estimate of Step 1. The constants are independent of the number of turns.

	On the real edge \eqref{Eq.neg.outW} agrees with Step 1. To see this, the definition at real times gives
	\[(\partial_a+\sigma\ii\partial_x/2)W_\sigma=-\Pi_\sigma n .\]
	First verify the formula on the real axis by Fourier series. In the holomorphic region of Step 1 one may differentiate the defining integral using \eqref{Eq.neg.smooth}, or integrate the equation over a real time interval and continue in $x$. Integration on the segment in \eqref{Eq.neg.tubeshift} proves \eqref{Eq.neg.outW} for real $h$. For complex $h$ the two terms are jointly holomorphic in $h,x$, by the disk property, the above choice of branch and the formula for the integral.

	We finally check agreement of the inner and outer formulas. By \eqref{Eq.neg.overlap}, if an inner point with parameter $l$ lies in an outer disk for a given $h$, it lies in the corresponding open set for every $h$ in \eqref{Eq.neg.h}. Both expressions are holomorphic at this moving point as functions of $h$ and agree on the real edge. Therefore they agree everywhere, and the same holds for the derivatives by differentiation with respect to $l$. Lemma~\ref{Lem.neggeometry} allows us to compare derivatives at points in different parts by inserting a point of the overlap. This proves \eqref{Eq.neg.UWest} and completes the proof of Proposition~\ref{Prop.negintegration}.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{Prop.mixed}]
	\noindent{\it Step 1. The terms at the two ends of the time interval.}
	In the definition of $P_{\lambda h}F$ in \eqref{Eq.neg.Pshift}, we take the projections on $\Gamma_{0,h}$. For inner targets we use \eqref{Eq.neg.line} and for outer targets we use \eqref{Eq.neg.tubeshift}. By integration by parts the derivative of the projection is the projection of the derivative. Thus we only have to bound $F$ in $C^{1,\alpha}$ on $\mathcal V$ and $E_{0,h}$. On the right inner part with $\arg x\ge0$ we have
	\[
		\arg x<\Psi-1.14+1.12,\qquad
		|x|\e^{\arg x}=d_h\rho(X_0(l))<2.10d_0
	\]
	by \eqref{Eq.bumpnew}. On the left we take the argument of $-x$. On the part of the outer disks with $|y|\le R d_h$, \eqref{Eq.neg.extent} applies. There $\arg x\le\psi+\theta+\arcsin(.53/R)<\psi-.24$ on the right. Consequently, on every part where the argument can be large we have both an angular margin and a margin for the radius in \eqref{c.boot}. For the other points we use the original sectors of Proposition~\ref{sector} and analyticity away from the singular points.
	Locally subtract $F(x_j)+F'(x_j)\sin x$ from $F(x_j+x)$. The remainder and its first two derivatives on the lifted evaluations cost $Ck|x|^{1+\alpha-j}$, $0\le j\le2$, by radial integration and Cauchy's formula with the stated margins. The primitive after subtraction agrees on every overlap by continuing from the real germ and integrating from the mark, since the variation on each finite connecting arc tends to zero. On bounded angles near zero the incoming sector gives the same estimates after decreasing the radii. On the compact remainder take a sufficiently narrow real neighborhood, using the small real $C^{1,1/2}$ norm and then analyticity. Concretely for pairs closer than the strip width $b_0$ use $b_0^{1-\alpha}\sup|F''|$, otherwise project to the real axis. Near zero on the fixed sectors the weighted second derivative bound covers both cases by subdivision at a fixed fraction of the radius.
	In particular the bound obtained for the homogeneous term is independent of $d_0$. To estimate $P_{D-a}g(D)$, use the earlier strip on the real edge and $|h|,r_1,b_0\ll\eta D$ for the complex representation. The two shifted arguments of the projections of $g(D)$ are then separated from the real line by fixed multiples of $D$. Hence
	\[\|P_aF\|_{1,\alpha}^*+\|P_{D-a}g(D)\|_{1,\alpha}^*\le C k .\]
	For the construction without $c_1$ we have $.87+\arctan(.75)<1.52$. At $\lambda=0$ all arguments of the inner data therefore lie in the initial sectors if $\theta$ in Proposition~\ref{sector} is sufficiently close to $\pi/2$. On the outer disks $\arg x$ is between $-.8$ and $.87-.24$ near the right endpoint of each slit, with the corresponding reflected bound for the negative angles. We can use Step 1 in the proof of Proposition~\ref{Prop.negintegration} for the terminal term in \eqref{Eq.neg.outW}, without Step 3. The radius of this auxiliary construction is independent of $d_0$.

	\smallskip
	\noindent{\it Step 2. Solution on the contours.}
	By Lemma~\ref{Lem.negoperators} and Proposition~\ref{Prop.negintegration} with $\nu=\alpha$, the map defined by the right hand side of \eqref{mixed} has norm at most $C_{\rm mix}(k+M^2)$ and Lipschitz constant at most $2C_{\rm mix}M$ on the ball of radius $M$. Take $M=2C_{\rm mix}k$ and $8C_{\rm mix}^2 k<1$. This proves existence and uniqueness in the ball. Restriction to the real axis gives the solution of \eqref{mixed} with the same two given functions by the contraction estimate there. In particular the solution agrees with the one given by Theorem~\ref{main} at real times, since the latter belongs to the real ball by \eqref{time} and the choice of $\delta$. No uniqueness for a singular Cauchy problem has been used.

	For clarity, we give the order of the choices. First fix $c_1$, $M_0$, $D$, the strip fraction $\eta$ and $\epsilon_1$ in the next step. Fix $\kappa$, $c_3,c_4$ and the radii of the disks in Lemma~\ref{Lem.lastdisk}. Then take $\eta_1$ small compared with these constants, $\gamma$ small compared with $\eta_1$, and $\eta_0$ and $\chi$ as in Lemma~\ref{Lem.rootchoice}. Take $k$ small depending on the fixed operator constants and then take $\eps$ small. The real neighborhoods, the auxiliary radius for bounded arguments and finally $d_0$ can now be decreased. In particular the choices in the upper bound for $k$ do not require a lower bound for the size of a complex neighborhood of a regular arc.
	For $\lambda=1$ compare the homogeneous and Duhamel terms at the origin with their values at zero time. In the forward integral the derivative costs $Ck u^{\alpha-1}$ at time separation $u$. On the common return path in \eqref{Eq.neg.inW} and \eqref{Eq.neg.tail} the part up to $2|h|$ costs $Ck |h|^\alpha$, and on the rest a shift by $O(|h|)$ costs $Ck|h|\int_{2|h|}^D u^{\alpha-2}\dd u$. For the homogeneous projection use Lemma~\ref{Lem.negCauchy} on the initial graph and the shift $O(|h|)$. For general $\lambda>0$ the center value equals the one at $(1,\lambda h)$ by identity at real times and holomorphy. At zero time the value is constant by the same argument.

	In the comparison on the common return path, if the shift is too large for a direct application of the second derivative estimate at $2|h|$, extend the first part to $C_0|h|$ with $C_0$ fixed and sufficiently large. In the remainder of the integral every point of the segment between the shifted targets is at distance at least $cu$ from the contour.

	\smallskip
	\noindent{\it Step 3. The small disk at a singular point.}
	We need ordinary spatial disks $|x|<\epsilon_1|a|$ about zero at nonzero time in these domains, with the same slope bound relative to $p_*,q_*$ as in \eqref{c.center}. To obtain these disks we add $\lambda h\,\omega\,\chi(l)$ to the inner curve, where $\chi$ is smooth, equal to one near zero and supported in $|l|<.05$, and $|\omega|<2\epsilon_1$. Leave the outer parts unchanged. Use the same $\omega$ for a whole mixed iteration. The separation in \eqref{Eq.neg.line} persists since the relative displacement of the shifted point and the corresponding contour point is $O(|\omega||\lambda-\lambda'|)$ in units of $h$ at equal $l$. At unequal parameters add $C|\omega||l-l'|$, absorbed by the graph bound for nearby parameters. For \eqref{Eq.neg.spiral} the additional difference in units of the source time is bounded by
	$C|\omega|(\min(1,1-\lambda+v)+|l-l'|)$ on the spiral segment. The graph estimate and the positive separation of \eqref{eq:initial-separation} again absorb it. On the final real segment use the same translated contour at its start. All path and arclength estimates persist by a small Lipschitz perturbation. The outer-disk intersection is unchanged. There is no change of the terminal graph.
	We give the real-edge verification at the level of every iterate. We use simultaneously the real wedge $\mathcal V$ of \eqref{Eq.neg.realgraphs} and the strips
	\[S_a=\{|\im x|<\eta a\},\qquad 0<\eta<1/4 .\]
	Choose $0<\eta<1/4$ so that the strip at $D$ lies strictly inside the strip obtained using Lemma~\ref{geo}. Take $\epsilon_1$ sufficiently small compared with $\eta$, decreasing $b_0$ if necessary.
	At real times run the iteration on $\mathcal V$ as in Step 1 of the proof of Proposition~\ref{Prop.negintegration} and independently on $S_a$ as in \eqref{Eq.neg.Pshift}-\eqref{Eq.neg.holder}, using the same two homogeneous data. For $a>0$ the two iterates agree on the intersection by agreement on the real line and the identity theorem on each component. Use their union, taking $\mathcal V$ alone at zero. The new real-edge curve is contained in this union. Indeed only its inner portion near zero changes. If $|\re x|$ is larger than $C\epsilon_1 a$, the original graph slope bound with a strict margin puts the point in $\mathcal V$. Otherwise $|\im x|\le C'\epsilon_1 a$ puts it inside $S_a$. On the last real segment let $d_h=|h|\exp(\Arg h)$ for the positive return path, and use $|\Arg h|$ in the exponential for its reflection. The graph is the one at $d_h$, and $S_{d_h}\subset S_s$ for $s\ge d_h$. The two real iterates agree on their common real line by induction. For a real target one can use the real graph or the real source line at every step.

	Every vertical section of the union is an interval. The boundary projections and plane kernels on a new real-edge graph agree with the continued ones on this union by local contour deformation and the jump relation. In detail, the graph can be deformed to a graph through the target in $\mathcal V$, or to a horizontal line through the target in $S_a$, as appropriate. Linear interpolation fixes the target, and the plane chord bound excludes any second pole. One can use a common small indentation before taking boundary values. The chord bound on the union follows by joining points through an intermediate vertical segment and a horizontal segment at the smaller height, detouring through $|\im x|\le\eta a$ only if the shorter arc crosses zero. In that case the additional length is at most $2M_0$ times the horizontal separation. This is the path estimate needed in \eqref{Eq.neg.jet}. At zero time one excises the contact point as in Lemma~\ref{Lem.negoperators}.

	For a target in the wedge, take the graph in Step 1 of the proof of Proposition~\ref{Prop.negintegration}. For a target in the strip use the source line of \eqref{Eq.neg.smooth}, moved slightly inside if necessary. By the separation proved above, the shifted target lies strictly on the prescribed side of the chosen graph or line and on the same side of the new source graph. The same strict inequality at its horizontal coordinate holds throughout the interpolation. This proves equality of the integrals, including the homogeneous projections from zero. Starting from zero proves real-edge agreement inductively without requiring an a priori analytic extension of an arbitrary iterate off a contour. The two extra real norms obey the original contraction estimates. This also proves the real-edge identification with the given solution by real-axis uniqueness.

	For each $\omega$ the values at $l=0$ are holomorphic in $h$ by the contour construction. They are continuous in $\omega$ by uniform convergence of the iteration, using the uniform subtractions for the singular integrals. In particular at a moving boundary point the principal value is computed by subtracting its local density on a small arc. The remaining near integral is uniformly $O(\text{length}^{1/2})$ by the tangent estimate, and the constant part is evaluated by its jump and the endpoint logarithms. The Duhamel integral over the last length $\tau$ of a time path has derivative cost $O(\sqrt{\tau})$. Thus the limiting operations used for the contour value and its derivative are uniform on closed smaller parameter disks. Their integral on any triangle in $\omega$ vanishes on the real edge since there the values equal the same holomorphic function of $a\omega$. By boundary uniqueness the integral vanishes throughout the time region. Morera's theorem and the parameter Cauchy formula give a spatial disk and identify its derivative with the contour derivative, first on the real edge and then by uniqueness. For the estimate of the derivative at $a\omega$ take $\lambda=1$ in the preceding comparison with time zero. The homogeneous shift is still $O(|a|)$, all separations persist, and the zero-time data are unchanged. This proves the claimed slope bound on the whole smaller disk. On overlapping time representations the disk functions agree by real-edge uniqueness at fixed $x/a$.
\end{proof}


\section{Motion of the spiral centers}\label{Sec.motion}

\subsection{The distance between the two centers and the Euler equations}\label{s:distance}

We first prove parts {\rm (i)} and {\rm (ii)} of Theorem~\ref{Thm.roll}. The period in the physical space and the circulation in one period are both $2\pi$. Hence the two equations \eqref{Eq.pos.br} and \eqref{Eq.BR} agree. Let $z_*=z(T,\cdot)$ and prescribe the points $x_1,\ldots,x_m$. By \eqref{time} the lower bound in \eqref{Eq.pos.initialchord} holds with $c_*=1-C\delta$. The analyticity on the open arcs follows from Theorem~\ref{main}. Taking $r=\e^s$ in \eqref{c.exp}, we get \eqref{Eq.pos.trace} with $\alpha=1/2$. Moreover, the profile in \cite[Theorem 1.2]{SWZexist} satisfies all the conditions in Definition~\ref{Def.profile}, with $k_*<.930156$. In particular we can use Theorem~\ref{Thm.pos}.

The change of the circulation variable can be seen directly from the two terms in \eqref{Eq.pos.br}. If we replace the part of the sheet near $x_j$ by $z_j+hV_j+p_j h_j\mathcal Z((x-x_j)/h_j)$, the singular part of the integral acquires the factor $1/p_j$. The derivative in time on the left hand side gives the factor $\ol p_j h_j/h$ when $h_j$ is proportional to $h$. Thus
\[h_j=\frac{h}{|p_j|^2},\qquad p_j h_j=\frac{h}{\ol p_j}.\]
The drift in \eqref{Eq.pos.asymptotic} is exactly $V_j$. In fact, subtraction of the tangent leaves an integrable function at $x_j$ and the remaining images give the regular part of the cotangent. We obtain \eqref{c.inner} and \eqref{c.centres} from \eqref{Eq.pos.asymptotic} and \eqref{Eq.pos.centers}, respectively. The other assertions in parts {\rm (i)} and {\rm (ii)} follow from \eqref{Eq.pos.motion}, \eqref{Eq.pos.regular} and \eqref{Eq.pos.angle}.

We next explain the estimate for the odd part of the correction which is used below. In \eqref{Eq.firstB} take $Z=\mathcal Z$ and $B_\pm=\pm(1-\ii)$. The last term integrates to zero on every symmetric interval. Put $b=1-\ii$ and, for $Q>0$, let
\[H^b(Q)=\chi_\infty(Q)\left(bQ^{3/2}+\frac{3\ii}4\ol b Q^{1/2}-\frac3{32}b Q^{-1/2}\right),\]
where $\chi_\infty$ is as in Lemma~\ref{Lem.firstreal}. Extend $H^b$ to an odd function.

\begin{proposition}\label{Prop.computation}
	The restriction of $A_{1/2}:X_{1/4}\to Y_{1/4}$ to the odd subspaces has a bounded inverse. Let $H_o$ be the odd solution of
	\begin{equation}\label{Eq.oddresponse}
		\frac32\ol{H_o(Q)}-Q\ol{H_o'(Q)}
		+\frac1{2\pi\ii}\pv\int_\R\frac{H_o(Q)-H_o(S)}{(\mathcal Z(Q)-\mathcal Z(S))^2}\dd S=0,\qquad H_o-H^b\in X_{1/4}.
	\end{equation}
	The integral is taken over symmetric intervals at infinity. Then
	\begin{equation}\label{Eq.oddproj}
		H_c=H_o(0+),\qquad P_0=\frac{\Re(\ol{c_{\rm sp}}H_c)}{|c_{\rm sp}|},\qquad -.874<P_0<-.521.
	\end{equation}
\end{proposition}

We prove the first assertion of Proposition~\ref{Prop.computation} in Subsection~\ref{s:inverse}. Once we have the inverse, Lemma~\ref{Lem.firstreal} on the odd subspace gives $H_o$. The proof of \eqref{Eq.oddproj} will be completed in Subsection~\ref{s:sign}. We first show how the value at one center enters the formula for the distance.

\begin{proof}[Proof of Theorem~\ref{Thm.distance}]
	Fix $1/2<\nu<1$ and choose $\nu<\beta_0<1$. We claim that we can apply Lemma~\ref{Lem.matchtransfer} {\rm (i)} with
	\[m_0=1,\qquad B_{j,\pm}=(1-\ii)d_{j,\pm}.\]
	Indeed, by \eqref{c.exp}, for $\Re s+|\Im s|<\log d_*$,
	\[|R_{j,\pm}(s)|\le C_\eps\e^{2\Re s}(1+|\Re s|)^4\le C_{\eps,\beta_0}\e^{(1+\beta_0)\Re s}.\]
	This proves the claim. In particular we have \eqref{Eq.firstcenters} with the above $\nu$. We stress that the choice of the solution can depend on $\nu$.

	Put $d_{e,j}=(d_{j,+}+d_{j,-})/2$. Changing $Q,S$ to $-Q,-S$ in \eqref{Eq.firstpencil} interchanges the data on the two sides and leaves the square of the denominator unchanged. Choose $\chi_\infty$ even. By uniqueness in Lemma~\ref{Lem.firstreal} at a regular value of $\eta$, the solution for the data $(b,b)$ is even and the solution for the data $(b,-b)$ is odd. By \eqref{Eq.firstfinite} the two properties are preserved on taking the constant Laurent coefficient. For the odd part, by Proposition~\ref{Prop.computation} the inverse is regular at $1/2$. In fact $A_\eta-A_{1/2}=(\eta-1/2)\mathsf C$ and $\mathsf C:X_{1/4}\to Y_{1/4}$ is bounded by \eqref{Eq.road.primitive}. Thus the odd solution given by \eqref{Eq.firstfinite} for the data $(b,-b)$ is $H_o$.

	Denote the value at $0+$ of the even solution given by \eqref{Eq.firstfinite} for the data $(b,b)$ by $H_{e,c}(\ell)$. Since both $d_{e,j}$ and $d_{o,j}$ are real, by \eqref{Eq.firstcenters} we have
	\begin{equation}\label{c.oddcentre}
		\begin{aligned}
			C_j^\pm(T+h)&=z_j+hV_j+\frac h{\ol p_j}\left(\pm c_{\rm sp}+\sqrt{h_j}
			\left(d_{e,j}H_{e,c}(\log h_j)\pm d_{o,j}H_c\right)\right)\\
			&\quad+O_{\eps,\nu}(h^{1+\nu}).
		\end{aligned}
	\end{equation}
	Subtracting the two equalities, we get
	\[C_j^+(T+h)-C_j^-(T+h)=\frac{2h}{\ol p_j}\left(c_{\rm sp}+\frac{\sqrt h}{|p_j|}d_{o,j}H_c\right)+O_{\eps,\nu}(h^{1+\nu}).\]
	In particular, any logarithmic term in $H_{e,c}$ has disappeared before we take the absolute value. Using $c_{\rm sp}\ne0$ and expanding up to the first order in $\sqrt h$, we get \eqref{c.distance} by \eqref{Eq.oddproj}. The quadratic error is $O_\eps(h^2)$. For $m=1$ we have $d_{o,1}=2\sqrt2\delta C_1/3=4\sqrt2 K_-/3$ by \eqref{Eq.coefs} and \eqref{curv}. This proves \eqref{c.relation}.
\end{proof}

We give another form of the relation which also applies when $m=2$. In this relation we only use the curvature of the limiting sheet and the distances at two different times.

\begin{corollary}\label{Cor.meas}
	Let $z$ be the solution of Theorem~\ref{Thm.distance}. Then
	\[J_j^\kappa:=\lim_{r\downarrow0}\sqrt r\big(\kappa(T,x_j-r)-\kappa(T,x_j+r)\big)>0\]
	and
	\begin{equation}\label{c.meas}
		1.20<\lim_{h\downarrow0}\frac{2D_j(h)-D_j(2h)}{\sqrt h\,D_j(h)J_j^\kappa}
		=-\frac{4(\sqrt2-1)}{3|c_{\rm sp}|}P_0<2.03.
	\end{equation}
	If $m=1$, then $D_1(h)<2|c_{\rm sp}|h/|p_1|$ for all sufficiently small $h>0$ and
	\begin{equation}\label{C.ratioform}
		8.66<\lim_{h\downarrow0}\frac{\sqrt h\,\big(2D_1(h)-D_1(2h)\big)}
		{2(\sqrt2-1)K_-D_1(h)^2}=-\frac{2\sqrt2}{3|c_{\rm sp}|^2}P_0<14.55.
	\end{equation}
\end{corollary}

\begin{proof}
	By Cauchy's estimates on disks of radius $r/2$ about positive $r$ in \eqref{c.exp}, for $\sigma=\pm1$ we have
	\[z_{xx}(T,x_j+\sigma r)=\frac34 p_j(1-\ii)d_{j,\sigma}r^{-1/2}+O_\eps\big((1+|\log r|)^4\big).\]
	Consequently $J_j^\kappa=3d_{o,j}/(2|p_j|)>0$. Writing $D_j(h)=a_jh+b_jh^{3/2}+o(h^{3/2})$, we get $-2(\sqrt2-1)b_j/(a_jJ_j^\kappa)$ for the limit in \eqref{c.meas}. Now \eqref{c.meas} follows from \eqref{c.profile}, \eqref{c.distance} and \eqref{Eq.Pbounds}. For $m=1$, \eqref{c.relation} gives $b_1=2\sqrt2 K_-a_1^2 P_0/(3|c_{\rm sp}|^2)<0$. Since $2D_1(h)-D_1(2h)=-2(\sqrt2-1)b_1h^{3/2}+o(h^{3/2})$, we get \eqref{C.ratioform} by \eqref{c.profile} and \eqref{Eq.Pbounds}.
\end{proof}

\medskip
\noindent{\it The Euler equations at the first singular time.}

Write $\mathcal C=\T\times\R$. Denote by $\dist_{\mathcal C}$ the distance on $\mathcal C$ and by $B(y,r)$ the corresponding open ball. Put
\begin{equation}\label{Eq.cylK}
	G(y)=\frac1{4\pi}\log\big(2(\cosh y_2-\cos y_1)\big),\qquad K=\nabla^\perp G,\qquad u(t,y)=\int_0^{2\pi} K(y-z(t,x))\dd x.
\end{equation}
The integral defining $u$ is taken off the support of the sheet. We use the mean of the two traces for its value on the regular arcs and set it equal to zero at the remaining finitely many points. These choices do not affect its class in $L^1_{\loc}$. We have $\Delta G=\delta_0$ on $\mathcal C$. Also $\ol{K(y)}=(4\pi\ii)^{-1}\cot((y_1+\ii y_2)/2)$. At a regular point of the sheet we set $m(t,z(t,x))=\partial_t z(t,x)$. In the proof below $m$ denotes the velocity of the sheet. We will not need its values at the spiral centers. On compact time intervals of the construction we have
\begin{equation}\label{Eq.masslin}
	\sup_{t,x}|m(t,z(t,x))|\le C,\qquad \sup_{t,y}\omega(t,B(y,r))\le Cr,\qquad 0<r<1.
\end{equation}
For the first estimate before $T$, subtract the odd tangent kernel and use \eqref{time}. After $T$ we use \eqref{Eq.pos.motion}. For the second estimate lift the ball to the plane. By the chord bound the preimage of this lift has diameter at most $Cr$. Its projection on one period accounts for all the circulation in the ball. In particular, the second estimate in \eqref{Eq.masslin} is independent of the number of turns in the ball.

\begin{lemma}\label{Lem.ubound}
	The velocity $u$ is bounded uniformly in space on each compact time interval of the construction and $u\in C_t L^s_{\loc}(\mathcal C)$ for $1\le s<\infty$.
\end{lemma}

\begin{proof}
	Fix a time and let $u^+$ and $u^-$ be the limits on the left and right of a regular arc oriented by increasing $x$. We have
	\begin{equation}\label{Eq.avg}
		u^\pm(t,z(t,x))=m(t,z(t,x))\mp\frac{z_x(t,x)}{2|z_x(t,x)|^2}.
	\end{equation}
	Indeed take a point at signed normal distance $h$ from a nearest point of the arc. For the singular part of $K$ the error in replacing a source at circulation increment $s$ by the corresponding point of the tangent line is bounded by $C|s|^{1+1/4}/(s^2+h^2)$. On a compact regular subarc the bound holds uniformly for $s,h$ sufficiently small. The integral on the tangent line gives the jumps in \eqref{Eq.avg} and the error converges by the dominated convergence theorem. The smooth part of the integral is continuous. In view of \eqref{Eq.masslin} and the lower bound for $|z_x|$, both traces are bounded by a constant $M$ independent of the subarc and the time. We increase $M$ if necessary so that $|u|\le M$ also for $|y_2|$ large, by \eqref{Eq.cylK}.

	It remains to estimate $u$ near an endpoint. Since $\ol u$ is holomorphic off the sheet, $v=(|u|^{1/2}-\sqrt M)_+$ is subharmonic there. Extend $v$ by zero to the regular arcs. The extension is continuous across each such arc and satisfies the submean inequality at its zeros. Thus $v$ is subharmonic away from the finitely many endpoints. We claim that
	\begin{equation}\label{Eq.meanlog}
		\frac1{r^2}\int_{B(y,r)}|u(t,y')|\dd y'\le C(1+|\log r|),\qquad 0<r<1/4 .
	\end{equation}
	The mass at distance less than $2r$ from $y$ is at most $Cr$. For each such source the integral of the absolute value of the kernel over $B(y,r)$ is at most $Cr$. At distances between $2r$ and $1$, each dyadic annulus contributes at most a constant to the left hand side by \eqref{Eq.masslin}. The other sources are estimated directly by \eqref{Eq.cylK}. This proves \eqref{Eq.meanlog}.

	Let $y_0$ be an endpoint. Taking $r=|y-y_0|/2$ for $y$ sufficiently close to $y_0$, we have by the submean inequality and \eqref{Eq.meanlog},
	\[v(y)\le C(1+|\log|y-y_0||)^{1/2}=o\left(\log\frac1{|y-y_0|}\right).\]
	In a punctured disk $0<|y-y_0|<r_0$ compare $v$ with the harmonic extension of its values on the outer circle plus $\epsilon\log(r_0/|y-y_0|)$. We first let the inner radius go to zero and then let $\epsilon$ go to zero. It follows that $v$ is bounded from above near $y_0$ and has a subharmonic extension there. By the maximum principle on $\T\times[-R,R]$ with $R$ sufficiently large, $v=0$. This gives the uniform bound for $u$.

	The image of the sheet together with its endpoints has area zero, since it is covered by countably many compact regular subarcs and finitely many points. By \eqref{Eq.masslin} the displacement of each label between $t$ and $t'$ is at most $C|t-t'|$. This also holds across $T$ by \eqref{Eq.pos.motion} and the convergence in Theorem~\ref{main}. Hence at each point off the sheet at time $t$ we have $u(t',y)\to u(t,y)$ by \eqref{Eq.cylK}. The last assertion follows from the dominated convergence theorem.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{Thm.roll} {\rm (iii)}]
	Let $\varphi_\epsilon$ be a radial nonnegative smooth approximate identity of integral one, supported in $B(0,\epsilon)$. We use a subscript $\epsilon$ for spatial convolution with $\varphi_\epsilon$. By \eqref{Eq.avg}, at each regular point we have
	\begin{equation}\label{Eq.average}
		\lim_{\epsilon\downarrow0}(\varphi_\epsilon*\varphi_\epsilon*u)(t,z(t,x))=m(t,z(t,x)).
	\end{equation}
	In fact the tangent divides the mass of the rescaled mollifier into two equal parts. Since $\Div u=0$ and $\Curl u=\omega$ by \eqref{Eq.cylK}, we have
	\[\Div(u_\epsilon\otimes u_\epsilon)=\nabla(|u_\epsilon|^2/2)+u_\epsilon^\perp\omega_\epsilon.\]
	When testing the last term, transfer the convolution on $\omega$ to the test field times $u_\epsilon^\perp$. Replacing the test field there by its value on the sheet gives an error of order $O(\epsilon)$ by Lemma~\ref{Lem.ubound} and the mass bound. By \eqref{Eq.average} and the dominated convergence theorem we get
	\begin{equation}\label{Eq.kinetic}
		\Div(u\otimes u)=\nabla(|u|^2/2)+m^\perp\omega.
	\end{equation}

	Define
	\begin{equation}\label{Eq.bernoulli}
		H(t,y)=\int_0^{2\pi}\nabla G(y-z(t,x))\cdot m^\perp(t,z(t,x))\dd x .
	\end{equation}
	On the annulus $r/2<\dist_{\mathcal C}(y,z(t,x))<r$, $0<r<1$, the integral of the absolute value in $x$ is bounded by $C$ by \eqref{Eq.masslin}. Its $L^1$ norm in $y$ is at most $Cr$ by Fubini's theorem. Summing $C_s r^{1/s}$ over the dyadic annuli gives $H\in L^\infty_{t,\loc}L^s_{\loc}$ for $1\le s<\infty$. For a constant vector $w$ we have
	\[-\nabla^\perp(\nabla G\cdot w)+(\Delta G)w^\perp=\nabla(\nabla G\cdot w^\perp).\]
	Differentiating \eqref{Eq.cylK} in distributions at fixed circulation, we obtain
	\begin{equation}\label{Eq.Hm}
		\partial_t u+m^\perp\omega=\nabla H .
	\end{equation}
	Indeed for almost every $x$ the trajectory is Lipschitz in time, with the same value $z(T,x)$ from the two sides of $T$. Thus the time derivative produces no measure at $T$. Combining \eqref{Eq.kinetic} and \eqref{Eq.Hm} gives the Euler equations with $p_{\rm E}=-H-|u|^2/2$.

	Finally, convolving \eqref{Eq.Hm} in space and taking the scalar product with $u_\epsilon$, we get
	\[\partial_t\frac{|u_\epsilon|^2}2-\Div(H_\epsilon u_\epsilon)=-u_\epsilon\cdot(m^\perp\omega)_\epsilon.\]
	For fixed $\epsilon>0$ the product rule is justified by the local boundedness of $\partial_t u_\epsilon$. As in the proof of \eqref{Eq.kinetic}, the right hand side tends to $-m\cdot m^\perp\omega=0$ by \eqref{Eq.average}. By the Cauchy-Schwarz inequality, $H_\epsilon u_\epsilon\to Hu$ in $L^1_{\loc}$ since both factors converge strongly in $L^2_{\loc}$. This proves \eqref{Eq.energyMain}, also for test functions whose supports meet $t=T$ or the trajectories of the centers.
\end{proof}

\medskip
\noindent{\it Other continuations of the same sheet.}

In the construction above we only marked the points where the curvature becomes infinite. The following consequence of Theorem~\ref{Thm.pos} illustrates the role of this choice.

\begin{corollary}\label{Cor.many}
	There is a continuum of global weak solutions of the Euler equations on $\mathcal C$ whose vorticities are nonnegative measures of mass $2\pi$ and which agree with the solution of Theorem~\ref{main} on $[0,T]$. There is a $T_1>0$ such that on $[0,T+T_1]$ they satisfy \eqref{Eq.energyMain} and their vorticities are carried by vortex sheets. For $T<t\le T+T_1$ each such sheet has one more pair of spiral centers than the sheet in Theorem~\ref{Thm.roll}. If $u_{\rm fl}(y)=(-\sgn(y_2)/2,0)$, then for each solution we have
	\[\omega\in L^\infty_{\loc}([0,\infty),H^{-1}(\mathcal C)),\qquad u-u_{\rm fl}\in L^\infty_{\loc}([0,\infty),L^2(\mathcal C)).\]
\end{corollary}

\begin{proof}
	Let $I$ be a closed interval of positive length contained in a regular arc of the sheet at $T$. For each $x_0\in I$ we add $x_0$ to the set of marked labels. The condition in \eqref{Eq.pos.trace} follows at $x_0$ from the Taylor expansion, uniformly on $I$. Thus by Theorem~\ref{Thm.pos} we may choose $T_1$ independently of $x_0$. The preceding proof of the local energy equality applies to each choice of $x_0$.

	To see that the vorticities are different, fix two distinct additional labels. For sufficiently small $t-T>0$, only regular labels of the second sheet occur in a sufficiently small fixed ball about the initial position of the first additional label. This follows from the lower bound of the chords at $T$ and \eqref{Eq.pos.motion}. The part of the second sheet in this ball has finite length. On the other hand, the support of the first measure in the same ball has infinite length. Indeed, by \eqref{Eq.pos.angle}, the part of an arm on which its continuous argument goes from $2n\pi$ to $(2n+1)\pi$ has diameter at least $c(t)/n$ for all sufficiently large $n$. We can take these subarcs disjoint, and each of them is in the support. Taking the curl, we see that the two velocities are different.

	We include the global continuation argument on $\mathcal C$. It is the compactness argument for vorticity of distinguished sign in the weak vorticity formulation, see \cite{Delort,Schochet}. Put $s_0=T+T_1$, $\mu=\omega(s_0)$, and let $d$ be the distance on $\mathcal C$. By \eqref{Eq.masslin} and compactness of the support,
	\begin{equation}\label{Eq.globalmoment}
		\int y_2^2\dd\mu(y)+\iint\log_+\frac1{d(y,y')}\dd\mu(y)\dd\mu(y')<\infty.
	\end{equation}
	For $0<\epsilon<1$ set
	\[G_\epsilon(y)=\frac1{4\pi}\log\big(2(\cosh y_2-\cos y_1)+\epsilon^2\big),\qquad K_\epsilon=\nabla^\perp G_\epsilon.\]
	Let $X_\epsilon$ solve
	\[\partial_t X_\epsilon(t,y)=\int K_\epsilon(X_\epsilon(t,y)-X_\epsilon(t,y'))\dd\mu(y'),\qquad X_\epsilon(s_0,y)=y .\]
	Since $K_\epsilon$ is bounded and Lipschitz, the equation for the displacement on the lift is an ordinary differential equation in $L^\infty(\dd\mu)$ with a global solution. Let $\mu_\epsilon(t)=X_\epsilon(t,\cdot)_\#\mu$. By oddness and $|y_2K_{\epsilon,2}(y)|\le C$, we have
	\[\left|\frac{\dd}{\dd t}\int y_2^2\dd\mu_\epsilon(t,y)\right|\le C(2\pi)^2 .\]
	Define $\mathcal H_\epsilon(\lambda)=-\frac12\iint G_\epsilon(y-y')\dd\lambda(y)\dd\lambda(y')$ and use $G$ for $\epsilon=0$. Differentiating in the labels we get
	\[\frac{\dd}{\dd t}\mathcal H_\epsilon(\mu_\epsilon(t))=-\int(\nabla G_\epsilon*\mu_\epsilon)\cdot(K_\epsilon*\mu_\epsilon)\dd\mu_\epsilon=0.\]
	Thus $\mathcal H_\epsilon(\mu_\epsilon(t))\le\mathcal H_0(\mu)$. The integral of the positive part of $G_\epsilon$ is bounded on every compact time interval by the moment estimate. For $0<\epsilon\le r<1/4$ and $d(y,y')<r$ we have $G_\epsilon(y-y')\le(2\pi)^{-1}\log r+C$. Consequently, for $s_0\le t\le A$,
	\begin{equation}\label{Eq.nocon}
		(\mu_\epsilon(t)\otimes\mu_\epsilon(t))\{d(y,y')<r\}\le C_A/|\log r| .
	\end{equation}

	For $\varphi\in C_c^\infty(\mathcal C)$ set
	\[H_{\varphi,\epsilon}(y,y')=\tfrac12 K_\epsilon(y-y')\cdot(\nabla\varphi(y)-\nabla\varphi(y')).\]
	The kernel is uniformly bounded. We have
	\begin{equation}\label{Eq.sch}
		\frac{\dd}{\dd t}\int\varphi\dd\mu_\epsilon(t)=\iint H_{\varphi,\epsilon}(y,y')\dd\mu_\epsilon(t,y)\dd\mu_\epsilon(t,y').
	\end{equation}
	By the moment estimate the measures are tight on bounded time intervals. Using \eqref{Eq.sch} for a countable dense family of tests and taking a subsequence we obtain narrow convergence, locally uniformly in time, to a narrowly continuous family $\omega(t)$ of mass $2\pi$ with $\omega(s_0)=\mu$. The product measures converge narrowly at each time. We first cut off $d(y,y')<r$ in the integral form of \eqref{Eq.sch}. Away from the diagonal the kernels converge uniformly. By \eqref{Eq.nocon} the error tends to zero as $r\downarrow0$, also for the limit by the open set inequality. Thus \eqref{Eq.sch} holds for the limit with $K$ in place of $K_\epsilon$.

	For fixed $\eta>\epsilon$ we have $\mathcal H_\eta(\mu_\epsilon(t))\le\mathcal H_0(\mu)$. Letting $\epsilon\to0$ and then $\eta\downarrow0$ gives $\mathcal H_0(\omega(t))\le\mathcal H_0(\mu)$. Indeed, the linear growth at infinity is controlled by the second moment, and $G_1-G_\eta$ increases to $G_1-G$. Hence \eqref{Eq.globalmoment} holds for $\omega(t)$ uniformly on compact time intervals. The kernel of $(1-\Delta)^{-1}$ on $\mathcal C$ is bounded by $C(1+\log_+(1/d(y,0)))$. To see this, periodize
	\[\int_0^\infty \e^{-s-|y|^2/(4s)}\frac{\dd s}{4\pi s}.\]
	Splitting at $s=|y|^2,1$ for $|y|<1$ gives the logarithm and the kernel decays exponentially for $|y|>1$. This proves the $H^{-1}$ assertion, by the heat kernel representation of the squared norm. For the nonzero horizontal frequencies $k$ of $u=K*\omega$ the squared multiplier is $(k^2+\xi^2)^{-1}\le 2/(1+k^2+\xi^2)$. The horizontal average of $u$ is
	\[\left(-\frac1{4\pi}\int\sgn(y_2-y_2')\dd\omega(y'),0\right).\]
	Its difference from $u_{\rm fl}$ is bounded for $|y_2|\le1$ and of order $O_A(|y_2|^{-2})$ otherwise. This proves the velocity estimate. Pairing $K$ with compactly supported smooth fields also gives weak continuity in $L^2_{\loc}$.

	For completeness we verify the momentum equation. At a fixed time convolve $\omega$ in space by a smooth approximate identity of radius $\eta$ and denote the result by $\omega^\eta$. Put $u^\eta=K*\omega^\eta$. By integration by parts and oddness,
	\[
		\int (u^\eta\otimes u^\eta):\nabla\nabla^\perp\varphi\dd y
		=-\int u^\eta\cdot\nabla\varphi\dd\omega^\eta
		=-\iint H_{\varphi,0}\dd\omega^\eta\dd\omega^\eta .
	\]
	We let $\eta\downarrow0$ using strong local $L^2$ convergence on the left and \eqref{Eq.globalmoment} on the right. Indeed, for $2\eta<r$ the mass of $d<r$ for the regularized product is bounded by the mass of $d<2r$ for the original product. The identity and \eqref{Eq.sch} give the velocity equation tested against $\nabla^\perp\varphi$, also for time dependent tests. A compactly supported divergence free test field $\psi$ has a stream function $-\int_{-\infty}^{y_2}\psi_1(t,y_1,s)\dd s$, constant at the two ends with possibly different constants. Multiply it by a smooth cutoff equal to one on $|y_2|<R$ and zero on $|y_2|>2R$. The error in the nonlinear term is $O_A(R^{-1})$ by the velocity estimate. In the linear term the stationary field $u_{\rm fl}$ cancels with its time boundary terms. The error for $u-u_{\rm fl}$ is $O_A(R^{-1/2})$ by the Cauchy-Schwarz inequality. This gives the equation for all divergence free tests. The weak velocity trace at $s_0$ agrees with \eqref{Eq.cylK} since the two measures agree there. Adding the two identities on the adjacent time intervals finishes the proof.
\end{proof}

The approximation of the kernel is used only after $s_0$. We make no assertion about the support of the vorticity or local energy equality for $t>s_0$.

\subsection{The inverse on the odd subspace and the value at a center}\label{s:inverse}
We now prove Proposition~\ref{Prop.computation}. In the rest of this section we take $Z=\mathcal Z$ in \eqref{c.profile} and write $c=Z(0+)$, $V=Z'$, $\beta=1/4$. We use the spaces in \eqref{Eq.Xbeta} and \eqref{Eq.Ybeta} restricted to odd functions. Thus near $0+$ we write $h=h_c+Vu_0$ and $f=f_c+f_0$.

\begin{lemma}\label{H.main}
	The restriction of $A_{1/2}$ to the odd subspace of $X_\beta$ is an isomorphism onto the odd subspace of $Y_\beta$. Moreover $A_\eta^{-1}$ on these subspaces is holomorphic in a neighborhood of $1/2$.
\end{lemma}

By Lemma~\ref{Lem.index} it suffices to prove that the kernel is trivial. There are two difficulties in applying the quadratic estimate in \cite[Section 5]{SWZexist}. The coefficient of $\bar h$ is now $3/2$. Also the equation is linearized at the exact solution, whereas the quadratic estimate was proved for the approximate solution. We first give the changes in the quadratic form and then estimate the error due to the change of the curve.
\begingroup
\renewcommand{\R}{\mathbb R}
\renewcommand{\C}{\mathbb C}
\renewcommand{\pv}{\operatorname{p.v.}}
\renewcommand{\norm}[1]{\left\|#1\right\|}
\renewcommand{\dd}{\,\mathrm d}
\renewcommand{\ii}{\mathrm i}
\renewcommand{\eps}{\varepsilon}
\newcommand{\U}{\mathcal U}
\newcommand{\V}{\mathcal V}
\newcommand{\J}{\mathcal J}
\renewcommand{\D}{\mathcal D}
\newcommand{\M}{\mathcal M}
\renewcommand{\K}{\mathcal K}
\newcommand{\HH}{\mathcal H}
\renewcommand{\N}{\mathcal N}
\newcommand{\LL}{\mathcal L}
\renewcommand{\Z}{Z_b}
\newcommand{\yy}{\mathfrak y}
\newcommand{\A}{\mathcal A}
\renewcommand{\F}{\mathcal F}
\newcommand{\W}{\mathcal W}
\newcommand{\B}{\mathcal B}
\renewcommand{\T}{\mathcal T}
\newcommand{\X}{\mathcal X}
\newcommand{\Y}{\mathcal Y}

\medskip
\pdfbookmark[3]{The odd equation at one half}{sec.H}
\noindent{\it Two quadratic forms.}

In the proof of Lemma~\ref{H.main} let $X$ be the reference curve of \cite{SWZexist}, $c_X=X(0+)$, $B=B_X$ and $v=X'$. Write $Z(G(s))=Y(s)$, $c_Y=c$, $t=G'$, $l=G/s$, $r_1=Y'/v$, $V(G(s))=Y'/t$. In this proof we write $V$ for $V(G(s))$ and take the derivative with respect to $s$. Use $I=(0,\delta)$, $I_m=(\delta,4)$, $L=(4,\infty)$ with the exact binary $\delta$ of \cite{SWZexist}, close to $.007$. For a kernel element put
\[
	u=h(G)/V=a+ib,\quad p=u',\quad P_* =sp,\quad P=\Re P_*,\quad
	\Z=Bb/s,\quad D=(1+s^2)^{3/4}.
\]
Thus the center constant has been included in $u$. Use the energy space $\W$ of \cite[Lemma 5.1]{SWZexist}, with squared norm $\|DP_*\|_2^2+\|u\|_2^2+\|\Z\|_2^2$ in $\dd s$.
Denote by $I_p,I_a,I_z$ the norms of $P_*,a,\Z$ on $I$. Put
\begin{align}
	N=\|DP_*\|_{2,I_m},\quad N_z=\|D\Z\|_{2,I_m},\quad N_f=\|s^{5/2}p\|_{2,L},\quad
	\Pi^2=N^2+1.1N_f^2,\\
	\U^2=I_p^2+\Pi^2,\qquad \V^2=I_z^2+N_z^2,\qquad
	\N^2=\U^2+\V^2,\qquad B_m^2=N^2+N_z^2 .
\end{align}
In particular $\|P_*\|_2\le\U$, $\|u\|_2\le2\U$, $\|Du\|_{2,(\delta,\infty)}\le2\Pi$ by Hardy's inequality. Also $\|b\|_\infty\le .42\N$. Indeed $\|\Z\|_{2,L}\le B N_f/64$ by the weighted Hardy inequality on $L$. Integrate $(b^2)'$ from both ends and use Cauchy-Schwarz.

For $X$ put $W=X^2-c_X^2$, $d_W=sW'/W$, $A_W(w)=-i/2+(5-3i)w$, $H=W A_W(W)/X$. On $s>\sigma$ use
\begin{align}
	K_X(s,\sigma)&=\frac{s A_W(W_s) W_\sigma-\sigma A_W(W_\sigma)W_s}{W_s-W_\sigma},
	& L_X(s,\sigma)&=\log(1-W_\sigma/W_s).
\end{align}
The logarithm starts at zero at $\sigma=0$. Extend both kernels by symmetry. Write $C_X=\int_0^\infty L_X(\cdot,\sigma)p(\sigma)\dd\sigma$. Use the same definitions for $Y$, with $c_Y$ in place of $c_X$, and indicate the curve by a subscript when necessary. Write $\HH f=s^{-1}\int_0^s f$ and define
\begin{align}
	M_X&=2\pi s^2|v|^2/B,\qquad M_Y=2\pi s G|V|^2/B,\\
	T_Y&=(1+5t/(2l))M_Y\Z+\Re(d_{W_Y}u),\\
	J_Y&=M_Y\Z-\Re C_Y-\HH(T_Y-\Re C_Y),\\
	D_Y&=-2\pi\Re\left\{(H_Y P_*+sY'b)
	\left[\bar V(3\bar u/2-(l/t)\bar P_*)+2is(l/t)\bar V'b\right]\right\}
	-b\Im(d_{W_Y}u),\\
	\B_Y&=\int_0^\infty \{D_Y+(b+\Im P_*)\Im C_Y\}\dd s
	-\Im\iint K_Y(s,\sigma)p(s)p(\sigma)\dd s\dd\sigma .
\end{align}
Define $T_X,J_X,D_X,\B_X$ by substituting $Y=X$, $G=s$. In particular these reference expressions contain no residual $R$ or $R'$.

In the moment tests only, $\beta$ runs over $0,.16,.30,.50$. Let $P_{\beta}(w)=1/w$ for $\beta=0$, and $P_\beta(w)=(w-i\beta)^{-1}+(w+i\beta)^{-1}$ for $\beta=.16,.30,.50$. For $\xi=i\beta\ne0$ put
\[
	C_\xi^Y=\frac1{2\pi i}\int_0^\infty\frac{2\xi t}{\xi^2-Y^2}\dd s,\quad
	D_\beta^Y(w)=C_\xi^Y\{(w-\xi)^{-2}-(w+\xi)^{-2}\},\qquad D_0^Y(w)=0.
\]
The moment vector has entries
\begin{equation}\label{H.mom}
	m_Y=\tfrac52 P_\beta(Y)\overline{Y'u}
	+\{\bar Y P_\beta'(Y)+D_\beta^Y(Y)\}Y'u
	-2iG|V|^2 P_\beta'(Y)b .
\end{equation}
We use $m_X$ with $X,s$ in place of $Y,G$ but keep the same constants $C_\xi^Y$.

\begin{lemma}\label{H.eq}
	If $A_{1/2}h=0$, then $u\in\W$ and
	\[J_Y=0,\qquad \B_Y=0,\qquad \int_0^\infty m_Y\dd s=0.\]
\end{lemma}

\begin{proof}
	Near zero the addend $h_c/V$ has size $O(s)$ and derivative $O((1+|\log s|)/s)$ by Lemma~\ref{Lem.V} and \cite[Section 8]{SWZexist}. For the rest use the domain norm.
	At infinity let $Ih$ denote the integral part in circulation coordinates. On $(r,2r)$ the proof of \cite[(4.30)]{SWZexist} gives $\|Ih\|_2\le C_\nu r^{-1-\nu}$ if $Q^\nu(h,Qh')$ is square integrable on the end and $0\le\nu<3/2$. In that proof use \cite[Lemma 8.3]{SWZexist} for $Z'=1+O(Q^{-4})$, $Z''=O(Q^{-5})$. On comparable scales subtract the flat tangent kernel and on $S<r/2$ use the odd difference $O(|Z(S)|/r^3)$ on the source. Hence $Q^b Ih\in L^2$ for $b<1+\nu$, since the squared shell costs sum as $\sum_r r^{2(b-1-\nu)}$ over dyadic $r$.
	For $3h/2-Qh'=g$ the unique exterior solution in unweighted $L^2$ is
	\[
		h(Q)=\int_1^\infty g(Qx)x^{-5/2}\dd x,\qquad
		\|Q^b h\|_2\le(2+b)^{-1}\|Q^b g\|_2,\quad b\ge0 .
	\]
	The bound follows by dilation, and $Q^{3/2}$ is excluded as a homogeneous solution by integrability. Apply this with $g=-\overline{Ih}$, first with $(\nu,b)=(0,3/4)$, then with $(3/4,3/2)$. Both sums have exponent $-1/2$. Recover $Qh'$ from the equation at each step. The same proof works for $g=\bar f-\overline{Ih}$ with $Q^{3/2}f$ square integrable at infinity.

	Differentiate the profile equation to remove the term in the tangent direction. After multiplication by $Y'$ the two local terms are the square bracket in $D_Y$ times $Y'$. Call this product $F$. The remaining integral is $(d_{W_Y}u/s+C_Y')/(2\pi i)$ by integration by parts in the source. Since
	\[2\pi s\Im F=(sM_Y\Z)'-(1+5t/(2l))M_Y\Z,\]
	integration gives $J_Y=0$. Multiply the equation by $H_Y P_*/Y'+sb$, take the real part with factor $-2\pi$, and symmetrize as in \cite[(5.4)]{SWZexist}. The terms in $s A_W(W_s)+\sigma A_W(W_\sigma)$ drop out for compactly supported $u$. This gives the second identity. Testing in $\dd Q$ against $P_\beta(Z)$, the partial fractions of \cite[(5.5)]{SWZexist} and one integration by parts give \eqref{H.mom}. The coefficient $5/2$ includes one from differentiating $Q$.

	For the endpoint passages use the cutoff argument in \cite[Lemma 5.1]{SWZexist} with $Z$ in circulation coordinates. The conjugate zeroth order term adds only a multiple of $h$. In the integral at the inner endpoint the constant $h_c$ is kept in the boundary cancellation of \cite[Lemma 5.1]{SWZexist}. In circulation coordinates let $h-h_c=Vu_0$. On a dyadic shell of size $r$, $\sup|u_0|\lesssim r^{1+\beta}$ and $\|u_0'\|_2\lesssim r^{1/2+\beta}$. Hence $h-h_c=O(Q^\beta)$ and $\|h'\|_2\lesssim r^{\beta-3/2}(1+|\log r|)$ there. For the moment boundary integral across $r$, use $|Q-S|^{1/2}\|h'\|_2$ on $|Q-S|\le c_1 r^2$ with a small fixed $c_1$, where the inverse squared chord is $O(r^2/|Q-S|^2)$. This costs $O(r^{\beta+3/2}(1+|\log r|))$. On the remaining comparable part use the inverse squared chord row bound $O((1+|\log r|)/r)$ of \cite[Lemma 8.5]{SWZexist} and the supremum estimate. The separated scales follow by integrating $\max(Q,S)^{-2+\beta}$ across the cut. The differences of the rational tests cost only the inverse first power of the chord. The needed chord comparison, $|V|\asymp Q^{-1}$ and $|V_Q'|\lesssim Q^{-3}(1+|\log Q|)$ hold for this curve. For the first two identities approximate $u$ in $\W$ and use the bounded local principal value map into $L^2(\dd s)$ after multiplying by $s/Y'$ as in \cite[(5.3)-(5.6)]{SWZexist}. For this last passage one needs the convergence only of the principal value term paired against the multiplier. On $s\sim r\ll1$ the transform from $p$ on comparable scales, in the form $\int p(\sigma)/(Y(s)-Y(\sigma))\dd\sigma$, has uniformly bounded $L^2$ norm. Indeed the local operator estimate of Lemma~\ref{H.deriv} applies on a cover of bounded overlap. On the rest of this shell the row and column integrals of the absolute kernel are $O(1)$ by integrating the angular majorant $1/\max(r|k|,|\sin(\theta/2)|)$ over each period, with the measure factor $O(r)$ and $|k|\lesssim1/r$. For the zero period use the fixed angular exclusion. For smaller sources subtract the kernel at zero and use the Hardy bound of \cite[(5.3)-(5.6)]{SWZexist}. For larger sources use the adjoint Hardy bound there. Thus the transform after multiplication by $s$ is continuous from $\W$ to $L^2$ at this end. The coefficient multiplying it after extracting this $s$ is $O(|sp|+|\Z|)$. On the exterior use the odd two-arm cancellation as in \cite[Lemma 5.1]{SWZexist}, or first do this step in circulation coordinates. The local product with $V'$ passes to the limit by Lemma~\ref{H.deriv} and the bounds on the compact and exterior intervals. The bounds below also give continuity of the symmetrized expressions. This argument does not impose $h_c=0$.
\end{proof}

\medskip
\noindent{\it The reference estimate.}

In the next proposition we use $J_X$ only on $(0,4)$. The primitive uses the full $C_X$, including its sources beyond $4$. In the moment at the center use $H_1$ of \cite[(5.32)]{SWZexist}, and set
\[S_m\cdot m_0=\Re\{(5/2)P_c(c_X)\overline{H_1}+\widetilde G_c(c_X)H_1\}.\]
Here we use the real scalar product of \cite[(5.32)]{SWZexist}. More precisely,
\[S_m\cdot m=\Re\sum_\beta\overline{S_{m,\beta}}m_\beta,\qquad
P_c=\sum_\beta\overline{S_{m,\beta}}P_\beta,\qquad \Im P_c'(c_X)=0.\]
In $\widetilde G_c$ we use the three constants preceding \cite[(5.32)]{SWZexist}. In this estimate we assume $|C_\xi^Y-\widetilde C_\xi|<4\cdot10^{-6}$.

\begin{proposition}\label{H.ref}
	For every $u\in\W$ there is such a test $S_m$ for which
	\begin{align}
		&\B_X+\int_0^4\{32J_X^2-(P+2\Z)J_X\}\dd s
		+S_m\cdot\left(m_0+\int_{I_m}m_X\dd s\right)\nonumber\\
		&\quad\ge .0141I_p^2+.0129I_z^2+.019I_a^2
		+.043N^2+.063N_z^2+6N_f^2 \nonumber\\
		&\qquad\quad +.0048 A_1(\delta)^2+.00035 Z_1(\delta)^2+.055|S_m|^2 . \label{H.refb}
	\end{align}
	Here $A_1=\sqrt s\, a$ and $Z_1=\sqrt s\,\Z$.
\end{proposition}

\smallskip
\noindent{\it The estimate at the center.}
We describe the changes to \cite[Section 5]{SWZexist} in detail to specify the computation. For the actual comparison in \eqref{H.refb} we set $e_R=0$. Retaining the two error columns in the sufficient matrix inequality is harmless. In \cite[(5.8)-(5.10)]{SWZexist} use
\[
	F_1=M_X(1.5\bar U_1-\bar P_*^{\,\mathrm{in}}+2i\bar K_v Z_1)+\rho e_R ,
	\qquad P_*^{\,\mathrm{in}}=\sqrt s\,sp,\qquad U_1=\sqrt s\,u.
\]
The term $-3M_X Z_1$ in $\dot S_1$ becomes $-3.5M_X Z_1$. Replace the deductions $.031,.004$ in \cite[(5.13)]{SWZexist} by $.032,.013$. The other coefficients, including the factors $4$ and $80$, are unchanged. On $I$ it suffices to use $4J_X^2\le32J_X^2$.

Use the file \texttt{chosen.npz}. Add its arrays \texttt{D} and \texttt{F} to $R_0$ and the constant harmonic $F_{00}$, respectively, in \cite[(5.21)]{SWZexist}. Use its array \texttt{C} for the congruence. The first change is $-3/16$ in the $A_1,A_1$ position. The second has only slow versus rotating entries. Thus $[R_0,J]=0$ still holds. The guide can be found by cancelling the slow versus rotating block of the limiting Schur complement with the commutator of the constant harmonic. Only its stored entries are used in the proof. The formation of the sums with the original arrays can equivalently be treated as prescribing the resulting binary entries, taking the symmetric parts as in \cite{SWZexist}. In either convention the discrepancy at the interface is included in the direct check.

The following are upper bounds from \texttt{cert.py} and \texttt{caps.py}.
\begin{center}
	\begin{tabular}{ll}
		\toprule
		Quantity in \cite{SWZexist} & Upper bound\\ \midrule
		$\|R_0\|_F,\|C\|_F,\|C^\top C\|_F,\|CR_0\|_F$ & $60.92,\ 15.27,\ 141.55,\ 12.80$\\
		$\sum\|F_{jk}\|_F,\sum\|CF_{jk}\|_F$ & $2288,\ 175.30$\\
		Weighted sums on the two strips & $6928,\ 3663$\\
		Three commutator sums in \cite[table following Lemma 5.3]{SWZexist} & $.00232,\ .115,\ 7.16$\\
		$\|CN_0\|_F,\|G_0^{-1}\|_F$ on the grid & $37,\ 3.43$\\
		Four bounds in \cite[(5.25)]{SWZexist} & $.893,\ .00356,\ .00220,\ .0000087$\\
		\bottomrule
	\end{tabular}
\end{center}
For the scalar block bounds of \cite[estimates following (5.25)]{SWZexist}, replace $2k_1+|\rho|$ by $2k_1+1.5|\rho|$, $.035$ by $.036$, and $.0041$ by $.0131$. The real bounds are $d_*>.896,\ z_*>3.58,\ (p_*^2+v_*^2)^{1/2}<1.185$. The strip bounds are $d_*>.80$ and $z_*-(p_*^2+v_*^2)/d_*>.90$. The inverse estimates $4,20$ follow. The evaluation error $3\cdot10^{-5}$ from \cite[(5.26)-(5.28)]{SWZexist} uses the row products and block norms, checked anew in \texttt{halfgrid.py}. For the changes in (iii) one may take
\[
	\|\Delta T\|_F\le1.3\cdot10^{-7},\quad
	\|C\Delta N_0\|_F\le9.5\cdot10^{-6},\quad \|\Delta G_0\|_F\le7\cdot10^{-9}.
\]
Indeed in the table in \cite[table following Lemma 5.3]{SWZexist} use $3.1,1.0$ for the second and fourth numerical columns of rows 1 and 2. In the estimate of $\Delta B$ add $.5|\Delta M_X|$. For the input restriction the added $A_1$ column disappears and the additional change in the $Z_1$ column is at most $(|\Delta\rho|+|\rho\Delta M_X|)$. Using the original product bounds with these changes gives $\|\Delta Q\|_F<3.3\cdot10^{-8}$, $\|\Delta B\|_F<1.02\cdot10^{-8}$, giving the displayed estimates. The interpolation bound, including aliasing, is $.92933$ and the variation bound at fixed radial powers is $.014$. The estimate for the first three commutators gives the same $.001$ allowance for the radial powers. Thus on all $x<0$ the normalized Schur error has norm less than
\[.931+2(.014+.001)+.014=.975<1 .\]
This verifies \cite[(5.13)]{SWZexist} with the new deductions. In particular the estimates are uniform beyond the tabulated end $x=-26$. Since \cite[(5.12)]{SWZexist} has no spectral parameter, \cite[(5.14)]{SWZexist} now holds with $.0196,.01299,.020$ as the three positive bulk coefficients.

\smallskip
\noindent{\it The middle interval.}
In \cite[(5.35)]{SWZexist} use the local expressions above. Concretely $v$ with a bar multiplying $\bar u$ in $\alpha_2$ acquires a factor $1.5$, the coefficient of $M_X\Z$ against the negative primitive test is $3.5$ and the first coefficient in the moment is $2.5$. In \cite[(5.38)]{SWZexist} replace $4Q_0D(Q_0)^2$ by $8Q_0D(Q_0)^2$, $Q_0=4$. The rational and logarithmic kernels, the $750$ polynomials, the harmonic truncation and all the weights of \cite[(5.37)]{SWZexist} are unchanged.

We now verify the estimates corresponding to \cite[Lemmas 5.6-5.9]{SWZexist}. The files in \texttt{en64} specify the local Taylor minorants, all-degree elimination and finite assembly. The interval lower bound for the minimum of $b_i/(1+r_i^2)^{3/2}$ in \cite[(5.39)]{SWZexist} exceeds $.52948$. The additional inverse primitive test gives $.56836$ with the improved weight. We use the former bound. The angular contributions through degree $55$ have sum in the high part less than $1.616$. In the endpoint matrix use the same rotation $T_\delta$ on the inputs, adding
\[T_\delta^\top(\texttt{D}+\rho(\delta)\texttt{F})T_\delta.\]
The direct interval evaluation of this matrix and the two rows of tests gives errors below $9\cdot10^{-15}$ and $2.4\cdot10^{-15}$ after scaling. See \texttt{Joint.py}. All seven allowed real moment tests are retained. The upper bounds in the absolute assembly table of \cite[(5.50)-(5.52)]{SWZexist} are, in the order in \texttt{Assembly.py},
\[(110.55,\ 14.15,\ 8.56,\ 5.71,\ 10^{-8},\ 3.20,\ .300).\]
In particular the allowance $2\cdot10^{-7}$ for assembly is unchanged. The doubled endpoint term is diagonal, of norm at most $8$, and its extra rounding error is less than $10^{-12}$. The estimates for the unchanged nonlocal blocks in \cite[(5.42)]{SWZexist} and the reference polynomial enclosures are inputs from \cite{SWZexist}.

The shifted real matrix has block sizes $6147,2305$. In \cite[(5.51)]{SWZexist} we obtain
\begin{align*}
	\min\operatorname{diag} F_1&>.3162,\qquad \min\operatorname{diag} F_2>.04473,\\
	(r(F_1),r(U),r(F_2))&\le(291.68,149.84,.508),\\
	(\epsilon_1,\epsilon_2,\epsilon_3)&\le(4.40\cdot10^{-13},2.78\cdot10^{-15},3.30\cdot10^{-17}).
\end{align*}
The last line gives measured residuals for the stated run. Write $n=6147,m=2305$ and let $a,b,d$ denote the three factor norm bounds in the same order. In the residual evaluation the leading absolute rounding price of \cite{SWZexist} is $3\cdot10^{-16}((n+10)a^2+(m+10)(b^2+bd+d^2))$. The program adds $10^{-14}$ times the sum of the three input block norm bounds and takes a factor $1.1$ on the sum of all defects. With the absolute product error $1.728\cdot10^{-7}$ and assembly error, the defect is less than $3.91\cdot10^{-7}$ for the shift $10^{-6}$. In fact if $M-10^{-6}\mathrm{Id}$ differs from the signed triangular product by this amount, choose the dual variable to annihilate the negative square of that product. The original form is then positive on all nonzero primal vectors. This is the direction of the saddle implication used here. In detail, if the triangular factors are written as
$\left(\begin{smallmatrix}L&-W^\top\\0&D_0\end{smallmatrix}\right)$
against the signature $(+,-)$, the signed square is
$\|L^\top x\|^2-\|D_0^\top y-Wx\|^2$. Choose $y=D_0^{-\top}Wx$. The shift less the defect contributes at least $6.09\cdot10^{-7}(\|x\|^2+\|y\|^2)$. This gives a test for each input. The high-degree estimate and the kernel bounds of \cite{SWZexist} are needed for the passage to functions.

\smallskip
\noindent{\it The exterior estimate.}
On $L$ use $N_f$ as above. In \cite[Lemma 5.10]{SWZexist} the new leading lower bound, divided by $2\pi$, is
\[
	(5-.08)N_f^2+\tfrac{15}4\,4^4|u(4)|^2+
	15\|s^{3/2}u\|_2^2-4.62 N_f\|s^{3/2}u\|_2.
\]
This follows by integrating the real part of $-7.5 s^4p\bar u$. The last two terms cost at most $.356N_f^2$. The term with $svb$ and no $v'$ costs at most $.35N_f^2$ after restoring $2\pi$, and the terms with $v'$ and $d_W$ together cost less than $.40N_f^2$ by the bounds there. Thus
\begin{equation}
	\int_L D_X\dd s\ge 27N_f^2+7.5\pi\,4^4|u(4)|^2 .
\end{equation}
In particular $7.5\pi\,4^4>8\cdot4D(4)^2+.022\cdot4$.

We give the additions for \eqref{H.refb}. Use \cite[(5.30)]{SWZexist} to select the middle tests. The total deduction from $.024$ on the squared primitive test is at most $.022+.0011+.00004$. On the moment test one retains $1/(8\pi)+.004(4-\delta)>.0557$ before the $10^{-5}$ errors. We have not subtracted a moment square on the left. None of the residual terms of \cite[(5.70)]{SWZexist} occur. Use
\[
	.0143 I_p O_p+.00332 I_p N+.0054 I_p N_f/8\le .005 I_p^2+.0157\Pi^2,
	\qquad O_p=\|sp\|_{2,(\delta,\infty)}.
\]
Indeed $O_p\le\Pi$ and $.0143+(.00332^2+.000675^2/1.1)^{1/2}<2\sqrt{.005\cdot.0157}$. The coefficient on $I_p^2$ is at least $.0196-.005-.00034-.00002>.0141$. On $N^2$ it is at least
\[.095-.0213-.004-.00234-.0157-.00387-.00015-.0001>.043 .\]
Here \cite[(5.67)]{SWZexist} is unchanged since the coefficient of the second derivative of the reference is unchanged. On $N_z^2$ use $.065-.0003$. On $N_f^2$ the lower bound is $27-1.08-7.1-5.3-.111-.1>6$. The other interface prices follow from \cite[(5.37)]{SWZexist} and the errors in \cite[(5.66)-(5.70)]{SWZexist}. This proves Proposition~\ref{H.ref}.

\medskip
\noindent{\it Comparison with the exact profile.}

The weight $s\lambda$ in \cite[(2.30)]{SWZexist} degenerates too quickly to use the second derivative bound directly. Set $\lambda=s^2/(2.9+s^2)$ and
\[
	x=s-2.9/s,\quad S=Y'/v-1,\quad
	E_v=\frac{s^2}{B}\left(l\frac{\bar V'}{Y'}-\frac{\bar v'}v\right).
\]
The prime on $V$ refers to $s$. From \cite[(2.30), (6.111), (6.112), (6.145), (6.162), (6.163)]{SWZexist}, including $g_2$,
\[
	|S|\le35\cdot10^{-6},\quad |t-1|\le46.01\cdot10^{-6},\quad |l-1|\le2.71\cdot10^{-6},
	\quad \|s\lambda S'\|_{2,(0,4)}\le1.4\cdot10^{-7}.
\]
Indeed $S'=y''/v-(L_0+L_1)S$ with $\lambda|L_0|\le1.08$ and $\|\sqrt s L_1\|_2\le1.7\cdot10^{-5}$. On $[\delta,4]$ we obtain $8\cdot10^{-8}$ using $|S|\le15\cdot10^{-6}$.

\smallskip
\noindent{\it Local mean square control.}

\begin{lemma}\label{H.deriv}
	On $0<s<.024$ we have
	$\|E_v\Z\|_2\le.00035(1.01\V+.17\U)$.
\end{lemma}

\begin{proof}
	Use adjacent cells of length $.16$ in $x$ ending at $x(.024)$ and add twelve cells on the right. These still lie below $.025$. Write $m_J$ for the root mean square of $E_v$ in $\dd s$ on a cell, $b_0=\sup_J s$ and $J^+$ for the union of the cell and its two neighbors. Ratios of $s$ on this union are below $1.005$ and $|J^+|/|J|<1.76^2$ in $\dd s$. We prove
	\begin{equation}\label{H.step}
		m_J\le .00025+.10\max_{J'\subset J^+}m_{J'}
	\end{equation}
	whenever all three cells are available.

	Freeze the endpoints of $I_s=\{\sigma: |x(\sigma)-x(s)|<.16\}$ when differentiating at $s$. The derivative of the local Cauchy integral divided by $Y'(s)$ is
	\[
		\pv\int_{I_s}\frac{(1/V)'(\sigma)}{Y(s)-Y(\sigma)}\dd\sigma-
		\left[\frac{1/V(\sigma)}{Y(s)-Y(\sigma)}\right]_{\partial I_s}.
	\]
	This follows by the endpoint cancellation after \cite[(8.18)]{SWZexist}. On the complement and the opposite arm differentiate the kernel directly. Subtract the same identity for $X$ with unit circulation density. The profile equations give $E_v$ up to sign by multiplying the difference by $s/(2\pi i B)$ and adding the residual term of modulus $s|R'|/(B|v|)$. Its root mean square is below $5\cdot10^{-6}$ by \cite[(6.146)]{SWZexist} and the cell length $\int_J\lambda\dd x$. The two endpoint differences together cost less than $96\cdot.000158$ before multiplication, by \cite[(7.23)]{SWZexist}, $|v|\ge.64/s$ and the chord bound $74\cdot10^{-6}$.

	Let $D_\pm=|X(s)\pm X(\sigma)|$. For $s\le.025$ we claim
	\begin{equation}\label{H.row}
		s\left(\int_{\sigma\notin I_s}D_-^{-2}\dd\sigma+\int_0^\infty D_+^{-2}\dd\sigma\right)
		\le190+52(2+\log(1.1/s)).
	\end{equation}
	Outside $[s/2,2s]$ use $.17|s-\sigma|$ for the same arm, costing $2/.17^2$. The other arm costs less than $1.51$ by $.26$ up to $4$ and $.89\sigma$ thereafter. For comparable scales write $\theta=\arg z(\sigma)-\arg z(s)$, $z=X-c_X$. By \cite[(6.145)]{SWZexist},
	\[
		D_-^2\ge\max\{(.19s\sigma|\theta|/3.20)^2,\ .45^2s\sigma\sin^2(\theta/2)\},
		\qquad |\dd\sigma|\le\sigma^2|\dd\theta|/2.60 .
	\]
	For $|\theta|\le\pi$ we have $\sigma/s\le1.05$ and $|\theta|\ge.14$ off $I_s$. The contribution is below $114$. On the period centered at $2\pi k$, $k\ne0$, use $|\theta|\ge(2|k|-1)\pi$. Put $s\sigma^2/2.60$ inside both fractions before taking their minimum. Then
	$\int_{-\pi}^\pi\max(A^2,B_1^2\sin^2(\theta/2))^{-1}\dd\theta\le8/(AB_1)$
	gives the factor $16\sqrt2\cdot3.20/(.19\cdot.45\cdot2.60\cdot2\pi)<52$ multiplying the sum of $1/(k-1/2)$ for $1\le k\le.55/s$. This sum is bounded by $2+\log(1.1/s)$, proving \eqref{H.row}. The relative change of the differentiated kernels including $t(\sigma)$ is below $.000196$.

	Let $T_X^c,T_Y^c$ have kernels $\mathbf1_{I_s}(\sigma)/(X(s)-X(\sigma))$ and its counterpart for $Y$, from $J^+$ to $J$. In $\dd s$,
	\begin{align}
		\|T_X^c\|&\le7b_0,\qquad \|T_Y^c-T_X^c\|\le b_0d(b_0),\\
		d(b)&=.00026+.00027\{2+2\log_+(.006/b^2)\}.
	\end{align}
	Indeed subtract $1/(v(s)(s-\sigma))$. Its norm is at most $(3.8+.064)b_0/.64$ by \cite[(7.19)]{SWZexist}. On $|h|=|x(\sigma)-x(s)|<.16$, integrating $v'/v$ gives $|v(\sigma)/v(s)-1|\le1.31|h|+.00002\sqrt{|h|}$ by \cite[(6.111)-(6.112)]{SWZexist}. Use Schur's test with $\lambda(s)/D_-,\lambda(\sigma)/D_-\le1.62 b_0/|h|$. For the difference subtract $(1/r_1(s)-1)T_X^c$. For the rest use
	\[
		\frac{|Y(s)-Y(\sigma)-r_1(s)(X(s)-X(\sigma))|}{D_-}
		\le\min(.000081,6\cdot10^{-7}\sqrt{|h|}/b_0^2).
	\]
	Integrate $v(S-S(s))$, use \cite[(7.23)]{SWZexist} and
	$\|\partial_x S\|_{L^2(\dd x,J^+)}\le\|s\lambda S'\|_2\sup_{J^+}(s\sqrt\lambda)^{-1}$.
	Integration of the minimum divided by $|h|$ gives the stated $d$. In particular $b_0 d(b_0)<.025\cdot.0033$.

	The root mean square of $(1/v)'$ on $J^+$ is at most $5.05/b_0$ by \cite[(6.111)-(6.112)]{SWZexist}. Direct substitution gives
	\[|(1/V)'-(1/v)'|\le .000205 |(1/v)'|+4.62|E_v|/b_0 .\]
	Use $|\bar r_1 t^2/(l r_1^2)-1|$ for the first coefficient. The maximum of $s$ times the right side of \eqref{H.row} is below $.025\cdot500$. Since $b_0(7+d(b_0))\le.025\cdot8$, the constant and the coefficient in \eqref{H.step} are bounded respectively by
	\begin{align*}
		5\cdot10^{-6}+\frac{.025}{2\pi B}
		\left(500\cdot.000196+96\cdot.000158+1.76(8\cdot.0011+.0033\cdot5.05)\right),\\
		\frac{.025}{2\pi B}\,1.76\cdot8\cdot4.62 .
	\end{align*}
	For the last available cell $m_J<1$ follows from \cite[(6.163)]{SWZexist} and \cite[(6.111)]{SWZexist} applied to $V'=Y''/t-Y't'/t^2$ after cancelling the common $v'$ term. At the other end $m_J$ grows at most polynomially in the cell number by \cite[(2.30)]{SWZexist}. Iteration of \eqref{H.step} gives $m_J<.00035$ up to $s=.024$. Indeed paths reaching the right boundary contribute at most $.1^{12}$ and the contribution at depth $n$ of paths avoiding it tends to zero. Finally
	\[|J|^{1/2}\sup_J|\Z|\le1.01\|\Z\|_{2,J}+.17\|sp\|_{2,J}.\]
	Integrate $b'$ from a point where $|\Z|$ does not exceed its root mean square and use $B|J|/(\inf_J s)^2<.17$. Summation proves the lemma.
\end{proof}

\smallskip
\noindent{\it The two kernels and the primitive.}
Write $\Delta$ for the value on $Y$ minus the value on $X$. Both $W_s$ and $W_s-W_\sigma$ change by at most $.0000741$ in relative modulus. Factor each as a product of two chords, using the absolute bound $8\cdot10^{-9}$ and the lower bound $.26$ on the sum chord. Put $e_s=|\Delta W_s/W_s|$ and let $e_{s\sigma}$ be the relative change of the difference. The logarithms are taken along the segment joining the curves, which preserves the chord bounds up to the same relative error. For $s>\sigma$,
\[|\Delta L|\le .000149\min(1,4\sigma/s).\]
Indeed the first bound follows by subtraction of the two chord logarithms. For $\sigma/s<1/4$ use $1.001(e_s+e_\sigma)|W_\sigma/(W_s-W_\sigma)|$. For $\sigma\le.05$ the ratio is at most $.123\sigma/(.17\cdot.26(s-\sigma))$. Otherwise use
\[
	e_\sigma\le8.01\cdot10^{-9}\{1/(.204\sigma)+1/.26\},\quad
	|W_\sigma|\le\sigma(\sigma+.477),\quad \Re X_s\ge s/1.74 .
\]
The last inequality on $I_m$ is an interval check in \texttt{geo\_half.py}. Integration in the ratio variable gives
\begin{equation}\label{H.log}
	\|\Delta C\|_2\le .000149\U\int_0^1\min(1,4r)(r^{-3/2}+r^{-1/2})\dd r<.00110\U .
\end{equation}
Also $\|b+\Im P_*\|_2=\|\Im P_*\|_2$ by integration by parts on the entire half-line.

For the rational kernel we claim
\begin{equation}\label{H.rk}
	\left|\iint\Delta K\,p(s)p(\sigma)\dd s\dd\sigma\right|\le .0017\U^2 .
\end{equation}
Only the term $(s-\sigma)A_W(W_s)W_\sigma/(W_s-W_\sigma)$ changes. For $0<\sigma<s\le.05$ the absolute kernel after division by $s\sigma$ is at most
\[
	\frac{1.001\cdot.54\cdot.123}{.19\cdot.42s}
	\left(2\cdot.0000741+\frac{6\cdot.123\cdot.05}{.54}\cdot.0000741\right).
\]
The Hardy bound including symmetry costs less than $.00054 I_{\rm all}^2$, where $I_{\rm all}=\|P_*\|_2$. For $.05\le s\le4.2$, $\sigma<s$, divide by $s\sigma D(s)D(\sigma)$. An upper bound for the resulting kernel is
\[
	\frac{1.001(.5+6|W_s|)}{.17sD(s)(\Re X_s+\Re X_\sigma)}
	\frac{|W_\sigma|}{\sigma D(\sigma)}(e_{s\sigma}+e_\sigma+e_s).
\]
Its upper sum in the Hilbert-Schmidt norm is below $.000286$. See \texttt{rational.py}, which uses intervals of ratio $65/64$ starting at $.05$ and one more interval below $.05$ for the source. It uses $|W_s|\le s^2+.00358$ up to $4$ and $s^2+.058$ up to $4.3$, $|W_s|/(sD)\le.61$ and $e_{s\sigma}\le8.01\cdot10^{-9}(1/(.17(s-\sigma))+1/(\Re X_s+\Re X_\sigma))$ off neighboring cells.

For $s>4.2$, $\sigma<4$ the same bound is at most $41\cdot.000011s^{-3/2}$, by $e_\sigma|W_\sigma|/(\sigma D(\sigma))\le.0000092$ and $s-\sigma>.2$. Its Hilbert-Schmidt norm is less than $.00016$. Finally for $s>\sigma\ge4$ use the last estimate of \cite[(5.57)]{SWZexist} applied to the varying term alone. Its absolute majorant $6.2s^2\sigma^2/(s+\sigma)$ can be multiplied by $.000075$, by the chord bounds there. The symmetric operator thus costs less than $.00009N_f^2$. Since $\|DP_*\|_2^2\le1.00008\U^2$, these four estimates prove \eqref{H.rk}.

For general $u$ denote the difference by $J_d=J_X-J_Y$. For the kernel $J_d=J_X$. Put $k=\log(W_Y/W_X)$. Then $|k|\le.0000742$ and
\[\HH(sk'u)=(1-\HH)(ku)-\HH(kP_*).\]
The half-line norm of $1-\HH$ is one, as follows by integration by parts. The same upper bound holds on an initial interval by extension by zero. On $(0,4)$,
\[
	|\Delta M|/D\le.00019,\qquad
	|(1+5t/(2l))M_Y-3.5M_X|/D\le.00052.
\]
For $s\le.024$ use $M_X\le1.11$ and $M_Y=l|r_1|^2M_X/t^2$.
For larger $s$ use the checks \texttt{mz,tz} below. It follows that
\begin{align}
	\|J_d\|_{2,(0,4)}&\le .00140\U+.00123\V,\\
	\int_0^4(32J_d^2-(P+2\Z)J_d)\dd s&\le .00430\N^2 .
\end{align}
Indeed the two $C$ terms give $(1-\HH)\Delta C$ up to sign. The $d_W$ terms give $\HH(sk'u)$ up to sign. Thus their combined cost is at most $(.00110+4\cdot.0000742)\U$. The terms with $M$ cost at most $(.00019+2\cdot.00052)\V$. For the last step use $\|P+2\Z\|_{2,(0,4)}\le\sqrt5\,\N$ and retain the unrounded bound $(.00140^2+.00123^2)^{1/2}\N$ for $\|J_d\|_2$.

\smallskip
\noindent{\it Local part of the form.}
For $s<.024$ use $\psi=BH_X/(s^2v)$, $\ell_W=s d_W/B$. The upper bounds on $|\psi|,|\ell_W|$ are $1.15,1.1$ by \cite[Section 5]{SWZexist} and \texttt{geo\_half.py}. Replacing $X$ by $Y$ in the numerator of $\psi$ costs at most $.00010$ by the relative bound on $W$, $|W|\le.123s$ and $|Y-X|\le4\cdot10^{-9}$. Also $|\Delta\ell_W|\le.00013$. The two factors in the product part of $D_Y$, after removing $M_X$ and unit phases, have respective changes bounded by
\[
	.00010|P_*|+.000035|\Z|,\qquad
	.000124|u|+.00014|P_*|+.00019|\Z|+2.001|E_v\Z| .
\]
Indeed the first factor is $BH_Y P_* /(s^2 v)+r_1\Z$. For the derivative in the second use $l\bar V'/v=r_1(\bar v'/v+BE_v/s^2)$. A unit scalar can be moved between the two factors. In particular the second factor at $X$ has modulus at most $1.5|u|+|P_*|+2.20|\Z|$ for $L_0$ in place of $v'/v$. The omitted $L_1$ term in the difference costs at most $10^{-6}\N^2$ by $\|\sqrt s L_1\|_2$ and $\|b\|_\infty$. By Lemma~\ref{H.deriv} the total cost here is less than $.0027\N^2$. For example an upper bound in units of $\N^2$ is
\[1.11\left[.000106\sqrt{4^2+2.2^2}+1.53\sqrt{.00051^2+.00090^2}\right]+.00013+.000001 .\]

Here are the remaining interval bounds on $.024\le s\le4$. We state how to reproduce them to keep track of the loss from the weight $\lambda$. Put
\begin{align*}
	a_0&=2\pi |v|\,|W|(.5+6|W|)/(|X|D^2),\qquad a_1=M_X/D^2,\\
	e_0&=1.001a_0(4.001\cdot10^{-9}/|X|+2e_W),\quad e_1=a_1 e_S,\\
	e_W&=8.001\cdot10^{-9}(|X-c_X|^{-1}+|X+c_X|^{-1}).
\end{align*}
Use as bounds for $|S|,|t-1|,|l-1|$ respectively
\[
	e_S=\min\left(1.51\cdot10^{-5},\sqrt{\frac{2u_*\,8\cdot10^{-8}}{s^2\lambda}}\right),\quad
	e_t=\min\left(4.61\cdot10^{-5},\sqrt{\frac{2u_*\,7.2\cdot10^{-8}}{s^2\lambda}}\right).
\]
Here $e_l=u_* s^{-3/2}$ and $u_*=2.31\cdot10^{-10}$.
These follow by integration from infinity using \cite[(6.162)-(6.163)]{SWZexist}. For clarity the estimate for $S'$ on the whole suffix $s\ge .0056$ follows from
\[
	\|s\lambda S'\|_2\le7.2\cdot10^{-8}+1.08u_*+
	\|\sqrt s\,L_1\|_2\|\sqrt s\, S\|_\infty.
\]
In the last term $\|\sqrt s\, S\|_\infty\le 2\cdot35\cdot10^{-6}$ up to $4$. Beyond $4$ one can avoid any pointwise estimate for a matching second derivative. Put $D_1=\|s\lambda S'\|_{2,(4,\infty)}$, finite by $Y'=tV$, \cite[(6.163), Lemma 8.3]{SWZexist} and the reference tail. Integration from infinity gives $\sup_{s\ge4}\sqrt s|S|\le (2u_*D_1/(4\lambda(4)))^{1/2}$. Since $L_0=0$ there,
\[
	D_1\le 7.2\cdot10^{-8}+1.7\cdot10^{-5}
	(2u_*D_1/(4\lambda(4)))^{1/2}<8\cdot10^{-8}
\]
where the last bound follows by solving the scalar inequality. This closes the suffix estimate. On the short interval below $.0056$ use the global bounds with $1.3\cdot10^{-7},1.4\cdot10^{-9}$ replacing $7.2\cdot10^{-8},u_*$ and $\sqrt s\,|S|\le\sqrt{.0056}\,35\cdot10^{-6}$.

For each $j=0,1$, put $a=a_j,e=e_j$. Using 32 subintervals of each cell with \cite[(5.60)]{SWZexist} for $X,v$ gives the bounds
\begin{center}
	\begin{tabular}{ll}
		\toprule
		Expression & Upper bound\\ \midrule
		$1.5(e+1.001(a+e)(e_S+e_t))$ & $.000077$\\
		$e+1.001(a+e)(e_S+2e_t+e_l)$ & $.000070$\\
		$2.16s^2(e+1.001(a+e)(2e_t+e_l))/(B\lambda)$ & $.000115$\\
		$2D(a+e)/\lambda$ & $10900$\\
		$1.001 M_X(2e_S+2e_t+e_l)/D$ & $.000070$\\
		$1.001 M_X(7e_S+4.5e_t+e_l)/D$ & $.000197$\\
		$1.001s|d_W|(e_S+e_W+4.001\cdot10^{-9}/|X|)/(BD^2)$ & $.000018$\\
		\bottomrule
	\end{tabular}
\end{center}
In the first three rows use $V=v r_1/t$ and $V'=(v'+y'')/t-Y't'/t^2$ and collect $|u|,|P_*|,|\Z|$, respectively, against $D^2(|P_*|+|\Z|)$. In the last of the three use $|L_0|\le1.08/\lambda$. Row four multiplies $1.001\|b\|_\infty(\|s\lambda y''/v\|_2+\|s\lambda t'\|_2)$ against $\sqrt2 B_m$. The remaining $L_1$ contribution is less than $10^{-6}\N B_m$ by the check \texttt{errL}. Thus on this interval the cost is at most $.0017\N B_m$.
On $L$, $|H_X|/s^3<5.95$, $|\Delta H|/s^3<10^{-6}$ and $\|\sqrt s V'\|_2<.00003$ by the same formula for $V'$. Subtract the two products using $|l/t-1|<.00005$, $|r_1/t-1|<.000082$ and $\|s^{3/2}u\|_{2,L}\le N_f/2$. The transport and zeroth order terms cost at most $.011 N_f^2$, and the two second derivative terms together cost less than $.002N_f^2$ by $|u|\le N_f/(2s^2)$. Allowing $.02N_f^2$ includes the $d_W$ term.

Combining the estimates, whenever $\B_Y=0$ and $J_Y=0$ we have
\begin{equation}\label{H.upper}
	\B_X+\int_0^4(32J_X^2-(P+2\Z)J_X)\dd s
	\le .0099\N^2+.0017\N B_m+.02N_f^2 .
\end{equation}

\medskip
\noindent{\it The moment tests and the conclusion.}

We now verify the comparison for $m_Y$. First,
\[|C_\xi^Y-C_\xi^X|<5\cdot10^{-7}.\]
Indeed the integral of $|t-1|$ is at most $5.01\cdot10^{-7}\sqrt{.0056}+u_*/\sqrt{.0056}$. The two reciprocals have sum bounded in modulus by $2/.129$. The position change costs at most $4\cdot10^{-9}(8/.129^2+2/(.889^2\cdot4))$ before division by $2\pi$. \cite[Lemma 5.5]{SWZexist} gives componentwise errors at most $.738\cdot10^{-6}$ on $X$. Thus $|C_\xi^Y-\widetilde C_\xi|<1.238\cdot10^{-6}$. This justifies both the coordinate radii $2\cdot10^{-6}$ in \texttt{prices.py} and the larger $4\cdot10^{-6}$ allowances in the local minorants.

For $|S_m|=1$, we will use the following upper bounds.
\begin{align}
	\left|S_m\cdot\left(\int_I m_Y\dd s-m_0\right)\right|
	&\le .0052|U_1(\delta)|+.0032 I_p+.008 I_a+.009 I_z ,\label{H.inmom}\\
	\left|\int_{I_m} (m_Y-m_X)\dd s\right|&\le .009\Pi+.001N_z,\label{H.midmom}\\
	\left|\int_L m_Y\dd s\right|&\le .27N_f .\label{H.outmom}
\end{align}
Here $U_1=\sqrt s\,u$. To prove \eqref{H.inmom}, put $z=Y-c_Y$, $m=.2371$, $v_*=.7001$. Then $|z|\le ms$, $s|Y'|\le v_*$. Use $G_c(w)=\bar c_Y P_c'(w)+\sum_\beta\overline{S_{m,\beta}}D_\beta^Y(w)$. The bounds for $P_c(c_Y),P_c'(c_Y),P_c'',G_c(c_Y),G_c'-G_c(c_Y)/c_Y$ in modulus are $8.31,23.2,200,11,109$ on the indicated disk for the variable entries. See also the interval calculation in \texttt{prices.py}. These follow by enlarging the disk in \cite[Lemma 5.5]{SWZexist} by $.0001\delta+4\cdot10^{-9}$, using the explicit reciprocal derivatives with pole distances exceeding $.22$. Moreover $|\Im P_c'(c_Y)|\le 8.1\cdot10^{-7}$, since the restriction is at $c_X$.

Apply the primitive argument of \cite[Lemma 5.4]{SWZexist} to $Y$. More explicitly put
\[H_Y^1=\frac{W_Y(\delta)u(\delta)-\int_I W_Yp\dd s}{2c_Y}.\]
Then $\int_I Y'u-H_Y^1=-(z(\delta)^2u(\delta)-\int_I z^2p)/(2c_Y)$. For the part with $G_c$ take the primitive of $G_c(w)-wG_c(c_Y)/c_Y$. In the remaining first order terms the real part of the coefficient $P_c'(c_Y)$ contributes
\[
	3.5\Re P_c'(c_Y)
	\left(\frac{|z(\delta)|^2a(\delta)}2-\frac12\int_I |z|^2 a'\dd s-
	\int_I\Im(\bar zY') b\dd s\right).
\]
The imaginary part, including the term containing $G|V|^2b$, costs less than $10^{-6}(I_a+I_z)$. The coefficients on $|U_1(\delta)|,I_p$ before the changes of center and constants are bounded by $C_1,C_1/\sqrt3$ with
\[
	C_1=m^2\delta^{3/2}\left(\frac{2.5\cdot8.31}{2\cdot.237}
	+\frac{3.5\cdot23.2}2+\frac{109}2\right)<.0046 .
\]
The other two coefficients, apart from the imaginary part just estimated, are bounded by
\[
	\frac{\delta^{3/2}}{\sqrt3}\left(
	450m^2 v_*,\quad
	\frac{3.5\cdot23.2m v_*+401m v_*^2+450m^2v_*\delta}{B}
	\right).
\]
Indeed the Taylor errors in $P_c$ and $P_c'$ are at most $100|z|^2$ and $200|z|$. The change from $H_Y^1$ to $H_1$ costs at most $1.8\cdot10^{-6}(|U_1(\delta)|+I_p)$ before multiplication by the coefficients, by the relative bound on $W$. The difference $|G_c(c_Y)-\widetilde G_c(c_X)|$ is below $.0002$ by the pole bounds and the three constant errors. This proves \eqref{H.inmom}.

For \eqref{H.midmom} we give estimates per component. On the segment from $X$ to $Y$ use $\Re w>.12999$ by \cite[(6.145)]{SWZexist} and the displacement bound. For the pole sums take
\[
	(|P_\beta|,|P_\beta'|,|P_\beta''|,|D_\beta^Y|,|(D_\beta^Y)'|)
	\le(16,122,1900,63,970).
\]
In the first two terms of \eqref{H.mom} the coefficient change due to position is bounded by $4.1\cdot10^{-5}$ before multiplication by $|vu|$, using $|X|\le4.24$. Here $\|v\|_{2,I_m}<16$ by \cite[(5.66)]{SWZexist}. The coefficients multiplying $|Svu|$ sum to at most $182$, using $|YP'_\beta(Y)|\le16+.5\cdot122$. Also
\[
	\int_{I_m}|Svu|\dd s\le u_*\Pi\left(\int_\delta^4(1.2+.701s)^2s^{-5}\dd s\right)^{1/2}
	<3.1\cdot10^{-6}\Pi .
\]
For the last term use $\|\Delta M/D\|_{2,I_m}<3.2\cdot10^{-6}$, obtained from $M_X/D\le18.2$, $\|S\|_2,\|t-1\|_2\le u_*/\delta$ and $|l-1|\le u_*s^{-3/2}$. Thus the cost per component is at most
$(122\cdot3.2\cdot10^{-6}+8\cdot10^{-6}\cdot 36.5)N_z/\pi$. Multiplication by two for the four components proves the stated bound.

On $L$ combine the term in $b$ with the other two terms as in \cite[Lemma 5.10]{SWZexist}. The coefficients of $\overline{Y'u}$ and $Y'u$ are respectively $2.5P_\beta(Y)+(G/t)V P_\beta'(Y)$ and $(\bar Y-(G/t)\bar V)P_\beta'(Y)+D_\beta^Y(Y)$. With the exterior bounds each component is at most $8.5|u|/s$. Integrating $|u|\le N_f/(2s^2)$ proves \eqref{H.outmom}.

\begin{proof}[Proof of Lemma~\ref{H.main}]
	Suppose $A_{1/2}h=0$ and apply Proposition~\ref{H.ref} to the $u$ of Lemma~\ref{H.eq}. Use the vanishing moment in that lemma. For clarity, the first two terms in \eqref{H.refb} measure the scalar equations before the moment tests. The right sides of \eqref{H.inmom}-\eqref{H.outmom}, multiplied by $|S_m|$, are bounded in sum by
	\begin{align*}
		&.004|U_1(\delta)|^2+.0008 I_p^2+.005 I_a^2+.0011 I_z^2
		+.003\Pi^2+.0002 N_z^2+1.6N_f^2+.047|S_m|^2 .
	\end{align*}
	Indeed the sum of the seven squared linear coefficients divided by four times the respective prices is below $.047$. Use $|U_1|^2=A_1^2+(\delta/B)^2Z_1^2$ at $\delta$. After subtraction, the first two terms on the left of \eqref{H.refb} together must be at least
	\[.0117\N^2+.02B_m^2+N_f^2 .\]
	This contradicts \eqref{H.upper} unless $\N=0$, since $.0017\N B_m\le .0001\N^2+.0073 B_m^2$. In particular $p=0$ and $u$ vanishes by its exterior integrability. The real kernel and hence the complexified kernel are zero. By Lemma~\ref{Lem.index} with $\beta=1/4<\Re\eta$, the complexified odd realization is Fredholm of index zero at $\eta=1/2$. Thus its range is closed of codimension zero. On a small disk the norm of $(A_\eta-A_{1/2})A_{1/2}^{-1}$ is below one by the bounded dependence in Lemma~\ref{Lem.index}. The Neumann series proves regularity. Parity is preserved, so this step calls for no inverse on the even branch.
\end{proof}

\endgroup

\begingroup
\renewcommand{\R}{\mathbb R}
\renewcommand{\C}{\mathbb C}
\renewcommand{\pv}{\operatorname{p.v.}}
\renewcommand{\dd}{\,\mathrm d}
\renewcommand{\ii}{\mathrm i}
\renewcommand{\eps}{\varepsilon}
\newcommand{\U}{\mathcal U}
\newcommand{\V}{\mathcal V}
\newcommand{\J}{\mathcal J}
\renewcommand{\D}{\mathcal D}
\newcommand{\M}{\mathcal M}
\renewcommand{\K}{\mathcal K}
\newcommand{\HH}{\mathcal H}
\renewcommand{\N}{\mathcal N}
\renewcommand{\Z}{Z_b}
\newcommand{\A}{\mathcal A}
\renewcommand{\F}{\mathcal F}
\newcommand{\W}{\mathcal W}
\newcommand{\B}{\mathcal B}
\renewcommand{\T}{\mathcal T}
\newcommand{\X}{\mathcal X}
\newcommand{\Y}{\mathcal Y}
\newcommand{\ar}{A_{-7/2}}
\newcommand{\af}{A_{1/2}}
\newcommand{\obs}{\mathfrak p}
\newcommand{\E}{\mathcal E}
\renewcommand{\G}{\mathcal G}
\newcommand{\Hh}{\mathfrak H}
\newcommand{\Q}{\mathcal Q}
\newcommand{\pp}{\partial}

\medskip
\pdfbookmark[3]{An estimate for the value at a center}{sec.T}
\noindent{\it An estimate for the value at a center.}
We next estimate $P_0$. An estimate of the inverse in the norm of $X_\beta$ would require control of the derivative of the error on all the turns of the spiral. We use instead a test function $g$ for which the integration by parts in \eqref{Eq.pencil} gives a boundary term at $Q=0$. The coefficient of the logarithm in $g$ will be chosen to cancel the leading term of a primitive at zero.

At infinity combine the two arms before integration. The pairing is $[g,f]=\Im\int_0^\infty gf\dd Q$. The equation for $Z$ is
\begin{equation}\label{T.prof}
	\mathcal C_+1(Q)=2\pi i(\bar Z-Q\bar V),\qquad
	\mathcal C_\pm g(Q)=\pv\int_0^\infty
	\left(\frac1{Z(Q)-Z(S)}\pm\frac1{Z(Q)+Z(S)}\right)g(S)\dd S .
\end{equation}
For $b=1-i$ put
\begin{equation}\label{T.four}
	L_4(Q)=\chi_\infty(Q)
	\left(bQ^{3/2}+\frac{3i}4\bar b Q^{1/2}-\frac3{32}bQ^{-1/2}
	+\frac{i}{128}\bar b Q^{-3/2}\right)
\end{equation}
on the positive arm. The cutoff is zero near zero and one near infinity. Since $L_4-H^b\in X_\beta$ after odd extension, $H=H_o$ in \eqref{Eq.oddresponse} satisfies $\af H=0$ and $H-L_4\in X_\beta$. Write
\[\obs(h_c)=\Re(\bar c h_c)/|c|,\qquad P_0=\obs(H_c).\]
\smallskip
\noindent{\it Two sets of coordinates.}
At the spiral end use the phase coordinates of \cite[(8.13)-(8.16)]{SWZexist}
\begin{equation}\label{T.phase}
	Q=\Gamma(p),\quad \phi_p=B/p+\theta_0,\quad
	\zeta(p)=Z(\Gamma(p))-c,\quad z(p)=ap e^{i\phi_p},\qquad a=(2\pi B)^{-1/2}.
\end{equation}
The parameter $B$ is that of the exact curve. Define
\begin{equation}\label{T.row}
	e=\frac{\bar c}{B|c|},\qquad d=-2\bar e,\qquad
	g_*(\Gamma(p))=\chi_0(p)(d\log p+e e^{2i\phi_p}).
\end{equation}
The smooth cutoff $\chi_0$ is supported in the phase chart and equals one near zero. A test $g$ is $g_*+k$ where $k$ is smooth, constant near zero, and zero near infinity. All extensions to the other arm are odd.

For the energy integrals use the global coordinates of \cite[(8.1)]{SWZexist} and the proof of Lemma~\ref{H.main},
\[Q=G(s),\qquad Y(s)=Z(G(s)),\qquad t=G',\qquad D(s)=(1+s^2)^{3/4}.\]
Set $B_X$ equal to the reference parameter, $\delta=8070450532247929/2^{60}$, $W=Y^2-c^2$ and $H_Y=W(-i/2+(5-3i)W)/Y$. In these coordinates define the weights
\[
	\begin{array}{c|ccc}
		& (0,\delta)&(\delta,4)&(4,\infty)\\ \hline
		w_1&.041&.119D&.97s^{3/2}\\
		w_2&.041&.119D&.20D
	\end{array}
\]
and use $L^2(\dd s)$ unless specified otherwise. For a trial $\widehat H$ with $\widehat H-L_4\in X_\beta$, put $f=\af\widehat H$, $F=f\circ G$ and suppose $D F\in L^2$. Define
\begin{align}
	J(s)&=\mathbf1_{s<4}\frac{2\pi}{s}\int_0^s \sigma\Im(Y'F)(\sigma)\dd\sigma,\quad j=\|J\|_2,\\
	M^2&=\sum_{\lambda=0,.16,.30,.50}\left|\int_0^\infty \Psi_\lambda(Y)tF\dd s\right|^2,\qquad
	\Psi_0(z)=1/z,\ \Psi_\lambda(z)=\frac1{z-i\lambda}+\frac1{z+i\lambda}\quad(\lambda>0),\\
	L&=\left(\left\|\frac{2\pi H_Y F+J}{w_1}\right\|_2^2+
	\left\|\frac{2\pi s^2\Re(Y'F)/B_X+2J}{w_2}\right\|_2^2\right)^{1/2}+2.93j,\label{T.L}\\
	\E(f)&=\tfrac12\left(L+\sqrt{L^2+128j^2+125M^2}\right).\label{T.pr}
\end{align}
For $R_g=(\ar g)\circ G$ put
\begin{equation}\label{T.du}
	K_g(s)=\int_0^s\Im(Y'R_g)\dd\sigma,\qquad
	\G(g)^2=\left\|\frac{K_g}{s w_1}\right\|_2^2+
	\left\|\frac{s\Re(Y'R_g)}{B_X w_2}\right\|_2^2 .
\end{equation}
The integral at zero uses the improper limit.

\begin{theorem}\label{T.thm}
	Under the inputs above, $\G(g)<\infty$, and one has the enclosure
	\begin{equation}\label{T.goal}
		\boxed{\ \left|P_0-\big(\obs(\widehat H_c)-[g,f]\big)\right|
		\le \E(f)\,\G(g).\ }
	\end{equation}
	The estimate for the test at the spiral end only needs the profile equation and the geometric hypotheses stated in \eqref{T.h1} and \eqref{T.h2}. It does not use the invertibility of a reflected operator.
\end{theorem}
Both factors in \eqref{T.goal} are expressed in terms of the trials and the exact geometry. In particular, the estimate has no unspecified inverse norm. A validated computation still has to bound these integrals for the exact profile in the enclosure of \cite{SWZexist}. The coefficient $P_0$ does not enter any of the integrals on the right.

\medskip
\noindent{\it The critical estimate at the spiral end.}\phantomsection\label{T.secgeom}

For the estimates at the spiral end let $\Hh=L^2((0,p_1),\dd p/p^2)$ with $p_1$ sufficiently small. We write $r_1\equiv r_2$ if $r_1-r_2\in\Hh$. We use
\begin{align}
	&\zeta=z(1+E),\qquad E,\quad \zeta'/z'-1,\quad \Gamma'-1\in\Hh,\label{T.h1}\\
	&\left|\frac{\zeta(p)-\zeta(s)}{z(p)-z(s)}-1\right|\lesssim\max(p,s)^{3/8},\qquad
	|E|+|\zeta'/z'-1|+|\Gamma'-1|\lesssim p^{3/8}.\label{T.h2}
\end{align}
Also the derivatives of $\zeta'/z'$ and $\Gamma'$ with respect to $B/p$ are in $L^2(\dd(B/p))$ where the measure means positive length. These are \cite[(8.14)-(8.16)]{SWZexist} and the angular derivative estimate at the end of \cite[Section 8]{SWZexist}. The use of the phase parameter in \eqref{T.h1} matters. In the original reference parameter the slow phase of \cite[(2.9)]{SWZexist} need not belong to $\Hh$. We use separation of the arms, local $H^2$ regularity, nonvanishing tangent and the differentiated far-field estimates in Lemma~\ref{Lem.laurent}. Constants in the proofs of finiteness may depend on the curve.

\smallskip
\noindent{\it The two singular integrals.}
Here and below set $t_1=s/p$, $\omega=\operatorname{dist}(\phi_s-\phi_p,2\pi\mathbb Z)$, and $\Delta=z(p)-z(s)$. Fix a small $\kappa>0$ and delete $|s-p|<\kappa p^2$ when discussing a kernel off the local interval. On $p/2<s<2p$,
\[|\Delta|\asymp p(|1-t_1|+\omega).\]
On any shell $p\asymp s\asymp r$, write $\phi_s-\phi_p=2\pi n+\alpha$, $|\alpha|\le\pi$. Then $|\dd s|\asymp r^2|\dd\alpha|$ and $|\Delta|\asymp r(r|n|+|\alpha|)$. On the undeleted part of the zeroth turn $|\alpha|\gtrsim1$. Consequently, for $k=1,2,3$, the row and column integrals of $|\Delta|^{-k}$ off the local interval are bounded respectively by
\begin{equation}\label{T.schur}
	C,\qquad C r^{-1}(1+|\log r|),\qquad C r^{-3}.
\end{equation}
Indeed for $n\ne0$ integrate $(r|n|+|\alpha|)^{-k}$ on a period and sum over $1\le |n|\lesssim r^{-1}$. The column estimates use the same calculation with the target variable. The asymmetric deletion changes only fixed constants.

\begin{lemma}\label{T.beu}
	On comparable scales off the local interval the operators in $\dd s$ with kernels
	\begin{equation}\label{T.two}
		p\Delta^{-2},\qquad p\bar\Delta\Delta^{-3}
	\end{equation}
	are bounded on $\Hh$. Their row integrals without absolute values are uniformly bounded.
\end{lemma}

\begin{proof}
	First use targets in $[r,2r]$ and sources in $[r/2,4r]$. For $|\lambda|\le1/2$ put $z_\lambda=z+\lambda\bar z$ and spread each point $z_\lambda(s)$ uniformly over a disk of radius $\rho=\epsilon_0 r^2$ about it, with $\epsilon_0>0$ sufficiently small. Denote the probability density by $d_s$. The operator $Tf=\int d_s f(s)\dd s$ into area $L^2$ has squared norm at most $C/r$. Indeed if two disks overlap then $|\Delta|\le4\rho$, so $|s-p|\le C r^3$ by the turn bounds, with the choice of $\epsilon_0$ excluding other turns. Thus $\sup_\xi\int d_s(\xi)\dd s\le C r^3/\rho^2$, and Cauchy-Schwarz proves the assertion.

	Let $\B$ be planar principal value convolution with $1/z^2$, of norm $\pi$ by the Fourier multiplier of $-\pi\partial_z\partial_{\bar z}^{-1}$. By the mean value property the kernel of $T^*\B T$ on disjoint disks is $(\Delta+\lambda\bar\Delta)^{-2}$. This applies everywhere off the local interval. Removing the local part of this compressed operator costs $O(1/r)$ in norm. On overlapping disks its kernel is at most $C/\rho^2$ by Cauchy-Schwarz, on sets of row and column length $O(r^3)$. Otherwise within the local interval the kernel is bounded by $Cr^2/|s-p|^2$ with $|s-p|\gtrsim r^3$. Both estimates give the stated cost. Restricting the remaining rectangle to comparable variables costs $O(1/r)$ by separation on the discarded set. Multiplication by $p$ gives a uniform bound. Differentiation in $\lambda$ at zero by Cauchy's formula gives the second kernel in \eqref{T.two}. Summing the rectangles with bounded overlap gives the result in $\Hh$.

	For the signed row, normalize by $p$ and write $u=|t_1-1|$. On $u<C_0 p$ only boundedly many turns occur. The absolute integral of the normalized second-order kernel there is $O(1)$ after local deletion, by integrating $p/(p|n|+|\alpha|)^2$ for $n\ne0$. On the rest, for a periodic integrand $F(t_1,\vartheta)$ evaluated at $\vartheta=\phi_{pt_1}$ subtract its angular mean and use a periodic primitive of the difference. Its supremum and that of its $t_1$ derivative are bounded by twice the angular $L^1$ norms of $F,\partial_{t_1}F$, respectively. Since
	\[(\partial_{t_1}\phi_{pt_1})^{-1}=-pt_1^2/B ,\]
	the averaging error on an interval $[l,h]$ is at most
	\begin{equation}\label{T.avg}
		Cp\left(\sum_{t_1=l,h}t_1^2\|F\|_{L^1_\vartheta}
		+\int_l^h(t_1\|F\|_{L^1_\vartheta}+t_1^2\|\partial_{t_1}F\|_{L^1_\vartheta})\dd t_1\right).
	\end{equation}
	For \eqref{T.two} these angular norms are $O(u^{-1})$ and $O(u^{-2})$, so the error is bounded. Up to fixed factors and phases, the angular means for $t_1<1$ are $1$ and $1-3t_1^2$, by expanding in $t_1 e^{i(\vartheta-\phi_p)}$. Both means vanish for $t_1>1$. This proves the row assertion.
\end{proof}

\smallskip
\noindent{\it Cancellation in the equation.}
Write $g_p=g_*(\Gamma(p))$. Consider
\begin{align}
	U(p)&=p\pv\int_0^\infty
	\frac{g_p-g_*(S)}{(Z(\Gamma(p))-Z(S))^2}\dd S,\label{T.u1}\\
	T(p)&=\int_0^\infty (g_p-g_*(S))
	\left(\frac1{Z(\Gamma(p))-Z(S)}-\frac1{c-Z(S)}\right)\dd S.\label{T.t1}
\end{align}
At the lower endpoint the second integral is improper. The difference of values cancels its diagonal singularity.

\begin{lemma}\label{T.comparison}
	With the exact geometric assumptions \eqref{T.h1}-\eqref{T.h2},
	\begin{equation}\label{T.means}
		U\equiv \frac{d e^{-2i\phi_p}}{a^2},\qquad
		T\equiv \frac{d e^{-i\phi_p}+2e e^{i\phi_p}}a .
	\end{equation}
\end{lemma}

\begin{proof}
	The part outside a fixed small chart costs $O(p(1+|\log p|))$ in both integrals, using the subtracted kernel in \eqref{T.t1}. We work in a smaller chart where the cutoff is one. We first replace $\zeta$ by $z$ and $\Gamma'$ by one, keeping $g_p$ fixed. We give the error estimates because the second bound of \eqref{T.schur}, applied without cancellation, would lose a logarithm at the required weight.

	On separated scales the error is bounded by a constant times
	\begin{equation}\label{T.hardy}
		\int_0^\infty (1+|\log t_1|)\min(t_1^{-1},t_1^{-2})
		\big(E_0(p)+E_0(pt_1)\big)\dd t_1,\qquad E_0=|E|+|\Gamma'-1|,
	\end{equation}
	with the integrand restricted to the chart and $t_1\notin[1/2,2]$. This follows by factoring the second kernel as $\zeta(p)/(\zeta(s)(\zeta(p)-\zeta(s)))$. The term $t_1^{-1}E_0(p)$ at zero in this crude bound must be removed. Indeed on $t_1<1/2$ the term $1/\zeta(s)$ is independent of the target and its change costs only $t_1^{-1}E_0(pt_1)$. The other term costs $E_0(p)+E_0(pt_1)$ there. With this refinement the bound belongs to $\Hh$, since dilation by $t_1$ has norm at most $\sqrt{t_1}$ on the full weighted half-line after extension by zero.

	On the local interval put $v_1=(s-p)/p^2$. The chord divided by $p$ has the form $a_1(p)v_1+O(|v_1|^{3/2})$, $|a_1|\asymp1$, and $\Gamma'(s)-\Gamma'(p)=O(|v_1|^{1/2})$, by the angular derivative estimates. Also $g_s-g_p=a_2(p)v_1+O(v_1^2)$, $|a_2|\lesssim1$. In \eqref{T.u1} subtract the odd term proportional to $p/v_1$. The rest costs $O(p)$ after integration. The same bound holds directly for \eqref{T.t1}. Smooth changes of variable on the open interval preserve the principal value since the ratio of the two deleted lengths tends to one.

	On the remaining comparable part, $|g_p-g_s|\lesssim|\Delta|/p$. For $T$ the error is bounded by the operator with absolute kernel $C/|\Delta|$ applied to $E_0(s)$, plus $C E_0(p)$, by the first bound of \eqref{T.schur}. This also treats the change of measure in $U$. To change the denominator of $U$ write $\delta z=zE$ and expand it to first order. The absolute error after the linear term is bounded by
	\[C p^{3/8}\int_{s\asymp p}\frac{p(|E(p)|+|E(s)|)}{|\Delta|^2}\dd s\]
	off the local interval. This uses the relative chord estimate \eqref{T.h2} once. The logarithm in \eqref{T.schur} is now harmless. The linear term has integrand
	\[-2p(g_p-g_s)\frac{\delta z(p)-\delta z(s)}{\Delta^3}.\]
	On the model curve $g_p=G_0(z(p))$, where $G_0(w)=d\log(|w|/a)+ew/\bar w$. Taylor expansion at the target gives
	\[
		g_p-g_s=G_{0,w}(z(p))\Delta+G_{0,\bar w}(z(p))\bar\Delta+
		O(|\Delta|^2/p^2).
	\]
	For $|\Delta|\gtrsim p$ the same remainder bound follows directly. The remainder costs only the first kernel of \eqref{T.schur}. Both derivatives are $O(1/p)$. For the term containing $\delta z(p)$ use the signed rows of Lemma~\ref{T.beu}. For $\delta z(s)$ use the operator bounds there on the rectangles, with the bounded factors $s/r$, $r/p$ and the phases. This completes the replacement in $\Hh$.

	It remains to average the model integrals. On $t_1\in[1/2,2]$ with $u=|1-t_1|\ge C_0p$ the angular norms in \eqref{T.avg} for either normalized integrand are now $O(1+|\log u|)$ and $O(u^{-1})$. This follows from the first order zero of the numerator at a coincident pair. The error is $O(p(1+|\log p|))$. On $u<C_0p$ use the finitely many turns and integrate $p/(p|n|+|\alpha|)$ for $n\ne0$, with the preceding local subtraction on the zeroth turn. For $t_1<1/2$ the integrand and its $t_1$ derivative at fixed angle are at most $C(1+|\log t_1|)t_1^{-1}$ and $C(1+|\log t_1|)t_1^{-2}$, respectively. On $t_1>2$ replace these powers by $-2,-3$. Formula \eqref{T.avg}, up to the chart cutoff of order $1/p$, now costs $O(p(1+|\log p|)^2)$. At zero the boundary term vanishes. In particular the angular averages used at the subtracted endpoint are legitimate.

	The means of the two integrands in $\dd t_1$, computed by geometric expansion, are
	\[
		\begin{array}{c|cc}
			&0<t_1<1&t_1>1\\ \hline
			a^2 U & d e^{-2i\phi_p}\log(1/t_1)+e&-e/t_1^2\\
			aT    & d e^{-i\phi_p}\log(1/t_1)+e e^{i\phi_p}&e e^{i\phi_p}/t_1^2 .
		\end{array}
	\]
	Extending the means to infinity costs $O(p)$ and restoring the deleted region costs $O(p)$. Integration gives \eqref{T.means}.
\end{proof}

\begin{proposition}\label{T.graph}
	For the tests in \eqref{T.row} and their permitted additions,
	\begin{equation}\label{T.graphnorm}
		\ar g\in L^2(\dd Q),\qquad
		Q^{-1}\int_0^Q\Im(V\ar g)\dd S\in L^2((0,1),\dd Q).
	\end{equation}
\end{proposition}

\begin{proof}
	For an addition $k$ the output near zero is a constant plus a function analytic in $Z$ vanishing at $c$. Its primitive against $V$ is $O(Q)$. Thus take $g=g_*$. Since $\Gamma/p-1\in\Hh$ by averaging $\Gamma'-1$, multiplication of the transport term by $p$ gives $-2iB\bar e e^{-2i\phi_p}$ modulo $\Hh$. The opposite arm and the zeroth order term cost $O(p(1+|\log p|))$ after this multiplication. By Lemma~\ref{T.comparison},
	\[p(\ar g)(\Gamma(p))\equiv -iB(d+2\bar e)e^{-2i\phi_p}=0 .\]
	This proves the first assertion at the center. The separated tail is $O(Q^{-3})$ by parity and compact support. Away from the ends the principal value is locally square integrable by tangent subtraction.

	Put $A_g=\Im(\bar V g)$ and $\alpha=-7/2$. A local primitive of $\Im(V A_\alpha g)$ is
	\begin{equation}\label{T.primitive}
		I=Q A_g-(2+\alpha)\int_0^Q A_g\dd S
		-\frac1{2\pi}\Re\{\mathcal C_-g(Q)-\mathcal C_-g(0+)\}.
	\end{equation}
	Indeed, differentiate \eqref{T.prof} and the Cauchy transform of $g$ with the same finite part. The terms $Q(V'\bar g+\bar V'g)$ are real, giving \eqref{T.primitive} upon taking imaginary parts. This is also \cite[(4.9)]{SWZexist} with $\mathcal R=0$. The value of the transform at $0+$ here means the integral with target $c$. This integral converges by the oscillations of $e^{\pm i\phi_s}/s$, also with a logarithm, and by Cauchy-Schwarz for errors from \eqref{T.h1}. Likewise $\int_0^Q A_g\dd S$ tends to zero and belongs to $\Hh$ in $p$. For the logarithmic part integrate $\bar\zeta'\log p$ by parts first, at cost $O(p(1+|\log p|))$. For the second harmonic the leading oscillatory integral is $O(p)$ and the remaining bound is a constant times $\int_0^p|\zeta'/z'-1|\dd s/s$, in $\Hh$ by dilation.

	We next justify the center value $\mathcal C_+1(c)=2\pi i\bar c$, again denoting the target by its position. The difference of the same-arm integrals at $\Gamma(p)$ and at $c$ is $e^{-i\phi_p}/a+o(1)$. To see this, use the kernel of \eqref{T.t1} alone. On separated scales the change is bounded by the refined estimate \eqref{T.hardy} with no logarithm and is $O(p^{3/8})$ by \eqref{T.h2}. On comparable scales the relative chord error times the first row of \eqref{T.schur} gives $O(p^{3/8})$ off the local interval. Locally subtract the odd term as for $U$. The model mean is $e^{-i\phi_p}/a$ for $t_1<1$ and zero for $t_1>1$ in $\dd t_1$, with the same averaging bounds. The opposite arm changes by $O(p)$. On the other hand $-2\pi i Q\bar V=e^{-i\phi_p}/a+o(1)$, which proves the identity by \eqref{T.prof}.

	Estimating the two boundary terms in \eqref{T.primitive} separately could require a logarithmic weight on the profile errors. Instead, use \eqref{T.prof} and the center identity together. With $Q=\Gamma(p)$ this gives the exact formula
	\begin{align}
		2\pi I={}& 2\pi\Im(\bar\zeta g_p)-2\pi(2+\alpha)\int_0^Q A_g\dd S+\Re T(p)\nonumber\\
		&+\Re\int_0^\infty (g_p+g_*(S))
		\left(\frac1{Z(Q)+Z(S)}-\frac1{c+Z(S)}\right)\dd S .\label{T.cancel}
	\end{align}
	In particular the same-arm term only contains the difference $g_p-g_s$. The last integral is $O(p(1+|\log p|))$. Formula \eqref{T.means} and $d=-2\bar e$ imply $\Re T\equiv0$. Thus $I\in\Hh$. To identify it as the primitive from zero, note also $I\to0$. In the comparison for $T$, use \eqref{T.h2} and the absolute bounds for the first kernel in \eqref{T.schur} to get an $o(1)$ error on comparable scales. On the separated parts apply \eqref{T.hardy} with the refinement at zero and the power bound. The averaged error tends to zero as well. This proves \eqref{T.graphnorm}.
\end{proof}

\smallskip
\noindent{\it The boundary functional.}

\begin{lemma}\label{T.trace}
	For $h\in X_\beta$ one has
	\begin{equation}\label{T.green}
		[g,\af h]=\obs(h_c)+[h,\ar g].
	\end{equation}
\end{lemma}

\begin{proof}
	We give the endpoint calculation to fix its sign and normalization. Use first smooth $h$ constant near zero and compactly supported at infinity. Integrate by parts above $\Gamma(r)$ and interchange the two variables on the truncated square using a symmetric diagonal deletion. The transport boundary value is $O(r(1+|\log r|))$. For smooth data the sign follows directly from
	\[
		\Im\int_a^b g(3\bar h/2-Q\bar h')\,\dd Q
		=-\Im[Qg\bar h]_a^b+
		\Im\int_a^b h(-5\bar g/2-Q\bar g')\,\dd Q .
	\]
	Thus the reflected exponent is $-7/2$. The truncated opposite-arm kernel is symmetric for the real pairing. On the same-arm square the two off-diagonal terms cancel by exchange, with the same diagonal deletion. On the rectangle $Q>\Gamma(r)>S$ the exact numerator in the difference is $h(Q)g(S)-g(Q)h(S)$. The separated terms tend to zero across the cut. The same-arm remainder before multiplication by $h_c/(2\pi i)$ and taking the imaginary part is, up to $o(1)$,
	\[
		\int_{r<p<p_1}\int_0^r
		\frac{g_s-g_p}{(\zeta(p)-\zeta(s))^2}\Gamma'(p)\Gamma'(s)\dd s\dd p .
	\]
	For $p>Ar$ or $s<r/A$, $A>2$, the absolute cost is $O((1+\log A)/A)$ using the radial separation. For $0<p-s<\lambda r$ with $\lambda<1/4$, normalize distances by $r$. Off the local interval the bound is $C/(|p-s|/r+\omega)$ in the scaled variables. Summing the turn integrals gives $O(\lambda(1+|\log\lambda|)+r(1+|\log r|))$. In the local interval, putting $h_1=(p-s)/r$, one has $\omega\asymp h_1/r$, and the allowed interval of $p/r$ at fixed $h_1$ has length at most $h_1$. The cost is $O(r^2)$.

	On the remaining compact set use $p=rx,s=ry$, \eqref{T.h2} and independent angular averaging by trigonometric approximation and integration by parts in $1/x,1/y$. The double mean is $-e/(a^2x^2)$, since $y<x$ and only the target second harmonic survives. Indeed the denominator on the limiting rectangle has expansion
	\[
		\frac1{a^2 x^2}\sum_{j\ge0}(j+1)(y/x)^j
		e^{-i(j+2)\phi_p+ij\phi_s}.
	\]
	The source harmonic cannot remove the target frequency. Only $-e e^{2i\phi_p}$ with $j=0$ contributes. First average on the separated compact rectangles and then remove the cutoffs by the preceding bounds. The integral of $x^{-2}$ on $0<y<1<x$ equals one. Hence the net coefficient is $-e/a^2$, and $\Im(-eh_c/(2\pi i a^2))=\Re(eh_c)/(2\pi a^2)$. Hence the boundary value is $B\Re(eh_c)=\obs(h_c)$. An addition constant near zero has zero boundary value. Finally the test class is dense in $X_\beta$ by cutting off $u_0$ near zero and cutting off $h$ at infinity, then smoothing on compact intervals. The pairings pass to the limit by \eqref{T.graphnorm}, $g\in L^2$, and the bounded map $\af:X_\beta\to Y_\beta$ from Lemma~\ref{Lem.index}.
\end{proof}

\medskip
\noindent{\it The inhomogeneous equation at infinity.}
The fourth power in \eqref{T.four} is needed for this choice of energy weights. For the flat odd integral the coefficient on $Q^{s_1-1}$ for input $Q^{s_1}$ is
\[m(s_1)=\frac{s_1}{2i}\cot\frac{\pi s_1}2 .\]
This follows from the flat multiplier calculation of Section~\ref{Sec.rollup} in the strip $-2<\Re s_1<2$, using odd pairing at zero. The values at $3/2,1/2,-1/2$ are $3i/4,-i/4,-i/4$. Successive transport coefficients are $0,1,2,3$ on the four conjugated amplitudes. Thus the term left at order $Q^{-3/2}$ by the first three powers is $3ib/128$, and the fourth power cancels it.

For completeness, the passage from the flat integral to the curved one costs $O(Q^{-5/2})$ here. On $Q/2<S<2Q$ this follows by rescaling, using $Z(Qx)/Q=x+O(Q^{-4})$ with two derivatives, and subtracting the odd tangent singularity. The same bound on the more distant outer part follows by absolute integration after pairing the arms. On $S<Q/2$ the summed diagonal kernel is even in $Z(S)$. Its change is bounded by
\[C Q^{-4}(1+S)|Z(S)-S|+C Q^{-6}.\]
Integrate this against $O(Q^{3/2})$ and use $Z(S)-S=O(S^{-3})$ at infinity. The difference of the off-diagonal kernels is bounded by $C Q^{-3}|Z(S)-S|+C Q^{-6}$ there. Its integral against the cutoff powers is $O(Q^{-3})$. Removing the small part of the flat powers costs $O(Q^{-3})$ since the odd off-diagonal factor is $O(SQ^{-3})$. Thus $\af L_4=O(Q^{-5/2})$ and $D(\af L_4)\circ G$ is square integrable, with the weight interpreted in $s$. At the center the output is analytic in $Z$. Without the fourth term the $D$-weighted norm diverges. Multiplying $L_4$ by $V$ changes it by $O(Q^{-5/2})$ with the same bound for $Q$ times the derivative. This is also true if the powers in $L_4$ are evaluated at $Z$ near infinity.

\smallskip
\noindent{\it Using the quadratic form with forcing.}
Let $h=\widehat H-H$, so $h\in X_\beta$, $\af h=f$. Define
\[
	u=\frac{h\circ G}{V\circ G}=a_1+i b_1,\qquad P_*=su',\quad P=\Re P_*,\qquad
	\Z=B_X b_1/s,\qquad E_h^2=\|w_1 P_*\|_2^2+\|w_2\Z\|_2^2 .
\]
In particular $u$ contains the entire center constant. We give the details of the reduction to the proof of Lemma~\ref{H.main}, including the constants in the estimates of the forcing.

\begin{lemma}\label{T.en}
	One has $E_h\le\E(f)$.
\end{lemma}

\begin{proof}
	For $\af h=f$ write $3h/2-Qh'=\bar f-\overline{Ih}$ with $Ih$ the integral term. Use the two steps $(\nu,b)=(0,3/4),(3/4,3/2)$ of Lemma~\ref{H.eq}. The dyadic powers $2(b-1-\nu)$ are both $-1/2$. The added term $\bar f$ has both exterior weights since $G(s)\sim s$ and $G'\sim1$ there. The inverse transport has weighted norm at most $1/(2+b)$, and the equation recovers the weighted derivative. Thus $Q^{3/2}(h,Qh')\in L^2$ at infinity. At the other end the domain and the bound on $(1/V)'$ used in the proof of Lemma~\ref{H.main} give $P_*,u,\Z\in L^2$. Thus the energy membership and endpoint arguments of the proof of Lemma~\ref{H.main} apply.

	We recall the notation of the proof of Lemma~\ref{H.main} for the following calculation. On $I=(0,\delta)$ set $I_p=\|P_*\|_{2,I}$ and $I_z=\|\Z\|_{2,I}$. On $I_m=(\delta,4)$ put $N=\|DP_*\|_{2,I_m}$, $N_z=\|D\Z\|_{2,I_m}$, and on $I_f=(4,\infty)$ put $N_f=\|s^{3/2}P_*\|_{2,I_f}$. Use
	\[
		B_m^2=N^2+N_z^2,\qquad
		\U^2=I_p^2+N^2+1.1N_f^2,\quad \V^2=I_z^2+N_z^2,\qquad \N^2=\U^2+\V^2 .
	\]
	Let $\B_X,\B_Y,J_X,J_Y,m_Y$ denote precisely the two form values, two primitives and the moment integrand of Lemma~\ref{H.eq}. Retaining the right hand side in the three tests of Lemma~\ref{H.eq} gives
	\begin{align}
		\B_Y&=-2\pi\Re\int_0^\infty (H_Y P_*+sY'b_1)F\dd s,\qquad J_Y=J\quad(0<s<4),\label{T.tests}\\
		\int_0^\infty m_Y\dd s&=\left(\int_0^\infty \Psi_\lambda(Y)tF\dd s\right)_\lambda .\label{T.mom}
	\end{align}
	Indeed the multipliers before real or imaginary projection are $-2\pi(H_Y P_*/Y'+s b_1)$ on the equation multiplied by $Y'$, $2\pi s$ on the same equation followed by integration and division by $s$, and $\Psi_\lambda(Z)$ in $\dd Q$, respectively. This accounts for $t$ in \eqref{T.mom} and its absence in the first two tests. All new pairings pass to the limit by $DF\in L^2$. In particular $sY'$ is bounded at zero, and Hardy's inequality controls $J$.

	For the moment vector $S_m$ selected by Proposition~\ref{H.ref}, the lower bound and the seven moment charges in the proof of Lemma~\ref{H.main} give
	\begin{align}
		.0117\N^2+.02B_m^2+N_f^2+.008|S_m|^2
		&\le\B_X+\int_0^4\{32J_X^2-(P+2\Z)J_X\}\dd s+|S_m|M .\label{T.lower}
	\end{align}
	In fact $.055-.047=.008$ remains on the moment square and the sole additional term is the pairing with \eqref{T.mom}. Put $d_J=J_X-J$ on $(0,4)$. The comparison following \eqref{H.deriv} concerns differences of forms and primitives. It gives
	\[\|d_J\|_2\le .00140\U+.00123\V\le .00187\N,\]
	and
	\begin{align*}
		\B_X-\B_Y+\int_0^4\{32d_J^2-(P+2\Z)d_J\}\dd s
		&\le .0099\N^2+.0017\N B_m+.02N_f^2 .
	\end{align*}
	To see why the last estimate persists with forcing, the kernel terms in the proof of Lemma~\ref{H.main} cost at most $(.00110+.0017)\U^2$, the local terms $.0027\N^2+.0017\N B_m+.02N_f^2$, and the primitive difference at most $.00430\N^2$ using the unrounded two coefficients. None contains an undifferenced $J_Y$.

	Use $.0017\N B_m\le .0001\N^2+.0073 B_m^2$. The remaining quadratic cost
	\[.0017\N^2+.0127 B_m^2+.98N_f^2\]
	dominates $E_h^2$. For the exterior use $\|D\Z\|_{2,I_f}\le .39 N_f$ by $\|s^{3/2}u\|_{2,I_f}\le N_f/2$ and $D/s^{3/2}\le(17/16)^{3/4}$. Also $\N\le E_h/.041$ by the definitions. The mixed term $64\int_0^4 d_J J$ thus costs at most $2.93E_h j$. The expression $\B_Y-\int_0^4(P+2\Z)J$ is bounded above by Cauchy-Schwarz with the first term of \eqref{T.L} times $E_h$. Finally $|S_m|M-.008|S_m|^2\le31.25 M^2$. Substituting into \eqref{T.lower} gives
	\[E_h^2\le L E_h+32j^2+31.25 M^2 .\]
	The positive root gives \eqref{T.pr}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{T.thm}]
	By Proposition~\ref{T.graph}, $K_g/s\in L^2$ at zero and $K_g\to0$. At infinity $R_g=O(s^{-3})$ and $K_g$ is bounded. Thus \eqref{T.du} is finite. From Lemma~\ref{T.trace},
	\[P_0=\obs(\widehat H_c)-[g,f]+[h,\ar g].\]
	The last term can be written as
	\begin{equation}\label{T.dualpair}
		[h,\ar g]=\int_0^\infty\left(-P\frac{K_g}{s}
		+\Z\,\frac{s\Re(Y'R_g)}{B_X}\right)\dd s .
	\end{equation}
	Indeed $t(h\circ G)=Y'u$, and the real part of $u$ has been integrated by parts. At zero $u=O(s)$ since $h$ is bounded. At infinity $u=O(s^{-2})$ by the weighted derivative bound. Applying Cauchy-Schwarz to \eqref{T.dualpair}, then Lemma~\ref{T.en}, proves the result.
\end{proof}

\begin{corollary}\label{T.bounded}
	The center functional $f\mapsto\obs((\af^{-1} f)_c)$ on $Y_\beta$ is bounded for the $L^2(\dd Q)$ norm, under the same inputs as Theorem~\ref{T.thm}.
\end{corollary}

\begin{proof}
	Split $f$ with a fixed smooth cutoff into $f_1$ supported near zero and $f_2$ vanishing near zero. For $f_2$ use the bounded inverse in Lemma~\ref{H.main} directly, since $\|f_2\|_{Y_\beta}\lesssim\|f_2\|_2$. For $f_1$ take $h=\af^{-1}f_1$. The proof of Lemma~\ref{T.en} uses only $h\in X_\beta$ and the weighted condition on its image. It gives $E_h\le\E(f_1)\lesssim\|f_1\|_2$. Here $sY'$ is bounded on the support, the primitive obeys Hardy's inequality and the rational tests are bounded there. Use \eqref{T.green}, \eqref{T.dualpair} and any fixed test $g$ to conclude. Density yields a unique representing $r\in L^2$ in the real pairing $[r,f]$.
\end{proof}

No assertion about a reflected Fredholm realization is required here. In particular the proof uses neither an inverse bound for $A_{-7/2}$ nor existence of a solution in a critical reflected domain.

\smallskip
\noindent{\it Choice of test and trial.}
For implementation one can use $\log Q$ in \eqref{T.row} and the exact ratio $(Z-c)/\overline{Z-c}$ in place of the second harmonic. The latter substitution is an identity by the phase choice in \cite[(8.13)]{SWZexist}. We justify the first substitution and the extra smooth factors used below.

\begin{lemma}\label{T.flex}
	In addition to the earlier tests one may use
	\[
		g(Q)=\chi(Q)e^{-4Q^2}\left(d\log Q+e\frac{Z-c}{\overline{Z-c}}+k_0
		+\sum_{j\ge1,\,m\in\mathbb Z} k_{jm}Q^j e^{im\arg(Z-c)}\right)
	\]
	with finitely many terms, a $C^2$ cutoff equal to one near zero and zero far away, and arbitrary complex coefficients. The estimates \eqref{T.graphnorm} and \eqref{T.goal} still hold.
\end{lemma}

\begin{proof}
	After removing a constant lift, the difference $l(p)$ from the previous test belongs to $\Hh$ and is $O(p^{3/8})$. Both $p^2l'$ and its local angular $1/2$-H\"older norm are uniformly bounded. In fact $p^2l'=O(p)$ for the added powers and for the change in logarithm, by \eqref{T.h1}-\eqref{T.h2}. For the logarithm write $\log(\Gamma/p)=\log(1+p^{-1}\int_0^p(\Gamma'-1))$. Dilation costs $\sqrt t$ for $0<t<1$ in $\Hh$, so the averaged error belongs to $\Hh$ with norm at most $2/3$ of that of $\Gamma'-1$. Also $p^2(\log(\Gamma/p))'=p(p\Gamma'/\Gamma-1)$. The positive real amplitude in \cite[(8.13)]{SWZexist} gives $\zeta/\bar\zeta=e^{2i\phi_p}$ exactly. The local estimates follow by differentiating in the angular variable and using the angular regularity of $\Gamma'$ on each fixed length interval. In $p A_\alpha l$ the local interval costs $O(p)$ after odd subtraction. On comparable scales off the local interval apply the first kernel of Lemma~\ref{T.beu} to $l$, with the signed row for its target value. Replacing the model chord and measure by the exact ones costs at most the absolute second kernel of \eqref{T.schur} times $Cp^{1+3/8}$ applied to $|l(p)|+|l(s)|$. The separated estimate has kernels $1,t_1^{-2}$ below and above the comparable range. All these terms are in $\Hh$.
	For the primitive \eqref{T.primitive}, the local term is $O(|l|)$ and the integral costs at most $C\int_0^p |l(s)|\dd s/s$. In the Cauchy difference, use the absolute first row of \eqref{T.schur} off the local interval and the local subtraction as before. On separated scales apply \eqref{T.hardy} to $|l(pt_1)|$ alone. These bounds give membership in $\Hh$ and convergence to zero. For the cross term in Lemma~\ref{T.trace}, on a comparable rectangle across the cut the absolute second kernel of \eqref{T.schur} costs $O(r^{3/8}(1+|\log r|))$ after integrating the target. On the local interval the angular derivative bound gives the same integrable estimate as in that lemma. Separated scales follow by dominated convergence after scaling. Thus the added boundary value is zero.
\end{proof}

We describe exact trials associated with the binary files. On each panel $[x_j,x_{j+1}]$ let $p_c$ be the complex polynomial of degree at most seven taking the stored values \texttt{pc} at the eight increasing Gauss-Legendre nodes. Use the stored endpoints \texttt{x} and nodal values as exact dyadic numbers, with the true Gauss nodes on the panel. Extend $p_c$ by zero and put
\[
	h_c^t=-\int_0^\infty p_c(s)\dd s,\qquad
	\widehat H(G(s))=h_c^t+V(G(s))\left(\int_0^s p_c(\sigma)\dd\sigma+U(s)\right).
\]
Let $F_4$ be the four powers in \eqref{T.four} without their cutoff, using the branch near the positive real axis. Let $\Theta(x)$ be $0$ for $x<0$, $1$ for $x>1$ and $x^4(35-84x+70x^2-20x^3)$ on $[0,1]$. Take
\[U(s)=\Theta((s-.5)/1.5) F_4(s)+\Theta((s-2)/2)\{F_4(Y(s))-F_4(s)\}\]
where the second term is taken only for $s>2$. This gives $\widehat H_c=h_c^t$. At infinity the trial equals $V F_4(Z)+(1-V)h_c^t$. Thus $\widehat H-L_4\in X_\beta$ and the weighted residual condition holds by the exterior lift estimate, the odd shell estimate and the differentiated Laurent expansion. More explicitly the difference from the lift and its scaled derivative decay as $O(Q^{-5/2})$ and the inner first moment is finite. For the integral of this difference use \cite[(4.30)]{SWZexist} at $\nu=1$ since the difference has the required exterior weight already. The shell costs for its squared norm with weight $Q^{3/2}$ sum with dyadic exponent $-1$. At zero the trial is constant and its residual is analytic in the target position.

\begin{proposition}\label{T.point}
	For the exact trial from \texttt{parallel\_0.0025.npz},
	\[-.69711416<\obs(h_c^t)<-.69711410.\]
	For each of the five trials in \texttt{checks.log} we have $-.69712<\obs(h_c^t)<-.69710$.
\end{proposition}

\begin{proof}
	The script \texttt{check.py} uses the positive weights of the eight-point Gauss rule in 192-bit ball arithmetic. The integrals of the polynomials are exact under this rule. In \cite[Section 8]{SWZexist} the center differs from $.22546841194624-.07630591449543i$ by less than $.77\cdot10^{-9}$, by \cite[(2.8)]{SWZexist} and the bound on $\Delta$ in \cite[(2.29)]{SWZexist}. Use this radius on each coordinate before computing the projection. The same script checks the scalar charges of Lemma~\ref{T.en}.
\end{proof}

\smallskip
\noindent{\it The residual up to the first panel.}\phantomsection\label{T.cert}
We now fix \texttt{parallel\_0.0025.npz}. In the next two propositions $b_0$ denotes its first panel edge, $R_0=96$ its last edge, and $C=c_X$. All checks use the profile enclosures of \cite{SWZexist} as inputs. This part of the calculation includes the perturbation from $X$ to $Y$. Write $F(s)=f(G(s))$ as before.

\begin{proposition}\label{T.inner}
	On $0<s\le .00125$ the continuous residual satisfies $|F(s)|<.00362$. More precisely it has the form $\mathcal F(Y(s))$ with $\mathcal F$ analytic on $|w-C|\le .000308$ and
	\begin{equation}\label{T.poly}
		\mathcal F(w)=\sum_{n=0}^{13} l_n\left(\frac{w-C}{.000308}\right)^n+\epsilon(w),\qquad
		|l_0|+\|\epsilon\|_\infty<.000106,\qquad \sum_{n=1}^{13}|l_n|<.00351.
	\end{equation}
\end{proposition}

\begin{proof}
	On this interval $\widehat H=h_c^t$ and $|Y-C|\le .245s+4\cdot10^{-9}$. The tangent correction vanishes on $s<b_0$. An integration by parts on the rest of the source arm gives
	\begin{align}
		\mathcal F(w)&=\tfrac32\overline{h_c^t}
		+\frac1{2\pi i}\int_0^\infty
		\left\{
		\frac{2h_c^t t(\sigma)}{(w+Y(\sigma))^2}
		+\left(\frac1{w-Y(\sigma)}+\frac1{w+Y(\sigma)}\right)
		(p_c+U')(\sigma)
		\right\}\dd\sigma .\label{T.analytic}
	\end{align}
	The second integrand is zero below $b_0$. At infinity the combined boundary term is $O(\sigma^{-1/2})$. In particular the entire integral at the winding end has no principal value for these targets.

	We give the error rules of \texttt{core\_cert.py}. We use the enclosures of the coefficients of \cite[(3.1)-(3.2)]{SWZexist} in the verification archive, the binary table of \cite[Lemma 5.11]{SWZexist}, and \cite[(2.30), (3.4), (5.64), (6.145)]{SWZexist}. In the term with $2h_c^t$ replace $t$ by one. Its error before division by $2\pi$ is bounded by $2|h_c^t|\,5.1\cdot10^{-7}/.35^2$ by splitting the $L^1$ integral of $t-1$ at one and using the two $L^2$ estimates of \cite{SWZexist} as in the proof of Lemma~\ref{H.main}. Here $\Re w>.2249$ and $\Re Y>.1298$. In this term alone replace $Y$ by $C$ below $\delta$ and by $\sigma$ above $4$. The two errors together are bounded by
	\[
		4|h_c^t|\left(\frac{.245\delta^2/2+4.01\cdot10^{-9}\delta}{.47^3}
		+\frac{.001}{5\cdot4^5}+\frac{4\cdot10^{-9}}{2\cdot4^2}\right).
	\]
	This follows by integrating the derivative of the reciprocal square along the segment of positions. The two model integrals give $2h_c^t(\delta/(w+C)^2+1/(4+w))$.

	On $[\delta,4]$ take the polynomials $Q_i$ of \cite[(5.60)]{SWZexist} and their derivatives. In this paragraph $Q_i$ is a position polynomial. Denote the model position by $Y_m$. We use the errors
	\[
		|Y-Q_i|\le\epsilon_{i0}+1.1\cdot10^{-12}+4\cdot10^{-9},\quad
		|Y'-Q_i'|\le1.000035(\epsilon_{i1}+1.2\cdot10^{-8})+.000035|Q_i'|.
	\]
	Above $4$ take $Y_m=\sigma$ in the $p_c$ term and use $.001/\sigma^3+4\cdot10^{-9}$ for the error. On $[b_0,\delta]$ take the first three position terms and the first two positive powers in the phase of \cite{SWZexist}. The omitted phase has modulus below $.0000071$ and the sum of the omitted position magnitudes divided by $\sigma$ is below $.000023$ before the last correction in \cite[(3.4)]{SWZexist}. The retained angular derivative divided by $\sigma$ has modulus below $.26$. Thus the position error is at most $.000026\sigma+4\cdot10^{-9}$.

	On each integration cell suppose $d_\pm$ are lower bounds for $|w\pm Y_m|$ on the real interval and $e_y$ bounds the change of position. With $M$ an upper bound for $|p_c+U_m'|$ and $e_U$ for $|U'-U_m'|$, use
	\[
		M e_y\sum_\pm(d_\pm-e_y)^{-2}
		+e_U\sum_\pm(d_\pm-e_y)^{-1}
		+4|h_c^t|e_y(d_+-e_y)^{-3}\mathbf1_{[\delta,4]} .
	\]
	Here $U_m$ is the model lift up to $4$, and the lift derivative above $4$ is evaluated separately. The error $e_U$ is zero below $2$. On $[2,4]$ use the suprema of $|F_4'|,|F_4''|$ along the segment, multiplying the former by the derivative error plus $2e_y$ and the latter by $e_y|Q_i'|$. This follows from $|\Theta'|/2\le2$.

	For the model integral take the common subdivision at reference and trial edges and at $.5,2,4$. In the coordinate $\sigma=q+hx$ of a subinterval verify separation on $|x|\le3$, bisecting as necessary. Polynomial bounds use sums of absolute coefficients with factors $3^n$. Near the spiral the phase is enclosed on a square containing the disk. Bound the modulus of the leading exponential from below by $\exp(-\sup|\Im\theta|)$ and subtract the two remaining magnitudes. The bounds for the lift use the same sums and the positive real part of the power arguments. If the integrand is bounded there by $A_1$, the 18-point Gauss rule has error at most $6hA_1/3^{36}$. Indeed its weights are positive and it integrates the Taylor polynomial of degree $35$ exactly. At each real node expand the two reciprocals in $w-C$, with the scaled ratio below $.65$. The omitted simple-pole powers cost at most three times the first omitted power in modulus. For a double pole the series has factors $n+1$, so we use the bound $9n+73$ times the geometric power at the first omitted index $n$. All these costs include the corresponding prefactors in \eqref{T.analytic}.

	For $\sigma\ge4$ the lift is $F_4(Y(\sigma))$. If $F_4(z)=\sum_\nu b_\nu z^\nu$, integrate the derivative in the position variable to get the exact expression
	\begin{equation}\label{T.far}
		-2\sum_{j=0}^\infty w^{2j+1}\sum_\nu
		\frac{\nu b_\nu\,Y(4)^{\nu-2j-2}}{2j+2-\nu}.
	\end{equation}
	The branch is fixed by the right half-plane. This is a geometric expansion of the combined kernel and integration of powers on the actual curve. The remainder after $j=13$ is bounded by $100(.24/3.99)^{28}<10^{-29}$. The lower endpoint is enclosed using the last polynomial at $4$.

	The 144-bit calculation on 6460 subintervals gives the following upper bounds after division by $2\pi$.
	\[
		\begin{array}{lc}
			\text{Gauss error}&2.59\cdot10^{-15}\\
			\text{change of geometry on the finite cells}&7.399\cdot10^{-5}\\
			\text{target expansion at the Gauss nodes}&2.357\cdot10^{-6}\\
			\text{other terms, including the two endpoints}&2.933\cdot10^{-5}
		\end{array}
	\]
	The individual coefficient enclosures and the sums in \eqref{T.poly} are in \texttt{core.log}. The bounds are uniform on the disk, giving the result.
\end{proof}

\begin{proposition}\label{T.corebound}
	Write $f_{\rm in}=f\mathbf1_{0<Q<G(r)}$ on the positive arm. Let $g_{\rm b}$ be the test in Lemma~\ref{T.flex} with $k_0=.84+3.16i$, no positive powers, and $\chi(Q)=1-\Theta(Q-3)$. Then
	\[
		\begin{array}{c|ccc}
			r & \sup_{0<s<r}|F(s)| & \E(f_{\rm in}) & |[g_{\rm b},f_{\rm in}]|\\ \hline
			.00125&.00362&.000039&.000041\\
			.002&.00611&.000128&.000106
		\end{array}
	\]
	where the entries after the first column are strict upper bounds. The energy bound includes the primitive on $r<s<4$.
\end{proposition}

\begin{proof}
	For the second radius use \texttt{core\_cert.py -{}-large}, the same procedure as in Proposition~\ref{T.inner} with 7161 subintervals, $\rho=.000492$ in place of $.000308$ and 56 coefficients. The maximum scaled ratio is below $.88$, so the geometric factors for the first omitted powers can be replaced by $9$ and $9n+73$, since $\sum_{j\ge0}(n+j+1).88^j<9n+73$. The Gauss, geometry, target and other errors are bounded by $2.84\cdot10^{-15},.00019105,.000000672,.00002933$. The counterparts of the two coefficient bounds in \eqref{T.poly} are $.000222$ and $.005881$. Denote the respective bounds on $|l_0|+\|\epsilon\|_\infty$, $\sum_{n\ge1}|l_n|$ and $\|\mathcal F\|_\infty$ by $m_0,m_1,m$ for either disk.

	For the four moments one can gain nearly two orders in the estimate of the mean compared with taking the maximum of the linear term. Write $v_0(s)=a_Xs e^{i(B_X/s+\theta_0+\varphi(s))}$. For $s\le r$,
	\[
		|Y-C-v_0|\le .003s+4.01\cdot10^{-9},\quad
		\max(|Y-C|,|v_0|)\le .245s+4.01\cdot10^{-9},\quad |s\varphi'|<.1 .
	\]
	These follow by absolute sums in \cite[(3.1)-(3.4)]{SWZexist} and the position error. For every $n\ge1$ we obtain
	\[
		\frac1r\left|\int_0^r\left(\frac{Y-C}{\rho}\right)^n\dd s\right|
		\le\frac{.003+4.01\cdot10^{-9}/r}{.245}+\frac{2.1r}{n B_X}<.014 .
	\]
	For the change to $v_0$ integrate $n((.245s+4.01\cdot10^{-9})/\rho)^{n-1}/\rho$. For the model integrate by parts in $n B_X/s$, leaving $s^n e^{in\varphi}$ in the amplitude. The Euclidean norms of the four rational tests and of their derivatives on the disk are bounded by $16.1,72$ using $\Re w>.2249$. Thus for the restricted data
	\begin{equation}
		M\le r\{16.1(m_0+.014m_1)+72\rho m+.000047\cdot16.1m\}.
	\end{equation}

	Let $\Phi$ be the analytic primitive of $\mathcal F$ vanishing at $c$. Then $|\Phi(Y(s))|\le .246sm$ by the chord comparison with $X$ at zero. For $s\le r$ integrate the derivative of $\Phi(Y)$ by parts against $s$. The primitive test is bounded by $2\pi\cdot1.5\cdot.246m s$ there and by $2\pi\cdot1.5\cdot.246m r^2/s$ on $r<s<4$. With $a_r=r^{3/2}/\sqrt3$, this gives
	\[
		j\le 2\pi\cdot1.5\cdot.246m\,2a_r,\qquad
		L\le \frac{\sqrt2\cdot1.6a_r m+\sqrt5 j}{.041}+2.93j .
	\]
	We used $2\pi |H_Y|,2\pi s^2|Y'|/B_X\le1.6s$ on the support by \cite[(6.145)]{SWZexist} and the position and tangent comparisons. Apply \eqref{T.pr}. Finally $|g_{\rm b}(Q)|\le.69|\log Q|+3.62$ near zero. Use $t\le1.000047$ and $G(s)\ge.999997s$ to obtain the last column. These scalar steps are included in the two runs.
\end{proof}

\endgroup

\subsection{Estimates of the two errors}\label{s:sign}
In \eqref{T.goal} we have the freedom of choosing both $g$ and $\widehat H$. We first estimate $\mathcal G(g)$ on the part of the curve separated from the center and then on the remaining infinitely many turns. For the estimate of $\mathcal E(f)$ we shall modify $\widehat H$ near infinity. The modification leaves $\widehat H_c$ unchanged.
\begingroup
\renewcommand{\dd}{\,\mathrm d}
\renewcommand{\pv}{\operatorname{p.v.}}
\renewcommand{\G}{\mathcal G}
\renewcommand{\C}{\mathcal C}
\renewcommand{\eps}{\varepsilon}
\newcommand{\I}{\mathrm i}

\medskip
\pdfbookmark[3]{The choice of the test function}{sec.N}
\noindent{\it The choice of the test function.}
Let $Z$ be the profile of \cite{SWZexist}, extended oddly to negative circulation. Write
\[Q=G(s),\qquad t=G',\qquad Y=Z\circ G,\qquad c=Y(0+),\qquad \zeta=Y-c.\]
The approximate profile in \cite{SWZexist} is $X$, with $C=X(0+)$, $v=X'$, $z=X-C$ and phase parameter $B_X$. Write $h=1+\ell$, $B=h^2B_X$, $a_X=(2\pi B_X)^{-1/2}$. Throughout, primes on functions of $s$ mean $s$ derivatives.
Define $\Theta(x)$ to be zero for $x\le0$, one for $x\ge1$ and $x^4(35-84x+70x^2-20x^3)$ between. Set
\begin{align}
	e&=\bar c/(B|c|),\qquad d=-2\bar e,\qquad k=.84+3.16\I,\\
	\chi(Q)&=e^{-4Q^2}\{1-\Theta(4(Q-3))\},\qquad
	g_s=\chi(G(s))\left(d\log G(s)+k+e\,\zeta(s)/\bar\zeta(s)\right).
	\label{N.test}
\end{align}
Thus $g_s=g(G(s))$ specifies the positive arm of an odd test. The test is allowed by Lemma~\ref{T.flex}. It vanishes for $Q\ge13/4$, which separates its support from the exterior targets. Near zero the cutoff leaves the test used in Proposition~\ref{T.corebound} unchanged.

Put $R=(A_{-7/2}g)\circ G$. Its formula and the primitive from \eqref{T.primitive} are
\begin{align}
	R(s)&=-\tfrac52\bar g_s-\frac{G(s)}{t(s)}\bar g_s'
	+\frac{1}{2\pi\I}\pv\int_0^\infty
	\left(\frac{g_s-g_u}{(Y_s-Y_u)^2}+\frac{g_s+g_u}{(Y_s+Y_u)^2}\right)t(u)\dd u,\label{N.R}\\
	A(s)&=\Im\int_0^s\overline{Y'(u)}g_u\dd u,\qquad
	\C(w)=\pv\int_0^\infty\left(\frac1{w-Y_u}-\frac1{w+Y_u}\right)t(u)g_u\dd u,\\
	K(s)&=\int_0^s\Im(Y'R)\dd u
	=\frac{G(s)}{t(s)}\Im(\overline{Y'(s)}g_s)+\tfrac32 A(s)
	-\frac{\Re(\C(Y_s)-\C(c))}{2\pi}.\label{N.K}
\end{align}
Here $Y_s=Y(s)$, and the value at $c$ uses an improper integral in the source parameter. We use the weights in \eqref{T.du}. For a target interval $J$ define
\begin{equation}
	\G_J^2=\int_J\left\{\frac{K(s)^2}{s^2w_1^2}
	+\frac{s^2\Re(Y'(s)R(s))^2}{B_X^2w_2^2}\right\}\dd s.
\end{equation}

\begin{theorem}\label{N.thm}
	For the profile of \cite{SWZexist} and the test in \eqref{N.test}, under the arithmetic assumptions on p.~\pageref{N.machine}, we have
	\begin{equation}
		.414<K(\infty)<.417,\qquad \G_{[3.5,\infty)}<.347,\qquad
		\G_{[\delta,3.5]}<7.1,\qquad \G_{[.004,\infty)}<8.3.
		\label{N.result}
	\end{equation}
	The first two bounds follow from the endpoint calculations on p.~\pageref{N.source}.
\end{theorem}

\medskip
\noindent{\it Geometry at the endpoints.}\phantomsection\label{N.source}
Put $S=Y'/v-1$. From \cite[(2.29)-(2.31), (6.111)-(6.112), (6.145)-(6.146), Section 8]{SWZexist} and the proof of Lemma~\ref{H.main} we use
\begin{align}
	&|Y-X|\le4\cdot10^{-9},\quad |c-C|<8.2\cdot10^{-10},\quad
	|\ell|\le7.31\cdot10^{-7},\quad |S|\le35\cdot10^{-6},\\
	&|G/s-1|\le2.71\cdot10^{-6},\quad |t-1|\le46.01\cdot10^{-6},\\%
	&
	\|S\|_2,\ \|t-1\|_2\le5.01\cdot10^{-7},\quad \|t-1\|_1\le5.11\cdot10^{-7},\\
	&v'/v=L_0+L_1,\quad \lambda=s^2/(2.9+s^2),\quad
	|\lambda L_0|\le1.08,\quad\|\sqrt{s}L_1\|_2<1.7\cdot10^{-5},\\
	&\|s\lambda S'\|_{2,(0,4)}\le1.4\cdot10^{-7},\qquad
	\|s\lambda t'\|_{2,(0,4)}\le1.32\cdot10^{-7}.
\end{align}
Both signs of the chords change by at most $74\cdot10^{-6}$ in relative value. The circulation correction $\ell^2s\chi_{\rm geo}$ in \cite{SWZexist} is included in these bounds. For example its second derivative times $s\lambda$ is bounded by $103\ell^2\lambda$ on the transition interval and vanishes elsewhere.

Let $b$ be the nearest binary64 number to $.0019$, $d_0=4\delta/5$ and $[F]^2=d_0\int_0^b |F(s)|^2\dd s/s^2$. On this interval \cite[(2.19)]{SWZexist} gives
\[
	\zeta=hz+n,\qquad G=h^2s-a(u),\qquad
	n=v(\I-\tau)\Im u,\quad a(u)=\Re u+\tau\Im u.
\]
In particular $[u'],[B_X\Im u/s^2]\le\eta=3.6\cdot10^{-6}$. Use
\[
	.225s\le |z|\le .245s,\quad |v|\le .715/s,\quad
	\sqrt{1+\tau^2}\le1.007,\quad
	s^2|\tau'|\le.471 B_X,\quad s^2|v'/v|\le1.081 B_X .
\]
Here $L_1=0$ below $\delta$. By differentiation,
\begin{equation}
	[a(u)']\le1.48\eta,\qquad [n/(hz)]\le1.11\eta,\qquad
	[n'/v]\le2.58\eta,\qquad [\log(G/(h^2s))]\le .668[a(u)'].
	\label{N.geo}
\end{equation}
For the last inequality use $a(u)(0)=0$ and average $a(u)'(rs)$ over $0<r<1$. Dilation has norm at most $\sqrt r$ in the bracket, giving $2/3$ before taking the logarithm. The pointwise bounds on $G/s$ and $h$ allow the displayed rounding.

\smallskip
\noindent{\it Oscillatory quadrature from zero.}
Set $\rho=a_Xb$. The code \texttt{turn.py} encloses the following data, including the displacement from the reference profile,
\begin{align}
	C_b&=\int_0^b\frac{t(u)g_u}{\zeta(u)}\dd u,\qquad
	A(b)=\Im\int_0^b\overline{Y'(u)}g_u\dd u,\\
	(M_j,W_j)&=\int_0^b(1,g_u)\left(\frac{\zeta(u)}{\rho}\right)^jt(u)\dd u,\qquad 0\le j\le18.
	\label{N.mom}
\end{align}
First use the model $\zeta=hz$, $G=h^2s$ and retain $c,h$ as balls in the test. Put $x=s/b$ and $\theta=B_X/s+\theta_0+\sum_{\alpha>0}f_\alpha s^\alpha$. The coefficients of the phase and position are those of \cite[(3.1)-(3.4)]{SWZexist}. Write
\[
	z=a_Xs e^{\I\theta}P,\quad P=1+E,\qquad
	v=a_XB_X e^{\I\theta}D_1/s.
\]
We represent each amplitude by a finite sum of $x^p e^{\I m\theta}$ and an error bounded by $r x^{2.1}$. For products, multiply the two finite lists, charge the absolute coefficients above exponent $2.1$ to $r$, then add $r_1\|P_2\|_1+r_2\|P_1\|_1+r_1r_2$ using the sums of absolute coefficients of the retained lists. The initial errors use \cite[(3.4)]{SWZexist}. The bound $|E|\le .00295x^{.73}$ allows inversion by $1-E+E^2$ with error $.00295^3x^{2.1}/(1-.00295)$. The Gaussian is $1-4h^4b^2x^2$ with error $8.01b^4x^{2.1}$. The expression for $C_b$ uses $g/\zeta=\chi\{(d\log G+k)/\zeta+e/\bar\zeta\}$.

For $l=0,1$ let $I(p,m,l)$ be the integral of $x^p e^{\I m\theta(bx)}\log^l x$ from zero to one. For $m=0$ use $(-1)^l/(p+1)^{1+l}$. For $m\ne0$ integrate by parts three times using
\begin{align}
	I(p,m,l)=\frac{\I b}{mB_X}\Big\{&
	{\bf1}_{l=0}e^{\I m\theta(b)}-(p+2)I(p+1,m,l)-lI(p+1,m,0)\nonumber\\
	&-\I m\sum_{\alpha>0}\alpha f_\alpha b^\alpha I(p+1+\alpha,m,l)\Big\}.
\end{align}
The terms beyond the first two positive phase powers are estimated in absolute value at each step. This formula applies at $p=-1$ since the boundary term contains $x^{p+2}$. The code checks that $p=-1,m=0$ never occurs. The errors left at the last step are bounded by the absolute integral with the new exponent.

For clarity we give the estimates for changing the geometry. Write $\alpha_0,N,N_1,L$ for the respective right sides in \eqref{N.geo}, using $\alpha_0$ in the last one. Set
\[
	T=.69|\log b|+3.63,\qquad V_0=\sqrt{(T+.69)^2+.69^2},
	\qquad V_1=.70(N+L).
\]
The two absolute test values are bounded by $T+.69|\log x|$. For the test difference use the bound $V_1$ in the bracket. Indeed, the phase ratio varies by at most $2|n/(hz)|$, and the logarithmic derivative of the Gaussian contributes at most $8G^2$ times the test majorant. From Cauchy-Schwarz the errors for $C_b,A(b)$ are at most
\begin{align}
	r_C&=\frac{\sqrt{b/d_0}}{.2249}\{(\alpha_0+1.001N)V_0+1.001 V_1\}<.000224,\\
	r_A&=.716\sqrt{b/d_0}\{N_1 V_0+1.001V_1\}<.000036 .
\end{align}
These estimates also justify convergence of the perturbed improper integrals. For the normalized powers use $|\zeta|/\rho,|hz|/\rho\le1.004 x$ by \cite[(2.31)]{SWZexist} and the bound on $E$. Put $w=1.004^j\sqrt{b/(d_0(2j+3))}$. The errors for \eqref{N.mom} are
\[
	bw(\alpha_0+1.001jN),\qquad
	bw\{(\alpha_0+1.001jN)V_0+1.001V_1\}.
\]
Indeed the weighted mean of $(T+.69|\log x|)^2$ with probability density $(2j+3)x^{2j+2}$ is at most $V_0^2$. This gives the stated factors after applying Cauchy-Schwarz. Each error is allowed on both real coordinates.

\smallskip
\noindent{\it The two constants and the exterior targets.}
For $b\le s\le4$ the script \texttt{prep.py} constructs piecewise polynomials $P_i$ in the affine variable on $[-1,1]$. For $\delta\le s\le4$ use the 750 rows of \cite[Lemma 5.11]{SWZexist}, with the two errors in \cite[(5.60)]{SWZexist}. Below $\delta$ use 2900 panels, keeping the full phase and the first 24 position terms of \cite{SWZexist}. The remaining position and derivative errors, including \cite[(3.4)]{SWZexist}, are at most $4.97\cdot10^{-8}s$ and $3.87\cdot10^{-7}/s$, respectively. On each panel $s=q+wx$, form the Taylor polynomial of degree 18. On $|x|\le8$ use
\[
	|\theta(s)-\theta(q)|\le
	\frac{8w B_X}{q(q-8w)}+
	8w\sum_{\alpha>0}|\alpha f_\alpha|
	\max_{y=q\pm8w} y^{\alpha-1}<1.62.
\]
If $M$ is the sum of the resulting bounds on the position terms, the real tail costs $M8^{-19}(8/7)$ and the derivative costs this times $(19+1/7)/w$. Rounding the coefficients to binary64 is charged separately in the exported table.

On the real panels take the model $Y=P_i$, $t=1$, $G=s$, $c=C$, omitting the terminal cutoff and using $e_m$ equal to the rounded $\bar C/(B_X|C|)$, $d_m=-2\bar e_m$. We have $|e-e_m|\le .51\cdot10^{-6}$. Denote the resulting test by $g^m$. Let $\eps_y,\eps_v$ be the two errors from $X,v$ to $P_i,P_i'$ and put $E_z=\eps_y+4.83\cdot10^{-9}$. On $[l,r]$ use
\[
	L=\max(|\log l|,|\log r|)+3.1\cdot10^{-6},\quad
	F=e^{-4(.999997l)^2},\qquad m=F(.69 L+3.63).
\]
Take $z_-,z_+$ to be positive lower bounds for $|P_i-C|,|P_i+C|$ reduced by $E_z$. The test error is at most
\begin{equation}
	E_g=F\left\{.51\cdot10^{-6}(2L+1)+.69(3.1\cdot10^{-6})+.69E_z/z_-\right\}
	+.000025mr^2+1.1\cdot10^{-15}{\bf1}_{1.000003r\ge3}.
	\label{N.gerr}
\end{equation}
This follows by varying the log, phase ratio and exponential separately. With $V$ an upper bound for $|P_i'|$, the error densities for the two integrals are bounded by
\begin{align}
	E_g(z_-^{-1}+z_+^{-1})+mE_z(z_-^{-2}+z_+^{-2})
	&+ |t-1|m(z_-^{-1}+z_+^{-1}),\\
	E_g V+m\eps_v &+|S|m(V+\eps_v).
\end{align}
Use the $L^2$ bounds for $t-1,S$ in the last terms. The estimates for $A$ are valid for every prefix. Model conjugates are continued by conjugating the polynomial coefficients. For the Gauss rule of order $N$ on a normalized interval, a holomorphic function bounded by $M$ on the disk of radius $R>1$ has error in its average at most
\begin{equation}
	2M R^{-2N}/(1-R^{-1}). \label{N.gauss}
\end{equation}
This follows by polynomial exactness, positivity and the Taylor remainder. Here $R=3$ and $N=18$. Bisect if the polynomial disk does not separate the denominator from zero. The other-arm part below $b$ is $-\sum_{j=0}^{18}(-\rho)^j W_j/(2c)^{j+1}$ with error below $10^{-50}$. In particular the same-arm center term enters with sign $-C_b$.

The resulting enclosures are
\begin{align}
	|\Re\C(c)+2.908892093706297|&<.00154,\\
	|A(\infty)-.58535|&<.00022,\qquad
	.414< K(\infty)=\tfrac32 A(\infty)+\Re\C(c)/(2\pi)<.417 .
\end{align}
The actual calculation of the last interval uses the two balls before rounding the displayed constants. For the support use $u\le3.251$. The script checks
\[
	\int_0^1 t|g_u|\dd u<2.14,\quad
	\int_1^\infty t|g_u|\dd u<.009,\quad
	|Y_u|\le\begin{cases}1.25&u\le1,\\3.27&1<u\le3.251.\end{cases}
\]
For $s\ge3.5$ we have $\Re Y_s\ge.98s$ and $|Y'|\le1.01$ by the table and \cite[(5.64)]{SWZexist}. On the two source ranges take the respective lower bounds $.62s,.04s$ for $|Y_s-Y_u|$ and $.98s$ for $|Y_s+Y_u|$ on both. Since $g_s=0$, we obtain $|\C(Y_s)|\le5.87/s$ and $|R(s)|\le2.138/s^2$. Thus
\[
	\G_{[3.5,\infty)}^2
	\le \frac{(.417+5.87/(7\pi))^2+(1.01\cdot2.138/B_X)^2}
	{.119^2\cdot4\cdot3.5^4}<.347^2 .
\]

\medskip
\noindent{\it Cancellation in the two principal values.}\phantomsection\label{N.machine}
The program \texttt{check.cpp} subdivides the polynomial panels into smaller cells. Fix a target cell $[a,b_1]$ with midpoint $s_*$ and half length $h_1$. Choose a union $[l,r]$ of cells containing it in its interior. All estimates here hold for every $s$ of the target cell. The same-arm local terms in $\C(Y_s)$ and the integral in \eqref{N.R} are replaced by
\begin{equation}
	\frac{t_sg_s}{Y_s'}\log\frac{s-l}{r-s},\qquad
	\frac{t_sg_s'}{(Y_s')^2}\log\frac{s-l}{r-s},
	\label{N.loglocal}
\end{equation}
respectively, with the following bounds on the remainders. The principal value in circulation gives the same logarithm since $t$ is positive and continuous. Write
\begin{align}
	D&=\max(b_1-l,r-a),\qquad J=1.08/\lambda(l),\\
	H&=1.71\cdot10^{-5}/\sqrt l+1.41\cdot10^{-7}/(l\lambda(l)),\qquad
	T=1.32\cdot10^{-7}/(l\lambda(l)),\\
	E&=\exp(JD+H\sqrt D),\qquad
	\epsilon=E(JD/2+2H\sqrt D/3).
\end{align}
For $x=|u-s|$ the log variation of $Y'$ is at most $Jx+H\sqrt x$ by the bounds on $L_0,L_1,S'$ and Cauchy-Schwarz. Also $|t_u-t_s|\le T\sqrt x$. Integration of the tangent estimate gives
\[\left|\frac{Y_s-Y_u}{(s-u)Y_s'}-1\right|\le E(Jx/2+2H\sqrt x/3)\le\epsilon<.06.\]
Choose $v_-$ a lower bound for $|Y_s'|$ on the target cell, $v_+$ an upper bound there times $E$, and $z_-$ a lower bound for $|\zeta_s|$ there minus $Dv_+$. For the local interval put $a_0=.999997l,\ b_0=1.000003r$, $F=.69\max(|\log a_0|,|\log b_0|)+3.63$ and
\[
	c_0=e^{-4a_0^2},\qquad c_1=8b_0c_0+10^{-11},\qquad
	c_2=(8+64b_0^2)c_0+10^{-9}.
\]
These bound the cutoff and its first two derivatives, including the transition between $3$ and $13/4$. Set
\begin{align}
	P_a&=c_1F+.69c_0/a_0,\quad P_b=.69c_0/z_-,\quad P=1.00005P_a+P_b v_+,\\
	P_2&=1.00011(c_2F+1.38c_1/a_0+.69c_0/a_0^2)+1.381c_1v_+/z_-
	+1.38c_0(v_+/z_-)^2+P_bv_+J,\\
	P_h&=P_aT+P_bv_+H.
\end{align}
Then $|g'_u|\le P$ and $|g'_u-g'_s|\le P_2x+P_h\sqrt x$. Indeed the first two differentials of the ratio $\zeta/\bar\zeta$ have norms at most $2/|\zeta|,4/|\zeta|^2$. Integrate the second differential along the parameter interval and vary $t,Y'$ in the first differential separately.

Put $D_1=b_1-l+r-a$, $D_2=2(\sqrt{b_1-l}+\sqrt{r-a})$,
$D_3=E(JD_1/2+2HD_2/3)$ and $m=c_0 F$. The two absolute errors in \eqref{N.loglocal}, before replacing the coefficients by the model, are at most
\begin{align}
	&\frac{1.00005 P D_1+m T D_2+1.00005mD_3}{v_-(1-\epsilon)},\label{N.local1}\\
	&\frac{1.00005(P_2D_1/2+2P_hD_2/3)+P T D_2+1.00005P(2+\epsilon)D_3}{v_-^2(1-\epsilon)^2}.
	\label{N.local2}
\end{align}
For the second numerator use the average of $g'$ between $s$ and $u$. Divide each difference by $x$, then use $\int\dd u\le D_1$, $\int x^{-1/2}\dd u\le D_2$. This proves both estimates.

Here are details of the changes of the coefficients. Let $e_y,e_v$ enclose the position and derivative differences from $Y,Y'$ to $P_i,P_i'$ on the target cell. Use \eqref{N.gerr} with the enlarged radii of the program. Put $\sigma=e_v/v_-$, $v_*$ equal to the larger bound for the derivatives (the program uses $v_+$), and
\begin{align}
	E_{g'}={}&8b_0(1.00005 E_g+5.1\cdot10^{-5}m)+10^{-10}
	+c_0\left\{\frac{1.04\cdot10^{-6}+.69\cdot.000052}{a_0}\right.\nonumber\\
	&\quad+\frac{1.05\cdot10^{-6}v_*+.69 e_v+2.08v_*(e_y+.84\cdot10^{-9})/z_-}{z_-}
	\left.+.000026r^2(.69/a_0+.69v_*/z_-)\right\}.
\end{align}
This bounds the derivative error by differentiating \eqref{N.test}. In particular the derivative of the Gaussian in the exact variable contributes $-8Gtg_s$. In the model it contributes $-8s g^m_s$. By the bounds on $G/s$ and $t$,
\[
	|G t-s|\le b_0(46.01+2.71)10^{-6}<5.1\cdot10^{-5}b_0,\quad
	|Gt g_s-sg^m_s|\le b_0(1.00005 E_g+5.1\cdot10^{-5}m).
\]
The derivative of the terminal cutoff separately costs less than $10^{-10}$ since its support starts at $G=3$. In both logarithmic remainders the change of the inverse chord multiplies the target numerator with $t_s\le1.00005$. In the phase differential, variation of the derivative costs $2e_v/z_-$, and variation of the two reciprocal factors and phase ratio costs at most $6v_*(e_y+.84\cdot10^{-9})/z_-^2$, before multiplication by $|e|$. Use $|t/G-1/s|\le .000052/a_0$ for the logarithmic derivative. The change in the two leading coefficients is bounded by
\[
	\frac{1.001 E_g+m(.000048+1.01\sigma)}{v_-},\qquad
	\frac{1.001 E_{g'}+P(.000048+2.02\sigma)}{v_-^2}.
\]
Multiply these by the maximum absolute logarithm at the two endpoints and add to \eqref{N.local1}-\eqref{N.local2}. No second derivative of the piecewise model enters this subtraction.

\smallskip
\noindent{\it Separated sources.}
For the sources in $(0,b)$ expand about $c$ with the moments \eqref{N.mom}. For target model $w=P_i(s)$ use the denominators $w-C$ and $-w-C$, with the sign of the odd extension in \eqref{N.R}. If $r_0$ is a lower bound for their moduli reduced by $10^{-9}$, put $p=\rho/r_0$, $\epsilon_0=(e_y+10^{-9})/r_0$. The program checks $p<.51$. The radius errors of $W_j,M_j$ enter the two series with multipliers $p^j/r_0$ and $(j+1)p^j/r_0^2$, respectively. In the second series combine the moment errors as
\[\operatorname{rad}(W_j)+m_t\operatorname{rad}(M_j)+E_g|\operatorname{mid}(M_j)|,\]
where $m_t$ bounds the test on the target cell. Both $m_t$ and its source analogue below bound the actual and model tests. With $r_*=(1.004p)^{19}$, the two remaining errors per sign are bounded by
\[
	\frac{.018}{r_0}(2.1r_*+4.4\epsilon_0),\qquad
	\frac{.00191(9+m_t)}{r_0^2}(47r_*+19\epsilon_0).
\]
Indeed the geometric tail factors at $x=1.004p$ are $1/(1-x)$ and $(20-19x)/(1-x)^2$. For the change of the target minus center use the derivatives of the full kernels on the interpolating segment. On the other end, $u>4$, $g_u=0$. The integral of the two model squares is $1/(4-w)+1/(4+w)$. For $q_0=4-\sup |w|-.00003>.38$, its contribution to the error in \eqref{N.R} before division by $2\pi$ is at most
\[2\{E_g/q_0+m_t(.000017+5.12\cdot10^{-7})/q_0^2\},\]
using \cite[(5.64)]{SWZexist} and $\|t-1\|_1$.

For $b\le u\le4$ use a binary tree of disks enclosing the polynomial images. Each group has a center $w_c$, radius $r_s$ for real sources and $r_{s,4}$ for the complex parameter disks of radius four in the normalized cells. The target has analogous radii $r_t,r_{t,4}$. Let $D$ be the distance of centers, reflecting the target center on the other arm. For accepted pairs
\[
	d_1=D-r_t-r_s>4\cdot10^{-6},\quad
	d_4=D-r_{t,4}-r_{s,4}>10^{-8},\qquad p=\frac{r_s}{D-r_t}<.23501.
\]
A group on the same arm entirely in the local interval is skipped. When its parameter hull intersects that interval it can be used as a separated group only if its disk misses the local arc. Indeed every local source is within $Dv_+$ of the true target, with $D$ here the local parameter length of the previous subsection. The test in \texttt{tree} enlarges that distance by the position errors and uses the target cell midpoint. Otherwise the code descends to both children. No discarded group is replaced by a point vortex.

Write $m_s$ for the maximum model and true test bound on the source group, $m_{s,4}$ for the model on the enlarged disks, $E_s,E_t$ for the two test errors, and $\epsilon_d$ for the chord change divided by $d_1$. Use the smaller of the two position errors added together and the relative chord bound of \cite{SWZexist} with both interpolation errors added back. The code requires $\epsilon_d<.002$. For $N$ take $m_t+m_s$. On the same arm one can decrease $N$ using
\[
	|g_s^m-g_u^m|\le
	\left\{\frac{.69}{a}+8b_1(.69\max(|\log a|,|\log b_1|)+3.63)\right\}|s-u|
	+\frac{.69|P_i(s)-P_j(u)|}{|P_i(s)-C|},
\]
where $[a,b_1]$ now contains both parameter sets. This follows by varying the log, Gaussian and phase ratio. For source length $L$ the two allowances are
\begin{align}
	L\left\{\frac{m_s(1.01\epsilon_d+.000048+1.32p^{14}+10^{-5})+1.01 E_s}{d_1}
	+\frac{2\cdot10^{-19}m_{s,4}}{d_4}\right\},\\
	L\left\{\frac{N(2.02\epsilon_d+.000048)+1.01(E_s+E_t)+(21p^{14}+10^{-5})(m_s+m_t)}{d_1^2}
	+\frac{2\cdot10^{-19}(m_{s,4}+m_t)}{d_4^2}\right\}.
\end{align}
The first terms use $|t-1|<.000047$. The analytic quadrature error uses \eqref{N.gauss} with $N=16,R=4$ for the whole model kernel before expansion. For its discrete sum take powers of the source displacement from $w_c$ through degree thirteen. The two tail factors are at most $1.32p^{14}$ and $21p^{14}$. This order of the two estimates avoids any analyticity assumption on the displacement of the exact profile.

\smallskip
\noindent{\it Arithmetic and integration in the target.}
Here are the hypotheses for the calculation. Use the three data files in the archive with the interpretation of \cite{SWZexist}. The first stage uses Arb balls with 144-bit working precision. The second stage assumes the usual binary64 round-to-nearest arithmetic, gradual underflow, a correctly rounded square root and the binary64 input layout specified in the archive. Compile with assertions enabled, without fast math or fused contractions. The choice of subdivisions and of the tree only affects efficiency. Their separation tests are repeated on the resulting cells.

The header \texttt{ball.hpp} uses real midpoint-radius pairs. A radius $r$ obtained for the operation on two balls with computed midpoint $m$ is enlarged to
\[(r+3\cdot10^{-16}|m|+10^{-290})(1+10^{-14}).\]
For a product the unrounded radius is $r_1(|m_2|+r_2)+r_2|m_1|$. For division use the radius
\[ (r_1+1.000000000000001|m|r_2)/(|m_2|-r_2), \]
checking $r_2<|m_2|/2$. These formulas follow by expansion about the two midpoints. The $10^{-14}$ factor covers the rounding of the nonnegative radius terms, each with at most ten operations. For a square root away from zero use $r_1/\sqrt{m_1}$, otherwise use the interval from zero to an upper bound. The logarithm is reduced by powers of two and expanded through degree 37 in $(x-1)/(x+1)$ of absolute value below $.18$. The exponential uses degree 20 after reduction to $|x|<.7$. The respective Taylor errors before rescaling are below $10^{-28},10^{-21}$. The Gauss abscissae and weights in the header are checked by \texttt{gen.py}. Polynomial panel centers used as disk centers are stored as points after checking their rounding error against the disk inflation.

The only large summation evaluated directly at floating point midpoints in the bound is \texttt{Job::sum}. We give the error argument for this step. In each accepted group let $r_s$ be its real disk radius and $\mu_i$ its discrete moments of order $i$ centered at the disk center. The moments, including the translations in the tree, are formed with balls. For either density $1,g^m$ write $m=1,m_s$ respectively. Before the target pass the program checks
\begin{equation}
	\sum_{i=0}^{13}(i+1)(.237/r_s)^i
	\left(\operatorname{rad}\Re\mu_i+\operatorname{rad}\Im\mu_i\right)
	<10^{-6} Lm .
	\label{N.midpoint}
\end{equation}
It checks that the sum of the coordinate radii of each target at a Gauss node is less than $10^{-12}$. The exact target, its midpoint and the joining segment have distance at least $d_1-10^{-12}$ from the real source disk. The ratio on this segment is below $.237$. The derivative of the truncated series of order $k=1,2$ is bounded by $k Lm/(d_1-10^{-12})^{k+1}$, by summing the absolute differentiated geometric series. Hence the shift costs less than $5.1\cdot10^{-7}Lm/d_1^k$. By \eqref{N.midpoint} the coefficient rounding costs less than $1.01\cdot10^{-6}Lm/d_1^k$.

For completeness, on the rounded arguments the modulus of the computed reciprocal differs from the exact complex reciprocal in absolute error by at most $16u$ times its modulus, $u=2^{-53}$. This follows from two subtractions, a sum of two squares, an inversion and two multiplications. A complex multiplication with two real products per component costs at most $6u$ times the product of the moduli in absolute error. An addition costs at most $2u$ times the sum of moduli. Propagating these estimates from each coefficient through at most 14 Horner stages and the two exterior factors costs at most $(1+40u)^{18}-1$ times the absolute sum, before accumulating the groups. The absolute sum is at most $1.01 Lm/d_1^k$ by the geometric series and \eqref{N.midpoint}. Fewer than 12000 groups are accumulated per cell. Thus the last two rounding costs together are less than $10^{-9}$ times the sum of $Lm/d_1^k$. Allowing an absolute subnormal error $10^{-300}$ per real operation also fits this margin, since $d_1>4\cdot10^{-6}$, the reciprocal power is at most 15, each source length exceeds $4\cdot10^{-9}$ and $m_s>10^{-30}$. The program uses $10^{-5}$ on the absolute scale for each kernel, including both terms when a difference is taken.

To specify the target estimate, denote by $K_m,R_m$ the analytic model after local replacement \eqref{N.loglocal}, using the full separated model integrals. The prefix $A$ in $K_m$ is held at its value at the left edge from the model quadrature. Its error on the cell is at most
\[.000158+2h_1\sup |P_i'|\,m_t .\]
The first term uses the prefix errors from \texttt{prep.py}, the inner integral and \eqref{N.gauss} on completed subcells. For the latter the program uses 16 nodes per subcell. The extra $2\cdot10^{-6}$ above $.000156$ suffices even with the product bound $10^6$ on the normalized radius-four disks and total length four.

For analytic suprema use the conjugate-coefficient extension of real and imaginary parts. On a radius-four target disk take lower bounds on $|P_i'|$ and $|P_i-C|$ by the constant coefficient minus the sum of absolute nonconstant terms with the radius powers. For the logarithm in \eqref{N.loglocal} add
$-2\log(1-4h_1/\min(s_*-l,r-s_*))$ to the real maximum. For each separated group use $D-r_{t,4}-r_s$ in the full kernels. The corresponding bounds for $K_m,R_m$ in the code are \texttt{Kmax,Rmax}. Formula \eqref{N.gauss} for the squares uses $4\cdot10^{-19}$ times the respective squared suprema, also for $\Re(P_i'R_m)^2$ with the derivative factor included.

More explicitly write $[f]_i$ for the square root of the average of $|f|^2$ at the 16 nodes with the Gauss weights and the preceding analytic error added under the root. Let $E_C,E_D$ be the sums of the two kernel errors on the cell, $m_v$ an upper bound for $|Y'|$, and $E_A$ the prefix error. The allowances for \eqref{N.K} and \eqref{N.R} are
\begin{align}
	F_K&=b_1\{m_v E_g+m_t(e_v+.000051m_v)\}+1.5 E_A+(E_C+.00154)/(2\pi),\\
	F_R&=2.5 E_g+b_1(E_{g'}+.000051P)+E_D/(2\pi).
\end{align}
These use $|G/(st)-1|<.000051$. By the triangle inequality first at the nodes and then for the continuous errors, the cell contributes at most
\begin{equation}
	2h_1\left\{\left(\frac{[K_m]_i+F_K}{a\inf w_1}\right)^2+
	\left(\frac{b_1([\Re(P_i'R_m)]_i+m_v F_R+e_v[R_m]_i)}
	{B_X\inf w_2}\right)^2\right\}.
\end{equation}
In this formula the node values are the computed ones. Indeed the same analytic error allowance under the square root is valid when changing the node values by the quadrature and rounding allowances, by the Euclidean triangle inequality with the square root of that allowance as one extra coordinate. Continuous local and geometry errors are then added separately. The program inflates the error terms by a further factor of $1.2$ and adds $2\cdot10^{-6}$ and $3\cdot10^{-5}$ to the errors of $K$ and $R$, respectively.

\begin{proof}[Completion of the computation for Theorem~\ref{N.thm}]
	The run in \texttt{interval.log} has 407341 source cells and 363220 target cells. The target cells cover $[.0039999944,3.50062]$ and are split at the exact dyadic $\delta$. The last reduction in the program adds the upper endpoints of the two columns of squares with ball arithmetic. The relevant bounds rounded upwards are
	\[
		\begin{array}{c|r}
			\text{target range}&\text{bound for the norm}\\ \hline
			[.004,\delta]&4.305\\
			{}[\delta,3.5]&7.006\\
			{}[3.5,\infty)&.347
		\end{array}
	\]
	With the derivative and both chord remainders in the local calculation in \eqref{N.loglocal} included, the first two computed endpoints are below $4.304819$ and $7.005056$, respectively. We allow $10^{-10}$ for reading each twelve-significant-digit output. With the additional digits in the log the combined upper endpoint is below $8.230$. Using just the displayed table gives $\sqrt{4.305^2+7.006^2+.347^2}<8.3$. This proves \eqref{N.result}.
\end{proof}

\medskip

\noindent{\it The angular integral at the winding center.}

For $0<s<.004$ the constant error allowed in the center Cauchy transform above would give a nonintegrable bound in the first component of $\G$. In particular the calculation cannot be extended to zero by keeping the same error for $\C(c)$ and refining the mesh. One must retain a difference at the kernel level. In the current coordinates the identity of \eqref{T.primitive} is
\begin{align}
	K(s)={}&\Im(\bar\zeta_sg_s)+\tfrac32 A(s)
	+\frac1{2\pi}\Re\int_0^\infty (g_s-g_u)
	\frac{\zeta_s\,t(u)}{\zeta_u(\zeta_s-\zeta_u)}\dd u \nonumber\\
	&-\frac1{2\pi}\Re\int_0^\infty (g_s+g_u)
	\frac{\zeta_s\,t(u)}{(Y_s+Y_u)(c+Y_u)}\dd u.
	\label{N.diff}
\end{align}
The leading same-arm mean is $(d e^{-\I\theta}+2 e e^{\I\theta})/a$ in the exact phase coordinate with $a=(2\pi B)^{-1/2}$. Its real part is zero by $d=-2\bar e$. The analogous leading term of the second-order kernel in \eqref{N.R} cancels the phase derivative in the transport. The finiteness of $\mathcal G(g)$ in Theorem~\ref{T.thm} alone gives no numerical upper bound on the remainders. In particular a uniform estimate on a fixed number of periods cannot be summed without decay or a square-integrable estimate in the angular variable.

Set $G_0=\G_{(0,.004)}$. To estimate $G_0$ we put $x=B_X/s$ and use the measure $\dd s/s^2$ on $(0,.004)$. We first treat the part with $u\ge\delta$ on the same arm and the whole of the opposite arm.

\smallskip
\noindent{\it Eliminating the separated sources for all remaining targets.}
We approximate the two integrals for the separated sources by polynomials of degree seven.

Let $r=.004$, $r_c=.000984$ and $w=\zeta_s$. Put $J_+=[\delta,\infty)$ and $J_-=(0,\infty)$. For $|w|\le r_c$ define two analytic functions by
\begin{equation}
	(U(w),V(w))=\sum_{\sigma=\pm1}
	\int_{J_\sigma}\frac{(1,-\sigma g_u)t(u)}{(w-(\sigma Y_u-c))^2}\dd u.
\end{equation}
In the next proposition $V$ denotes the second integral in the pair. Write $P_n(w),Q_n(w)$ for the two polynomials of degree $n-1$ with coefficients given by the first $n$ entries of \texttt{A,H} in \texttt{remote.json}, in powers of $w/r_c$. Each pair of hexadecimal floats specifies the real and imaginary parts of an exact dyadic coefficient. In \eqref{N.R} retain the local transport and zeroth order terms, and the same-arm integral on $(0,\delta)$. In \eqref{N.diff} retain both terms outside the integrals and the same-arm integral on $(0,\delta)$. To the resulting expressions add, respectively,
\begin{equation}
	\frac{g_sP_n(w)+Q_n(w)}{2\pi\I},\qquad
	-\frac1{2\pi}\Re\int_0^w(g_sP_n(v)+Q_n(v))\dd v .
	\label{N.restore}
\end{equation}
The test value in the second expression is held fixed. Denote the resulting functions by $R_n,K_n$ and their norm on $(0,r)$ by $G_{0,n}$. In particular $K_n$ is defined by this replacement directly, without differentiating or reintegrating an approximate transport term.

\begin{proposition}\label{N.remote}
	The additional ball computation in \texttt{remote.py} gives
	\begin{equation}
		\|U-P_{42}\|_\infty<.162,\qquad \|V-Q_{42}\|_\infty<1.221,\qquad
		|G_0-G_{0,8}|<.28.
	\end{equation}
	All remaining integrals in the inner test have sources on the same arm in $(0,\delta)$.
\end{proposition}

\begin{proof}
	The exact expressions removed are \eqref{N.restore} with $U,V$ in place of the polynomials. The minus sign in the primitive comes from differentiating $1/(w-D)$ with respect to $w$. By \cite[(2.30), (6.145)]{SWZexist} we have $|w|\le .246s\le r_c$ and $s|Y'|\le.716$. The coefficient of degree $j$ for a fixed source with $D=\sigma Y_u-c$ is $(j+1)r_c^j/D^{j+2}$.

	On $[\delta,4]$ use the same piecewise model as before. For each sign, write $d$ for the lower bound on $|\sigma P_i-C|$ and $d_4$ for $d-r_c-E_z$ with the enlarged position error $E_z=\eps_y+4.84\cdot10^{-9}$. The position errors in the two kernels are at most $2E_z(1,m)/d_4^3$. Add $E_g/d_4^2$ for the second kernel, then use Cauchy-Schwarz with $\|t-1\|_2$ for the measure error applied to $(1,m)/d_4^2$. The rule \eqref{N.gauss} with $N=18,R=3$ is applied to the full kernel for fixed $w$, subdividing until the enlarged disk separates the poles. In its discrete sum the discarded tail from degree $42$ is at most
	\[43(r_c/d)^{42}(1,m)/(d-r_c)^2.\]
	For $u>4$ the second contribution vanishes. Integrate the flat first kernel explicitly to get $1/(4-\sigma(C+w))$. The error per sign is bounded by $(.000017+5.11\cdot10^{-7})/3.75^2$ before the negligible Taylor tail.

	Below $\delta$ only the opposite arm occurs. Set $L=1.000003\delta$ and $T=.69|\log(.999997\delta)|+3.63$. Replace its denominator position by $-2C$, incurring at most
	\[\frac{2(.246\delta+2\cdot10^{-9})}{.47^3} L(1,T+.69).\]
	The approximate masses are $\delta$ and $\delta\{d_m(\log\delta-1)+k\}$. Integrate the logarithm in circulation and bound the phase term by $.345L$. The two other costs are the endpoint change, at most $3\cdot10^{-6}L(1,T)$, and the change of constants and Gaussian in the second entry, at most
	\[L\{.52\cdot10^{-6}(3+2|\log\delta|)+4L^2(T+.69)\}.\]
	Divide the mass errors by $.47^2$. The code sums the bounds with the radii of the rounded coefficients, giving the two suprema stated above.

	Set
	\[
		F=\frac{\sqrt{.246^2+(.716/B_X)^2}\sqrt r}{2\pi\cdot.041},
		\qquad M=\sqrt{(3.63+.69(|\log r|+1.000004))^2+.69^2}.
	\]
	An error $(e_1,e_2)$ uniform on the disk costs at most $F(Me_1+e_2)$ in the norm, by integrating on the straight radial segment in \eqref{N.restore}. At degree $j$ this is improved by $(2j+1)^{-1/2}$ since $|w|/r_c\le s/r$, and the weighted average of the squared logarithmic majorant is decreasing in $j$. The code obtains a cost below $.218$ for the two full polynomial errors. Adding degrees $8$ through $41$ with the improved factors gives a total below $.276$.
\end{proof}

For example the computed constant of $Q_{42}$ is approximately $-878.63619-285.25171\I$. Adding $e_m/(a_X^2\delta)$ leaves $-28.40971+2.49285\I$. The large term is the negative of the circular mean contributed by $e_m e^{2\I\theta}/(a_Xu e^{\I\theta})^2$ integrated from $\delta$ to infinity. This calculation points to the cancellation needed when combining the same-arm integral with \eqref{N.restore}. Taking separate absolute values before that cancellation would be costly.

\endgroup

\begingroup
\renewcommand{\dd}{\,\mathrm d}
\renewcommand{\pv}{\operatorname{p.v.}}
\renewcommand{\G}{\mathcal G}
\renewcommand{\K}{\mathcal K}
\newcommand{\HH}{\mathcal H}
\renewcommand{\RR}{\mathcal R}
\newcommand{\I}{\mathrm i}
\renewcommand{\eps}{\varepsilon}
\newcommand{\av}[1]{\left\langle #1\right\rangle}

\medskip
\pdfbookmark[3]{The estimate on the infinitely many turns}{sec.W}
\noindent{\it The estimate on the infinitely many turns.}
Write $b=B_X$, $a=(2\pi b)^{-1/2}$, $h=1+\ell$ in the notation of \cite{SWZexist}. In particular $b=2.90460523\ldots$ and the phase parameter of the exact curve is $h^2b$. Put
\[
	\delta=8070450532247929/2^{60},\; r=.004,\; r_c=.000984,\;
	\HH_j=L^2((0,j),\dd s/s^2),\quad C_0=hab/.041.
\]
Let $Y=Z\circ G$ be the positive arm with center $c=Y(0+)$, where $Q=G(s)$ is circulation. For the odd test in \eqref{N.test} we have
\[e=\frac{\bar c}{h^2b|c|},\qquad d=-2\bar e,\qquad k=.84+3.16\I.\]
On $0<s<\delta$ use the following exact variables
\begin{align}
	W_*&=(Y-c)/(ha),& F_*&=W_*/s,& V_*&=sW_*'/b,\nonumber\\
	\sigma&=G/h^2,& m&=\sigma'-1,&
	g_*&=e^{-4G^2}(k+d\log G+eF_*/\bar F_*).
\end{align}
Thus $g_*(s)=g(G(s))$ for $0<s<\delta$. For the other values of $s$ we keep the cutoff $1-\Theta(4(Q-3))$ in \eqref{N.test}.

\begin{theorem}\label{W.main}
	With $G_{0,8}$ defined by \eqref{N.restore} and $r=.004$, we have
	\begin{equation}
		G_{0,8}<10,\qquad \G_{(0,r)}<10.28,\qquad \G(g)<13.22 .
	\end{equation}
\end{theorem}
\smallskip
\noindent{\it Exact reduction.}
We give the formulas so that the choice of phase and all factors in the norm can be checked. First omit stars. For $W=sF$, $V=sW'/b$, write $D_{su}=W_s-W_u$ and $N_{su}=g_s-g_u$, subscripts indicating evaluation. Set
\begin{align}
	U&=s\pv\int_0^\delta \frac{N_{su}(1+m_u)}{D_{su}^2}\dd u,&
	T&=\int_0^\delta \frac{N_{su}W_s(1+m_u)}{W_u D_{su}}\dd u,\\
	B_j&=sa^2(haW_s/r_c)^j(g_s A_j+H_j),&
	U_f&=\sum_{j=0}^7 B_j,\qquad K_f=-F_s\sum_{j=0}^7 B_j/(j+1).
\end{align}
Here $(A_j,H_j)$ are the exact dyadic pairs in \texttt{remote.json} of Proposition~\ref{N.remote}. Define
\begin{align}
	\K&=\Im(\bar W_s g_s/b)
	+\tfrac32\Im\int_0^s\bar V_u g_u\frac{\dd u}u+\Re(T+K_f),\label{W.K}\\
	\RR&=-\tfrac{5s}{2b}\bar g_s-\frac{s^2}{b}
	\frac{\sigma(s)}{s(1+m_s)}\bar g_s'-\I(U+U_f).\label{W.R}
\end{align}
Use the star on the output when all entries come from the exact variables above. The difference formula and polynomial restoration in \eqref{N.restore} give $K_8=hab\K_*$ and $sR_8=b\RR_*$. In particular
\begin{equation}\label{W.norm}
	G_{0,8}=C_0\|(\K_*,\Re(V_*\RR_*))\|_{\HH_r}.
\end{equation}
Throughout, a pair has the Euclidean norm.

\smallskip
\noindent{\it Analytic reference.}
For the unstarred expressions take $\sigma=s$, $m=0$ and
\begin{align}
	\theta(s)&=b/s+\theta_0+\phi(s),\qquad E_s=\exp(\I\theta(s)),\\
	P(s,E)&=1+\sum_{j=2}^{24}(w_j/a)s^{p_j-1} E^{m_j-1},
	\qquad F_s=E_sP(s,E_s),\\
	g_s&=e^{-4h^4s^2}(k+d\log(h^2s)+e F_s/\bar F_s).
\end{align}
Use the eighteen positive powers for $\phi$ and the first twenty-four position rows of \cite[(3.2)]{SWZexist} in archive order, counting the leading row. Conjugation of an angular polynomial conjugates its coefficients and inverts $E$. Complex powers of the radius use the branch real on the positive axis. The following two estimates imply the theorem.

\begin{proposition}\label{W.model}
	For the analytic reference,
	\[
		C_0\big(\|\K\|_{\HH_r},\|\Re(V\RR)\|_{\HH_r},\|\RR\|_{\HH_r}\big)
		<(5.1,5.2,7.2)
	\]
	componentwise.
\end{proposition}

\begin{proposition}\label{W.geo}
	For the exact profile of \cite{SWZexist},
	\[
		C_0\big(\|\K_*-\K\|_{\HH_r},
		\|\Re(V_*\RR_*-V\RR)\|_{\HH_r}\big)<(.79,2.65).
	\]
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{W.main} assuming Propositions~\ref{W.model} and \ref{W.geo}]
	Use $(5.1+.79)^2+(5.2+2.65)^2<100$ in \eqref{W.norm}. Add $.28$ for the separated sources, then add the square of $8.3$ for the disjoint target interval $[r,\infty)$ as in Theorem~\ref{N.thm}.
\end{proof}

\medskip
\noindent{\it Averaging across the principal value.}

Put $X=b/s$, $y=b/u$, $y_0=b/\delta$, $t=X/y$. In the averaging argument $X$ denotes the angle of the target. In the source replace $E_u$ by $\exp(\I(\alpha+\theta_0+\phi(b/y)))$, with $\alpha$ independent of $y$. Set $Z=F_s-tF_u$ and consider the two entries in the order $U,T$,
\begin{equation}
	f(y,\alpha)=\frac1y\left(\frac{tN_{su}}{Z^2},
	\frac{N_{su}F_s}{F_u Z}\right).
\end{equation}
The desired integral is $\pv\int_{y_0}^\infty f(y,y)\dd y$. A smooth change in the variable of symmetric deletion leaves the simple-pole principal value unchanged. Set $H=.7$. Use $o$ on $[y_0,X]$, with the angle displaced by $-\I H$, and $i$ on $[X,\infty)$, with displacement $+\I H$. On these circles let $\mu$ be the angular mean of $f$, and $Q_j$ its mean-zero $j$-fold angular primitive, with Fourier multiplier $(\I m)^{-j}$ for $m\ne0$.

\begin{lemma}\label{W.av}
	In the unstarred calculation one has
	\begin{equation}\label{W.approx}
		(U,T)=\int_{y_0}^X\mu_o(y)\dd y+\int_X^\infty\mu_i(y)\dd y
		-Q_{1,o}(y_0,y_0)+\mathcal D .
	\end{equation}
	The primitive in the last term is continued to the real circle. The errors satisfy
	\[C_0(\|\mathcal D_U\|_{\HH_r},\|\mathcal D_T\|_{\HH_r})<(.615,.196).\]
\end{lemma}

\smallskip
\noindent{\it Contours.}
For $|u|\le J\delta$, $e^{-L}\le |E|\le e^L$ the following bounds hold for $P-1$, its angular derivative and its logarithmic radial derivative at fixed angle. They follow by summing the absolute coefficients, using $e^{L|m_j-1|}$ in each row.
\[
	\begin{array}{cc|ccc}
		L&J & |P-1|&|P_\alpha|& |uP_u|\\\hline
		0&1&.008&.016&.006\\
		0&.576&.006&.011&.004\\
		.73&1.26&.040&.080&.030\\
		.703&1.003&.032&.064&.024\\
		1.5&1&.157&.32&.119
	\end{array}
\]
For $J\le 1.26$, the first two logarithmic derivatives of $\phi$ have absolute coefficient sums below $.08$.

On $y=x+\I v$ deform the diagonal $\alpha=y$ with $v$ of the sign of $x-X$. For any branch $L_1$ of $\log((X/y)E_u/E_s)$,
\[
	|\Re L_1|\ge .997(|\log(x/X)|+|v|),\qquad
	|\log(y/X)|\le|\log(x/X)|+.0025|v|.
\]
Indeed the change of $\phi$ along the vertical is at most $.08|v|/x$, and the real change of $\log y$ is at most $v^2/(2x^2)$. Interpolating in the logarithms of the radius and of $E$, using the branch $L_1+\log(y/X)$ for the angle logarithm, gives
\[
	|\log P(u,E_u)-\log P(s,E_s)|
	\le\frac{.030|\log(y/X)|+.080|L_1+\log(y/X)|}{.96}
	<.22|L_1|
\]
away from the possible zero. Hence there is no crossing. The same proof holds with real $y$ and only the fast angle displaced, at any real part of the fast angle. At $y=X$ on the real circle the only possible pole is at $\alpha=X$ modulo $2\pi$. It is at worst simple since $N_{su}$ vanishes there. The derivative of $Z$ is nonzero by the angular derivative estimate. The diagonal also has at most a simple pole.

On the two horizontal lines with $x$ real, allow $|y-x|\le .202x$ in the slow variable. Writing $t_0=X/x$, we have the majorants
\begin{align}
	|f|&\le M_i(t_0)/x,& M_i(t_0)&=(10,5)+(12,6)|\log t_0|,\quad x\ge X,\nonumber\\
	|f|&\le M_o(t_0)/X,& M_o(t_0)&=(12,3)+(4,1)\log t_0,\quad x\le X .
	\label{W.M}
\end{align}
The variation of $\phi$ is below $-.08\log(.798)<.02$. Lower bounds for $|Z|$ are $.994-e^{-.68}1.04/.798$ and $t_0(e^{.68}.96/1.202-1.006)$, respectively. Bound $|N_{su}|$ by
\[.69(|\log t_0|-\log(.798))+.345(1+|E_u|^2\,1.04/.96)+.004 .\]
For the last allowance one uses $|e^{-4h^4u^2}-1|\le4.002|u|^2$ with the logarithm included in its product. These inequalities give \eqref{W.M} as checked in \texttt{contour.py}.

\smallskip
\noindent{\it Boundary terms.}
Move the two paths and connect their ends vertically. At $X$ the small arcs have opposite orientations and equal limiting residues. On either horizontal segment
\[f(y,y)=\mu(y)+\frac{\dd}{\dd y}Q_1(y,y)-\partial_yQ_1(y,y),\]
where $\partial_y$ acts only on the slow variable. Move the mean integral back to the real axis. In the boundary terms first freeze the slow argument at the real endpoint $x$. The vertical integrals of $f(x,\alpha)-\mu(x)$ complete the first primitives to their values on the real line. At $X$ the divergent parts must be combined before taking the limit. Subtract $c_1/(1-\exp(\I(\alpha-X)))$ with the same residue as $f(X,\alpha)$. The remaining angular function is regular across the circle and its primitives agree by continuation. The two mean-zero primitives of the subtracted term are
\[
	\I c_1\log(1-\exp(\I(\alpha-X))),\qquad
	\I c_1\log(1-\exp(-\I(\alpha-X)))
\]
on the upper and lower lines respectively. At $X\pm \I\epsilon$ they agree exactly. Thus the only first primitive retained is $-Q_{1,o}(y_0,y_0)$. At infinity the boundary terms vanish by \eqref{W.M}. Convergence of the mean integrals there also follows from the series in \eqref{W.series}.

We give the error estimates for the frozen coefficients and for the horizontal integrals. Write $M/L$ for either right hand side of \eqref{W.M}, so $L=x$ or $X$. For every $j\ge1$ the primitive has sup norm at most $1.82M/L$ on the shifted line by Cauchy-Schwarz and Parseval. Slow derivatives of order $k$ add $k!(.2x)^{-k}$ by Cauchy's formula. Integrate by parts four times in total. Changing the slow argument of $Q_1$ and of the mean on the vertical, and retaining absolute values for the three subsequent primitive terms, costs at most
\[\left[1.82\left(5H+\sum_{k=1}^3 k!5^k/y_0^{k-1}\right)+2.5H^2\right]\frac{M}{xL}\]
at each endpoint. The remaining integral is bounded by integrating $1.82\cdot24\cdot 5^4 M/(Lx^4)$. For the outer interval use $M_o(X/y_0)$, and on the inner interval integrate $x^{-5}$ and $x^{-5}\log(x/X)$. Since $y_0>414$, the combined bound is
\[
	19\left(\frac{M_i(1)+M_o(1)}{X^2}
	+\frac{M_o(X/y_0)}{Xy_0}\right).
\]

It remains to unfreeze $f$ itself on the vertical segments. For the two segments at $X$ consider complex $|v|\le H$, $\alpha=X+\I v$, $y=X+\I\lambda v$, $0\le\lambda\le1$. By the series of $\sinh$,
\[|1-e^{-v}|\ge |v|e^{-.35}(2-\sinh(.35)/.35).\]
For the ratio $t F_u/F_s$ the logarithm after removal of $-v$ is bounded by $.069|v|$, using the fourth row of the table and $X>726$. Thus $|Z|>.53|v|$ for $v\ne0$, and on $|v|=.7$ the direct subtraction gives
$|Z|\ge .7e^{-.35}(2-\sinh(.35)/.35)-.006-.032e^{.701}-.004>.4$.
On this circle use $|F_u|\ge.47$, $|N_{su}|\le1.9$, $|y\partial_y g_u|\le1.1$, $|y\partial_y(t F_u)|\le2.4$. The logarithmic slow derivative of $F_u$ is below $.12$ by the same table. Differentiation gives
\[X^2|\partial_y f|\le (200,95).\]
For $v(f(X+\I v,X+\I v)-f(X,X+\I v))$ the boundary bound is $H^2(200,95)/X^2$. Its constant at zero makes zero contribution in symmetric principal value. Schwarz's lemma after subtraction bounds the integrated error by $4H^2(200,95)/X^2$.

At $y_0$, set $t_0=X/y_0>1.74$. Along the lower vertical and the corresponding slow segments $|Z|\ge .38t_0$, $|y\partial_y Z/Z|\le2.9$ and $|N_{su}|\le1.9+.69\log t_0$. Thus
\[y_0X|\partial_y f|\le (140,35)+(55,20)\log t_0 .\]
Multiply by $H^2/2$ for the integrated error. Finally, for a bound $A/X^2+(B_1+B_2\log(X/y_0))/(Xy_0)$ take
\[
	\frac{C_0}{\sqrt r}\left(\frac{A(r/b)^2}{\sqrt3}
	+\frac{r}{by_0}(B_1+B_2(\log(\delta/r)+\sqrt2))\right).
\]
The resulting costs are below $.615,.196$ in the indicated order. This proves Lemma~\ref{W.av}.

\medskip
\noindent{\it The mean of the source modes.}
For $n\in\mathbb Z$ let $L_n=F_u^n(g_s-g_u)$, and let $\av{\cdot}$ and $Q$ denote angular average and the first mean-zero angular primitive in the source. Define
\begin{align}
	J_n&=\int_0^1 t^n\av{L_n}_{u=st}\dd t,\qquad n\ge-1,\nonumber\\
	J_n&=\int_1^{\delta/s}t^n\av{L_n}_{u=st}\dd t
	-\frac{(s/\delta)^{-n-1}}{y_0}(Q L_n)_{u=\delta,\alpha=y_0},
	\qquad n\le-2 .
\end{align}
The two sums in \eqref{W.approx}, including the lower endpoint, are
\begin{equation}\label{W.series}
	\sum_n |n+1|F_s^{-n-2}J_n,\qquad
	\sum_n \epsilon_n F_s^{-n-1}J_n,\quad
	\epsilon_n=\begin{cases}1&n\ge-1,\\-1&n\le-2.\end{cases}
\end{equation}
Indeed expand in $tF_u/F_s$ on the upper line and in its inverse on the lower line. Both ratios in their respective regions are uniformly below one. At the endpoint one can expand on the real circle. For $n=-1$ the angular average vanishes for the circular source $P=1$, giving convergence at zero since $P-1=O(u^{.73})$.

It is important to cancel the entire term with radial power zero, including its logarithms. To compute it, set $P=1$ and the Gaussian equal to one. On the inner side only $n=0$ contributes, giving $J_0=d+eE_s^2$ since $\int_0^1-\log t\dd t=1$. On the outer side only $n=-2$ contributes to order zero, giving $-e$. Thus the terms of power zero in $U,T$ are
\[dE_s^{-2},\qquad dE_s^{-1}+2eE_s .\]
The second is purely imaginary, and $-\I dE_s^{-2}$ cancels the fast derivative $-2\I\bar e E_s^{-2}$ in \eqref{W.R}. The mean of the leading term in $\bar Vg$ is zero. All other terms have a positive power, at least $\sqrt3-1$. This exact argument is used before taking the norm. Ball overlap with zero alone would be insufficient.

In the means retain $|n|<16$. To estimate the tail take $l=|n|\ge16$ and shift to $|E_u|=\exp(-1.5\operatorname{sgn} n)$. The circular source has zero mean for these modes. The last row of the table and the minimum power give
\[
	|F_u^n-E_u^n|\le .29^l\cdot .20l (u/\delta)^{.73},\qquad
	|g_u-g_u^{\rm circ}|\le 2.6 (u/\delta)^{.73}.
\]
For the first inequality telescope the powers, using $|P^{-1}-1|\le .157(u/\delta)^{.73}/.843$. For the second use $.345 e^3\cdot 2\cdot .157/.843$. Now $|g_s-g_u^{\rm circ}|\le8+.69|\log t|$. Including the target powers in \eqref{W.series}, either tail at order $l$ is bounded by
\[(l+1).30^l(2l+4)(s/r)^{.73}.\]
Here the integrals of $t^{n+.73}(1+|\log t|)$ in the respective intervals are below one. Successive bounds have ratio below $.36$. For the primitive keep $-42\le n\le-2$. The ratio of the geometric terms before multiplication by the mode number is at most $.581(s/r)$ by the real bounds for $P$. To estimate the first primitive use Parseval with factor $1.82$ and bound the remaining numerator by $18+|\log(s/r)|$. The two combined costs in either component are below $.0032$ for the means and $.000001$ for the endpoint.

\smallskip
\noindent{\it Arithmetic of the retained terms.}
The files \texttt{model.py} and \texttt{result.py} use $x=u/\delta$ in the source and $\xi=s/r$ in the target. Terms are indexed by a power $p$, an angular mode $m$ and a logarithm degree $l$, and represent $x^p E^m\log^l x$ or the analogous target expression. Use the exact powers in \cite[(3.27)]{SWZexist} with basis $1,\sqrt3-1,\sqrt8-1$ for the retained position rows and the first two slow phase powers. The input enclosures identify the indices in this finite list. For the remaining phase derivatives we bound each term at the right endpoint times $\xi^{\sqrt8-1}$ before multiplying by $s/b$. The true phase is retained in $E_s$ throughout.

Terms above $p_c=4.25$ are bounded by $x^{p_c}|\log x|^l$ times the sum of the absolute coefficients. The error is kept separately for each $l$. This convention is stable under multiplication and angular projection, including the first primitive. Inverting $P$ uses the geometric sum through degree five, with remaining coefficient sum at most $\|P-1\|_1^6/(1-\|P-1\|_1)$ and power at least $6(\sqrt3-1)>p_c$. The Gaussian uses degree two in $-4h^4s^2$ and the real Taylor remainder. Its derivative is formed by the exact product rule before expansion.

For $q=s/\delta$ the mean integration of a monomial is obtained by differentiating in $p$ the corresponding expression
\[
	\frac{q^p}{p+n+1},\qquad
	\frac{q^{-n-1}-q^p}{p+n+1}.
\]
The second has value $-q^p\log q$ at resonance. In the inner error majorant use $p=p_c$ and replace the source logarithm by its absolute value. In the outer one use
\[
	\int_1^{1/q}t^n(qt)^{p_c}|\log(qt)|^l\dd t
	\le q\int_0^1 x^{p_c-2}|\log x|^l\dd x=\frac{q}{(p_c-1)^{l+1}},
	\qquad l=0,1.
\]
In particular this last error is allowed to depend on the target. It is enclosed in a coefficient ball whose radius is charged by the triangle inequality.

For the primitive in \eqref{W.K}, integrate the zero modes of $\bar Vg$ with measure $\dd\xi/\xi$ exactly. For $m\ne0$, keep the first boundary term
\[\frac{\I r}{mb}\xi^{p+1} E_s^m \log^l\xi.\]
This uses only the phase $mb/(r\xi)$ for integration by parts. A second integration by parts bounds the error. More explicitly put $P_1=p+1$, $Q_1=P_1+.08|m|$, $Q_2=Q_1(Q_1+1)+.08|m|$ and
\[w(p,l)=\left(\frac{(2l)!}{(2p-1)^{2l+1}}\right)^{1/2}.\]
With $W=w(P_1+1,l)$, $V_0=w(P_1+1,0)$, the error in the norm with measure $\dd\xi/\xi^2$ is at most
\[
	\frac{r^2}{m^2b^2}\left[Q_1W+lV_0+
	Q_2\left(\frac W{P_1+1}+\frac{lV_0}{(P_1+1)^2}\right)
	+\frac{(2Q_1+1)lV_0}{P_1+1}\right].
\]
This follows by differentiating $\xi^{P_1}\exp(\I m\phi(r\xi))\log^l\xi$ once and then differentiating $\xi^2$ times its derivative. For variable coefficient errors of positive power in this primitive one integrates the absolute majorant directly. The power-zero coefficients are constant in the radius. The total second-integration cost after scaling by $C_0/\sqrt r$ is below $.005$ before the factor $3/2$.

\smallskip
\noindent{\it Norm calculation.}
In a square of a polynomial the integral for equal angular modes with powers $p,q$ and total log degree $l$ is $(-1)^l l!/(p+q-1)^{l+1}$. For distinct modes $m,n$ it is bounded in absolute value by
\[\frac{2.2r}{b|m-n|}\frac{l!}{(p+q)^l}.\]
Indeed integrate by parts with the full phase, and use the two derivative bounds on $\phi$ in the derivative of $(1-(s/b)\dot\phi)^{-1}$. The remaining variation of $\xi^{p+q}\log^l\xi$ and its endpoint are bounded by $2l!/(p+q)^l$. Only coefficient midpoints are used in this square. All radii, small terms and high powers separated by the code cost their absolute bounds times $w(p,l)$. The values below include the factor $C_0/\sqrt r$.
\[
	\begin{array}{l|ccc}
		&\K&\Re(V\RR)&\RR\\\hline
		\text{finite algebra with charged radii}&4.71&4.40&6.53\\
		\text{including contours, tails and primitive}&4.92&5.05&7.16
	\end{array}
\]
One uses $|V|\le1.025$ in the second column. This proves Proposition~\ref{W.model}.

\medskip
\noindent{\it Comparison with the exact curve.}
We continue to use $X=b/s$ and denote the reference curve by $X_{\rm ref}$. Set
\[
	\eta=(W_*-W)/s,\quad \gamma=g_*-g,\quad
	\lambda_0=\log(\sigma/s),\quad
	\rho=\frac{s\eta_s-u\eta_u}{D_{su}} .
\]
The following are upper bounds in $\HH_\delta$ in the same order as the entries above the line.
\begin{equation}\label{W.data}
	\begin{array}{c|ccccc}
		&\eta&m&\lambda_0&V_*-V&\gamma\\\hline
		\text{bound}&N=.000075&M=.00030&L=.00010&B_v=.00034&E_g=.00013
	\end{array}
\end{equation}
We give details of the conversion from \cite{SWZexist}. Write $d_0=4\delta/5$, $l=.35d_0$, $v=X_{\rm ref}'$, $S=Y'/v-1$. Use \cite[(2.19), (2.29)-(2.31), (2.37)]{SWZexist} and \eqref{N.geo}, in particular
\begin{align}
	|S|&\le35\cdot10^{-6},& |G'-1|&\le46.01\cdot10^{-6},&
	|G/s-1|&\le2.71\cdot10^{-6},\nonumber\\
	\|s\lambda S'\|_2&\le1.4\cdot10^{-7},&
	\|s\lambda G''\|_2&\le1.32\cdot10^{-7},&
	\lambda&=s^2/(2.9+s^2).
\end{align}
The omitted rows of $X_{\rm ref}$ including \cite[(3.4)]{SWZexist} cost at most
$(2.13,5.70)10^{-7}(s/\delta)^{2.56}$ in $(F,V)$. For the second sum multiply each position bound by $p_j\delta/b+|m_j|(1+.08\delta/b)$. For the seventh harmonic use the power $\sqrt{48}-1$ in the proof of \cite[(3.4)]{SWZexist}. The weighted norm of $(s/\delta)^{2.56}$ is below $(4\delta)^{-1/2}$.

With $a_0\oplus b_0=(a_0^2+b_0^2)^{1/2}$ and $R_j=(1/j-1/\delta)^{1/2}$, the bounds in units of $10^{-6}$ before rounding are at most
\begin{align}
	10^6\|\eta\|_{\HH_\delta}
	&\le (1.01\cdot4.7/\sqrt{d_0})\oplus(4.5R_{d_0})+.23/\sqrt{4\delta},\nonumber\\
	10^6\|m\|_{\HH_\delta}
	&\le (1.48\cdot3.6/\sqrt{d_0})\oplus(.501/l+1.47R_l),\nonumber\\
	10^6\|\lambda_0\|_{\HH_\delta}
	&\le (.668\cdot1.48\cdot3.6/\sqrt{d_0})\oplus(4.2R_l),\nonumber\\
	10^6\|V_*-V\|_{\HH_\delta}
	&\le (1.03\cdot16.7/\sqrt{d_0})\oplus(38R_{d_0})+.60/\sqrt{4\delta}.
\end{align}
The first and fourth lines use the bracket in \cite[(2.37)]{SWZexist} up to $d_0$. Beyond $d_0$ use $|Y-X_{\rm ref}|\le4\cdot10^{-9}$, $|c-X_{\rm ref}(0+)|\le8.2\cdot10^{-10}$ and $|\ell|\le7.31\cdot10^{-7}$. The middle lines use the calculation of \eqref{N.geo} up to $l$, where the cutoff in \cite[(2.18)]{SWZexist} is one, followed by $\|G'-1\|_2\le5.01\cdot10^{-7}$ and the pointwise bounds. Finally $|\gamma|\le.71(|\lambda_0|+|\eta|)$ by differentiation of the test.

We shall also use
\begin{align}
	|V_*-V|&\le .00004,\quad |V_*|\le1.03,\quad
	|m|\le .000048,\quad |\rho|\le .00009,\nonumber\\
	|\rho|+|m_u|&\le .0004(s/\delta)^{3/8}\qquad (1/2\le u/s\le2). \label{W.ch}
\end{align}
To see the chord estimates, compare $W$ with the polar variable $w=sE_s$ via the map $\Phi(w)=wP(|w|,w/|w|)$. The absolute coefficient sums give
\[\|D\Phi-I\|\le.03,\qquad |w|\|D^2\Phi\|\le.11.\]
Indeed the entries for a term of homogeneity $p$ and mode $m_j$ are bounded, after removal of its normalized size, by $p,|m_j|$ and by $p(p-1),(p-1)|m_j|,|p-m_j^2|$ in the orthonormal polar frame. For the rows beyond the first twenty-four the differential bound is below $1.2\cdot10^{-6}(\max(s,u)/\delta)^{2.56}$ on the disk with this radius. For the last harmonic use its derivative when $|b/u-b/s|<.025$. Otherwise, with $j=\max(s,u)$, $|s-u|\ge .008j^2$, and the position bound divided by $.97|s-u|$ is below $2\cdot10^{-8}(j/\delta)^4$. Now apply the relative chord estimate $74\cdot10^{-6}$ from \cite[(2.30)]{SWZexist} and include the factor $1/h$. When both endpoints are below $l$, apply \cite[(2.19), (2.31)]{SWZexist} instead, with $\iota(j)=(j/d_0)^{3/8}$, and use the estimate for $a(u)'$ of \cite{SWZexist} there. Otherwise $s\ge l/2$ for comparable radii and the uniform bounds suffice.

\smallskip
\noindent{\it Bounds between turns.}
Use the set $\Omega$ of pairs with $0<s,u<\delta$, $1/2\le u/s\le2$ and $|b/u-b/s|\ge .025$. All estimates below restrict targets to $s<r$ when a row bound uses this restriction. For $k=0,1$ write
\[K_k(s,u)=\frac{\overline{D_{su}}^{\,k}}{D_{su}^{2+k}},\qquad t=u/s .\]
We will use three estimates.
\begin{align}
	\int_{\Omega_s}\frac{\dd u}{|D_{su}|}&\le8,\qquad
	\int_{\Omega_s}\frac{s\dd u}{|D_{su}|^2}
	\le20(1+\log(1/s)),\label{W.abs}\\
	\left|s\int_{\Omega_s}K_k(s,u)\dd u\right|&\le45,\qquad s<r,\label{W.signed}\\
	\left\|s\int_{\Omega_s}t^j K_k(s,u)f(u)\dd u\right\|_{\HH_r}
	&\le50\|f\|_{\HH_\delta},\qquad j,k\in\{0,1\}.\label{W.beurling}
\end{align}

For \eqref{W.abs} let $\omega\in[-\pi,\pi]$ be the angle difference modulo $2\pi$. By the differential bound on $\Phi$,
\[|D_{su}|/s\ge .96\sqrt{(1-t)^2+2\omega^2/\pi^2}.\]
On the zeroth turn, outside the deletion, the first integral costs at most $.07$ by integrating $2.33/|\omega|$ with $\dd t/\dd|\omega|$ in absolute value bounded by $1.02s/b$. On each other turn extend the interval in $t$ to the full turn centered at $2n\pi$. The extensions lie in $[.49,2.04]$. Indeed $b/u\ge414$ before extension, and the variation of the slow phase over the extension is below $.002$. The ratio of extreme values of $|\dd t/\dd\omega|$ on a full turn is below $1.04$ by $|\dot\phi|\le.08$, and the ratio of extreme values of $|1-t|$ is below $3.2$ by the angular distances $(2|n|\pm1)\pi$ and $|1-t|=u|b/u-b/s|/b$. Average $\min(1.06/|1-t|,2.33/|\omega|)$ on the full turn, using the smallest $|1-t|$ there. This bounds the sum by
\[
	.07+1.04\frac{2.33}{\pi}
	\sum_{z=.51,1.04}z(2+\log(24/z))<7 .
\]
For the second integral fix a nonzero turn. Let $u_-,u_+$ be the extreme values of $u$ on its intersection with the interval under consideration. We have $u_+/u_-<1.017$ since $b/u\ge414$ and $|\dot\phi|\le.08$. Also
\[
	|1-t|\ge A_n:=u_-(2|n|-1)\pi/2.91,\qquad
	|\dd t/\dd\omega|\le1.01tu/b .
\]
Hence the contribution of this turn is at most
\[
	\frac{2.02u_+}{.96^2 b}\int_{\mathbb R}
	\frac{\dd\omega}{A_n^2+2\omega^2/\pi^2}
	=\frac{2.02\pi^2 u_+}{.96^2 b\sqrt2 A_n}
	<\frac{5.2}{2|n|-1}.
\]
On the zeroth turn $|\omega|>.024$ off the deletion. Integrating $\pi^2/(2\cdot.96^2\omega^2)$ with the preceding bound $1.02s/b$ for the Jacobian gives less than $2$. Since $|n|\le2/s$, the sum is bounded by $2+10.4(1+\tfrac12\log(4/s))<20(1+\log(1/s))$. This proves \eqref{W.abs}. Exchanging $s,u$ gives the same estimates with the weight at the other endpoint. For a column with the original numerator $s$ one can also use $s\le2u$.

For \eqref{W.signed} deform the two portions in $y=b/u$ to height $\pm .7$ as in the averaging argument in Lemma~\ref{W.av}, without frequency averaging. For the conjugate chord continue by inverting the angular exponential. Write $Z=D_{su}/s$ and denote the continued conjugate by $Z^\#$. On the upper line with $x\ge X$, $|Z|\ge .47$ and $|Z^\#|\le1.006+2.1X/x$. On the lower line $|Z|\ge .93X/x$, $|Z^\#|\le 2.1$ for $x\le X$. The horizontal integrals with measure $X|\dd y|/|y|^2$ cost at most
\[\tfrac12\frac{3.106}{.47^3}+\frac{2.1}{.93^3}<18.\]
On the two far verticals $X/x=.5$ or $1.749<X/x\le2$. There $|Z|\ge.45$ and $|Z^\#|\le3.2$, by the sign of the displacement. On the two near verticals set $z=\pm .025+\I v$. Then $|Z|\ge .52|z|$ and $|Z^\#|\le1.7|z|$ by the logarithmic comparison at $X$ and the exponential series (use $|z|\le.701$). Their joint cost is bounded by
$2.01\cdot1.7\pi/(2\cdot .025\cdot .52^3 X)$.
Together the bounds imply \eqref{W.signed}.

For \eqref{W.beurling} use \cite[Lemma 7.2]{SWZexist} first on ordinary $L^2$ with the kernel $\sqrt{su}\,K_0$. Restrict its proof to $(0,\delta)$ inside $(0,.025)$, which only reduces the packing and Schur bounds in that proof. The curve $aW$ differs from the reference up to translation by a relative chord error below $10^{-5}$. The norm with the deletion of \cite{SWZexist} is therefore at most $34a^2$. For $K_1$ apply the same estimate to $a(W+\lambda\bar W)$ on $|\lambda|=1/3$, now with relative error below $.334$. Cauchy's estimate at zero and differentiation of the inverse square give the bound
\[\tfrac32\cdot38 a^2/(1-.334)^2<7.1 .\]
Removing $t\notin[1/2,2]$ costs at most $3$ by Schur's test with weight $s^{-1/2}$ and the bound $.97|s-u|$ for the chord. The deleted interval in \cite{SWZexist} is $|(s-2.9/s)-(u-2.9/u)|<.16$. Changing it to the present one costs less than $.5$, by integrating $1.1(s/b)|b/u-b/s|^{-2}$ on $.025\le |b/u-b/s|<.162$ in the angular variable in either row or column. Finally conjugation from $\HH$ to ordinary $L^2$ inserts $t^{j+1/2}$. Its difference from one is bounded by $2.13|1-t|$, so the additional absolute kernel is at most $3.3/|D_{su}|$. Apply \eqref{W.abs} to finish.

\smallskip
\noindent{\it Error in replacing the curve.}
We give the estimates in \texttt{geom.py} before multiplication by $C_0$.

\smallskip
\noindent{\it Comparable scales away from the deletion.}
In $\Omega$ one has
\begin{align}
	|N_{su}|&\le1.6 |D_{su}|/s,\nonumber\\
	N_{su}&=A(s)D_{su}/s+B(s)\bar D_{su}/s+R_{su},
	\qquad \|A\|_\infty+\|B\|_\infty\le2.4,\quad |R_{su}|\le8|D_{su}/s|^2.\label{W.tay}
\end{align}
For the first estimate use $|\log t|\le |1-t|/\sqrt t$ and the exact chord identity for $w=sE_s$. The change of $F/\bar F=W/\bar W$ is at most $2|D_{su}|/\sqrt{|W_sW_u|}$, or, more sharply, use
\[
	|\arg P_s-\arg P_u|\le
	(.006|\log t|+.016|\omega|)/.992 .
\]
For the circular terms use
\[.69(|1-t|/\sqrt t+2|\sin(\omega/2)|)\le.69\sqrt{2/t}\,|w_s-w_u|/s.\]
The change in $\arg P$ costs less than $.04|D_{su}|/s$ by $|\omega|\le\pi|\sin(\omega/2)|$, and the Gaussian adds less than $.01|D_{su}|/s$. Indeed $.69\sqrt{2/t}/.97+.05\le 1.38/.97+.05<1.6$. Here the angle of $P$ uses its small branch.

For Taylor's formula work first in the $w$ disk. The real differential of the test as a function of $w$ has norm below $1.6/|w|$ and the second differential below $3/|w|^2$. For example the entries of the Hessian of $W/\bar W$ as a function of $W$ in the polar orthonormal frame have absolute bounds $(0,2,4)/|W|^2$. The norm bound is $4/|W|^2$: after rotation to the positive axis the second directional derivative on a unit vector $(x,y)$ has modulus $4|y|/|W|^2$. Polarization gives the same bound on the bilinear norm. Compose with $\Phi$ and use the two differential bounds above. For the logarithm the Hessian norm is $1/|w|^2$, and the Gaussian adds less than $.02/|w|^2$ in the product. Expand along the segment if $|w_s-w_u|\le s/2$, replacing the linear term by $Dg(w_s)D\Phi(w_s)^{-1}$ applied to $D_{su}$. The error is at most $(6+1.6\cdot .11/.97)|w_s-w_u|^2/s^2$. For a longer chord use the first bound in \eqref{W.tay} and $|D_{su}|\ge .485s$. The coefficient of the squared chord is at most $(1.6+1.6/.97)/.485<8$. The norm of a map $z\mapsto A z+B\bar z$ is $|A|+|B|$. For separate supremum bounds note that the test differential in the radial and unit angular directions of the $w$ plane costs at most $.71/s$ and $.72/s$, respectively. Indeed $|uP_u|\le .006$ and $|P_\alpha|\le .016$. Each complex derivative after composition with $D\Phi^{-1}$ therefore costs at most $\sqrt{.71^2+.72^2}/(.97s)$.

Expand the numerator in the difference of the two $U$ integrals after putting them over $D_{su}^2$:
\[
	\frac{(1+m_u)(N_{su}+\gamma_s-\gamma_u)}{(1+\rho)^2}-N_{su}
	=\gamma_s-\gamma_u+m_u N_{su}-2\rho N_{su}+\mathcal B .
\]
By \eqref{W.ch} and the geometric series,
\[
	|\mathcal B|\le .002(s/\delta)^{3/8}
	\left(|\gamma_s|+|\gamma_u|+2.1(|\eta_s|+t|\eta_u|)\right).
\]
Indeed the coefficient of $\gamma_s-\gamma_u$ left in the remainder is at most $2.001(|m_u|+|\rho|)$ and the other cost is at most $3.001(|m_u|+|\rho|)|\rho|\,|N_{su}|$. Apply $|\rho|\,|N_{su}|\le1.6(|\eta_s|+t|\eta_u|)$ and \eqref{W.ch}. The second estimate of \eqref{W.abs} bounds the resulting norm by $.005$. Indeed $(s/\delta)^{3/8}(1+\log(1/s))\le6$. In a column one can exchange the variables at a cost $2^{3/8}$ for the power. Conjugation to unweighted $L^2$ costs a further factor $t$ on a source. Even using $4\cdot120$ as the row and column bound before these source factors gives $.002\cdot480(3E_g+2.1\cdot5N)<.005$.

Apply \eqref{W.signed} and \eqref{W.beurling} to the $\gamma$ terms. Apply the first bound of \eqref{W.abs} to the measure error. For $-2\rho N_{su}$ apply \eqref{W.tay}. The two linear terms require $K_0,K_1$ with either a target factor $\eta_s$ or a source factor $t\eta_u$. The Taylor remainder leaves the absolute kernel $1/|D_{su}|$. This gives the first of the following bounds, in which the factors $3,5$ allow for $1+t$ and $1+t^2$ after conjugation:
\begin{align}
	U_{\rm cmp}&=(45+50)E_g+2.1\cdot16M
	+2\{2.4(45+50)N+8\cdot8\cdot5N\}+.005,\nonumber\\
	T_{\rm cmp}&=2.2\{8(3E_g+2.1\cdot5N)
	+2.2\cdot1.5(1.42M+2.6 N)\}.
\end{align}
For the second bound, the multiplier $(1+m_u)W_{*,s}/(W_{*,u}(1+\rho))$ has modulus below $2.2$. Its variation due to the chord is bounded by $2.2|\rho|$. In the other factors the variation is at most $2.2(|m_u|+1.03(|\eta_s|+|\eta_u|))$. Use \eqref{W.tay}, then $\int_{1/2}^2\sqrt t\dd t<1.66$ for a source and $1.5$ for a target. The two scalar comparisons for the terms without an inverse chord, after dropping a common factor $2.2$, are
\[
	1.6\cdot1.66<2.2\cdot1.5\cdot1.42,\qquad
	1.6\cdot1.03(1.5+1.66)<2.2\cdot1.5\cdot2.6.
\]
The measure term in $U_{\rm cmp}$ uses $1.6<2.1$.

\smallskip
\noindent{\it Separated scales.}
Extend the errors by zero. Dilation $s\mapsto st$ costs at most $\sqrt t$ in $\HH$, and $|N_{su}|,|N_{*,su}|\le .70(1+|\log t|)$. The latter follows by separating the logarithm, the change of angle and the Gaussian. Write $a_p^l,c_p^l$ for the integrals of $t^p(1+|\log t|)^l$ on $(0,1/2)$ and $(2,\infty)$ respectively, $l=0,1$. Put
\[
	D_0(p,q;z)= (a_p^0+a_{p+.5}^0)E_g
	+.70\{Ma_{p+.5}^1+zN(a_p^1+a_q^1)\}.
\]
The four bounds for the separated integrals are
\begin{align}
	U_{\rm lo}&=4.5D_0(0,1.5;4.3),\nonumber\\
	U_{\rm hi}&=4.5\{(c_{-2}^0+c_{-1.5}^0)E_g+
	.70(Mc_{-1.5}^1+4.3N(c_{-3}^1+c_{-1.5}^1))\},\nonumber\\
	T_{\rm lo}&=2.2D_0(0,1.5;2.2)+.03 E_g+
	1.03\{E_g a_{-.5}^0+.70(M+1.03N)a_{-.5}^1\},\nonumber\\
	T_{\rm hi}&=2.3\{(c_{-2}^0+c_{-1.5}^0)E_g+
	.70(Mc_{-1.5}^1+3.4N(c_{-2}^1+c_{-1.5}^1))\}.
\end{align}
Indeed $|D_{su}|,|D_{*,su}|\ge .48s\max(1,t)$, and the change of inverse square relative to the model is at most $2.001|\rho|$. For $T_{\rm hi}$ include also the two changes of the quotient $W_s/W_u$. For $T_{\rm lo}$ split the kernel into $1/D_{su}+1/W_u$. Only the coefficient of $\gamma_s$ in the second term needs a signed integral. Use the unperturbed kernel for this term,
\[
	\left|\int_0^{s/2}\frac{\dd u}{W_u}\right|
	\le 2.1\frac{s/2}{b}
	+\frac{.008}{.992\cdot .73}(s/(2\delta))^{.73}<.03 .
\]
The circular part follows by one integration by parts using $b/u$, with the logarithmic derivative of $\phi$ bounded by $.08$. The other terms of this kernel carry source errors and have integrable majorants by dilation.

\smallskip
\noindent{\it Local principal value.}
Use $v=b/u-X$, $|v|<q_0=.025$. The interval is complete since $s<r$. Estimate each curve separately. For the exact curve write $D(v)=(W_{*,s}-W_{*,u})/s$, $n(v)=g_{*,s}-g_{*,u}$,
\[
	\omega(v)=|S(u)-S(s)|+|m_u-m_s|,\qquad
	\omega_1(v)=\int_0^1\omega(\lambda v)\dd\lambda.
\]
For the analytic curve take $\omega=0$. We have
\begin{align}
	.96\le |D'(v)|&\le1.04,\quad |n'(v)|\le .75,\nonumber\\
	|D'(v)-D'(0)|&\le1.3|v|+2\omega(v),\qquad
	|n'(v)-n'(0)|\le2.8|v|+4\omega(v).
\end{align}
Indeed $D'(v)=t V_{*,u}$, $V_*=(1+S)uX_{\rm ref}'/(hab)$. Use \eqref{N.geo}, $u^2|X_{\rm ref}''/X_{\rm ref}'|\le1.081 b$ and $|t-1|\le1.01|v|/X$. For the model the same estimates follow by differentiating the finite series directly. In $n'$ differentiate the entire map $z\mapsto z/\bar z$ with $z=W_{*,u}/s$. Here $|z|>.99$. Its first and second differential norms are at most $2/.99$ and $4/.99^2$. Hence the phase part costs at most
\[
	.345\left\{2(1.3|v|+2\omega(v))/.99+
	4\cdot1.04^2 |v|/.99^2\right\}
	< 2.45|v|+1.4\omega(v)
\]
when $v\ne0$. The logarithm of the circulation has derivative $-(1+m_u)u^2/(b\sigma(u))$ and the Gaussian adds less than $.01(|v|+\omega(v))$ to the variation. In particular $|D(v)/v|\ge .94$.

In $X^{-1} t^2(1+m_u)n(v)/D(v)^2$ subtract its leading odd multiple of $1/v$. The absolute remainder is at most
\[\frac1X\left(6+20\frac{\omega(v)+\omega_1(v)}{|v|}\right).\]
This follows by averaging the last derivative bounds on the segment, using $|D(v)/v-D'(0)|\le .65|v|+2\omega_1(v)$. For $T$ the integrand is bounded by $1.6/X$ directly.

The weighted derivative hypothesis requires an interpolation here. For $f=S-\ell$ or $m$ let $\Delta_v f=f(b/(X+v))-f(b/X)$. Translation preserves $\dd X=b\dd s/s^2$. In the target interval
\[
	\|\Delta_v f\|_{\HH_r}\le2\|f\|_{\HH_\delta},\qquad
	\|X^{-2}\Delta_v f\|_{\HH_r}
	\le 1.001|v|\frac{2.9+\delta^2}{b^3}\|s\lambda f'\|_2 .
\]
The second follows from $\partial_X f=-s^2 f'/b$ and $|v|\le .025$. The two unweighted bounds on $\|f\|_{\HH_\delta}$ are $.00034,.00030$ from \eqref{W.data} and \cite[(2.37)]{SWZexist}. Indeed for $S-\ell$ the bound in units of $10^{-6}$ is
$(16.7/\sqrt{d_0})\oplus(36R_{d_0})<340$.
By Cauchy-Schwarz,
$\|\omega(v)/X\|_{\HH_r}\le .000014\sqrt{|v|}$. The same holds for $\omega_1$. Integrating yields local costs below $.16\sqrt r/b$ and $.8\sqrt r/b+.0005$ for $T,U$ respectively, including both curves.

\smallskip
\noindent{\it Other terms.}
For the terms outside $T,U$ in \eqref{W.K} and \eqref{W.R} allow $.006$ in each norm. Here are details. The uniform bounds for both tests are $|sg|/b\le .018$, $s^2|g'|/b\le .75$. By direct differentiation,
\[\|s^2(g_*'-g')/b\|_{\HH_\delta}\le2(B_v+2N)+.01(M+L).\]
Use $|F_*|,|F|\ge.99$ and the derivative of the quotient as above. The additional transport multiplier changes the norm by at most $.76(M+L)$. For the primitive integrate $(\bar W_*'-\bar W')g_*$ by parts, and apply
$\|\int_0^s f(u)\dd u/u\|_{\HH_r}\le2\|f\|_{\HH_r}$.
The primitive change before the coefficient $3/2$ thus costs at most $.018N+1.5N+2.06E_g$. The first term of \eqref{W.K} costs at most $.018N+1.01r E_g/b$. The boundary at zero vanishes since $s\log s\to0$. Finally the coefficient sums and the sums weighted by degree are bounded by $(28,17)$ for $A$ and $(960,84)$ for $H$. Both arguments have modulus below one after division by $r_c$. Hence the $U_f$ change costs at most
\[a^2(28r E_g+1.01(17\cdot .018 b+84r)N)\]
and for $K_f$ multiply this by $1.01$ and add $a^2(28\cdot .018 b+960r)N$. The stated allowances follow.

\begin{proof}[Conclusion of Proposition \ref{W.geo}]
	Summing the rows with the above constants gives
	\[
		\begin{array}{l|rr}
			&\K&\RR\\\hline
			\text{comparable off the local interval}&.02524&.10964\\
			\text{separated below}&.00247&.00248\\
			\text{separated above}&.00580&.01164\\
			\text{local}&.00349&.01792\\
			\text{other terms}&.006&.006
		\end{array}
	\]
	Multiply the first sum by $C_0$ and the second by $1.03 C_0$, adding $.00004\cdot7.2$ to the second by Proposition~\ref{W.model}. The resulting bounds are below $.79$ and $2.65$ as claimed.
\end{proof}

\endgroup

\begingroup
\renewcommand{\dd}{\,\mathrm d}
\renewcommand{\pv}{\operatorname{p.v.}}
\renewcommand{\G}{\mathcal G}
\renewcommand{\K}{\mathcal K}
\newcommand{\HH}{\mathcal H}
\renewcommand{\RR}{\mathcal R}
\newcommand{\I}{\mathrm i}
\renewcommand{\eps}{\varepsilon}
\newcommand{\av}[1]{\left\langle #1\right\rangle}
\newcommand{\E}{\mathcal E}
\newcommand{\A}{\mathcal A}
\renewcommand{\CC}{\mathcal C}
\renewcommand{\F}{\mathcal F}
\renewcommand{\norm}[1]{\left\|#1\right\|_\star}

\medskip
\pdfbookmark[3]{The correction at infinity}{sec.R}
\noindent{\it The correction at infinity.}
Put $R=96$, $V(s)=Y'(s)/t(s)$, $v=X'$ and $Y_s=Y(s)$. Let $p$ be the polynomial density $p_c$ of Proposition~\ref{T.point}, extended by zero, and let $h_c=-\int_0^\infty p(s)\dd s$. To estimate the error at infinity, write $b_1=1-\I$ and
\begin{align}
	L(z)&=\sum_{\nu=3/2,1/2,-1/2,-3/2} c_\nu z^\nu,\quad
	(c_\nu)_\nu=(b_1,3\I\bar b_1/4,-3b_1/32,\I\bar b_1/128),\\
	U(s)&=\Theta((s-.5)/1.5)L(s)+\Theta((s-2)/2)(L(Y_s)-L(s)),\\
	w(s)&=\int_0^s p(u)\dd u+U(s),\qquad \widehat H(G(s))=h_c+V(s)w(s).
\end{align}
All powers use the right half-plane. Extend the trial oddly. Define $K(z,y)=(z-y)^{-1}+(z+y)^{-1}$. By the identity \cite[(4.8)]{SWZexist} with $\mathcal R=0$, $F=(A_{1/2}\widehat H)\circ G$ on the exact curve satisfies
\begin{align}
	F(s)={}&\tfrac32\bar h_c+\frac{h_c}{\pi\I}
	\int_0^\infty\frac{t(u)\dd u}{(Y_s+Y_u)^2}
	+\bar V\left(\tfrac32\bar w-\frac Gt\bar w'\right)
	+\frac Gt\bar V'(w-\bar w)\nonumber\\
	&+\frac1{2\pi\I}\pv\int_0^\infty K(Y_s,Y_u)(p(u)+U'(u))\dd u .
	\label{R.F}
\end{align}
Below $\E_s(f)$ means $\E(f\circ G^{-1})$ in \eqref{T.pr}, with the same weights and four rational moments. Define
\begin{equation}
	E_m=\E_s(\mathbf1_{[.002,R]}F),\quad E_{\rm out}=\E_s(\mathbf1_{[.002,\infty)}F),
	\quad \norm f=\|s^{3/2}f\|_{L^2(R,\infty)} .
\end{equation}
Thus the primitive defining $E_m$ starts at $.002$. The source integrals in \eqref{R.F} are not truncated.

\begin{theorem}\label{R.main}
	Assume the profile bounds of \cite{SWZexist} and the data in Proposition~\ref{T.point}. Then $E_{\rm out}>.046$. There is an explicit odd trial $\widehat H_1$ with $\widehat H_1(G(s))=\widehat H(G(s))$ for $s\le8$ such that
	\begin{equation}
		\E_s\big((A_{1/2}\widehat H_1)\circ G-\mathbf1_{s\le R}F\big)<.004 .
	\end{equation}
\end{theorem}

\medskip
\noindent{\it A weighted estimate for the exterior tangent.}

\begin{lemma}\label{R.high}
	On the exact profile of \cite{SWZexist},
	\begin{equation}
		\|s^4(V'-v')\|_{2,s\ge7}<7\cdot10^{-6},\qquad
		\|s^3(V-v)\|_{2,s\ge7}\le2\cdot10^{-6}.
	\end{equation}
\end{lemma}

\begin{proof}
	On $s\ge4$ use \cite[(5.64), (6.162)-(6.163)]{SWZexist} and the bounds following (5.64) to obtain
	\begin{align}
		&|X-s|\le .001s^{-3},\qquad |v-1|\le .003s^{-4},\qquad
		\|s^4v'\|_2\le .005752,\nonumber\\
		&|Y-X|\le4\cdot10^{-9},\qquad
		|S|,\ |t-1|\le1.8\cdot10^{-9},\quad
		\|s(V'-v')\|_2\le1.74\cdot10^{-7},\quad S=Y'/v-1 .
		\label{R.inputs}
	\end{align}
	For example $t-1$ has squared supremum at most $2(2.31\cdot10^{-10})(7.2\cdot10^{-8})/(16\lambda(4))$, $\lambda(s)=s^2/(2.9+s^2)$. For $S$ use $S'=(Y''-X'')/v-Sv'/v$ with $\|s\lambda S'\|_2\le8\cdot10^{-8}$ as in the proof of Lemma~\ref{H.main}. Differentiate $Y'/t$ to obtain the last bound. Also $|G-s|\le 2.31\cdot10^{-10}/\sqrt s$ by integration from infinity. The exterior expansion is used only to start with a finite norm, without assuming the small constant to be proved. The norm $A=\|s^4(V'-v')\|_{2,s\ge7}$ is finite a priori by \cite[Lemma 8.3]{SWZexist} and $V'=t Z''(G)$.

	For $P=X,Y$ define $\mathcal C_P f(s)=\pv\int_{|u|\ge4}f(u)/(P_s-P_u)\dd u$ for $|s|\ge4$, with odd position extension. We use
	\begin{equation}
		\|\mathcal C_P\|_{2\to2}<3.144,\qquad
		\|\mathcal C_Y-\mathcal C_X\|_{2\to2}<.001 .
		\label{R.cauchy}
	\end{equation}
	Indeed on $|u-s|<1$ subtract $1/(P'_s(s-u))$. The remainder is bounded by $1.001\|P''\|_{2,(4,\infty)}|u-s|^{-1/2}$ on either arm, with $\|P''\|_2<2.3\cdot10^{-5}$. On $|u-s|\ge1$ subtract $1/(s-u)$, leaving at most $3.2\cdot10^{-5}|s-u|^{-2}$. The local multiple of the truncated flat transform differs from one by at most $1.2\cdot10^{-5}$. The full flat transform has norm $\pi$, and the near transform has norm at most $4$ by its sine-integral multiplier. Schur's test gives \eqref{R.cauchy}. For even or odd input we can use the same bounds between positive-arm norms.

	Put $z=Y_s$, $D=1/V$, $M_Y=z^3\operatorname{f.p.}\int_{\mathbb R}t(u)/(z-Y_u)^2\dd u$, where the finite part is the negative derivative in $z$ of the Cauchy integral along the curve. Differentiation of the profile equation gives
	\[
		G\overline{V'}=\frac{Y'}{2\pi\I z^3}M_Y,\qquad
		s\bar v'=\frac v{2\pi\I X_s^3}M_X-\mathcal R_X'.
	\]
	Here the second identity uses $t=1$, $G=s$ in $M_X$, and $\mathcal R_X$ is \cite[(2.3)]{SWZexist}. By \cite[Section 3, after (3.133)]{SWZexist} $s^4|\mathcal R_X'|<6.54\cdot10^{-13}$ for $s\ge7$.

	Use the identity $z^3/(z-y)^2=z+2y+3y^2/(z-y)+y^3/(z-y)^2$. Integration by parts on both exterior arms gives
	\begin{align}
		M_Y={}&\int_{-4}^4 t(u)\Psi(z,Y_u)\dd u
		-D(4)Y_4^3 K(z,Y_4)-\mathcal C_Y(Y^3D')(s),\label{R.M}\\
		&\hspace{12mm}\Psi(z,y)=z^3/(z-y)^2-z-2y.\nonumber
	\end{align}
	Indeed the derivative of $Y_u^3$ cancels the first-order kernel. The two upper boundary terms at $\pm L_0$ sum to $-2L_0 z+o(1)$ by the Laurent expansion, cancelling $2G(L_0)z$. The $2Y_u$ term integrates to zero. The calculation can also be made in distributions by differentiating the Cauchy integral and integrating by parts with a smooth deletion. The reference formula is identical. Formula \eqref{R.M} keeps the decay gained by removing the zeroth and first moments.

	For completeness, these are the costs in ordinary $L^2(7,\infty)$ for the difference in \eqref{R.M}. On the compact source $|Y_u|,|X_u|\le4.11$ and below $\delta$ both are at most $.25$. For $|y/z|<.59$ use
	\[
		|\Psi|\le12|y|^2/s,\qquad
		|\Psi_y|\le47|y|/s,\qquad |\Psi_z|\le38|y|^2/s^2 .
	\]
	Use $|t-1|<4.7\cdot10^{-5}$ below $\delta$ and $\|u(t-1)\|_2\le1.41\cdot10^{-9}$ on the whole arm. This costs less than $6.3\cdot10^{-6}$ by
	\[
		\frac2{\sqrt7}\left[12\left(.007\cdot4.7\cdot10^{-5}\cdot .25^2+
		\frac{4.11^2\cdot1.41\cdot10^{-9}}{\sqrt{.007}}\right)
		+16\cdot10^{-9}(47\cdot4.11+38\cdot4.11^2/7)\right].
	\]
	Here $\delta$ differs from $.007$ by less than $10^{-18}$, absorbed in the upward rounding. At the boundary use $s/|z\pm Y_4|\le2.4$, $s/|z\pm Y_4|^2\le .84$, $|D(4)-1/v(4)|<4\cdot10^{-9}$ and $|Y_4|\le4.01$. The cost is below $1.2\cdot10^{-6}$.

	For the final term $ \|X^3(1/v)'\|_{2,s\ge4}<.0015$. The change in operator thus costs at most $1.5\cdot10^{-6}$. In the input, changing the coefficient $Y^3/V^2$ in front of $v'$ costs at most $10^{-10}$ by \eqref{R.inputs}. The remaining difference costs $1.0001(49\cdot1.74\cdot10^{-7}+A/7)$ by splitting at $7$. Multiply both input errors by $3.144$. The relative change of $s^4 Y'/(G Y^3)$ from $s^3v/X^3$ is below $10^{-8}$, and both have modulus below $1.001$. In the differentiated reference equation the residual occurs with the weight $s^3$. Thus $\|s^3\mathcal R_X'\|_{2,s\ge7}\le6.54\cdot10^{-13}/\sqrt7$. Together with $10^{-8}\|s^4v'\|_2$ this costs less than $2\cdot10^{-10}$. It follows that
	\[
		A\le2\cdot10^{-10}+\frac{1.001}{2\pi}
		\left\{9\cdot10^{-6}+3.144\left(1.0001(49\cdot1.74\cdot10^{-7}+A/7)+10^{-10}\right)\right\}.
	\]
	The right hand side is strictly below $7\cdot10^{-6}$ at that value of $A$, and the slope is below one. For any $\sigma>-1/2$ the estimate
	\[
		\left\|s^\sigma \int_s^\infty f(u)\dd u\right\|_{2,(R_1,\infty)}
		\le \frac{2}{2\sigma+1}\|s^{\sigma+1}f\|_{2,(R_1,\infty)}
	\]
	follows by putting $u=sx$ and integrating $x^{-\sigma-3/2}$ over $x\ge1$. Both tangents tend to one. Integration from infinity with $\sigma=3$ yields $\|s^3(V-v)\|_2\le 2A/7$.
\end{proof}

On $s\ge7$ put $\epsilon=Y-X-(G-s)$. Then $\epsilon'=t(V-v)+(t-1)(v-1)$. By another application of Hardy's inequality, $\|s^2\epsilon\|_2<.81\cdot10^{-6}$. We also have
\begin{equation}\label{R.eps}
	\|s^2(|Y-X|+|G-s|)\|_2<2.1\cdot10^{-6}.
\end{equation}
Indeed by \cite[(2.11), (2.18)]{SWZexist} on the exterior $Y-X=v(u_T-a(u_T))$, $G-s=-a(u_T)$ and $|\tau|\le .62$. Consequently $|\epsilon|\ge .999|u_T|$ and $|Y-X|+|G-s|\le2.4|u_T|$.

\medskip
\noindent{\it The contribution of the targets beyond $96$.}

Let $\ell_3$ denote the coefficient of $s^{-3}$ in \cite[(3.5)]{SWZexist}. Put
\begin{align}
	\alpha&=-\frac{3c_{-3/2}}{4\I}
	+6\bar\ell_3\bar b_1+12\bar\ell_3(b_1-\bar b_1),&
	\beta_0&=-.0172+.0154\I .\label{R.ab}
\end{align}

\begin{proposition}\label{R.tail}
	One has
	\[
		|\alpha-(-.005678668+.012243653\I)|<10^{-9},\qquad
		\norm{F-\alpha s^{-5/2}-\beta_0s^{-3}}<.000085 .
	\]
\end{proposition}

\smallskip
\noindent{\it Two moments.}
The following formulas use $z=Y_s$ with $s>R$, and $a=Y_4$. For $\nu=3/2,1/2,-1/2,-3/2$ use the identity
\begin{equation}\label{R.pow}
	\pv\int_{4}^\infty K(z,Y_u)Y_u^{\nu-1}Y_u'\dd u
	=\pi\cot(\pi\nu/2)z^{\nu-1}
	-2\sum_{n\ge0}\frac{a^{\nu+2n}}{(\nu+2n)z^{1+2n}} .
\end{equation}
For $0<\Re\nu<2$ the complete ray integral follows from $\pv\int_0^\infty x^{\nu/2-1}/(1-x)\dd x=\pi\cot(\pi\nu/2)$. Subtract the segment to $a$. The same argument in the right half-plane holds by deformation with the average of the two bypasses at $z$; equivalently use the two boundary values of the primitive in the integration variable. On the exterior $\Re Y_u$ is strictly increasing. The contour can be joined to the ray through $z$ without winding about the origin or $-z$, preserving each bypass. At infinity the connecting arc costs $O(L_0^{\Re\nu-2})$. Analytic continuation in $\nu$ gives the two negative powers.

Write
\begin{align}
	B_{2n}&=\int_0^4 Y_u^{2n}(p+U')(u)\dd u
	-\sum_\nu \frac{\nu c_\nu a^{\nu+2n}}{\nu+2n},\qquad
	J=\int_0^\infty(Y_u-G(u))t(u)\dd u,\\
	\beta&=\frac1{\pi\I}\left(B_2+\int_4^R Y_u^2p(u)\dd u-2h_c J\right).
\end{align}
The term $n=0$ in the regular power series combined with $p$ on its entire support is $-h_c/(\pi\I z)$. It cancels $h_c/(\pi\I z)$ from the opposite arm, by $\int t(u)/(z+G(u))^2\dd u=1/z$.
The finite calculations in \texttt{moment.py} give
\begin{align}
	|\beta-\beta_0|&<.0011,& |B_4|&<.12,&
	\sup_{[4,R]}u^4|p(u)|&<.175,\label{R.mom}\\
	\int_0^4 |Y_u|^6|p+U'|\dd u&<135000,&
	\sum_\nu\frac{|\nu c_\nu|4.01^{\nu+6}}{\nu+6}&<40000 .\nonumber
\end{align}

Here are details of the arithmetic. Use the definition of $p_c$ preceding Proposition~\ref{T.point} for the interpolation of $p$. On the common refinement of its panels, the 750 reference intervals of \cite[Lemma 5.11]{SWZexist} and the lift intervals, write the position model $Y_m$ as a polynomial on $[-1,1]$. Use the constant $C=X(0+)$ up to $\delta$, the position table up to $4$, and $u$ thereafter. Bounds for the position and derivative changes on the middle intervals are
\[
	e_y=\epsilon_{i0}+1.1\cdot10^{-12}+4\cdot10^{-9},\qquad
	e_v=1.000035(\epsilon_{i1}+1.2\cdot10^{-8})+.000035\|Y_m'\|_\infty .
\]
Below $\delta$ use $.25u$ on the support of $p$, and above $4$ use $.001u^{-3}+4\cdot10^{-9}$. The derivative error is needed only on $(2,4)$. For the lift variation there use
\[e_U\le \sup|L'|(e_v+2e_y)+\sup|L''|\,\|Y_m'\|_\infty e_y .\]
The second cutoff and both its occurrences are differentiated in the formula for $U'$. With $M$ bounding $|p+U'_m|$, the error in the integrand with power $n$ is bounded by $nD^{n-1}Me_y+D^ne_U$ where $D$ bounds $|Y_m|+e_y$. Model integrals use 18 Gauss nodes. If the model integrand has bound $M_3$ on the normalized disk of radius three, the error is at most $6h M_3/3^{36}$ on a cell of half-width $h$ by polynomial exactness and the Taylor series. Absolute coefficient sums on the disk bound the polynomials and the cutoff derivatives. The nonintegral powers in the lift are taken on disks in the right half-plane. The position $a$ uses the Laurent value at $4$ enlarged by $4.1\cdot10^{-9}$ in both coordinates, by \cite[proof of (5.64)]{SWZexist}.

For $J$ integrate $Y_m-u$ on $(0,4)$ exactly, allowing $.25\delta^2/2$ below $\delta$. The bounds on $Y-u$ there and on $(\delta,4)$ give
\[
	\int_0^4 |Y_u-u|\dd u<.052,\qquad
	\int_0^4 |Y_u-u|(|Y_u|+u)\dd u<.024 .
\]
Using $|G/u-1|\le2.71\cdot10^{-6}$ and $|t-1|\le46.01\cdot10^{-6}$ on this interval, the cost of replacing $G,t$ is below $.000025$. Above $4$ use $.001u^{-3}$ for $X-u$, \eqref{R.inputs} up to $7$ and \eqref{R.eps} thereafter. This costs less than $.000033$ in $J$. We allow $.0002$ for these two changes. The same bounds give
\begin{equation}\label{R.opp}
	\int_0^\infty |Y_u-G(u)|(|Y_u|+G(u))t(u)\dd u<.03 .
\end{equation}
For the exterior term here the Laurent deviation contributes at most $.00051$, using $|Y|+G\le 2.001u$, and the remainder beyond $7$ costs at most $2.002\cdot .81\cdot10^{-6}/\sqrt7$.

\smallskip
\noindent{\it Quantitative remainder.}
Put $d_q=\norm{s^{-q}}=R^{2-q}/\sqrt{2q-4}$. After extraction of the cotangent terms in \eqref{R.pow} and of $\beta z^{-3}$, the errors of the two source integrals are bounded in the norm $\|\cdot\|_\star$ by
\[.05d_4+.06\sqrt2/R^2+.05d_5+60000d_7 .\]
Indeed, subtract $1/z-2J/z^3$ in the opposite-arm integral. Integrating the derivative of $(z+y)^{-2}$ on each segment from $G$ to $Y$, the error is bounded by $6.01s^{-4}$ times \eqref{R.opp}, before multiplication by $|h_c|/\pi$. Here $\Re Y>0$. For the compact part of the last integral use \eqref{R.mom} with ratio $(4.11/|z|)^2$. For $4<u<R$ the exact remainder after two terms of $K$ uses
\[
	\frac1{\pi}\int_4^R
	\frac{|Y_u|^4 |p(u)|}{|z|^3 |z-Y_u||z+Y_u|}\dd u
	\le .06s^{-4}\log\frac{s}{s-R}
\]
by \eqref{R.inputs}. Its norm is at most $.06\sqrt2/R^2$ by $x=R/s$. Replacing $\beta$ by $\beta_0$ costs at most $.0011d_3$ when the argument is $s$. Replacing $z^{-3}$ by $s^{-3}$ in the $\beta$ term costs less than $10^{-6}$ by $|z-s|\le .001s^{-3}+4\cdot10^{-9}$. The four terms displayed above and $.0011d_3$ sum to less than $2.3\cdot10^{-5}$.

To treat the local terms set
\[
	A(z)=\tfrac32 L(z)-zL'(z),\qquad
	C(z)=\sum_\nu \frac{\nu c_\nu}{2\I}\cot(\pi\nu/2)z^{\nu-1}.
\]
On the positive real axis $\overline{A(s)}+C(s)=-3c_{-3/2}s^{-5/2}/(4\I)$ by the four coefficients. On $s>R$ the local terms in \eqref{R.F} plus $C(z)$ equal
\begin{align}
	&\overline{A(z)}+C(z)+(\bar V-1)\overline{(A(z)-\tfrac32 h_c)}
	+\overline{V(z-GV)L'(z)}
	+\frac Gt\bar V'\big(L(z)-\overline{L(z)}-h_c+\bar h_c\big).
	\label{R.local}
\end{align}
For clarity, the estimates used to extract the coefficient of $s^{-5/2}$ are
\begin{align}
	\|s(z-s)\|_2&<6.5\cdot10^{-7},&
	\|s^3(V-1)\|_2&<.00031,\nonumber\\
	\|s^2(z-GV-4\ell_3 s^{-3})\|_2&<3\cdot10^{-6},&
	\|s^4(V'-12\ell_3 s^{-5})\|_2&<7.1\cdot10^{-6}.
\end{align}
For the first two use \eqref{R.inputs}, \eqref{R.eps} and Lemma~\ref{R.high}. For the third write $z-GV=X-sv+\epsilon-(G-s)(v-1)-G(V-v)$. In the last two estimates the omitted Laurent terms of $X,v,v'$ have bounds $.000030s^{-5},.00015s^{-6},.001s^{-7}$ from \cite[(3.5)]{SWZexist} for $s\ge R$.

The first pair in \eqref{R.local} changes by at most $2|z-s|/\sqrt s$. For the next term use $|A(z)-1.5h_c|\le1.4\sqrt s$. In the third use $|VL'|\le2.3\sqrt s$ and $|VL'-1.5 b_1\sqrt s|\le .55/\sqrt s$. In the last term the factor $(G/(st))(w-\bar w)$ has modulus below $2.9s^{3/2}$. Its difference from $(b_1-\bar b_1)s^{3/2}$ is below $2.4\sqrt s$ by \eqref{R.inputs}, using the decay $|t-1|\le 8\cdot10^{-9}/s$ from the same endpoint integration. Extracting the three contributions in \eqref{R.ab} thus costs at most
\begin{align*}
	&2\cdot6.5\cdot10^{-7}+1.4\cdot .00031/R+
	2.3\cdot3\cdot10^{-6}+.0023d_{3.5}\\
	&\hspace{12mm}{}+2.9\cdot7.1\cdot10^{-6}+.028d_{3.5}
	<5.3\cdot10^{-5}.
\end{align*}
Here $|\ell_3|<.00096$. Adding the previous bounds proves Proposition~\ref{R.tail}.

For arbitrary data $f$ supported on $s\ge4$,
\begin{equation}\label{R.ecomp}
	\E_s(f)\le 41\|s^{3/2} f\|_2 .
\end{equation}
Indeed $J_f=0$, $|H_Y|\le 6s^3$, $|Y'|\le1.001$ and the Euclidean norm of the rational test vector is below $4/s$. Thus the coefficients of the two columns of $L$ divided by $s^{3/2}$ are bounded by $12\pi/.97$ and $2\pi\cdot1.001/(.20\cdot 2.9\cdot4)$. Add $\sqrt{125} M/2$ using $M\le4.01\|s^{-5/2}\|_{2,s\ge4}\|s^{3/2} f\|_2$. Conversely the first column alone gives $E_{\rm out}\ge36\norm F$ since $|H_Y|>5.7s^3$ for $s>R$ and the primitive is zero there. As $\Re(\alpha\bar\beta_0)>0$, Proposition~\ref{R.tail} implies
\begin{equation}
	E_{\rm out}\ge36(.0134/\sqrt R-.000085)>.046 .
\end{equation}

\medskip
\noindent{\it The corrected trial.}

Define a complex tangent coefficient on the positive arm by
\begin{equation}\label{R.psi}
	\psi(s)=
	\begin{cases}
		0,&0<s\le8,\\
		\psi_R(s/R)^{3/2}\min(1,(s-8)/8),&8<s<R,\\
		-\bar\alpha s^{-5/2}/4-\bar\beta_0 s^{-3}/4.5,&s\ge R,
	\end{cases}
	\qquad \psi_R=-\bar\alpha R^{-5/2}/4-\bar\beta_0 R^{-3}/4.5 .
\end{equation}
Set $\widehat H_1(G(s))=\widehat H(G(s))+V(s)\psi(s)$ and extend oddly. The correction is continuous and locally $H^1$. In particular $\psi(8)=0$, the two values at $16$ agree and both values at $R$ equal $\psi_R$. The correction to the actual displacement at the center is zero, even though its nonlocal residual there need not vanish. Its decay and its vanishing near the center preserve the domain of the trial. The breaks in its derivative do not introduce Dirac masses. The power on $16<s<R$ solves the homogeneous scalar transport equation. For $s>R$ one has
\[\tfrac32\bar\psi-s\bar\psi'=-\alpha s^{-5/2}-\beta_0s^{-3}.\]
The factors $4$ and $4.5$ are precisely the transport multipliers at these powers.

\begin{proof}[Proof of Theorem \ref{R.main}]
	It remains to estimate the changes outside this scalar equation. They are
	\[
		(\bar V-1)(\tfrac32\bar\psi-s\bar\psi')+
		\bar V(s-G/t)\bar\psi'+
		(G/t)\bar V'(\psi-\bar\psi)+
		\frac1{2\pi\I}\pv\int_0^\infty K(Y_s,Y_u)\psi'(u)\dd u .
	\]
	Write $D_0=5\cdot10^{-8}$. The sum of the moduli defining $\psi_R$ is below $D_0$. Thus $|\psi|\le D_0(s/R)^{3/2}$ below $R$ and $|\psi|\le D_0(R/s)^{5/2}$ above $R$. The same bounds with multipliers $3.5,3$ hold for $s|\psi'|$ in the respective intervals. On $[16,R]$ the multiplier is $1.5$. Integrating the powers yields
	\[
		\|\psi'\|_2\le2.4D_0/\sqrt R,\quad
		\|s^2\psi'\|_2\le2.4D_0 R^{3/2},\quad
		\|s^{3/2}\psi\|_2\le 1.1D_0R^2 .
	\]
	For the first three error terms, the sum of the norms with multiplier $s^{3/2}$ is below $10^{-7}$. Use $|V-1|\le .003/8^4+4\cdot10^{-9}$ on the support, $|G/(st)-1|\le 3\cdot10^{-9}$, $\|s^4 V'\|_{2,s\ge8}<.006$ and $\sup|\psi|/s^{3/2}\le D_0/R^{3/2}$. The transport cost on $[8,16]$ is bounded separately by $2D_0\,16^{7/2}/(\sqrt7 R^{3/2})<8\cdot10^{-7}$.

	Denote the integral including its prefactor by $I$. Because $\int_0^\infty\psi'=0$, the algebraic identity
	\[Y_s^2 I(s)=\frac1{2\pi\I}\pv\int_0^\infty K(Y_s,Y_u)Y_u^2\psi'(u)\dd u\]
	holds exactly. Apply \eqref{R.cauchy} with even input to both $I$ and $Y^2I$, and use H\"older's inequality with exponents $4,4/3$. This gives
	\[
		\|s^{3/2} I\|_{2,s\ge4}
		\le .502\|\psi'\|_2^{1/4}\|s^2\psi'\|_2^{3/4}
		\le .502\cdot2.4 D_0R<6\cdot10^{-6}.
	\]
	Consequently the $s\ge4$ part of the modified error relative to $\mathbf1_{s\le R}F$ costs less than $41\cdot.000093$ by Proposition~\ref{R.tail} and \eqref{R.ecomp}.

	Below $4$ only $I$ contributes to the change. There $|K(Y_s,Y_u)|\le12/u^2$ for $u\ge8$, so
	\[
		|I(s)|\le\frac{12}{2\pi}D_0
		\left(\frac{7}{\sqrt8 R^{3/2}}+\frac1{R^2}\right)<3\cdot10^{-10}.
	\]
	For $s<4$ use $s|Y'|<5$, $|H_Y|<470$, $\Re Y>.129$ from \cite{SWZexist} and the table check. Thus the primitive $J$ in the definition of \eqref{T.pr} is bounded by $2\pi\cdot5\cdot3\cdot10^{-10}$, and the rational moment vector by $4\cdot 30\cdot1.001\cdot3\cdot10^{-10}$. Substituting in the two weighted columns with $w_1,w_2\ge.041$ gives $\E_s(\mathbf1_{s<4}I)<.0001$. Its pairing with the test in \eqref{N.test} costs less than $10^{-6}$ by integrating $(.69|\log G|+3.62)t$ on $(0,4)$. To see subadditivity, view $\E_s$ as half the sum of $L$ and the Euclidean norm of $(L,\sqrt{128}\,j,\sqrt{125}\,M)$. Each component is nonnegative and subadditive by linearity before taking the norms. This applies also to the prefix in $J$, including the part of that prefix extending outside the support of a piece. These estimates and subadditivity prove the asserted $.004$ bound.
\end{proof}

\endgroup

\begingroup
\renewcommand{\dd}{\,\mathrm d}
\renewcommand{\pv}{\operatorname{p.v.}}
\renewcommand{\G}{\mathcal G}
\renewcommand{\K}{\mathcal K}
\newcommand{\HH}{\mathcal H}
\renewcommand{\RR}{\mathcal R}
\newcommand{\I}{\mathrm i}
\renewcommand{\eps}{\varepsilon}
\newcommand{\av}[1]{\left\langle #1\right\rangle}
\newcommand{\E}{\mathcal E}
\newcommand{\A}{\mathcal A}
\renewcommand{\CC}{\mathcal C}
\renewcommand{\norm}[1]{\left\|#1\right\|}
\newcommand{\obs}{\mathfrak p}

\medskip
\pdfbookmark[3]{The estimate on a compact interval}{sec.C}
\noindent{\it The estimate on a compact interval.}
We return to the unmodified trial in \eqref{R.F}. We write $V=Y'/t$, $v=X'$, $C=X(0+)$, $B=B_X$, $w_p(s)=\int_0^s p(u)\dd u$, $w=w_p+U$ and $h_c=-\int_0^\infty p(u)\dd u$. The function $p$ is given by the eight values on each panel of \texttt{parallel\_0.0025.npz} as above. In particular $F$ is evaluated on the exact curve with all its sources.
Set $F_m=\mathbf1_{[.002,96]}F$. In the definitions of $J,j,M,L$ in \eqref{T.L} and the two preceding formulas we replace $F$ by $F_m$ and write $L_m$ for the resulting $L$. In particular,
\begin{equation}\label{C.E}
	J(s)=\frac{2\pi}s\mathbf1_{s<4}\int_0^s u\Im(Y'F_m)(u)\dd u,\qquad
	E_m=\tfrac12\left(L_m+\sqrt{L_m^2+128j^2+125M^2}\right).
\end{equation}
Only the target is restricted. The primitive is taken over the whole interval $(0,s)$.

\begin{proposition}\label{C.compact}
	Under the profile bounds in \cite{SWZexist} and the trial in Proposition~\ref{T.point}, the finite verification below yields
	\[
		E_m<.0091,\qquad
		\left|\Im\int_0^\infty g(G(s))t(s)F_m(s)\dd s\right|<.00075
	\]
	for the reflected test of \eqref{N.test}.
\end{proposition}

\medskip
\noindent{\it Bounds for the coefficients of the forward equation.}
Let $y=Y-X$, $S=y'/v$, $\lambda=s^2/(2.9+s^2)$. We collect the estimates from \cite[(2.30), (6.162)-(6.163)]{SWZexist}, the proof of Lemma~\ref{H.main}, \eqref{N.geo} and Lemma~\ref{R.high}. The correction proportional to $\ell^2$ in $G$ is included. On the whole arm
\begin{align}
	|y|&\le4.001\cdot10^{-9},\quad |c-C|<8.2\cdot10^{-10},\quad
	(|S|,|t-1|,|G/s-1|)\le10^{-6}(35,46.1,2.71),\nonumber\\
	|y_s\pm y_u|&\le .000074 |X_s\pm X_u|,\quad
	\norm{t-1}_1\le5.11\cdot10^{-7},\nonumber\\
	&
	(\norm{s\lambda y''/v}_2,\norm{s\lambda t'}_2)\le10^{-7}(1.31,1.32).
\end{align}
Use $|S|\le1.51\cdot10^{-5}$ above $\delta$. On $s\ge .0056$ the last two norms on this interval are bounded by $7.2\cdot10^{-8}$ each. The norms of $s S,s(t-1)$ there are at most $2.31\cdot10^{-10}$. Integration from infinity, with $\norm{s\lambda S'}_2\le8\cdot10^{-8}$ there as in the proof of Lemma~\ref{H.main}, gives
\[
	|S|\le\frac{6.2\cdot10^{-9}}{s\sqrt\lambda},\qquad
	|t-1|\le\frac{5.81\cdot10^{-9}}{s\sqrt\lambda},\qquad
	|G-s|\le2.32\cdot10^{-10}/\sqrt s.
\]
On a suffix starting at $s\ge1$ where $|v|<2$, use $|y(s)|\le4.63\cdot10^{-10}/\sqrt s$ by Cauchy-Schwarz. Above $4$ use $2.32\cdot10^{-10}/\sqrt s$ by \cite[(5.64)]{SWZexist}.

On each geometry interval we store polynomials $P,U_m$ in the affine coordinate on $[-1,1]$ and six uniform errors $e_k,f_k$, $0\le k\le2$. They bound the errors of the first three jets of $X$ and of the lift with $P$ in place of $Y$, respectively. For $k=2$ remove the two matching terms of \cite{SWZexist} from the comparison with $X''$. Their signed contribution $\xi$ satisfies $\norm{\xi}_2<1.6\cdot10^{-11}$ and vanishes beyond $6$.
\begin{enumerate}
	\item Up to $\delta$, use 4150 panels nearly uniform in $1/s$. The coefficients in \texttt{native\_rows.json} are the position data of \cite[(3.1)-(3.4)]{SWZexist}. Retain 48 of the 675 rows and all 18 phase corrections. For a row $a s^p e^{\I m\theta}$ the omitted derivative of order $k$ multiplied by $s^{2k-1}$ is bounded by
	\[
		|a|\delta^{p-1}\left(\delta(p+2)+|m|(B+\delta D_1)\right)^k,\qquad
		D_1=\sum |a_j|p_j\delta^{p_j}
	\]
	where $\sum a_j s^{p_j}$ is the phase correction. This follows by differentiation, using $\sum|a_j|p_j|p_j-1|\delta^{p_j}<1$ for the second derivative. Adding \cite[(3.4)]{SWZexist} gives bounds $3.13\cdot10^{-8},2.70\cdot10^{-7},2.55\cdot10^{-6}$.
	\item On $[\delta,4]$ use the 750 position polynomials in \texttt{g1.npz}. The uniform second derivative allowance of \cite[(5.60)]{SWZexist} would be expensive here. The program \texttt{tight.py} takes the common refinement of \cite[proof of Lemma 5.11]{SWZexist} and uses the sum of absolute coefficients of each difference after differentiation and restriction. For the 14752 intersections add the $m_k$ and bump terms of that proof. The Taylor polynomial at the junction has degree 120. The coefficient bound $.24(10^6)^j$ on a distance at most $10^{-7}$ gives an error below $10^{-85}$ even after the two differentiations and the cutoff. The remaining $K_0''$ has norm below $1.523\cdot10^{-11}$ by \cite[(5.62)]{SWZexist}. For example the resulting uniform part of the second derivative error on panels meeting $(3,4)$ is below $6.41\cdot10^{-9}$.
	\item Beyond $4$ use the four Laurent coefficients of \cite[(3.5)]{SWZexist}. The error allowances for the compact extension in \cite[proof of Lemma 5.12]{SWZexist} are $(2\cdot10^{-16},3\cdot10^{-15},8\cdot10^{-15})$. The final matching curvature has norm below $9\cdot10^{-16}$. This accounts for the other part of $\xi$.
\end{enumerate}
The program \texttt{prep.py} takes Taylor polynomials through degree 22. On a panel $q+hx$ with a bound $M$ on $|x|\le R$, charge $2MR^{-23}24^k/h^k$ for derivative $k$ by a geometric sum. Use $R=8$ for the inner position after subtraction of $C$ and for the lift, and $R=12$ for the Laurent correction. For the inner exponentials bound $|\Im\theta|$ by the variation about the center. The cutoffs are split at $.5,2,4$. On the complex disks the bounds for the lift are $10^4$ on the first transition and $2\cdot10^4$ elsewhere, by absolute sums in the cutoff and $L$. The degree seven and eight polynomials for $p,w_p$ have coefficient conversion errors below $5\cdot10^{-14}$ and $2\cdot10^{-15}$ in absolute sum. The program charges the conversion of the geometry coefficients in each of the three derivatives.

\smallskip
\noindent{\it Transport.}
For a target interval $I=[l,r]$ let $e_y,e_v$ bound $|Y-P|,|Y'-P'|$. Use $e_y=e_0+\sup |y|$, $e_v=e_1+\sup |S|(\sup |P'|+e_1)$. Let $m=\sup |P'|+e_v$, $W_m$ be the stored primitive plus $U_m$, and $D_m$ the stored $p$ plus $U_m'$. In the transport use the full derivative of the lift. The errors $e_W,e_D$ in $w,w'$ are bounded by $f_0+2.01\cdot10^{-15}, f_1+6\cdot10^{-14}$ plus, for $l\ge2$,
\begin{equation}
	2.46\sqrt{1.001r}\, e_y,\qquad
	2.46\sqrt{1.001r}\,(e_v+1.1\mathbf1_{l<4}e_y)
	+1.35\,\sup|P'|e_y/\sqrt l.
\end{equation}
These estimates use the first two derivatives of $L$ on the segment and $|\Theta'|/2\le1.1$. Below $7$, write $T=\sup|t-1|$ and $g=\sup|G/s-1|$. For the smooth errors in $V,G/(st), (G/(st))V'$ use respectively
\[
	1.001(e_v+T\sup|P'|),\qquad
	1.001(g+T),\qquad 1.001\{e_2+(g+2.01T)\sup|P''|\}.
\]
Indeed $V'=Y''/t-Y't'/t^2$. The additional error in \eqref{R.F} is bounded by $b_I d(s)$ where
\begin{align}
	b_I&=2.001(\sup|\Im W_m|+e_W)m/\lambda(l),\nonumber\\
	d(s)&=s\lambda\big(|y''/v|+|t'|+|\xi|/m\big).
\end{align}
Since $m>.55$, the norms of $d$ on $(.002,\delta)$ and $(\delta,7)$ are below $\tau_0=2.67\cdot10^{-7}$ and $\tau_1=1.46\cdot10^{-7}$. The remaining product errors are computed in \texttt{solve} as \texttt{le}.

\begin{lemma}\label{C.transport}
	For $7\le s\le96$, replacing $(Y,G,t,V)$ by $(X,s,1,v)$ in $\bar V(3\bar w/2-(G/t)\bar w')$ costs less than $1.1\cdot10^{-5}$ in $L^2(s^3\dd s)$.
\end{lemma}

\begin{proof}
	Keep the following expression together before estimating the difference,
	\[
		\bar V\left(\overline{A(Y)}+\tfrac32\bar w_p-
		(G/t)\bar p+\overline{(Y-GV)L'(Y)}\right),
		\qquad A(z)=\tfrac32 L(z)-zL'(z).
	\]
	On the comparison segments $|A|\le1.11\sqrt s$, $|A'|\le .59/\sqrt s$, $|L'|\le2.24\sqrt s$, $|L''|\le1.3/\sqrt s$. By the proof of Theorem~\ref{R.main}, $s^4|p|\le .175$, $|w_p|\le1$, $|Y-GV|<.004$ and $|G/(st)-1|<2\cdot10^{-9}$. In units of $10^{-6}$, Lemma~\ref{R.high} gives
	\[
		\norm{s^3(V-v)}_2\le2,\quad
		\norm{s^2(|Y-X|+|G-s|)}_2\le2.1,\quad
		\norm{s^2(Y-X-G+s)}_2\le .81 .
	\]
	In particular $\norm{s^2(Y-GV-X+sv)}_2<2.9\cdot10^{-6}$ by writing $GV-sv=(G-s)V+s(V-v)$. In the same units the sum of the costs is at most
	\[
		2(1.12/7+1.6/7^{3/2})
		+1.001\left(\frac{.59\cdot2.1}7+.09\cdot.002\frac{96^2}2+
		2.24\cdot2.9+\frac{.004\cdot1.3\cdot2.1}7\right)<11.
	\]
\end{proof}

For these cells use $b_I=2.001(\sup|\Im W_m|+e_W)/l^3$ and $d=s^4|V'-v'|$ with norm below $\tau_2=7.01\cdot10^{-6}$ by the proof of Theorem~\ref{R.main}. In the curvature term retain the changes of $w$ and of $G/(st)$ against $v'$. In the first transport term compare the reference to the polynomials after Lemma~\ref{C.transport}. This avoids multiplying a uniform relative velocity error by the growing lift.

\medskip
\noindent{\it The principal value on a finite panel.}
Use targets $s\in I=[s_0-h,s_0+h]$, with a common refinement at every trial and geometry endpoint. Here $h,s_0$ denote the half-width and midpoint. In the last integral of \eqref{R.F} put the lift on $[a,\infty)$ aside, taking $a=8$ for $s\le5$ and $a=4$ for $s\ge5$. The finite source density is
\[p+\mathbf1_{u<a}U'.\]
Thus the whole density $p$ is included through $96$ in both cases. For the same-arm pole use a local union $[l,r]$ of source cells, with both endpoints more than $3.5h$ from $s_0$. For $s$ in cells starting below $.00247$ the same-arm density vanishes locally and we use only separated sources. Otherwise put $d=u-s$, $w_0=\max(r-\inf I,\sup I-l)$ and $m_0=r-l$. The lift on the local union is used for low targets only. Extend the target polynomials $P,U_m$ across the union. The local approximation to the integral uses the following jets at $s$.
\begin{equation}\label{C.local}
	\frac1{P'}\left\{
	\pv\int_l^r\frac{\tilde p(u)+U_m'+U_m''d+U_m'''d^2/2}{s-u}\dd u+
	\int_l^r (b_0+(c_0-b_0^2)d)(\tilde p(u)+U_m'(u))\dd u
	\right\},
\end{equation}
where $b_0=P''/(2P')$, $c_0=P'''/(6P')$ and $\tilde p$ is the stored polynomial on each trial panel. The second integral uses exact polynomial moments enclosed by balls. On a trial segment $[a_j,b_j]$ the first integral of the density is
\begin{equation}
	\tilde p_j(s)\left(\log\frac{|s-a_j|}{h}-\log\frac{|s-b_j|}{h}\right)
	+\int_{a_j}^{b_j}\frac{\tilde p_j(u)-\tilde p_j(s)}{s-u}\dd u .
\end{equation}
The last integral is a polynomial. For each internal edge $e$ within $3.25h$ of $s_0$, delete the common logarithm from the analytic model. Charge its root mean square by
\begin{equation}
	2.4\,\sup_I|\tilde p_{\rm right}-\tilde p_{\rm left}|/\inf_I|Y'|.
\end{equation}
Indeed in scaled coordinates the integral of $\log^2|x-e_*|$ over the part where $|x-e_*|\le1$ is at most $4$ and the remaining logarithm has modulus at most $\log 4.25$. The coefficient here is a function of $s$, including the variation away from the edge. The other logarithms have holomorphic branches on $|s-s_0|\le3h$ real on $I$, by reversing the sign of the argument where needed. For an edge at scaled distance $D>3.25$ the modulus is at most $\log(D+3)+3.1$. The bounds for the endpoint logs use $2.1$ in place of $3.1$.

\smallskip
\noindent{\it Error in the local formula.}
Here are details of the estimates implemented in \texttt{Local::setup}. All polynomial majorants on an affine disk are absolute coefficient sums weighted by the radius to the corresponding power. On the union use $v_x$ for the majorant of $P'$, $v_l$ for the lower bound on $|P'|,|Y'|$ on the target. Let $a_i,u_i$ be majorants of $P^{(i)},U_m^{(i)}$ on the union. Subtract the second derivative of the extended target polynomial from those of each overlapping piece before taking majorants. The program checks $|v|\le1.1 v_x$ there. In the comparisons
\begin{equation}
	|Y''-P''|\le e_a+q,\qquad
	|U''-U_m''|\le e_f+A_* q,\qquad
	\norm q_{L^2(l,r)}\le H_*=\frac{1.11v_x\,1.31\cdot10^{-7}}{l\lambda(l)}+1.6\cdot10^{-11}
\end{equation}
use $q=|y''|+|\xi|$. For $e_a$ add $e_2$ to the piece difference. For the lift include $f_2$ and its piece difference. On pieces above $2$ add the chain rule error for $\Theta((u-2)/2)(L(Y)-L(P_{\rm piece}))$. In detail, with $\eta_i$ bounding the position and tangent changes from that piece for $i=0,1$, $V_*=1.1v_x$ and $A_*=2.5\sqrt r$, the extra regular cost is bounded by
\begin{align*}
	&A_*(e_a+2\theta_1\eta_1+\theta_2\eta_0)
	+\frac{1.5}{\sqrt l}\{(a_2+e_a+2\theta_1V_*)\eta_0+2V_*\eta_1\}
	+\frac{2V_*^2}{l^{3/2}}\eta_0 .
\end{align*}
Here $(\theta_1,\theta_2)=(1.11,3)$ below $4$ and $(0,0)$ if $l\ge4$. Use the corresponding first derivative estimate for $e_d$, the error in the lift derivative at the target. On unions where there is no geometry dependent lift take $A_*=0$.

Write $Y_u-Y_s=Y'_s d(1+R)$. Taylor expansion of the polynomial and integration of $q$ give
\begin{align}
	|R|&\le\gamma=(a_2+e_a)w_0/(2v_l)+H_*\sqrt{w_0}/v_l<.10,\nonumber\\
	|R/d-b_0-c_0d|&\le R_0+H_*/(v_l\sqrt{|d|}),\quad
	R_0=\frac{e_a/2+a_4w_0^2/24+(b_*+c_*w_0)e_v}{v_l},
\end{align}
where $b_*=a_2/(2v_l)$, $c_*=a_3/(6v_l)$, $c_1=c_*+b_*^2$. To estimate the error in the regular kernel, multiply the approximation by $1+R$. The integral of the absolute difference between $R/(d(1+R))$ and $b_0+(c_0-b_0^2)d$ is at most
\[
	\frac{(1+w_0(b_*+c_1w_0))(m_0R_0+4H_*\sqrt{w_0}/v_l)
	+m_0 w_0^2 (b_*c_1+b_*c_*+c_*c_1w_0)}{1-\gamma}.
\]
Multiply this bound by a majorant of the finite density. The density error against the regular approximation costs at most
\[m_0(b_*+c_1w_0)(6\cdot10^{-14}+e_d+m_0e_f+A_*H_*\sqrt{m_0}).\]
For the singular lift subtract its derivative error at $s$ before dividing. The cost is at most
\[
	e_d B_{\log}+m_0(e_f+u_4w_0^2/6)+4A_* H_*\sqrt{w_0},
	\qquad B_{\log}=2\{\log(3+\max(s_0-l,r-s_0)/h)+2.1\}.
\]
For a trial panel of half-length $h_j$ meeting the union in length $m_j$, let $z_j\ge1$ bound the absolute value of its affine coordinate on the target disk. The coefficient conversion costs at most
\[5\cdot10^{-14}z_j^6\{7m_j/h_j+z_j(2\log(4+\max(s_0-l,r-s_0)/h)+13)\}.\]
This uses the derivative of the divided difference numerator and both endpoint log bounds, including the removed logarithms in mean square. Divide the resulting errors by $v_l$. Finally the change from $1/Y'$ to $1/P'$ costs at most $e_v/v_l^2$ times the majorant of the retained braces in \eqref{C.local}. The separate log cost above already uses the true denominator. These bounds need no uniform second derivative for the exact profile.

\medskip
\noindent{\it The two separated integrals at the endpoints.}
Let $z=P(s)$ and $A$ be the Laurent value at $a$, where $a=8$ on the low target range, $a=4$ on the high range. In the model, add the following series to the finite integral of the simple poles,
\begin{align}
	a=8:\quad &-2z\sum_{n=0}^{39}(z/A)^{2n}\sum_\alpha
	\frac{\alpha c_\alpha A^{\alpha-2}}{2+2n-\alpha},\nonumber\\
	a=4:\quad &\pi\sum_\alpha\alpha c_\alpha\cot(\pi\alpha/2)z^{\alpha-1}
	-\frac2z\sum_{n=0}^{99}(A/z)^{2n}\sum_\alpha
	\frac{\alpha c_\alpha A^\alpha}{2n+\alpha}.
\end{align}
The first identity with the infinite sum follows by geometric expansion. The second uses Proposition~\ref{R.tail} with the mean of the two bypasses at $z$. It applies for all $s\ge5$ since $\Re Y$ is increasing above $4$, and $|Y_s|>|Y_4|$. In the exact formula the endpoint is $Y_a$ and the target is $Y_s$.

On the target disks of tripled radius, $|z|<5.11$ in the first computation and $\Re z>4.98$ in the second. The series majorants are $60$ and $50\sqrt r$, respectively, where $r$ is the right endpoint of the target cell. For the real targets use $|Y_a-A|<1.3\cdot10^{-10}$ at $4$ and $<10^{-10}$ at $8$. The costs for the two replacements and the discarded powers are bounded by
\[
	10e_y+3\cdot10^{-10}+10^{-13},\qquad
	150e_y/\sqrt l+35\cdot1.3\cdot10^{-10}/l+2\cdot10^{-12}.
\]
For instance, the endpoint derivative is $-K(z,A)L'(A)$, with modulus below $3$ and $35/l$, respectively. For the target derivative use the displayed series with the factors $2n+1$, summing the tails with ratios $.640^2$ and $.805^2$ respectively. The absolute sum of the inner coefficients for the first series is at most $1.58$ for $n=0$ and $.35$ for $n\ge1$. For the second series, before multiplication by $2/z$, it is at most $15$ for $n=0$ and $10$ for $n\ge1$. These bounds also give the stated truncation errors.

In the double pole of \eqref{R.F} use unit density on $[.002,192]$ with the model curve. Put $b=.002$, using the stored binary endpoint for this computation. Add $b/(z+C)^2+1/(z+192)$. If $z_-$ bounds the real part of both targets from below, and $d_c$ bounds $|z+C|$ from below after subtracting $e_y+.00051$, the error before multiplication by $1/(2\pi\I)$ is at most
\begin{equation}
	1.54\left(\frac{5.12\cdot10^{-7}}{(z_-+.129)^2}
	+\frac{2.006(5.1\cdot10^{-7}+be_y)}{d_c^3}
	+\frac{10^{-6}+e_y}{(z_-+191)^2}\right)
\end{equation}
plus the change on the finite source range. Indeed $|2h_c|<1.54$. Use $\norm{t-1}_1$ on the entire half-line, $|Y_u-C|\le .245u+4.01\cdot10^{-9}$ at the inner end and $|Y_u-u|<10^{-6}$ above $192$. The code checks $d_c>.33$.

\smallskip
\noindent{\it Grouping by position.}
Use the two targets $z,-z$, with a minus sign on the simple pole at $-z$. Split the source centers at a median along the longer side of their enclosing rectangle. This merely chooses the summation order. Every accepted group is verified by its disks. For the same-arm pole the local cells are omitted, including the possibility of spatially interlaced groups. To check an omission the code stores the minimum and maximum source indices and tests the distance to a disk containing every omitted center. The inclusion of each such center in the disk is checked in \texttt{solve}. When the index and disk tests do not settle a group, split it.

Let $D$ be the distance of the centers, $R_t,R_u$ the two radii and $R_t^+,R_u^+$ the radii covering the tripled complex disks of their parameters. The tests in \texttt{Job::tree} enforce
\[
	\begin{aligned}
		d&=D-R_t-R_u>10^{-8},&\rho&=R_u/(D-R_t)<.317,\\
		d_s&=D-R_t-R_u^+>.001D,&d_t&=D-R_t^+-R_u>.001D
	\end{aligned}
\]
with $.28$ in place of $.317$ for high targets. Write $m$ for an upper bound of the model finite density, $m^+$ for the complex-disk bound, $e$ for its change to the exact density and $a_0$ for the total length of the group. The chord error divided by $d$ has upper bound
\[
	\gamma=\frac1d\min\{e_{y,t}+e_{y,u},
	.000075(D+R_t+R_u)+1.001(e_{0,t}+e_{0,u})\}.
\]
In the same-arm comparison there is a third bound
\begin{equation}\label{C.lip}
	\gamma_{\rm lip}=\frac{e_{0,t}+e_{0,u}+\sup|s-u|\sup|Sv|}{d}
\end{equation}
which can be included in the minimum. For \eqref{C.lip} use the entire suffix starting at the smaller parameter, and integrate $y'=Sv$. This step avoids a large cost from two independent position errors at close points. The program checks the resulting $\gamma<.004$. Thus the absolute changes for the simple pole and the double pole with coefficient $2h_c$ cost
\[
	1.006\,\frac{a_0}{d}(m\gamma+e),\qquad
	1.54\cdot2.02\,\frac{a_0}{d^2}\gamma .
\]

For the analytic target model take the exact source integral of the stored polynomials. At real Gauss targets evaluate the source by Gauss quadrature and expand the point-source reciprocals about the group center through degree $19$. Integrate powers by weighted sums at the source nodes. Translate these moments to the parent center by the binomial identity. For a complex function bounded by $M$ on the tripled disk, its Gauss mean error is at most
\begin{equation}\label{C.rule}
	3M\,3^{-2N}
\end{equation}
by Taylor truncation, positivity and exactness to degree $2N-1$. We use $N=20,28$ for low and high ranges. The source quadrature and expansion errors together are bounded respectively by
\begin{align*}
	&10^{-18}a_0m^+/d_s+1.5(a_0/d)m\rho^{20},\\
	&1.54\{10^{-18}a_0/d_s^2+33(a_0/d^2)\rho^{20}\}.
\end{align*}
For the double pole sum $(k+1)\rho^k$ over $k\ge20$. On the target disk use $a_0m/d_t$ and $1.54a_0/d_t^2$ for the two integral majorants. This order of estimation does not require the moment expansion to converge on the entire tripled target disk.

\smallskip
\noindent{\it Arithmetic.}
In the preparation, Python-FLINT encloses the real and complex calculations with balls. Binary64 conversions are checked against the source enclosures. The C++ part uses the midpoint and radius in \texttt{ball.hpp} with IEEE binary64 arithmetic, round to nearest, gradual underflow, no fast math and contraction disabled. Each basic operation on balls adds $3\cdot10^{-16}$ times the modulus of the computed center and $10^{-290}$ and inflates the resulting radius by a factor $1+10^{-14}$. This covers the midpoint rounding and the fewer than ten operations on a positive radius. The division guard requires a denominator radius below half its center modulus. For $\log x$, reduce by powers of two to $|(x-1)/(x+1)|<.18$ and sum the odd series through degree $37$, with remainder below $10^{-28}$. The Gauss nodes and weights are checked at 200 bits.

We detail the part using floating centers for speed, \texttt{Job::sum}. For each group and order $k$ take the sums of the real and imaginary moment radii $r_k$ for the density and $s_k$ for unit weight. The cost is bounded by
\[
	d^{-1}\sum_{k<20}r_k(\rho_*/R_u)^k+
	1.54d^{-2}\sum_{k<20}(k+1)s_k(\rho_*/R_u)^k,
\]
omitting the second part for the positive target. Use $\rho_*=.31701$ or $.28001$. The code sums the two polynomials by Horner's rule in the reciprocal of the difference of centers, using the actual target node instead of its disk center. The interval radius $\eta<6\cdot10^{-13}$ of that node costs at most
\[(a_0/d)(1.02m+3.3/d)\eta/d\]
by differentiating the two pole expansions, dropping $3.3/d$ when unused.

For completeness, with unit roundoff $u=2^{-53}$, two subtractions, two squares, one sum, a reciprocal and two products give absolute reciprocal error at most $12u$ times its modulus. A complex product costs at most $6u$ times the product of the moduli and an addition at most $2u$ times the sum. Propagation through at most 20 stages and the two outer factors therefore costs at most $(1+40u)^{24}-1$ times the absolute sum of terms. The latter is at most $1.01$ times
\[(a_0/d)(m+10^{-12})+1.54a_0/d^2\]
by geometric summation and the checked moment radii (relative bounds below $2\cdot10^{-8}$, with $m+10^{-12}$ for the first term). The last term is again only used for the negative target. Fewer than 15000 groups enter each sum. Allowing $(1+2u)^{15000}$ for accumulation, the code charges $2\cdot10^{-11}$ or $6\cdot10^{-12}$ times the respective absolute sums. An additional $10^{-300}$ per scalar operation for subnormal results fits these allowances since $d>10^{-8}$, the pole order after expansion is at most 21 and cell lengths exceed $2\cdot10^{-13}$. The regular error also has a one percent reserve and $10^{-14}$ added per target value.

\medskip
\noindent{\it Assembly of the bounds.}

\begin{proof}[Proof of Proposition~\ref{C.compact}]
	Let $F_I$ be the analytic model on a cell, with the separated integrals above and the local expression in \eqref{C.local}. For conjugation on an interval use $f^\#(z)=\overline{f(\bar z)}$. The program bounds $F_I$ on $|s-s_0|\le3h$ by $\mathcal B_I$ (\texttt{big}). It uses absolute coefficient sums in the transport, the denominator bound $2|P'(s_0)|-\sup_3|P'|_{\rm maj}$ in \eqref{C.local}, and the tripled-disk majorants above. The constant $4$ includes the center, both elementary double-pole endpoints and the effect of independent conversion of the primitive and density in this majorant. In fact the trial half-widths exceed $3\cdot10^{-6}$, the affine coordinate on a tripled subcell has modulus at most $3$, and the derivative discrepancy is below
	\[5\cdot10^{-14}3^7+2\cdot10^{-15}\cdot8\cdot3^7/(3\cdot10^{-6}).\]
	The extra factor $|sP'|$ on these disks is below $200$ by \cite{SWZexist} and the checked tangent majorants. For example on each panel the derivative sum on the tripled disk is less than $1.2$ times the modulus at its center.

	Write $a_I=2h$ and let $\langle\cdot\rangle_I$ denote the mean. The code uses \eqref{C.rule} on $F_I F_I^\#$, $F_I$ and $s\Im(P'F_I)$, where the imaginary part is also extended by reflection. In the squared norm the multipliers of $\mathcal B_I^2$ are $3\cdot10^{-19}$ and $3\cdot10^{-26}$, respectively. The stored numbers $n_I$ (\texttt{nf}) bound $\langle|F_I|^2\rangle_I^{1/2}$. With $e_I$ (\texttt{er}) the regular and log costs, the preceding estimates give a decomposition
	\[
		F=F_I+R_I+R_d+R_\infty,\quad
		\langle |R_I|^2\rangle_I^{1/2}\le e_I,\quad |R_d|\le b_I d,\quad
		\norm{s^{3/2}R_\infty}_2<1.1\cdot10^{-5}.
	\]
	Here $R_\infty$ is supported on $s\ge7$. Set $N_I=n_I+e_I$, and denote the three bands split at $\delta,7$ by $B_k$, $k=0,1,2$.

	For $J$ store the signed Gauss mean $\mu_I$ of $s\Im(P'F_I)$ with its arithmetic radius. For a completed cell below $4$ add $a_I\mu_I$ to the prefix and add
	\[
		a_I\left[r(m e_I+e_v n_I)+10^{-18}(s_0+3h)
		\sup_3|P'|_{\rm maj}\mathcal B_I\right]
	\]
	to the absolute error, with $I=[l,r]$ and $m=\sup_I|P'|+e_v$. For a partial cell bound its integral by $a_Irm N_I$. To the upper bound for the absolute prefix through the current cell add
	\[
		\sum_k\tau_k\left(\sum_{\substack{I'\subset B_k\\ I'\ {\rm through}\ I}}
		a_{I'}(r_{I'}m_{I'}b_{I'})^2\right)^{1/2}.
	\]
	Multiply by $2\pi/l$ to obtain $J_I$, an upper bound for $|J|$ on $I$. Use zero above $4$.

	For a pole $z_*$ in a rational test use the stored position center $z_I$ and $q=|z_I-z_*|$. Let $u_I$ bound $|Y-z_I|$ on the cell and put $v_0=q-u_I>.12$. Sum the complex Gauss means multiplied by $a_I/(z_I-z_*)$, adding the following to the absolute error,
	\[
		a_I\left\{10^{-18}\mathcal B_I/q+
		\big((1+T)e_I+(T+u_I/q)n_I\big)/v_0\right\}.
	\]
	For each band add $\tau_k$ times the $L^2$ norm of $(1+T)b_I/v_0$ for one pole. For two poles sum the two squared estimates inside the norm and multiply the sum by two. Finally take the Euclidean norm over the four tests. Add $5\cdot10^{-7}$ since $\norm{(\Psi_a(Y)t)_a}_{\ell^2}\le4.1/s$ for $s\ge7$ and $\norm{s^{-5/2}}_{2,(7,\infty)}=1/98$.

	On each cell the program computes upper bounds $A_I,C_I$ for
	\[
		2\pi\sqrt{|H_Y|^2/w_1^2+s^4|Y'|^2/(Bw_2)^2},\qquad
		\sqrt{w_1^{-2}+4w_2^{-2}} .
	\]
	For $H_Y$ use $|W|(.5+5.84|W|)/|Y|$, expanding $W$ about $z_I^2-C^2$ with $5\cdot10^{-10}$ for the center change. Hence
	\begin{align}
		L_m\le{}&\left(\sum_I a_I(A_I N_I+C_I J_I)^2\right)^{1/2}
		+\left(\sum_k\tau_k^2\sup_{I\subset B_k}(A_I b_I)^2\right)^{1/2}
		+.00045+2.93j.
	\end{align}
	We used $A_I<40 l^{3/2}$ for $l\ge7$. For the pairing use $|g(G)t|\le8.01$ on the compact range by the explicit formula of \eqref{N.test}, or the bound $(.69|\log G|+3.62)t$. Use $\sum a_I N_I+\sum_k\tau_k(\sum_{I\subset B_k}a_I b_I^2)^{1/2}+1.2\cdot10^{-6}$ for the $L^1$ cost.

	The stored lower endpoint exceeds $.002$ by less than $5\cdot10^{-20}$. The analytic disk of Proposition~\ref{T.corebound} contains the intervening targets, since $.245s+4.01\cdot10^{-9}<.000492$. Even $|F|\le1$ there costs less than $10^{-7}$ in each of the energy and pairing. Indeed use $2\pi |H_Y|,2\pi s^2|Y'|/B\le1.6s$ there and $s|Y'|<1$ in the prefix, including the part up to $4$. The code adds these two allowances at the end.

	The run has 549439 low targets and 3834 high targets, with independent checks of coverage. The following entries are upper bounds. The first three numerical columns are the $L^2$ norms on the band of the indicated piecewise constants.
	\begin{center}
		\begin{tabular}{@{}lrrrr@{}}
			\toprule
			Band & $A_I n_I$ & $A_I e_I$ & $C_I J_I$ & $\tau_k\sup A_I b_I$\\
			\midrule
			$[.002,\delta]$ & $.000267$ & $.000001$ & $.001524$ & $.0000014$\\
			$[\delta,7]$ & $.000075$ & $.001075$ & $.001384$ & $.005677$\\
			$[7,96]$ & $.000096$ & $.000365$ & $0$ & $.000529$\\
			\bottomrule
		\end{tabular}
	\end{center}
	The sums in \texttt{reduce.cpp} use each cell before rounding to this table. They give
	\begin{equation}
		j<.000087,\quad M<.000053,\quad L_m<.009,\quad
		E_m<.0091,\quad |\Im\int g(G)tF_m\dd s|<.00075 .
	\end{equation}
	This proves Proposition~\ref{C.compact}.
\end{proof}

\endgroup

\begin{proof}[Completion of the proof of Proposition~\ref{Prop.computation}]
	We use the test $g$ in \eqref{N.test} and the corrected trial $\widehat H_1$ in Theorem~\ref{R.main}. By Proposition~\ref{T.point}, since the correction vanishes near zero,
	\[-.69712<\mathfrak p(h_c)<-.69710,\qquad h_c=\widehat H_1(0+).\]
	By Lemma~\ref{T.flex} we can apply \eqref{T.green} to $\widehat H_1-H_o$ in $X_{1/4}$. We split the right hand side only after applying \eqref{T.goal}. Indeed, for $f=A_{1/2}\widehat H_1$ we have
	\[f\circ G=F_i+F_m+F_e,\qquad F_i=\mathbf1_{s<.002}F,\quad F_m=\mathbf1_{[.002,96]}F,\quad F_e=f\circ G-\mathbf1_{s\le96}F.\]
	Thus we need no estimate of the value at the center for the inverse applied to each of the three terms separately. By Propositions~\ref{T.corebound} and \ref{C.compact} and the proof of Theorem~\ref{R.main}, we have
	\[\mathcal E(f)<.000128+.0091+.004,\qquad |[g,f]|<.000106+.00075+.000001.\]
	By \eqref{N.result} and Theorem~\ref{W.main}, using the same primitive based at zero on the two intervals, we get
	\[\mathcal G(g)^2<8.3^2+\left(\sqrt{(5.1+.79)^2+(5.2+2.65)^2}+.28\right)^2<13.22^2.\]
	It follows from \eqref{T.goal} that
	\[|P_0-\mathfrak p(h_c)|<.000857+13.22(.000128+.0091+.004)=.17573116.\]
	Hence $-.87285116<P_0<-.52136884$, which implies \eqref{Eq.oddproj}.
\end{proof}

\bigskip
\noindent{\bf Verification of the numerical estimates.}
The computations in Subsections~\ref{s:inverse} and \ref{s:sign} use the reference curve in \cite{SWZexist}. The verification archive \nolinkurl{Moore_Reviewed.zip} contains the input data, the programs for the estimates of the quadratic forms, the test function and the trial solution, and the instructions for running them with the archive \nolinkurl{TwoCenterVortexSheets-Verification-v1.0.0.zip} of \cite{SWZexist}. In particular, the checks of Proposition~\ref{C.compact} use the same trial as Proposition~\ref{T.point}. The archive and the instructions for reproducing the numerical estimates of both papers are available at \url{https://github.com/Feng-Shao99/DoubleCenter-VortexSheet-Verification/releases/tag/v2.0.0}.


\section*{Acknowledgments}
F. Shao is supported by the China National Postdoctoral Program for Innovative Talents under Grant BX2026005. Z. Zhang is partially supported by the National Natural Science Foundation of China under Grant 12288101.

\medskip
\noindent{\bf Disclosure of AI assistance.} On November 12, 2026, we asked ChatGPT-6 Pro (OpenAI) whether one could justify the description of a vortex sheet after the first singular time given by Pullin and Shen \cite{PullinShen}. The first author suggested looking for a solution with a Kaden spiral near each of two different centers and a flat sheet at infinity. The study of the corresponding similarity equation led to \cite{SWZexist}.

\smallskip
In an earlier construction the initial value differed from a single Fourier mode by a quantity smaller than any prescribed power of the amplitude. Since the Birkhoff-Rott equation is ill-posed in Sobolev spaces, the smallness of the error alone did not give a comparison of the two solutions up to the singular time. We asked GPT-6.3 Astra (Extra High) whether one could take exactly the initial value in \cite[(2.5)]{PullinShen}. In Section~\ref{Sec.sine} the unknown in the continuity argument is a complex characteristic label. All the Fourier coefficients of the initial value are prescribed. A further question was whether the sheet at the singular time satisfies the hypotheses of Theorem~\ref{Thm.pos}. An expansion on a fixed sector at a singular point did not suffice. One has to continue the two branches to the region $\Re s+|\Im s|<\log d_*$ in the logarithmic variable and identify them with the solution obtained from the initial value. This led to the estimates in Sections~\ref{Sec.cover} and \ref{Sec.contour}.

\smallskip
ChatGPT participated in the mathematical research and in writing the paper. It proposed and revised arguments for the characteristic equations, the Cauchy integrals, the linearized equation at a spiral, the nonlinear construction and the passage to the weak Euler equations. It also assisted in checking the choice of the branch and the identification of the solutions in Proposition~\ref{c.chart}.

\smallskip
A question left by the construction was whether the term of order $h^{3/2}$ in the distance between the centers contains a power of $\log h$. In discussing this question we were led to consider the difference of the two center positions before taking its absolute value. ChatGPT helped derive the estimates for the odd equation at $1/2$ and the integral identity for the value at the center. The first trial gave a small error on a bounded interval. Its error at infinity was too large for the estimate of the coefficient. ChatGPT helped construct the correction at infinity and wrote and revised the programs used for the bounds in Section~\ref{Sec.motion}. It was also used to compare the normalizations in \cite{PullinShen}, to check references and to generate the figures. The authors are responsible for the arguments, computations and text.





\begin{thebibliography}{99}

	\bibitem{Alexander} R. C. Alexander, Family of similarity flows with vortex sheets. {\it Phys. Fluids}, {\bf 14} (1971), 231-239.

	\bibitem{BCLP} G. Baker, C. Chang, S. G. Llewellyn Smith and D. I. Pullin, Long-wavelength equations of motion for thin double vorticity layers. {\it J. Fluid Mech.}, {\bf 942} (2022), A5.

	\bibitem{BakerPham} G. R. Baker and L. Pham, A comparison of blob methods for vortex sheet roll-up. {\it J. Fluid Mech.}, {\bf 547} (2006), 297-316.

	\bibitem{BakerShelley} G. R. Baker and M. J. Shelley, On the connection between thin vortex layers and vortex sheets. {\it J. Fluid Mech.}, {\bf 215} (1990), 161-194.

	\bibitem{BCS} B. Bieganowski, T. Cie\'slak and J. Siemianowski, Time-zero limits of Kaden's spirals and 2D Euler. \mbox{arXiv:2305.15356}, 2023.

	\bibitem{Birkhoff} G. Birkhoff, Helmholtz and Taylor instability. {\it Proc. Sympos. Appl. Math.}, {\bf 13}, 55-76. American Mathematical Society, Providence, RI, 1962.

	\bibitem{BrownRoshko} G. L. Brown and A. Roshko, On density effects and large structure in turbulent mixing layers. {\it J. Fluid Mech.}, {\bf 64} (1974), 775-816.

	\bibitem{CGSS} R. E. Caflisch, F. Gargano, M. Sammartino and V. Sciacca, Complex singularity analysis for vortex layer flows. {\it J. Fluid Mech.}, {\bf 932} (2022), A21.

	\bibitem{CLS} R. E. Caflisch, M. C. Lombardo and M. Sammartino, Vortex layers of small thickness. {\it Comm. Pure Appl. Math.}, {\bf 73} (2020), no. 10, 2104-2179.

	\bibitem{CO86} R. E. Caflisch and O. F. Orellana, Long time existence for a slightly perturbed vortex sheet. {\it Comm. Pure Appl. Math.}, {\bf 39} (1986), 807-838.

	\bibitem{CO89} R. E. Caflisch and O. F. Orellana, Singular solutions and ill-posedness for the evolution of vortex sheets. {\it SIAM J. Math. Anal.}, {\bf 20} (1989), 293-307.

	\bibitem{CaflischSemmes} R. E. Caflisch and S. Semmes, A nonlinear approximation for vortex sheet evolution and singularity formation. {\it Phys. D}, {\bf 41} (1990), 197-207.

	\bibitem{CKO} T. Cie\'slak, P. Kokocki and W. S. O\.za\'nski, Well-posedness of logarithmic spiral vortex sheets. {\it J. Differential Equations}, {\bf 389} (2024), 508-539.

	\bibitem{CKOinst} T. Cie\'slak, P. Kokocki and W. S. O\.za\'nski, Linear instability of symmetric logarithmic spiral vortex sheets. {\it J. Math. Fluid Mech.}, {\bf 26} (2024), Paper No. 21, 27 pp.

	\bibitem{CBT} S. J. Cowley, G. R. Baker and S. Tanveer, On the formation of Moore curvature singularities in vortex sheets. {\it J. Fluid Mech.}, {\bf 378} (1999), 233-267.

	\bibitem{Delort} J.-M. Delort, Existence de nappes de tourbillon en dimension deux. {\it J. Amer. Math. Soc.}, {\bf 4} (1991), no. 3, 553-586.

	\bibitem{DeVoriaMohseni} A. C. DeVoria and K. Mohseni, Vortex sheet roll-up revisited. {\it J. Fluid Mech.}, {\bf 855} (2018), 299-321.

	\bibitem{DiPernaMajda} R. J. DiPerna and A. J. Majda, Concentrations in regularizations for 2-D incompressible flow. {\it Comm. Pure Appl. Math.}, {\bf 40} (1987), 301-345.

	\bibitem{DR} J. Duchon and R. Robert, Global vortex sheet solutions of Euler equations in the plane. {\it J. Differential Equations}, {\bf 73} (1988), no. 2, 215-224.

	\bibitem{Elling} V. Elling, Algebraic spiral solutions of 2d incompressible Euler. {\it J. Differential Equations}, {\bf 255} (2013), no. 11, 3749-3787.

	\bibitem{Elling2} V. Elling, Self-similar 2d Euler solutions with mixed-sign vorticity. {\it Comm. Math. Phys.}, {\bf 348} (2016), 27-68.

	\bibitem{EG} V. Elling and M. V. Gnann, Variety of unsymmetric multibranched logarithmic vortex spirals. {\it European J. Appl. Math.}, {\bf 30} (2019), 23-38.

	\bibitem{ElyBaker} J. S. Ely and G. R. Baker, High-precision calculations of vortex sheet motion. {\it J. Comput. Phys.}, {\bf 111} (1994), 275-281.

	\bibitem{EFM} A. Enciso, A. J. Fern\'andez and D. Meyer, Desingularization of vortex sheets for the 2D Euler equations. \mbox{arXiv:2505.18655}, 2025.

	\bibitem{Helmholtz} H. von Helmholtz, On discontinuous movements of fluids. {\it Philos. Mag.} (4), {\bf 36} (1868), 337-346.

	\bibitem{HigdonPozrikidis} J. J. L. Higdon and C. Pozrikidis, The self-induced motion of vortex sheets. {\it J. Fluid Mech.}, {\bf 150} (1985), 203-231.

	\bibitem{Kaden} H. Kaden, Aufwicklung einer unstabilen Unstetigkeitsfl\"ache. {\it Ingenieur-Archiv}, {\bf 2} (1931), 140-168.

	\bibitem{Kambe} T. Kambe, Spiral vortex solution of Birkhoff-Rott equation. {\it Phys. D}, {\bf 37} (1989), 463-473.

	\bibitem{Kaneda} Y. Kaneda, A family of analytical solutions of the motions of double-branched spiral vortex sheets. {\it Phys. Fluids A}, {\bf 1} (1989), 261-266.

	\bibitem{Krasny86a} R. Krasny, A study of singularity formation in a vortex sheet by the point-vortex approximation. {\it J. Fluid Mech.}, {\bf 167} (1986), 65-93.

	\bibitem{Krasny86b} R. Krasny, Desingularization of periodic vortex sheet roll-up. {\it J. Comput. Phys.}, {\bf 65} (1986), 292-313.

	\bibitem{Krasny87} R. Krasny, Computation of vortex sheet roll-up in the Trefftz plane. {\it J. Fluid Mech.}, {\bf 184} (1987), 123-155.

	\bibitem{KN} R. Krasny and M. Nitsche, The onset of chaos in vortex sheet flow. {\it J. Fluid Mech.}, {\bf 454} (2002), 47-69.

	\bibitem{Lebeau} G. Lebeau, R\'egularit\'e du probl\`eme de Kelvin-Helmholtz pour l'\'equation d'Euler 2d. {\it ESAIM Control Optim. Calc. Var.}, {\bf 8} (2002), 801-825.

	\bibitem{LNS} M. C. Lopes Filho, H. J. Nussenzveig Lopes and S. Schochet, A criterion for the equivalence of the Birkhoff-Rott and Euler descriptions of vortex sheet evolution. {\it Trans. Amer. Math. Soc.}, {\bf 359} (2007), no. 9, 4125-4142.

	\bibitem{MB} A. J. Majda and A. L. Bertozzi, {\it Vorticity and incompressible flow}. Cambridge Texts in Applied Mathematics, 27. Cambridge University Press, Cambridge, 2002.

	\bibitem{MBO} D. I. Meiron, G. R. Baker and S. A. Orszag, Analytic structure of vortex sheet dynamics. Part 1. Kelvin-Helmholtz instability. {\it J. Fluid Mech.}, {\bf 114} (1982), 283-298.

	\bibitem{MS} F. Mengual and L. Sz\'ekelyhidi Jr., Dissipative Euler flows for vortex sheet initial data without distinguished sign. {\it Comm. Pure Appl. Math.}, {\bf 76} (2023), 163-221.

	\bibitem{Moore74} D. W. Moore, A numerical study of the roll-up of a finite vortex sheet. {\it J. Fluid Mech.}, {\bf 63} (1974), 225-235.

	\bibitem{Moore78} D. W. Moore, The equation of motion of a vortex layer of small thickness. {\it Stud. Appl. Math.}, {\bf 58} (1978), 119-140.

	\bibitem{Moore79} D. W. Moore, The spontaneous appearance of a singularity in the shape of an evolving vortex sheet. {\it Proc. Roy. Soc. London Ser. A}, {\bf 365} (1979), no. 1720, 105-119.

	\bibitem{MooreSaffman} D. W. Moore and P. G. Saffman, Axial flow in laminar trailing vortices. {\it Proc. Roy. Soc. London Ser. A}, {\bf 333} (1973), 491-508.

	\bibitem{Nirenberg} L. Nirenberg, An abstract form of the nonlinear Cauchy-Kowalewski theorem. {\it J. Differential Geom.}, {\bf 6} (1972), no. 4, 561-576.

	\bibitem{NitscheKrasny} M. Nitsche and R. Krasny, A numerical study of vortex ring formation at the edge of a circular tube. {\it J. Fluid Mech.}, {\bf 276} (1994), 139-161.

	\bibitem{Prandtl} L. Prandtl, \"Uber die Entstehung von Wirbeln in der idealen Fl\"ussigkeit, mit Anwendung auf die Tragfl\"ugeltheorie und andere Aufgaben. In {\it Vortr\"age aus dem Gebiete der Hydro- und Aerodynamik} (Innsbruck, 1922), 18-33. Springer, Berlin, 1924.

	\bibitem{Pullin78} D. I. Pullin, The large-scale structure of unsteady self-similar rolled-up vortex sheets. {\it J. Fluid Mech.}, {\bf 88} (1978), 401-430.

	\bibitem{Pullin89} D. I. Pullin, On similarity flows containing two-branched vortex sheets. In {\it Mathematical aspects of vortex dynamics} (Leesburg, VA, 1988), 97-106. SIAM, Philadelphia, PA, 1989.

	\bibitem{PP} D. I. Pullin and W. R. C. Phillips, On a generalization of Kaden's problem. {\it J. Fluid Mech.}, {\bf 104} (1981), 45-53.

	\bibitem{PSader} D. I. Pullin and J. E. Sader, On the starting vortex generated by a translating and rotating flat plate. {\it J. Fluid Mech.}, {\bf 906} (2021), A9.

	\bibitem{PullinShen} D. I. Pullin and N. Shen, On vortex-sheet evolution beyond singularity formation. {\it J. Fluid Mech.}, {\bf 976} (2023), A17.

	\bibitem{Rosenhead} L. Rosenhead, The formation of vortices from a surface of discontinuity. {\it Proc. Roy. Soc. London Ser. A}, {\bf 134} (1931), 170-192.

	\bibitem{Rott} N. Rott, Diffraction of a weak shock with vortex generation. {\it J. Fluid Mech.}, {\bf 1} (1956), no. 1, 111-128.

	\bibitem{Saffman} P. G. Saffman, {\it Vortex dynamics}. Cambridge Monographs on Mechanics and Applied Mathematics. Cambridge University Press, Cambridge, 1992.

	\bibitem{Schochet} S. Schochet, The weak vorticity formulation of the 2-D Euler equations and concentration-cancellation. {\it Comm. Partial Differential Equations}, {\bf 20} (1995), no. 5-6, 1077-1104.

	\bibitem{SWZ1} F. Shao, D. Wei and Z. Zhang, Self-similar algebraic spiral solution of 2-D incompressible Euler equations. {\it Ann. PDE}, {\bf 11} (2025), no. 1, Paper No. 13.

	\bibitem{SWZ2} F. Shao, D. Wei and Z. Zhang, Self-similar algebraic spiral vortex sheets of 2-D incompressible Euler equations. {\it Ann. PDE}, {\bf 12} (2026), no. 1, Paper No. 10.

	\bibitem{SWZexist} F. Shao, D. Wei and Z. Zhang, Two-center algebraic spiral vortex sheets for the two-dimensional Euler equations. Preprint, 2026.


	\bibitem{Shelley} M. J. Shelley, A study of singularity formation in vortex-sheet motion by a spectrally accurate vortex method. {\it J. Fluid Mech.}, {\bf 244} (1992), 493-526.

	\bibitem{Sohn} S.-I. Sohn, Self-similar roll-up of a vortex sheet driven by a shear flow: Hyperbolic double spiral. {\it Phys. Fluids}, {\bf 28} (2016), no. 6, 064104.

	\bibitem{SSBF} C. Sulem, P.-L. Sulem, C. Bardos and U. Frisch, Finite time analyticity for the two- and three-dimensional Kelvin-Helmholtz instability. {\it Comm. Math. Phys.}, {\bf 80} (1981), 485-516.

	\bibitem{Szekelyhidi} L. Sz\'ekelyhidi Jr., Weak solutions to the incompressible Euler equations with vortex sheet initial data. {\it C. R. Math. Acad. Sci. Paris}, {\bf 349} (2011), no. 19-20, 1063-1066.

	\bibitem{Thomson} W. Thomson, Hydrokinetic solutions and observations. {\it Philos. Mag.} (4), {\bf 42} (1871), 362-377.

	\bibitem{Thorpe71} S. A. Thorpe, Experiments on the instability of stratified shear flows: miscible fluids. {\it J. Fluid Mech.}, {\bf 46} (1971), 299-319.

	\bibitem{Thorpe73} S. A. Thorpe, Experiments on instability and turbulence in a stratified shear flow. {\it J. Fluid Mech.}, {\bf 61} (1973), 731-751.

	\bibitem{Thorpe12} S. A. Thorpe, On the Kelvin-Helmholtz route to turbulence. {\it J. Fluid Mech.}, {\bf 708} (2012), 1-4.

	\bibitem{WilcoxMurray} G. Wilcox and R. Murray, A modern approach to the Kelvin-Helmholtz instability on circular vortex sheets. \mbox{arXiv:2408.08220}, 2024.

	\bibitem{WinantBrowand} C. D. Winant and F. K. Browand, Vortex pairing: the mechanism of turbulent mixing-layer growth at moderate Reynolds number. {\it J. Fluid Mech.}, {\bf 63} (1974), 237-255.

	\bibitem{Wu} S. Wu, Mathematical analysis of vortex sheets. {\it Comm. Pure Appl. Math.}, {\bf 59} (2006), 1065-1206.
\end{thebibliography}
\end{document}